\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage[hidelinks]{hyperref}
\newcommand{\versiondate}{December 22, 2026}
\hypersetup{
  pdftitle={Harper's theorem and tensor rigidity for Hermitian lattices},
  pdfauthor={Dakota Charles Baker},
  pdfsubject={Version 2, \versiondate},
  pdfkeywords={Hermitian vector bundles, Euclidean lattices, Arakelov geometry, slopes, tensor products, edge-isoperimetric inequality, Takagi function, stability, root lattice A3}
}
\usepackage[nameinlink,noabbrev]{cleveref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem*{theoremA}{Theorem A}
\newtheorem*{theoremB}{Theorem B}
\newtheorem*{theoremC}{Theorem C}
\newtheorem*{theoremD}{Theorem D}
\newtheorem*{corollaryE}{Corollary E}
\newtheorem*{theoremF}{Theorem F}
\newtheorem*{theoremG}{Theorem G}
\newtheorem*{theoremR}{Theorem R}
\newtheorem*{theoremS}{Theorem S}
\newtheorem*{corollaryS}{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\OK}{\mathcal{O}_K}
\newcommand{\hdeg}{\widehat{\deg}}
\newcommand{\hmu}{\widehat{\mu}}
\newcommand{\mumax}{\widehat{\mu}_{\max}}
\newcommand{\mumin}{\widehat{\mu}_{\min}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\Var}{\operatorname{Var}}

\newcommand{\End}{\operatorname{End}}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Lz}{\mathcal{L}}
\newcommand{\defeq}{\coloneqq}
\newcommand{\eps}{\varepsilon}
\newcommand{\Ebar}{\overline{E}}
\newcommand{\Fbar}{\overline{F}}

\title[Harper's theorem and tensor rigidity]{Harper's theorem and tensor rigidity\\
for Hermitian lattices}
\author{Dakota Charles Baker}
\email{dcb@dakotacharlesbaker.com}
\subjclass[2020]{Primary 14G40; Secondary 11H06, 11G50, 05C35}
\keywords{Hermitian vector bundles, Euclidean lattices, slopes, tensor
products, edge-isoperimetric inequality, Takagi function, stability, root
lattice $A_3$}

\begin{document}

\begin{abstract}
Let $E$ be the hexagonal lattice of covolume one, viewed as a Hermitian vector
bundle over $\operatorname{Spec}\Z$.  For all $n$ and $r$ we determine the
least value of $-\hdeg W$ over the $r$-dimensional subspaces $W$ of
$E^{\otimes n}$ defined over $\Qbar$: it is $\tfrac14\log\tfrac43$ times the
least edge boundary of an $r$-element subset of the $n$-dimensional cube.  The
minimizers are exactly the spans of minimum-boundary down-sets of the cube in
product bases adapted to minimal vectors; they are defined over $\Q$, and every
other subspace exceeds the minimum by at least $\tfrac16\log\tfrac43$.  By a
classical identity of Trollope and Delange, the normalized minimum is
$\tfrac14\log\tfrac43$ times the Takagi function.
The value extends to tensor products of semistable lattices of rank two and
covolume one.  For the hexagonal lattice, subspaces of $E^{\otimes n}$ whose
degree is within $\delta2^n$ of the minimum lie within rank distance $\eps2^n$
of a minimizer, with an explicit $\delta$ depending only on $\eps$.  In rank three we
show that the same minima for the tensor powers of the root lattice $A_3$ and
of its dual, over every number field, equal the values of a down-set problem on
the ternary cube with two edge weights, $\tfrac16\log2$ and
$\tfrac12\log3-\tfrac23\log2$; they are attained over $\Q$, and minimizers of
consecutive dimensions need not be nested.  Absolutely stable lattices of rank
three with minima of the same form realize every positive ratio of the two
weights.  We also give an absolutely stable lattice of rank three whose densest
line and plane are not incident, and for which the minimum in dimension five on
its tensor square is strictly smaller than the value of the down-set problem
for every choice of complete flags in the two factors.  We
then study equality in the
theorem of Chen and Yuan that tensor products of semistable Hermitian vector
bundles are semistable.  For semistable bundles $\Ebar$, $\Fbar$ of slope zero over
a number field, the subspaces of slope zero of $\Ebar\otimes\Fbar$ defined over
$\Qbar$ are exactly the sums of products $U\otimes V$ of subspaces of slope zero
of the factors, and a tensor product of two stable bundles is stable if and
only if the absolute Galois group acts transitively on pairs of minimal
summands.  We prove a rigidity theorem: there is $\eta_E>0$, depending only on
$\Ebar$, such that for every Hermitian vector bundle $\Fbar$, a subspace $W$ of
$\Ebar\otimes\Fbar$ all of whose nonzero quotients have slope at least
$a-\eta_E$, and such that every nonzero subspace of $(E\otimes F)/W$ has slope at
most $a+\eta_E$, for some real $a$, is exactly a sum of products; and every
nonempty finite poset with positive integer weights arises from some $\Ebar$.  Along the way we record that, as a consequence of the theorem of
Chen and Yuan, tensor products of absolutely stable bundles are absolutely
stable; unlike on a curve, the identity line of $\Ebar\otimes\Ebar^\vee$ has
degree $-\tfrac12\log\rk E$.  Finally we give a second proof of the theorem of
Chen and Yuan for Hermitian vector bundles over number fields, by balancing a
destabilizing subspace at one archimedean place and amplifying it along random
partial matchings.
\end{abstract}

\maketitle

\begin{center}
\small Version 2 (\versiondate)
\end{center}

\section{Introduction}
\label{sec:intro}

\subsection{Slopes and tensor products}
Let $K$ be a number field with ring of integers $\OK$.  A Hermitian vector
bundle $\Ebar$ over $\operatorname{Spec}\OK$ is a finitely generated projective
$\OK$-module together with a Hermitian (at real places, Euclidean) inner
product at each archimedean place; for $K=\Q$ it is a Euclidean lattice.  Its
normalized Arakelov degree $\hdeg\Ebar$, its slope
$\hmu(\Ebar)=\hdeg\Ebar/\rk E$, and the slopes of its subspaces define, as for
vector bundles on a curve, semistability, stability and a Harder--Narasimhan
filtration~\cite{Stuhler,Grayson,BostBourbaki}.

In a lecture at Oberwolfach in 1997 Bost conjectured that the maximal slope is
additive under tensor product,
\begin{equation}
  \mumax(\Ebar\otimes\Fbar)=\mumax(\Ebar)+\mumax(\Fbar),
  \label{eq:bost}
\end{equation}
equivalently that the tensor product of two semistable Hermitian vector bundles
is semistable; see Bost and Chen~\cite[Problems~1.3--1.5]{BostChen}.
Partial results include bounds with an error term depending on the ranks, by
Chen~\cite{ChenMaxSlope}, Gaudron and R\'emond~\cite{GaudronRemond},
Andr\'e~\cite{Andre} and Bost--Chen~\cite{BostChen}; cases of small rank, by
Bost--Chen~\cite{BostChen} and de~Shalit--Parzanchevski~\cite{dSP}; and cases
with large symmetry groups, by Bost--Chen~\cite[Proposition~1.14]{BostChen},
Gaudron--R\'emond~\cite[Proposition~5.1]{GaudronRemond}, Coulangeon and
Nebe~\cite{CoulangeonNebe}, R\'emond~\cite{RemondCN} and
Coulangeon~\cite{CoulangeonIsodual}.
Gaudron and R\'emond proved the inequality for tensor lines in any number of
factors~\cite[Corollaire~5.5]{GaudronRemond}: for Hermitian vector bundles
$\Ebar_1,\dots,\Ebar_m$ and every nonzero $x\in E_1\otimes\cdots\otimes E_m$
defined over $\Qbar$, the height of $x$ is at least $-\sum_i\mumax(\Ebar_i)$.
Chen and Yuan proved~\eqref{eq:bost} in full~\cite[Theorem~1.2]{ChenYuan}, for
Hermitian adelic vector bundles on proper adelic curves whose base field is
countable of characteristic zero; number fields are a special case.  We
use their theorem in the form recalled in \Cref{thm:CY}.  Since then Pei
\cite{Pei1,Pei2} and Pullagurla~\cite{Pullagurla} have studied exterior powers
and the stability of tensor products.

The theorem of Chen and Yuan determines the largest slope of a subspace of a
tensor product.  This paper is about the subspaces themselves: how far below
the bound the subspaces of a given rank must lie, in an example where this can
be computed exactly, and which subspaces attain the bound.

\subsection{An arithmetic Harper theorem}
Let $E$ be the Hermitian vector bundle over $\operatorname{Spec}\Z$ given by
the lattice $\Z^2$ with Gram matrix $\tfrac{2}{\sqrt3}\bigl(
\begin{smallmatrix}1&1/2\\1/2&1\end{smallmatrix}\bigr)$, the hexagonal lattice
of covolume one, and put $h=\tfrac14\log\tfrac43$; the three lines spanned by
minimal vectors have degree $-h$.  The tensor power $E^{\otimes n}$ is
semistable of slope zero (\Cref{cor:harper}(b)), so every subspace has degree at
most zero.  For a
subset $S$ of the cube $\{0,1\}^n$ let $\partial S$ be the set of edges of the
cube with exactly one endpoint in $S$, and let $\beta_n(r)$ be the least value
of $|\partial S|$ over $r$-element subsets $S$.  By the edge-isoperimetric
theorem of Harper~\cite{Harper}, Lindsey~\cite{Lindsey},
Bernstein~\cite{Bernstein} and Hart~\cite[Theorems~1.4--1.5]{Hart}, initial segments in the binary
order are optimal and $\beta_n(r)=nr-2\sum_{a<r}s_2(a)$, where $s_2(a)$ is the
binary digit sum.

\begin{theoremA}[\Cref{thm:harper}]
For every $n\ge0$ and $0\le r\le 2^n$, the least value of $-\hdeg W$ over all
$r$-dimensional subspaces $W$ of $E^{\otimes n}$ defined over $\Qbar$ is
$h\,\beta_n(r)$.  The subspaces attaining it are exactly the spans of the
minimum-boundary down-sets of the cube in product bases adapted, at each tensor
factor, to one of the three lines of $E$ spanned by a minimal vector; in
particular they are defined over $\Q$.  Every other $r$-dimensional subspace
$W$ satisfies $-\hdeg W\ge h\,\beta_n(r)+\tfrac23h$.
\end{theoremA}

The proof of Theorem~A does not use the theorem of Chen and Yuan; in particular
it shows directly that $E^{\otimes n}$ is semistable of slope zero over every
number field.

Over $\Q$, Theorem~A computes all the Rankin invariants of the lattice
$E^{\otimes n}$~\cite{Rankin,BergeMartinet}: the least Gram determinant of a
primitive sublattice of rank $r$ of $E^{\otimes n}$ is $(4/3)^{\beta_n(r)/2}$, and
the theorem classifies the sublattices attaining it.  For Rankin invariants of
ideal lattices see Chew and Oggier~\cite{ChewOggier}.  An analogue in coding
theory is the sequence of generalized Hamming weights of a product code, which is
a tensor product of codes; see Wei and Yang~\cite{WeiYang}.
The identity
$2^{-n}\beta_n(r)=\mathcal T(r/2^n)$ between the cube profile and the Takagi
function $\mathcal T$ goes back to Trollope~\cite{Trollope} and
Delange~\cite{Delange} (see~\cite[\S8.1]{AllaartKawamura}); combined with Theorem~A it
gives $2^{-n}\min_{\dim W=r}(-\hdeg W)=h\,\mathcal T(r/2^n)$
(\Cref{cor:takagi}).
The theorem of Chen and Yuan, and the tensor-line inequality of Gaudron and
R\'emond, give only the bound $-\hdeg W\ge0$ here.  The minima of tensor
products of lattices have been studied by Kitaoka~\cite[Chapter~7]{Kitaoka},
by Coulangeon~\cite{CoulangeonHermitian} for Hermitian lattices, and by
Coulangeon and Nebe~\cite{CoulangeonNebeDense,CoulangeonNebe}; Theorem~A
concerns all ranks $r$, not only $r=1$, and subspaces defined over $\Qbar$.  As
far as we know, Theorems~A, B and~C are new, except for the case $r=1$ of
Theorem~A over $\Q$, the minimum of the lattice $E^{\otimes n}$, which follows
from Kitaoka's theorem that lattices of small rank are of
$E$-type~\cite[Theorem~1 and Lemma~2]{Kitaoka77}.

The proof is an induction on $n$ driven by an inequality for a single tensor
factor (\Cref{lem:compress}).  For $W\subset E\otimes F$ it compares the degree
of $W$ with the degrees of the three kernels and the three images of $W$ under
the minimal linear forms of $E$.  The three minimal covectors of $E$ form a
tight frame, which controls the archimedean contribution, and the incidence of
three lines in a plane controls the dimensions; after the part of $W$ of the
form $E\otimes K_W$ is split off, an exact identity at $t=\tfrac23$ in a
one-variable function reproduces the recurrence for $\beta_n$.  The
classification follows from the equality cases of the same inequality, which
force $W$ to be a coordinate subspace in adapted bases.

The value in Theorem~A extends to tensor products of arbitrary semistable
lattices of rank two.  For $S\subset\{0,1\}^n$ let $\partial_jS$ be the set of
edges of $\partial S$ in the direction $j$.

\begin{theoremB}[\Cref{thm:weighted}]
Let $\Ebar_1,\dots,\Ebar_n$ be semistable Euclidean lattices of rank two and
covolume one, with shortest nonzero vectors of lengths $e^{h_1}\le\cdots\le
e^{h_n}$, and put $h_0=0$.  For $0\le r\le2^n$, the least value of $-\hdeg W$
over the $r$-dimensional subspaces $W$ of $\Ebar_1\otimes\cdots\otimes\Ebar_n$
defined over $\Qbar$ is $\min_{|S|=r}\sum_jh_j|\partial_jS|=\sum_{j=1}^n
(h_j-h_{j-1})\,\beta_{n-j+1}(r\bmod2^{n-j+1})$, and it is attained over $\Q$
by the span of a lexicographic down-set in bases adapted to shortest vectors.
\end{theoremB}

For the hexagonal lattice we also show that subspaces whose degree is close to
the minimum, at the scale of the ambient dimension, are close to minimizers.
For subspaces $U,V$ of a common space put $\dist(U,V)=\dim U+\dim V-
2\dim(U\cap V)$, the \emph{rank distance}.

\begin{theoremC}[\Cref{thm:inverse}]
For every $\eps>0$ there is $\delta>0$, independent of $n$, $r$ and the number
field, such that every $r$-dimensional subspace $W$ of $E^{\otimes n}$ defined
over a number field with $-\hdeg W\le h\beta_n(r)+\delta2^n$ is at distance at most $\eps2^n$ from a
subspace attaining the bound of Theorem~A.
\end{theoremC}

The number $\delta$ in Theorem~C comes from a compactness argument.  An explicit
value, doubly exponential in $1/\eps$, is given in \Cref{thm:explicit}, with a
separate proof.  The proof of \Cref{thm:inverse} combines the one-factor inequality with an inequality of
Boros for the Takagi function~\cite{Boros}, whose equality cases we analyse
(\Cref{lem:theta}), and a martingale argument over random sequences of children
of $W$.  The combinatorial counterpart of Theorem~C, stability for the
edge-isoperimetric inequality of the cube, is known in a much stronger form, at
every size and with an absolute constant linear in the excess, by Ellis, Keller
and Lifshitz~\cite[Theorem~1.5]{EKL} (see also Ellis~\cite{Ellis}, and Keevash
and Long~\cite{KeevashLong}, who show that a subset of the cube whose average
boundary degree is within a constant $K$ of the minimum is $\eps$-close to a
union of at most $L(K,\eps)$ disjoint subcubes, where $L(K,\eps)$ does not
depend on the dimension); for edge-isoperimetric
problems on products of graphs see the survey of Bezrukov~\cite{Bezrukov}, and
for powers of one graph Ahlswede and Cai~\cite{AhlswedeCai}.

\subsection{The structure of equality}
For a semistable Hermitian vector bundle $\Ebar$ of slope zero let
$\Lz(\Ebar)$ be the set of subspaces of $E\otimes_K\Qbar$, defined over finite
extensions of $K$, whose degree is zero.  It is a finite distributive lattice
(\Cref{lem:lattice}).  By the theorem of Chen and Yuan, if $\Ebar$ and $\Fbar$ are
semistable of slope zero then so is $\Ebar\otimes\Fbar$, and the subspaces of
$\Ebar\otimes\Fbar$ attaining the bound are the elements of $\Lz(\Ebar\otimes\Fbar)$.

\begin{theoremD}[\Cref{thm:rect}]
Let $\Ebar$ and $\Fbar$ be semistable Hermitian vector bundles of slope zero
over $\operatorname{Spec}\OK$.  Then $\Lz(\Ebar\otimes\Fbar)$ consists exactly of
the finite sums $\sum_\ell U_\ell\otimes V_\ell$ with $U_\ell\in\Lz(\Ebar)$ and
$V_\ell\in\Lz(\Fbar)$.
\end{theoremD}

Call a Hermitian vector bundle \emph{absolutely stable} if it stays stable over
every finite extension of $K$ (\Cref{def:stable}); stability over $K$ is not
preserved by finite extensions (\Cref{rem:witness}).

\begin{corollaryE}[\Cref{cor:galois}]
Let $\Ebar$ and $\Fbar$ be stable over $K$.  Over a finite Galois extension of
$K$, each of them is the direct sum, orthogonal at the archimedean places and
lattice-direct at the finite places, of its minimal
nonzero subspaces of slope $\hmu(\Ebar)$, respectively $\hmu(\Fbar)$, defined
over finite extensions of $K$; these
summands are absolutely stable, and the absolute Galois group of $K$ permutes
the summands of each factor transitively.  The tensor product
$\Ebar\otimes\Fbar$ is stable over $K$ if and only if the absolute Galois
group of $K$ acts transitively on the set of pairs of summands.
\end{corollaryE}

The proof of Theorem~D uses the following consequence of the theorem of Chen
and Yuan.  Corollary~E with one summand on each side, applied over every finite
extension, recovers it; the proof of Corollary~E uses it.

\begin{corollaryS}[\Cref{thm:abs}]
The tensor product of two absolutely stable Hermitian vector bundles over
$\operatorname{Spec}\OK$ is absolutely stable.
\end{corollaryS}

On a smooth projective curve over $\C$ of genus at least two, the tensor product
of two stable vector bundles of degree zero is polystable: by the theorem of
Narasimhan and Seshadri~\cite{NarasimhanSeshadri} (see~\cite[Main
Theorem~6.1, with $m=0$ (the local monodromy is then trivial, so these are the
representations of $\pi_1(X)$)]{Nitsure} for a recent account), the stable bundles of
degree zero are exactly the flat bundles of irreducible unitary representations
of the fundamental group; the tensor product of two such bundles is the flat
bundle of the tensor product of the representations, which is unitary and
hence a direct sum of irreducible unitary representations.  It is in general
not stable: if
$E$ is stable of rank $r\ge2$, the
identity spans a trivial line subbundle of $\End(E)=E\otimes E^\vee$ of degree
zero, and the trace splits it off.  Over a number field the line spanned by the
identity in $\Ebar\otimes\Ebar^\vee$ has degree $-\tfrac12\log r$, because the
identity is primitive in $\End(L_E)$ and has Hilbert--Schmidt norm $\sqrt r$ at
every archimedean place (\Cref{rem:identity}).  The hypothesis of absolute
stability cannot be weakened to stability over $K$: Pullagurla gives examples
over $\Q(\sqrt{-5})$ of stable bundles whose tensor product is not
stable~\cite[Proposition~3.1]{Pullagurla}, and Corollary~E describes the shape
of such splittings (\Cref{rem:pullagurla}).  Statements close to these are
known when an absolutely irreducible group acts on one
factor~\cite[Proposition~1.14]{BostChen},
\cite[Proposition~5.1, Lemme~5.2]{GaudronRemond}.  Pullagurla proves that a
tensor product of polystable bundles is polystable when one factor has rank at
most two~\cite[Theorem~3(1)]{Pullagurla}.

The key point in these proofs is that equality in the supermodularity
$\hdeg(U+V)+\hdeg(U\cap V)\ge\hdeg U+\hdeg V$ forces the orthogonal projections
onto two subspaces of degree zero of a semistable bundle of slope zero to commute
at every archimedean place (\Cref{prop:commute}).  For $W\in
\Lz(\Ebar\otimes\Fbar)$ we apply this to the two overlapping copies of
$W\otimes E$ in $E\otimes F\otimes E$, and to the subspaces $E_i\otimes F$ and
$E\otimes F_j$ for filtrations with absolutely stable quotients.

\subsection{Rigidity}
Theorem~D has a quantitative form in which the auxiliary factor is arbitrary.
By \Cref{lem:lattice} and Birkhoff's theorem, $\Lz(\Ebar)$ is the lattice of down-sets of
a finite poset $P(\Ebar)$, whose elements $i$ correspond to elements $D_i$ of
$\Lz(\Ebar)$ (\Cref{sec:claims}).

\begin{theoremF}[\Cref{thm:A2}]
Let $\Ebar$ be semistable of slope zero over $\operatorname{Spec}\OK$.  There is
$\eta_E>0$ such that, for every Hermitian vector bundle $\Fbar$ over a finite
extension of $K$ and every subspace $W\subset E\otimes F$ with
$\mumin(\overline W)\ge a-\eta_E$ and $\mumax\bigl((E\otimes F)/W\bigr)\le
a+\eta_E$ for some real $a$ (that is, every nonzero quotient of $W$ has slope at
least $a-\eta_E$ and every nonzero subspace of $(E\otimes F)/W$ has slope at most
$a+\eta_E$), one has exactly
$W=\sum_{i\in P(\Ebar)}D_i\otimes K_i$ for subspaces $K_i$ of $F$, defined over a
finite extension, that decrease along $P(\Ebar)$.
\end{theoremF}

The constant $\eta_E$ depends only on $\Ebar$.  The proof expresses it in terms
of the poset $P(\Ebar)$ with its weights, one maximal slope attached to each
bundle $\overline B_i$ (\Cref{lem:cylinder}), and the constants of
\Cref{lem:liouville} for the covering relations of $P(\Ebar)$; we do not discuss
how to compute these from $\Ebar$, and we give no value.  As far as we know, Theorem~F and the realization theorem
(\Cref{thm:A5}) are new.  Two consequences of the method show that it has content beyond the theorem of
Chen and Yuan (\Cref{rem:A2special}): absolutely stable bundles have a stability
gap that is uniform over all finite extensions, which Northcott's theorem does
not give, and the lines of a rank-two bundle with a unique line of degree zero
satisfy a Liouville-type inequality.  The proof rests on two estimates of this
kind (\Cref{lem:cylinder,lem:liouville}).  From Theorem~F we deduce a rounding
inequality for tensor words of any length in a fixed finite alphabet, an exact
description of near-optimal subspaces at every Harder--Narasimhan level, and,
conversely, that every nonempty finite poset with positive integer weights
arises as $P(\Ebar)$ (\Cref{thm:A3,thm:A4,thm:A5}).

\subsection{A second proof of the tensor product theorem}
In \Cref{sec:bost} we give a proof of the theorem of Chen and Yuan in the case
of Hermitian vector bundles over number fields.

\begin{theoremG}[\Cref{thm:bost}]
For nonzero Hermitian vector bundles $\Ebar$ and $\Fbar$ over
$\operatorname{Spec}\OK$, $\mumax(\Ebar\otimes\Fbar)=\mumax(\Ebar)+\mumax(\Fbar)$.
\end{theoremG}

The result is due to Chen and Yuan~\cite{ChenYuan}, who proved it first and in
greater generality.  Our argument uses different tools.  Assuming a
counterexample with semistable factors of least total rank, we deform the
metrics at one archimedean place until the orthogonal projection onto a
destabilizing subspace $U\subset E\otimes F$ has nearly scalar partial traces.
We then place copies of $U$ along the edges of random partial matchings
between $N$ copies of $E$ and $N$ copies of $F$; for a balanced projection the
traces of products of two such configurations are computed exactly on paths,
and only cycles contribute an error.  The high-slope parts of these copies
therefore span a positive proportion of $E^{\otimes N}\otimes F^{\otimes N}$,
which contradicts the linear growth in $N$ of the variance of the
Harder--Narasimhan slopes.  The balancing condition, that both partial traces
are scalar, says that the moment map for the action of the special unitary
groups of the two factors vanishes at the Pl\"ucker point of a subspace whose projection is balanced; by the
easy direction of the Kempf--Ness theorem~\cite{KempfNess} that point is then semistable for the
action of $\mathrm{SL}(E)\times\mathrm{SL}(F)$, which is the hypothesis of the
geometric slope inequality of Chen and Yuan~\cite[Theorem~6.2]{ChenYuan}
(\Cref{rem:momentmap}; compare~\cite[Problem~1.17]{BostChen}).  The argument
does not use the representation theory of symmetric groups.

\subsection{Rank three}
Theorem~A has an analogue for the root lattice $A_3$.  Let $\overline A_3$ be
the lattice $\{x\in\Z^4:\sum_ix_i=0\}$ with the Euclidean metric scaled by
$2^{-1/3}$, so that it has covolume one, viewed as a Hermitian vector bundle
over $\operatorname{Spec}\Z$, and let $\overline A_3^\vee$ be its dual.  On the
ternary cube $\{0,1,2\}^n$, a \emph{line in the direction $j$} is a set of three
words that differ only in the coordinate $j$.  For a down-set $S$ (for the
coordinatewise order) let $N_{j,k}(S)$ be the number of lines in the direction
$j$ that meet $S$ in exactly $k$ points, and for real $a,b$ put
\[
  B_{a,b}(S)=\sum_{j=1}^n\bigl(a\,N_{j,1}(S)+b\,N_{j,2}(S)\bigr),\qquad
  \beta_n(r;a,b)=\min_{|S|=r}B_{a,b}(S),
\]
the minimum being over down-sets.  Thus $B_{a,b}(S)$ is the edge boundary of
$S$ in the grid $\{0,1,2\}^n$ when the edges between the digits $0$ and $1$ have
weight $a$ and those between $1$ and $2$ have weight $b$.  Put
\[
  a=\tfrac16\log2,\qquad b=\tfrac12\log3-\tfrac23\log2 ;
\]
these are the values of $-\hdeg$ on a line spanned by a root of $\overline A_3$
and on a plane spanned by two roots at an angle of $\pi/3$ (\Cref{lem:A3facts}(a);
two such roots have inner product $1$ for the standard metric of $\Z^4$, so up to
a common sign they are $e_k-e_l$ and $e_k-e_m$, which span the plane
$\{x_i=0\}$ for the fourth index $i$), and $a/b\approx1.325$.

\begin{theoremR}[\Cref{thm:root}]
For all $n\ge0$ and $0\le r\le3^n$, the least value of $-\hdeg W$ over the
$r$-dimensional subspaces $W$ of $\overline A_3^{\otimes n}$ defined over $\Qbar$
is $\beta_n(r;a,b)$, and over those of $(\overline A_3^\vee)^{\otimes n}$ it is
$\beta_n(r;b,a)$; both values are attained over $\Q$.  For $n=2$ and $n=3$, no
$3$-dimensional subspace of $\overline A_3^{\otimes n}$ attaining the least value
is contained in a $4$-dimensional one attaining it, and no
$(3^n-4)$-dimensional subspace of $(\overline A_3^\vee)^{\otimes n}$ attaining
the least value is contained in a $(3^n-3)$-dimensional one attaining it.
\end{theoremR}

The proof replaces the three lines of the hexagonal lattice by the four planes
$P_i=\{x_i=0\}$ of $A_3$ and the six lines $L_{ij}=P_i\cap P_j$ spanned by
roots.  For a Hermitian vector bundle $\Fbar$ and a subspace $W\subset
A_3\otimes F$ it compares $\hdeg W$ with the degrees of
three subspaces of $F$ attached to each ordered pair $(i,j)$, sorted into a chain
by sums and intersections; besides the incidences of lines and planes, the new
ingredient is a lower bound for the part of the trace of the projection onto $W$
that is carried by the planes (\Cref{lem:tracecount}).  The inequality is
iterated over the tensor factors with the same random choices for all subspaces
at once; this preserves inclusions and does not need nested minimizers
(\Cref{thm:principle}).  Over $\Q$, Theorem~R likewise computes the Rankin
invariants of $\overline A_3^{\otimes n}$ and $(\overline A_3^\vee)^{\otimes n}$:
the least Gram determinant of a primitive sublattice of rank $r$ is
$e^{2\beta_n(r;a,b)}$, respectively $e^{2\beta_n(r;b,a)}$.  For $r=1$ and over
$\Q$, Theorem~R says that the
minimum of the lattice $A_3^{\otimes n}$, for $A_3$ normalized to have minimum
$2$, is $2^n$; this also follows from Kitaoka's theorem on lattices of
$E$-type~\cite[Theorem~1 and Lemma~2]{Kitaoka77}.  For equal weights $t\ge0$,
$B_{t,t}(S)$ is $\tfrac t2$ times the edge boundary of $S$ in the product of
triangles $K_3^n$, so the minima $\beta_n(r;t,t)$ are attained by a nested
family of down-sets, by Lindsey's theorem~\cite{Lindsey}
(see~\cite[Part~I, p.~355]{AhlswedeCai} and \Cref{rem:equalweights}); extremal sets that are not
nested occur in edge-isoperimetric problems on grids, as Bollob\'as and Leader
showed~\cite{BollobasLeader} (see also~\cite[Part~I, p.~356]{AhlswedeCai}).  For edge-isoperimetric theorems on arrays of
integer points see also Ahlswede and Bezrukov~\cite{AhlswedeBezrukov}.

The down-set form of these minima has a precedent in coding theory.  For the
generalized Hamming weights of a product of two linear codes, the minimum over
down-sets formed with the weight hierarchies of the two codes is a lower bound
for arbitrary codes, by Schaathun~\cite{Schaathun}, and an upper bound when
both codes satisfy the chain condition, by Wei and Yang~\cite{WeiYang}, so that
for such codes the two agree; see~\cite[Theorem~38 and the remark after
it]{Randriambololona}, and see also Schaathun and
Willems~\cite{SchaathunWillems}.  The Arakelov degree is not a count of supports,
and for lattices the same expression formed with the degrees of a complete flag
in each factor, in place of the weight hierarchies, is not a lower bound:
\Cref{prop:nonincident} gives an absolutely stable Euclidean lattice
$\Ebar$ of rank three and covolume one, whose densest line and densest plane
are not incident, such that the least value of $-\hdeg W$ over the
$5$-dimensional subspaces $W$ of $\Ebar\otimes\Ebar$ is strictly smaller than
$\sum_{j=1,2}\bigl((-\hdeg L_j)\,N_{j,1}(S)+(-\hdeg P_j)\,N_{j,2}(S)\bigr)$ for
every down-set $S\subset\{0,1,2\}^2$ with $|S|=5$ and every choice of complete
flags $0\subset L_j\subset P_j\subset E$ in the two factors.

Every ratio of the two weights occurs.

\begin{theoremS}[\Cref{thm:shear}, \Cref{cor:ratios}]
For every $\lambda>0$ there is an absolutely stable Euclidean lattice $\Ebar$ of
rank three and covolume one, with a line $L$ contained in a plane $P$, both
defined over $\Q$, such that $-\hdeg L=\lambda\,(-\hdeg P)>0$ and, for all $n\ge0$
and $0\le r\le3^n$, the least value of $-\hdeg W$ over the $r$-dimensional
subspaces $W$ of $\Ebar^{\otimes n}$ defined over $\Qbar$ is
$\beta_n(r;-\hdeg L,-\hdeg P)$, attained over $\Q$.
\end{theoremS}

For $\lambda<2$ the lattice can be taken from an explicit family whose Gram
matrices form an open set of positive definite matrices of determinant one, and
then, for every Hermitian vector bundle $\Fbar$, a subspace $W$ of $E\otimes F$
either is of the form $L\otimes D_1+P\otimes
D_2+E\otimes D_3$ or satisfies the inequality behind Theorem~S with a fixed
positive margin (\Cref{thm:shear}); the other ratios come from duality.  The
same description of the minima holds for every metric of covolume one close
enough to that of $\overline A_3$ on the same lattice, with weights the least
values of $-\hdeg$ on the six lines spanned by roots and on the four planes
$\{x_i=0\}$, provided that a line spanned by a root on which the first least
value is attained lies in a plane $\{x_i=0\}$ on which the second is attained
(\Cref{thm:neighbourhood}).

\subsection{Organization}
\Cref{sec:prelim} fixes conventions and recalls the facts on slopes that we
use, including the theorem of Chen and Yuan.  \Cref{sec:harper} proves
Theorems~A, B and~C, and gives an explicit constant for Theorem~C.  \Cref{sec:equality} studies equality in supermodularity,
\Cref{sec:abs} proves the corollary on absolute stability, and
\Cref{sec:rect} proves Theorem~D and Corollary~E.  \Cref{sec:claims} treats
rigidity, \Cref{sec:bost} proves Theorem~G, and \Cref{sec:rank3} proves
Theorems~R and~S.

Version~2 writes out several standard arguments, adds exact references, and
clarifies that the stability statement in the abstract is for the hexagonal
lattice; no result changes.

\section{Hermitian vector bundles over number fields}
\label{sec:prelim}

\subsection{Conventions}
Throughout, $K$ is a number field, $M_K$ its set of places, and for $v\in M_K$
we write $K_v$ for the completion and
\[
  n_v=\frac{[K_v:\Q_v]}{[K:\Q]},\qquad\text{so that}\qquad
  \sum_{v\mid\infty}n_v=1 .
\]
The absolute value $|\cdot|_v$ on $K_v$ is the one extending the usual
absolute value of $\Q_p$ or $\R$; at a complex place it is the usual modulus.
The product formula reads $\sum_{v\in M_K}n_v\log|a|_v=0$ for $a\in K^\times$.

\begin{definition}\label{def:hvb}
A \emph{Hermitian vector bundle} $\Ebar$ over $\operatorname{Spec}\OK$ consists
of a finite-dimensional $K$-vector space $E$, a finitely generated
$\OK$-submodule $L_E\subset E$ with $K L_E=E$, and, for every archimedean place
$v$, an inner product $\langle\cdot,\cdot\rangle_v$ on $E_v=E\otimes_KK_v$,
real if $v$ is real and Hermitian if $v$ is complex.  We call it a
\emph{Hermitian lattice} when we wish to stress the lattice $L_E$.
\end{definition}

Since $\OK$ is a Dedekind domain, $L_E$ is projective.  At an archimedean place
$v$ we put $\|x\|_v=\langle x,x\rangle_v^{1/2}$.  At a finite place $v$ we use
the lattice norm $\|x\|_v=\min\{|a|_v:a\in K_v^\times,\ x\in aL_{E,v}\}$ for
$x\neq0$, where $L_{E,v}=L_E\otimes_{\OK}\mathcal O_{K_v}$; its unit ball is
$L_{E,v}$.  For an embedding $\sigma\colon K\to\C$ lying over the place $v$, we
write $E_\sigma=E\otimes_{K,\sigma}\C$ with the Hermitian inner product induced
by $\langle\cdot,\cdot\rangle_v$ (the complexification when $v$ is real).  For
a $K$-subspace $U\subset E$ we write $U_\sigma\subset E_\sigma$ for its image
and $P_{U,\sigma}$ for the orthogonal projection of $E_\sigma$ onto
$U_\sigma$.  At a real place $P_{U,\sigma}$ is the complexification of a real
orthogonal projection.

A $K$-subspace $U\subset E$ carries the induced structure
$\overline U=(U,L_E\cap U,\langle\cdot,\cdot\rangle_v|_{U})$ and the quotient
$E/U$ carries the quotient structure (the image of $L_E$, and at archimedean
places the inner product of the orthogonal complement of $U_v$).  The norms of
$\overline U$ are the restrictions of those of $\Ebar$, and the norms of
$\overline{E/U}$ are the quotient norms, at every place.  For subspaces
$A\subset B\subset C$ of $E$, the quotient structure of $\overline B$ on $B/A$
coincides with the structure induced on $B/A\subset C/A$ by the quotient
structure of $\overline C$: at an archimedean place both are given by the
orthogonal complement of $A_v$ in $B_v$, and at a finite place an element of
$L_E\cap C$ whose class lies in $B/A$ lies in $L_E\cap B$.  We use this
compatibility without further comment.  The dual
$\Ebar^\vee$ has lattice $\operatorname{Hom}_{\OK}(L_E,\OK)$ and the dual inner
products; the tensor product $\Ebar\otimes\Fbar$ has lattice $L_E\otimes L_F$
and the tensor product inner products, so that $\Ebar\otimes\Fbar^\vee$ carries
the Hilbert--Schmidt norm on $\operatorname{Hom}(F,E)$ at archimedean places.

For a nonzero $K$-subspace $U\subset E$ of dimension $r$ with basis
$u_1,\dots,u_r$ we define the \emph{degree} and the \emph{slope}
\[
  \hdeg U=-\sum_{v\in M_K}n_v\log\|u_1\wedge\cdots\wedge u_r\|_v,\qquad
  \hmu(U)=\frac{\hdeg U}{r},
\]
where $\Lambda^rE$ carries the lattice $\Lambda^rL_E$ and the induced inner
products.  By the product formula $\hdeg U$ does not depend on the basis.  We
put $\hdeg 0=0$.  When $U=E$ we also write $\hdeg\Ebar$ and $\hmu(\Ebar)$.  For
$K=\Q$, $\hdeg\Ebar=-\log\operatorname{covol}(L_E)$.  The degree is Bost's
normalized Arakelov degree.  We also write $\Delta(W)=-\hdeg W$ when it is
convenient to work with a nonnegative quantity; no sign is assumed.

\emph{Base change.}  For a finite extension $K'/K$ let
$\Ebar_{K'}$ be the Hermitian vector bundle over $\operatorname{Spec}\mathcal
O_{K'}$ with space $E\otimes_KK'$, lattice $\mathcal O_{K'}\otimes_{\OK}L_E$, and
at each archimedean place $w$ of $K'$ over $v$ the inner product on
$E\otimes_KK'_w=E_v\otimes_{K_v}K'_w$ extended from $\langle\cdot,\cdot\rangle_v$.
For every $K$-subspace $U$ of $E$ one has $\hdeg(U\otimes_KK')=\hdeg U$, because
the local norms extend, saturation commutes with the flat extension
$\OK\to\mathcal O_{K'}$, and $\sum_{w\mid v}n_w=n_v$.
When we speak of a subspace of $E$ \emph{defined over a finite extension}
$K'$, we mean a $K'$-subspace of $E\otimes_KK'$ with the induced structure; its
degree is unchanged by further extension, so the degree of a subspace of
$E\otimes_K\Qbar$ defined over some finite extension is well defined.

\subsection{Degree of subquotients}

\begin{lemma}\label{lem:basic}
Let $\Ebar$ be a Hermitian vector bundle over $\operatorname{Spec}\OK$.
\begin{enumerate}[label=(\alph*)]
\item If $U\subset V\subset E$, then $\hdeg V=\hdeg U+\hdeg(V/U)$, where
$V/U$ carries the quotient structure of $\overline V$.
\item Let $\varphi\colon A\to B$ be a $K$-linear isomorphism between
Hermitian vector bundles, and put
$|\det\varphi|_v=\|\varphi(a_1)\wedge\cdots\wedge\varphi(a_s)\|_v/
\|a_1\wedge\cdots\wedge a_s\|_v$ for a basis $(a_i)$ of $A$.  Then
$\hdeg B=\hdeg A-\sum_vn_v\log|\det\varphi|_v$.  If $\varphi$ has operator
norm at most $1$ at the place $v$, then $|\det\varphi|_v\le1$, with equality
if and only if $\varphi$ is an isometry at $v$.  In particular, if $\varphi$
has norm at most one at every place then $\hdeg B\ge\hdeg A$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) At an archimedean place, $V_v$ is the orthogonal sum of $U_v$ and its
orthogonal complement in $V_v$, which represents $V/U$; at a finite place,
$L_V/L_U$ is torsion free, hence projective, and $L_{V,v}=L_{U,v}\oplus M$ for a
submodule $M$ mapping isomorphically onto the lattice of $V/U$.  In both cases
a basis of $V$ adapted to $U$ gives the factorization of the exterior norm.
(b) The formula is the definition of $|\det\varphi|_v$.  At an archimedean
place, $|\det\varphi|_v$ is the product of the singular values of $\varphi_v$
with respect to orthonormal bases; if they are all at most one, their product
is at most one, with equality exactly when all are equal to one.  At a finite
place, norm at most one means $\varphi(L_{A,v})\subset L_{B,v}$, and
$|\det\varphi|_v$ is the absolute value of the determinant of $\varphi$ in
$\mathcal O_{K_v}$-bases of the two lattices; it is at most one, with equality
exactly when $\varphi(L_{A,v})=L_{B,v}$.
\end{proof}

\begin{lemma}[Supermodularity]\label{lem:supermod}
For $K$-subspaces $U,V$ of $E$, let
$\varphi\colon U/(U\cap V)\to(U+V)/V$ be the natural isomorphism, where the
source and target carry the quotient structures of $\overline U$ and
$\overline{U+V}$.  Then $\varphi$ has norm at most one at every place, and
\[
  \hdeg(U+V)+\hdeg(U\cap V)=\hdeg U+\hdeg V+\sum_{v\in M_K}n_v\,\ell_v(U,V),
  \qquad \ell_v(U,V)\defeq-\log|\det\varphi|_v\ge0 .
\]
In particular $\hdeg(U+V)+\hdeg(U\cap V)\ge\hdeg U+\hdeg V$.
\end{lemma}

\begin{proof}
The quotient norm of the class of $u\in U$ in $(U+V)/V$ is an infimum over the
coset $u+V$, which contains the coset $u+(U\cap V)$; so $\varphi$ has norm at
most one.  By \Cref{lem:basic}(a), $\hdeg(U/(U\cap V))=\hdeg U-\hdeg(U\cap V)$
and $\hdeg((U+V)/V)=\hdeg(U+V)-\hdeg V$, and \Cref{lem:basic}(b) gives the
identity.
\end{proof}

\begin{lemma}[Tensor products]\label{lem:tensor}
Let $\Ebar,\Fbar$ be Hermitian vector bundles over $\operatorname{Spec}\OK$.
\begin{enumerate}[label=(\roman*)]
\item For subspaces $U\subset E$ and $V\subset F$, the structure induced on
$U\otimes V\subset E\otimes F$ is $\overline U\otimes\overline V$.
\item For subspaces $U'\subset U\subset E$ and $V'\subset V\subset F$, the
quotient $(U\otimes V)/(U'\otimes V+U\otimes V')$, with the quotient of the
induced structure, is isometric at every place to
$\overline{U/U'}\otimes\overline{V/V'}$.
\item $\hdeg(\Ebar\otimes\Fbar)=\rk F\cdot\hdeg\Ebar+\rk E\cdot\hdeg\Fbar$, so
$\hmu(\Ebar\otimes\Fbar)=\hmu(\Ebar)+\hmu(\Fbar)$; and
$\hdeg\Ebar^\vee=-\hdeg\Ebar$.
\item Permuting the factors of a tensor product is an isometry at every place.
\item If $\overline{\Lambda}$ has rank one, $U\mapsto U\otimes\Lambda$ is a
bijection from the subspaces of $E$ to those of $E\otimes\Lambda$, and
$\hmu(U\otimes\Lambda)=\hmu(U)+\hdeg\overline\Lambda$.
\end{enumerate}
\end{lemma}

\begin{proof}
At a finite place $v$, the saturated submodules $L_E\cap U'\subset L_E\cap U$
of the free $\mathcal O_{K_v}$-module $L_{E,v}$ are direct summands, so
$L_{E,v}$ has a basis adapted to the flag $U'\subset U\subset E$; the same
holds for $F$.  The tensor products of these bases form a basis of
$L_{E,v}\otimes L_{F,v}$ adapted to all the subspaces in (i) and (ii), and in
these coordinates the lattices are the coordinate lattices.  At an archimedean
place, orthonormal bases adapted to the orthogonal decompositions
$E_v=U'_v\oplus(U_v\ominus U'_v)\oplus(E_v\ominus U_v)$ and the analogous one
for $F$ do the same.  This proves (i) and (ii).  For (iii), if $(e_i)$ and
$(f_j)$ are bases, the Gram matrix of $(e_i\otimes f_j)$ is the Kronecker
product of the Gram matrices, and the determinant of a Kronecker product of a
$a\times a$ and a $b\times b$ matrix is $\det(G)^b\det(H)^a$; the finite
places are treated in the same way with lattice bases.
The dual statement is~\cite[Proposition~4.21]{Gaudron}, in the Hermitian case.
Directly: let $(e_i)$ be a $K$-basis of $E$, of size $m$, and $(e_i^*)$ the
dual basis.  At an archimedean place the Gram matrix of $(e_i^*)$ for the dual
inner product is the inverse of that of $(e_i)$, up to transposition.  At a
finite place $v$, if $(e_1,\dots,e_m)=(b_1,\dots,b_m)\,a$ for an $\mathcal
O_{K_v}$-basis $(b_j)$ of $L_{E,v}$ and a matrix $a$, then
$(e_1^*,\dots,e_m^*)=(b_1^*,\dots,b_m^*)\,(a^{-1})^{\mathsf T}$, where $(b_j^*)$
is a basis of $\operatorname{Hom}(L_{E,v},\mathcal O_{K_v})$.  In both cases
$\|e_1^*\wedge\cdots\wedge e_m^*\|_v=\|e_1\wedge\cdots\wedge e_m\|_v^{-1}$, and
summing with the weights $n_v$ gives $\hdeg\Ebar^\vee=-\hdeg\Ebar$.  (iv) is
clear, and (v) follows from (i) and (iii).
\end{proof}

\subsection{Stability}

\begin{definition}\label{def:stable}
A nonzero Hermitian vector bundle $\Ebar$ over $\operatorname{Spec}\OK$ is
\emph{semistable} if $\hmu(U)\le\hmu(\Ebar)$ for every nonzero $K$-subspace
$U\subset E$, and \emph{stable} if $\hmu(U)<\hmu(\Ebar)$ for every nonzero
proper $K$-subspace $U$.  It is \emph{absolutely stable} if $\Ebar_{K'}$ is
stable for every finite extension $K'/K$.
\end{definition}

A Hermitian vector bundle of rank one is absolutely stable.  Multiplying the
inner product at one archimedean place $v$ by $e^{2c}$ adds $-n_vc\dim U$ to
the degree of every subspace $U$; it changes all slopes by the same amount and
preserves the three notions.  We use this to normalize slopes to zero.

\begin{lemma}\label{lem:northcott}
Let $\Ebar$ be a Hermitian vector bundle over $\operatorname{Spec}\OK$.
\begin{enumerate}[label=(\alph*)]
\item For every $r$ and every real $C$, only finitely many $r$-dimensional
$K$-subspaces $U$ of $E$ satisfy $\hdeg U\ge C$.
\item The maximal slope $\mumax(\Ebar)=\max\{\hmu(U):0\ne U\subset E\}$ exists,
and there is a largest $K$-subspace of slope $\mumax(\Ebar)$.
\item $\Ebar$ has a unique Harder--Narasimhan filtration
$0=E_0\subsetneq E_1\subsetneq\cdots\subsetneq E_s=E$ by $K$-subspaces whose
successive quotients $E_i/E_{i-1}$ are semistable of strictly decreasing
slopes.  Write $\mumin(\Ebar)$ for the last of these slopes; it is the least
slope of a nonzero quotient of $\Ebar$, and $\mumin(\Ebar)=-\mumax(\Ebar^\vee)$.
\item For every nonzero $U\subset E$, $\hdeg U$ is at most the sum of the
$\dim U$ largest Harder--Narasimhan slopes of $\Ebar$, counted with
multiplicity $\rk(E_i/E_{i-1})$.
\end{enumerate}
\end{lemma}

\begin{proof}[References]
(a) is~\cite[Proposition~5.3]{Gaudron}: for $\dim U=r\ge1$ the condition
$\hdeg U\ge C$ reads $\hmu(U)\ge C/r$ (for $r=0$ there is nothing to prove), and
the proof there applies Northcott's theorem~\cite[Proposition~4.12]{Gaudron} to
the point of $\mathbb P(\Lambda^rE)$ defined by $\Lambda^rU$, whose height is
$-\hdeg U$.  (b) If $U$ and $V$ both have the maximal slope $m$, then
by \Cref{lem:supermod} $\hdeg(U+V)\ge m\dim U+m\dim V-\hdeg(U\cap V)\ge
m\dim(U+V)$, so $U+V$ also has slope $m$; the maximum exists by (a).

(c) and (d) are the theory of Stuhler and Grayson~\cite{Stuhler,Grayson}; we use
it in the form of~\cite{Gaudron}, where a Hermitian vector bundle over
$\operatorname{Spec}\OK$ is a Hermitian adelic vector bundle
(\cite[\S3, D\'efinition~3.1 and the comments following it, pp.~37--40]{Gaudron}) and our degree is
the normalized degree.  By (a), the set of points $(\dim U,\hdeg U)$, $U\subset
E$, meets every half-plane $\{y\ge c\}$ in a finite set, and the upper boundary
of its convex hull is a concave, piecewise affine function $P_{\Ebar}$ on
$[0,\rk E]$ with $P_{\Ebar}(0)=0$~\cite[\S5.2]{Gaudron}; thus $\hdeg U\le
P_{\Ebar}(\dim U)$ for every $U$.  There is a unique filtration
$0=E_0\subsetneq E_1\subsetneq\cdots\subsetneq E_s=E$ such that
$P_{\Ebar}(\dim E_j)=\hdeg E_j$ for every $j$ and the $\dim E_j$, $0<j<s$, are
exactly the points at which $P_{\Ebar}$ is not
differentiable~\cite[Proposition~5.13]{Gaudron}.  So $P_{\Ebar}$ is affine on
each interval $[\dim E_{j-1},\dim E_j]$, of slope $\hmu(E_j/E_{j-1})$ by
\Cref{lem:basic}(a), and these slopes strictly decrease.  Hence $P_{\Ebar}(d)$ is
the sum of the $d$ largest of the numbers $\hmu(E_j/E_{j-1})$, each counted
$\rk(E_j/E_{j-1})$ times (compare~\cite[D\'efinition~5.9 and the proof of
Lemme~5.10]{Gaudron}), and $\hdeg U\le P_{\Ebar}(\dim U)$ is (d).  If
$E_{j-1}\subset U\subset E_j$, then $\hdeg U\le P_{\Ebar}(\dim U)$ and
\Cref{lem:basic}(a) give $\hmu(U/E_{j-1})\le\hmu(E_j/E_{j-1})$, so each quotient
$E_j/E_{j-1}$ is semistable.

Conversely, let $0=E'_0\subsetneq\cdots\subsetneq E'_t=E$ have semistable
quotients of strictly decreasing slopes $\nu_1>\cdots>\nu_t$.  For every $U$, the
pieces $(U\cap E'_j)/(U\cap E'_{j-1})$ map injectively, with norm at most one at
every place, into $E'_j/E'_{j-1}$, so by \Cref{lem:basic} and semistability
$\hdeg U\le\sum_j\nu_ju_j$ with $0\le u_j\le\rk(E'_j/E'_{j-1})$ and
$\sum_ju_j=\dim U$.  Hence the concave polygon through the points
$(\dim E'_j,\hdeg E'_j)$ lies above every point $(\dim U,\hdeg U)$ and has its
vertices among these points, so it is $P_{\Ebar}$; its points of
non-differentiability are the $\dim E'_j$, $0<j<t$, and $E'_j=E_j$ by the
uniqueness in~\cite[Proposition~5.13]{Gaudron}.  This proves (c) except for the
assertions on $\mumin$.

By \Cref{lem:dualannih}(b) below, $W\mapsto W^\perp$ is a bijection from the
subspaces $W\ne E$ of $E$ to the nonzero subspaces of $E^\vee$, with $\dim
W^\perp=\dim(E/W)$ and $\hdeg W^\perp=-\hdeg(E/W)$; so
$\mumax(\Ebar^\vee)=-\min_{W\ne E}\hmu(E/W)$.  By (d) and \Cref{lem:basic}(a),
$\hdeg(E/W)=\hdeg E-\hdeg W$ is at least the sum of the $\dim(E/W)$ smallest
Harder--Narasimhan slopes, so $\hmu(E/W)$ is at least the last slope, which
$E/E_{s-1}$ attains.  This proves the assertions on $\mumin$; see
also~\cite[Remarque~5.5, Lemmes~5.6 and~5.11]{Gaudron}, in the Hermitian case,
and~\cite[Proposition~2.6]{ChenMaxSlope}.
\end{proof}

\begin{lemma}[Base change]\label{lem:basechange}
Let $K'/K$ be a finite extension.  Then $\mumax(\Ebar_{K'})=\mumax(\Ebar)$, and
$\Ebar$ is semistable if and only if $\Ebar_{K'}$ is.  In particular a
semistable bundle stays semistable over every finite extension.
\end{lemma}

\begin{proof}
Base change preserves slopes of subspaces defined over $K$, so
$\mumax(\Ebar_{K'})\ge\mumax(\Ebar)$, and the same holds for any intermediate
field.  It therefore suffices to treat a Galois extension $K'/K$ with group
$\Gamma$.  The group $\Gamma$ acts on $E\otimes_KK'$ through the second factor.
It preserves the lattice $\mathcal O_{K'}\otimes L_E$, and since the archimedean
inner products of $\Ebar_{K'}$ are extended from those of $\Ebar$, an element
$\gamma\in\Gamma$ carries the norm at a place $w$ to the norm at $\gamma w$,
where $n_{\gamma w}=n_w$.  Hence $\hdeg(\gamma U)=\hdeg U$ for every
$K'$-subspace $U$.  The largest subspace $D$ of slope $\mumax(\Ebar_{K'})$
(\Cref{lem:northcott}(b)) is therefore $\Gamma$-stable, so by Galois descent
$D=D_0\otimes_KK'$ for a $K$-subspace $D_0$ of $E$, and
$\mumax(\Ebar)\ge\hmu(D_0)=\hmu(D)=\mumax(\Ebar_{K'})$.  Since $\hmu(\Ebar)$ is
unchanged by base change and semistability means $\mumax=\hmu$, the second
assertion follows.
\end{proof}

Stability, unlike semistability, is not preserved by base change
(\Cref{rem:witness} gives an example); this is why we use the notion of
absolute stability.

\subsection{The theorem of Chen and Yuan}

\begin{theorem}[Chen--Yuan~{\cite[Theorem~1.2]{ChenYuan}}]\label{thm:CY}
Let $K$ be a number field and let $\Ebar$, $\Fbar$ be nonzero Hermitian vector
bundles over $\operatorname{Spec}\OK$.  Then
$\mumax(\Ebar\otimes\Fbar)=\mumax(\Ebar)+\mumax(\Fbar)$.  In particular the
tensor product of two semistable Hermitian vector bundles over
$\operatorname{Spec}\OK$ is semistable.
\end{theorem}

Chen and Yuan state and prove this for Hermitian adelic vector bundles on a
proper adelic curve whose underlying field is countable of characteristic
zero, with the Hilbert--Schmidt tensor norm at archimedean places and the
$\varepsilon$-tensor norm at the other places, and for every finite family of
factors~\cite[Theorem~1.2]{ChenYuan}.  A number field $K$ with its places and
the weights $[K_v:\Q_v]$ is a proper adelic curve~\cite[\S3.2.2]{ChenMoriwaki};
lattice norms are dominated~\cite[Proposition~4.4.5]{ChenMoriwaki}; the
$\varepsilon$-tensor norm of two lattice norms is the lattice norm of the tensor
product lattice (in $\mathcal O_{K_v}$-bases $(e_i)$ and $(f_j)$ of the two
lattices, the $\varepsilon$-tensor norm of $\sum_{i,j}a_{ij}e_i\otimes f_j$ is the
supremum of $|\sum_{i,j}a_{ij}\ell(e_i)m(f_j)|_v$ over the linear forms $\ell$, $m$
of norm at most one, that is, with all $\ell(e_i)$ and $m(f_j)$ in $\mathcal
O_{K_v}$; this is at most $\max_{i,j}|a_{ij}|_v$, with equality for coordinate
forms, and $\max_{i,j}|a_{ij}|_v$ is the lattice norm of
$\sum_{i,j}a_{ij}e_i\otimes f_j$); and the slope used in~\cite{ChenYuan} is $[K:\Q]$ times ours.
This gives \Cref{thm:CY}.  We apply it over every finite extension of the base
field, and in the proof of \Cref{thm:abs} to bundles whose inner product at
one archimedean place has been changed by a positive definite operator; at a
real place that operator is real symmetric, so the result is again a
Hermitian vector bundle in the sense of \Cref{def:hvb}.  Its consequence on
Harder--Narasimhan filtrations, that for every real $v$ the step of slopes at
least $v$ of $\Ebar\otimes\Fbar$ is the sum of the tensor products of the steps of
slopes at least $t$ of $\Ebar$ and at least $u$ of $\Fbar$ over $t+u\ge v$
\cite[Corollary~7.3]{ChenYuan}, is used only in \Cref{sec:claims}, in the
proof of \Cref{thm:A4}.

\subsection{Deforming the metric at one place}

\begin{lemma}\label{lem:open}
Let $\Ebar$ be stable over $K$, let $v$ be an archimedean place, and let $H$ be
a self-adjoint operator on $E_v$ of trace zero, real symmetric if $v$ is real.
For $t\in\R$ let $\Ebar_t$ be the Hermitian vector bundle with the same space,
lattice and inner products as $\Ebar$ except that
$\langle x,y\rangle_{v,t}=\langle e^{tH}x,y\rangle_v$.  Then
$\hdeg\Ebar_t=\hdeg\Ebar$, for every nonzero subspace $U$
\begin{equation}
  |\hmu_t(U)-\hmu(U)|\le\tfrac12n_v|t|\,\|H\|,
  \label{eq:drift}
\end{equation}
where $\|H\|$ is the operator norm, and there is $t_0>0$ such that $\Ebar_t$
is stable for $|t|<t_0$.
\end{lemma}

\begin{proof}
Since $e^{tH}$ is positive definite and self-adjoint (and real at a real
place), $\langle\cdot,\cdot\rangle_{v,t}$ is again an inner product of the
required kind, and $\|x\|_{v,t}=\|e^{tH/2}x\|_v$.  On $\Lambda^kE_v$ this gives
$e^{-k|t|\|H\|/2}\le\|\omega\|_{v,t}/\|\omega\|_v\le e^{k|t|\|H\|/2}$, which
is~\eqref{eq:drift}; for $k=\dim E$ the ratio is $(\det e^{tH})^{1/2}=1$, so
the degree of $E$ is unchanged.  By \Cref{lem:northcott}(a), only finitely many
nonzero proper subspaces $U$ have $\hmu(U)\ge\hmu(\Ebar)-1$, and each of them has
$\hmu(U)<\hmu(\Ebar)$; hence $\gamma=\min\bigl(1,\min_U(\hmu(\Ebar)-\hmu(U))\bigr)>0$
and $\hmu(U)\le\hmu(\Ebar)-\gamma$ for every nonzero proper $U$.
By~\eqref{eq:drift}, $\Ebar_t$ is stable for $|t|<2\gamma/(n_v\|H\|)$.
\end{proof}

\subsection{Duals and annihilators}
For a Hermitian vector bundle $\overline X$ and a $K$-subspace $W\subset X$ we
write $W^\perp\subset X^\vee$ for the annihilator of $W$, with the structure
induced by $\overline X^\vee$.

\begin{lemma}\label{lem:dualannih}
Let $\overline X$ and $\overline Y$ be Hermitian vector bundles over
$\operatorname{Spec}\OK$.
\begin{enumerate}[label=(\alph*)]
\item The natural isomorphism $X^\vee\otimes Y^\vee\to(X\otimes Y)^\vee$ is an
isometry at every place.  If $\varphi\colon X\to X'$ and $\varphi'\colon Y\to Y'$
are isomorphisms of Hermitian vector bundles that are isometries at every place,
so is $\varphi\otimes\varphi'$.
\item Let $W\subset X$ be a $K$-subspace, and give $X/W$ the quotient structure.
Composition with the projection $X\to X/W$ is an isomorphism $(X/W)^\vee\to
W^\perp$ that is an isometry at every place.  Hence $\dim W^\perp=\dim X-\dim W$
and
\[
  \hdeg W^\perp=-\hdeg(X/W)=\hdeg W-\hdeg\overline X .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $(x_i)$ and $(y_j)$ be bases, at an archimedean place $v$ of $X_v$ and
$Y_v$, and at a finite place $v$ of the lattices $L_{X,v}$ and $L_{Y,v}$, and let
$(x_i^*)$ and $(y_j^*)$ be the dual bases; then $(x_i^*\otimes y_j^*)$ is the
dual basis of $(x_i\otimes y_j)$.  At an archimedean place, if the inner products
are $\langle x,x'\rangle=x'^*Gx$ and $\langle y,y'\rangle=y'^*Hy$ in coordinates,
the dual norm of a linear form with row vector $\lambda$ is
$(\lambda G^{-1}\lambda^*)^{1/2}$, and $(G\otimes H)^{-1}=G^{-1}\otimes H^{-1}$; so
the dual of the tensor product inner product is the tensor product of the dual
inner products.  At a finite place,
$\operatorname{Hom}(L_{X,v}\otimes L_{Y,v},\mathcal O_{K_v})$ and
$\operatorname{Hom}(L_{X,v},\mathcal O_{K_v})\otimes\operatorname{Hom}(L_{Y,v},
\mathcal O_{K_v})$ both have the basis $(x_i^*\otimes y_j^*)$.  For the second
assertion, at an archimedean place a tensor product of unitary maps is unitary
for the tensor product inner products, and at a finite place
$\varphi\otimes\varphi'$ carries $L_{X,v}\otimes L_{Y,v}$ onto $L_{X',v}\otimes
L_{Y',v}$.

(b) Composition with the projection is a bijection from the linear forms on
$X/W$ onto those on $X$ that vanish on $W$.  At an archimedean place $v$, let
$W'$ be the orthogonal complement of $W_v$ in $X_v$; it represents $X/W$ with the
quotient inner product.  A form $\varphi$ that vanishes on $W$ satisfies
$|\varphi(w+x')|=|\varphi(x')|$ and $\|w+x'\|\ge\|x'\|$ for $w\in W_v$ and $x'\in
W'$, so its dual norm is that of its restriction to $W'$, which is the dual norm
of the induced form on $X/W$; and the norms determine the inner products.  At a
finite place, the lattice of $\overline{X/W}$ is the image $L_X/(L_X\cap W)$ of
$L_X$, and the elements of $\operatorname{Hom}_{\OK}(L_X,\OK)$ that vanish on $W$
are the forms induced by the elements of
$\operatorname{Hom}_{\OK}(L_X/(L_X\cap W),\OK)$; so the lattice of $W^\perp$
corresponds to the dual lattice of that of $\overline{X/W}$.  The dimension
formula is linear algebra, and by \Cref{lem:basic}(b) (the isomorphism is an
isometry at every place), \Cref{lem:tensor}(iii) and
\Cref{lem:basic}(a), $\hdeg W^\perp=-\hdeg(X/W)=-(\hdeg\overline X-\hdeg W)$.
\end{proof}

\subsection{Two subspaces of a Hermitian space}

\begin{lemma}[Canonical form of two subspaces]\label{lem:twosub}
Let $U',V'$ be subspaces of a finite-dimensional complex Hermitian space with
$U'\cap V'=0$.  Then $U'+V'$ is the orthogonal sum of planes
$\Pi_i=\mathrm{span}(u_i,v_i)$, $1\le i\le m$, and of subspaces $R_U\subset U'$
and $R_V\subset V'$, such that $U'=\bigoplus_i\C u_i\oplus R_U$,
$V'=\bigoplus_i\C v_i\oplus R_V$, $R_U\perp V'$, $R_V\perp U'$, the $u_i$ and
$v_i$ are unit vectors, and $\langle u_i,v_i\rangle=\cos\vartheta_i$ with
$\vartheta_i\in(0,\pi/2)$.  In the orthonormal basis $u_i$,
$w_i=(v_i-\cos\vartheta_i\,u_i)/\sin\vartheta_i$ of $\Pi_i$, the restrictions of
$P_{U'}$ and $P_{V'}$ to $\Pi_i$ have the matrices
$\bigl(\begin{smallmatrix}1&0\\0&0\end{smallmatrix}\bigr)$ and
$\bigl(\begin{smallmatrix}c^2&cs\\cs&s^2\end{smallmatrix}\bigr)$, with
$c=\cos\vartheta_i$ and $s=\sin\vartheta_i$, and on $R_U\oplus R_V$ they are the
orthogonal projections onto $R_U$ and $R_V$.
\end{lemma}

\begin{proof}
Take a singular value decomposition of $T=P_{V'}|_{U'}\colon U'\to V'$:
orthonormal bases $(u_i)$ of $U'$ and $(v_j)$ of $V'$ and numbers $c_i\ge0$ with
$Tu_i=c_iv_i$ for $i\le\min(\dim U',\dim V')$ and $Tu_i=0$ otherwise.  Then
$\langle u_i,v_j\rangle=\langle Tu_i,v_j\rangle=c_i\delta_{ij}$, and $c_i<1$,
since $\|Tu_i\|=1$ would give $u_i=Tu_i=v_i\in U'\cap V'$.  Keep as $u_i,v_i$ the
pairs with $c_i>0$, renumbered $1\le i\le m$, and put $\vartheta_i=\arccos c_i$.
Let $R_U$ be spanned by the other $u_i$, and $R_V$ by the other $v_j$.  All the
inner products between vectors of different pairs, and between a pair and
$R_U$ or $R_V$, vanish; and $\langle u,v_j\rangle=0$ for $u\in R_U$ and all $j$, so
$R_U\perp V'$, and likewise $R_V\perp U'$.  So the sum is orthogonal, each
$\Pi_i$ is a plane, and $v_i=cu_i+sw_i$ with $w_i$ a unit vector orthogonal to
$u_i$.  Since $P_{U'}$ is the sum of the projections onto the lines $\C u_k$ and
onto $R_U$, and likewise for $P_{V'}$, the matrices are as stated.
\end{proof}

\section{An arithmetic Harper theorem}
\label{sec:harper}

\subsection{The hexagonal lattice}
Let $K$ be a number field.  We write $E$ for the Hermitian vector bundle over
$\operatorname{Spec}\OK$ with space $K^2$, standard basis $e_0,e_1$, lattice
$\OK^2$, and at every archimedean place the inner product
$\langle x,y\rangle=y^*Gx$ with
\[
  G=\frac{2}{\sqrt3}\begin{pmatrix}1&1/2\\1/2&1\end{pmatrix},\qquad
  h=\tfrac14\log\tfrac43 .
\]
It is the base change to $K$ of the hexagonal lattice of covolume one over
$\Q$.  For $n\ge1$ we write $E^{\otimes n}$ for its $n$-th tensor power, and
$E^{\otimes0}$ for the trivial bundle of rank one.  For a subspace $X$ of a
Hermitian vector bundle we write $\Delta(X)=-\hdeg X$.  Consider the three lines
and three linear forms
\[
  \ell_0=Ke_0,\quad \ell_1=Ke_1,\quad \ell_2=K(e_1-e_0);\qquad
  \lambda_0=e_1^*,\quad\lambda_1=e_0^*,\quad\lambda_2=e_0^*+e_1^*,
\]
and let $a_0=e_0$, $a_1=e_1$, $a_2=e_1-e_0$ be generators of the lines.  At an
archimedean place, $\lambda^\sharp$ denotes the vector with
$\lambda(x)=\langle x,\lambda^\sharp\rangle$, and $\lambda^\sharp\lambda$ the
operator $x\mapsto\lambda(x)\lambda^\sharp$.

\begin{lemma}\label{lem:hex}
\begin{enumerate}[label=(\alph*)]
\item $\hdeg E=0$, and $\ker\lambda_i=\ell_i$ for $i=0,1,2$.
\item $\Delta(\ell_i)=h$ for $i=0,1,2$.
\item The linear form $\lambda_i$ has operator norm $1$ at every finite place
and $e^h$ at every archimedean place.
\item At every archimedean place,
$\sum_{i=0}^2\lambda_i^\sharp\lambda_i=\tfrac32e^{2h}\cdot\mathrm{id}=\sqrt3\cdot\mathrm{id}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\det G=\tfrac43\cdot\tfrac34=1$, and $e_0,e_1$ is a basis of the lattice;
the kernels are read off.  (b) Each $a_i$ is primitive in $\OK^2$, so its norm
is $1$ at every finite place, and $\langle a_i,a_i\rangle=2/\sqrt3=e^{2h}$ at
every archimedean place.  (c) $\lambda_i(\OK^2)=\OK$, and the dual Gram matrix
$G^{-1}=\tfrac2{\sqrt3}\bigl(\begin{smallmatrix}1&-1/2\\-1/2&1\end{smallmatrix}\bigr)$
gives $\|\lambda_i\|^2=2/\sqrt3=e^{2h}$.  (d) In the basis $e_0,e_1$,
$\lambda_i^\sharp\lambda_i$ has matrix $G^{-1}\lambda_i^T\lambda_i$, with
$\lambda_i$ viewed as a row vector, and
$\sum_i\lambda_i^T\lambda_i=\bigl(\begin{smallmatrix}2&1\\1&2\end{smallmatrix}\bigr)
=\sqrt3\,G$.
\end{proof}

\subsection{An inequality for one tensor factor}
Let $\Fbar$ be a Hermitian vector bundle over $\operatorname{Spec}\OK$, and
$W\subset E\otimes F$ a $K$-subspace of dimension $r$.  Put
\[
  U_i=\{y\in F: a_i\otimes y\in W\},\qquad V_i=(\lambda_i\otimes1)(W),\qquad
  s_i=\dim V_i,\qquad K_W=\{y\in F:E\otimes y\subset W\},
\]
for $i=0,1,2$, and $k=\dim K_W$, $r_0=r-2k$.  The kernel of
$c_i=(\lambda_i\otimes1)|_W\colon W\to V_i$ is $W\cap(\ell_i\otimes F)=\ell_i
\otimes U_i$, so $\dim U_i=r-s_i$.  Subspaces of $F$ carry the induced
structure.

\begin{lemma}[Three-direction compression]\label{lem:compress}
With this notation,
\begin{equation}
  \Delta(W)\;\ge\;\frac13\sum_{i=0}^2\Bigl(\Delta(U_i)+\Delta(V_i)+h\,|r-2s_i|\Bigr).
  \label{eq:compress}
\end{equation}
If $r_0=0$, or if $W=E\otimes K_W+\ell_j\otimes U_j$ for some $j$, then
\eqref{eq:compress} is an equality.  In every other case
\[
  \Delta(W)\ge\frac13\sum_{i=0}^2\Bigl(\Delta(U_i)+\Delta(V_i)+h\,|r-2s_i|\Bigr)+\frac23h .
\]
\end{lemma}

\begin{proof}
\emph{Dimensions.}  Since $E\otimes K_W\subset W$ and $\lambda_i\ne0$, we have
$K_W=c_i(E\otimes K_W)\subset V_i$ and $K_W\subset U_i$; so $s_i\ge k$.  If $W''$
is a complement of $E\otimes K_W$ in $W$, then $V_i=K_W+c_i(W'')$, so $s_i\le
k+r_0$.  Put $s_i'=s_i-k\in[0,r_0]$ and $S=\sum_is_i'$.  We claim that
\begin{equation}
  S\ge2r_0 .
  \label{eq:S}
\end{equation}
Let $\bar U_i$ be the image of $U_i$ in $F/K_W$, of dimension $r-s_i-k=r_0-s_i'$.
The subspaces $\ell_i\otimes\bar U_i$ of $(E\otimes F)/(E\otimes K_W)=
E\otimes(F/K_W)$ lie in $W/(E\otimes K_W)$, which has dimension $r_0$.  Their
sum is direct: if $\sum_ia_i\otimes\bar y_i=0$ with $\bar y_i\in\bar U_i$, then,
since $a_2=a_1-a_0$, we get $\bar y_0=\bar y_2$ and $\bar y_1=-\bar y_2$.  If
$\bar y_2\ne0$, lift it to $y\in U_2$; then $y$ differs from an element of
$U_0$ and from an element of $U_1$ by elements of $K_W\subset U_0\cap U_1$, so
$y\in U_0\cap U_1\cap U_2$, hence $a_i\otimes y\in W$ for all $i$, so $E\otimes
y\subset W$ and $y\in K_W$, a contradiction.  So
$\sum_i(r_0-s_i')\le r_0$, which is~\eqref{eq:S}.

\emph{A degree identity.}  The sequence $0\to\ell_i\otimes U_i\to W\to V_i\to0$
is exact.  By \Cref{lem:tensor}(i), (iii) and \Cref{lem:hex}(b),
$\Delta(\ell_i\otimes U_i)=(r-s_i)h+\Delta(U_i)$.  Let
$\varphi_i\colon W/(\ell_i\otimes U_i)\to V_i$ be the isomorphism induced by
$c_i$, with the quotient structure on the source and the induced structure on
the target, and put $J_i=\sum_vn_v\log|\det\varphi_i|_v$.  By
\Cref{lem:basic},
\begin{equation}
  \Delta(W)=\Delta(U_i)+(r-s_i)h+\Delta(V_i)-J_i .
  \label{eq:degid}
\end{equation}

\emph{Finite places.}  By \Cref{lem:hex}(c), $\lambda_i\otimes1$ has norm at
most one at every finite place, so $\varphi_i$ does too, and
$\log|\det\varphi_i|_v\le0$ by \Cref{lem:basic}(b).

\emph{Archimedean places.}  Fix an archimedean place $v$ and compute in $W_v$
(complexified if $v$ is real; nothing below changes).  Let $W'$ be the
orthogonal complement of $(E\otimes K_W)_v$ in $W_v$.  For $w'\in W'$ and $y\in
K_{W,v}$, $\langle c_iw',y\rangle=\langle w',\lambda_i^\sharp\otimes y\rangle=0$,
because $\lambda_i^\sharp\otimes y\in E\otimes K_W$.  So $c_i$ maps
$(E\otimes K_W)_v$ onto $K_{W,v}$ and $W'$ into the orthogonal complement of
$K_{W,v}$, and the nonzero singular values of $c_i$ are those of the two
blocks.  On $(E\otimes K_W)_v$, $c_i=\lambda_i\otimes\mathrm{id}$ has $k$
singular values equal to $\|\lambda_i\|=e^h$.  On $W'$, $c_i$ has rank $s_i'$,
since $c_i(W)=K_W+c_i(W')$.  Since $c_i^*c_i=P_W\bigl((\lambda_i^\sharp\lambda_i)
\otimes1\bigr)|_W$, \Cref{lem:hex}(d) gives $\sum_ic_i^*c_i=\sqrt3\cdot
\mathrm{id}_W$, and both blocks are invariant, so the squares of the $S$
nonzero singular values $\varsigma$ of the maps $c_i|_{W'}$ add up to
$\sqrt3\,r_0=\tfrac32e^{2h}r_0$.  Suppose $r_0>0$, so that $S>0$
by~\eqref{eq:S}.  By the concavity of the logarithm,
$\sum\log\varsigma^2\le S\log\bigl(\tfrac32e^{2h}r_0/S\bigr)$, and since
$|\det\varphi_i|_v$ is the product of the nonzero singular values of $c_i$,
\[
  \sum_{i=0}^2\log|\det\varphi_i|_v\le3kh+Sh+\frac S2\log\frac{3r_0}{2S}.
\]
The bound is the same at every archimedean place, and $\sum_{v\mid\infty}n_v=1$.

\emph{Averaging.}  Average~\eqref{eq:degid} over $i$, use $\sum_is_i=3k+S$, the
bound $J_i\le\sum_{v\mid\infty}n_v\log|\det\varphi_i|_v$ from the finite
places, and the archimedean bound.  With $t=S/(3r_0)$ this gives, for $r_0>0$,
\begin{equation}
  \Delta(W)\ge\frac13\sum_i\bigl(\Delta(U_i)+\Delta(V_i)\bigr)+r_0\,g(t),\qquad
  g(t)=(1-2t)h+\frac t2\log(2t).
  \label{eq:gt}
\end{equation}
By~\eqref{eq:S} and $s_i'\le r_0$ we have $\tfrac23\le t\le1$.  Since
$\log\tfrac43=4h$, $g(\tfrac23)=-\tfrac h3+\tfrac43h=h$; moreover
$g'(t)=-2h+\tfrac12(1+\log2t)$ equals $\tfrac12$ at $t=\tfrac23$ and $g''(t)=
1/(2t)>0$, so $g$ is increasing on $[\tfrac23,1]$ and $g(t)\ge h$.  Finally
$|r-2s_i|=|r_0-2s_i'|\le r_0$, so $r_0h\ge\tfrac13\sum_ih|r-2s_i|$,
and~\eqref{eq:compress} follows.

\emph{The case $r_0=0$.}  Then $W=E\otimes K_W$, $U_i=V_i=K_W$, $s_i=k$ and
$r=2k$, and $\Delta(W)=2\Delta(K_W)$ by \Cref{lem:tensor}(iii) and
\Cref{lem:hex}(a), which is the right side of~\eqref{eq:compress}.

\emph{The gap.}  Let $r_0>0$.  If $0<s_i'<r_0$ for some $i$, then
$|r_0-2s_i'|\le r_0-2$, so $\tfrac13\sum_ih|r-2s_i|\le h(r_0-\tfrac23)$, and
\eqref{eq:gt} with $g(t)\ge h$ gives the gap $\tfrac23h$.  Otherwise each
$s_i'$ is $0$ or $r_0$, and by~\eqref{eq:S} at most one of them is $0$.  If
none is $0$, then $t=1$ and the excess over~\eqref{eq:compress} is at least
$r_0(g(1)-h)=r_0\cdot\tfrac12\log\tfrac32>\tfrac23h$.  If $s_j'=0$, then
$V_j=K_W$, so $W\subset(\lambda_j\otimes1)^{-1}(K_W)=E\otimes K_W+\ell_j\otimes
F$, and therefore $W=E\otimes K_W+\ell_j\otimes U_j$.

\emph{Equality in the second exceptional case.}  Let $W=E\otimes K_W+\ell_j
\otimes U$ with $K_W\subset U$ and $u=\dim U$, so $U_j=U$ and $r=k+u$.  For
$i\ne j$ one finds $U_i=K_W$ (an element $a_i\otimes y$ of $W$ has $y\in K_W$,
by reduction modulo $E\otimes K_W$) and $V_i=U$ (as $\lambda_i(a_j)\ne0$), while
$V_j=K_W$.  So each of the three summands in~\eqref{eq:compress} equals
$\Delta(U)+\Delta(K_W)+h(u-k)$.  On the other hand
$W/(E\otimes K_W)=\ell_j\otimes(U/K_W)$ inside $E\otimes(F/K_W)$, with the
induced structure equal to $\overline{\ell_j}\otimes\overline{U/K_W}$ by
\Cref{lem:tensor}(i), (ii); hence $\Delta(W)=2\Delta(K_W)+(u-k)h+\Delta(U)-
\Delta(K_W)$, the same value.
\end{proof}

\subsection{The cube}
Let $Q_n=\{0,1\}^n$, with edges between words differing in one coordinate.
For $S\subset Q_n$, $\partial S$ is the set of edges with exactly one endpoint
in $S$, and $\beta_n(r)=\min\{|\partial S|:S\subset Q_n,\ |S|=r\}$.  The
\emph{initial segment} $I_r^{(n)}$ is the set of the $r$ words $w$ with the
smallest values of $\sum_mw_m2^{m-1}$.  A subset $D$ is a \emph{down-set} if
$w\in D$ and $u\le w$ coordinatewise imply $u\in D$.  We write $s_2(a)$ for the
number of ones in the binary expansion of $a$.

\begin{theorem}[Harper, Lindsey, Bernstein, Hart]\label{thm:cube}
For all $n\ge0$ and $0\le r\le2^n$, $|\partial I_r^{(n)}|=\beta_n(r)$ and
$\beta_n(r)=nr-2\sum_{a=0}^{r-1}s_2(a)$.
\end{theorem}

This is~\cite[Theorems~1.4 and~1.5]{Hart}: when a word $w$ is identified with
the integer $\sum_mw_m2^{m-1}$, $I_r^{(n)}$ is the set $\{0,1,\dots,r-1\}$, which
is a ``good set''~\cite[p.~158]{Hart}; moreover $s_2(0)=0$, and the cases $r=0$
and $n=0$ are trivial.  The optimality of initial segments is also stated
in~\cite[Theorem~1.3]{EKL}, for the lexicographic order, whose initial
segments are the images of the $I_r^{(n)}$ under the automorphism of $Q_n$
that complements every coordinate and reverses their order.

\begin{lemma}\label{lem:cube}
Let $n\ge1$.
\begin{enumerate}[label=(\alph*)]
\item $\beta_n(2^n-r)=\beta_n(r)$, and $\beta_n(r)\ge1$ for $0<r<2^n$.
\item If $x+y=r$ and $0\le x,y\le2^{n-1}$, then
$\beta_n(r)\le\beta_{n-1}(x)+\beta_{n-1}(y)+|x-y|$.
\item Every initial segment is a down-set, and for every down-set $D$,
$\sum_{u\in D}(n-2|u|)=|\partial D|$, where $|u|$ is the number of ones in $u$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\partial S=\partial(Q_n\setminus S)$, and $Q_n$ is connected.  (b) Write
$Q_n=Q_{n-1}\times\{0,1\}$ and let $D=I_x^{(n-1)}\times\{0\}\cup
I_y^{(n-1)}\times\{1\}$.  Its boundary consists of the boundaries of the two
initial segments in $Q_{n-1}$, which have sizes $\beta_{n-1}(x)$ and
$\beta_{n-1}(y)$ by \Cref{thm:cube}, and of the edges in the last direction
over the symmetric difference of the two nested segments, of size $|x-y|$.  (c)
If $u\le w$ coordinatewise then $\sum_mu_m2^{m-1}\le\sum_mw_m2^{m-1}$.  In a
down-set, a word $u$ has exactly $|u|$ neighbours below it, all in $D$, and
every edge inside $D$ is counted once at its upper end; so
$\sum_{u\in D}|u|$ is the number $e(D)$ of edges inside $D$, and
$|\partial D|=n|D|-2e(D)$.
\end{proof}

\subsection{The minimum at every rank}
For each tensor factor $m\in\{1,\dots,n\}$ of $E^{\otimes n}$ choose
$j_m\in\{0,1,2\}$ and the basis $(b_0,b_1)$ of $\Z^2$ given by $(e_0,e_1)$,
$(e_1,e_0)$ or $(e_1-e_0,e_1)$ according as $j_m=0,1,2$; it is a basis of the
lattice with $b_0$ spanning $\ell_{j_m}$.  For $w\in Q_n$ let $b_w$ be the
tensor product of the vectors $b_{w_m}$ chosen in the factors $m$, and for
$D\subset Q_n$ let $W_D$ be the $K$-span of $\{b_w:w\in D\}$.  It is defined
over $\Q$.

\begin{lemma}\label{lem:downset}
If $D$ is a down-set, then $\Delta(W_D)=h\,|\partial D|$, for every choice of
$(j_m)$ and every number field $K$.
\end{lemma}

\begin{proof}
The $b_w$ form a basis of the lattice $\OK^{2^n}$, so $W_D\cap\OK^{2^n}$ is the
span of $\{b_w:w\in D\}$ and the exterior product of these vectors has norm
$1$ at every finite place.  At an archimedean place, in each factor write
$b_1=b_1^\perp+\gamma b_0$ with $b_1^\perp$ orthogonal to $b_0$; then
$\|b_0\|=e^h$ by \Cref{lem:hex}(b), and $\|b_1^\perp\|=e^{-h}$ because
$\|b_0\wedge b_1\|=1$.  Expanding, $b_w=\sum_{u\le w}\gamma^{|w|-|u|}b_u^\perp$,
where $b_u^\perp$ is the tensor product of $b_0$ in the factors with $u_m=0$ and
$b_1^\perp$ in the factors with $u_m=1$.  Since $D$ is a down-set, the matrix
expressing $(b_w)_{w\in D}$ in terms of $(b_u^\perp)_{u\in D}$ is unitriangular,
so the two families have the same exterior product.  The $b_u^\perp$ are
pairwise orthogonal with $\|b_u^\perp\|=e^{h(n-2|u|)}$.  Hence
$\Delta(W_D)=h\sum_{u\in D}(n-2|u|)$, which is $h|\partial D|$ by
\Cref{lem:cube}(c).
\end{proof}

\begin{theorem}\label{thm:harper}
Let $n\ge0$, $0\le r\le2^n$, let $K$ be a number field, and let $W$ be an
$r$-dimensional $K$-subspace of $E^{\otimes n}$.  Then
$\Delta(W)\ge h\,\beta_n(r)$.  Equality holds if and only if $W=W_D$ for some
choice of $(j_m)$ and some down-set $D$ with $|D|=r$ and $|\partial
D|=\beta_n(r)$; in particular every subspace attaining the bound is defined
over $\Q$, and the bound is attained by $W_{I_r^{(n)}}$.  If equality does not
hold, then $\Delta(W)\ge h\,\beta_n(r)+\tfrac23h$.
\end{theorem}

\begin{proof}
\emph{Lower bound.}  Induction on $n$, for all number fields at once.  For
$n=0$, $E^{\otimes0}$ has rank one, $\beta_0=0$, and $\Delta(0)=\Delta(E^{\otimes
0})=0$.  Let $n\ge1$ and write $E^{\otimes n}=E\otimes F$ with $F=E^{\otimes
(n-1)}$ (\Cref{lem:tensor}(iv)).  The spaces $U_i$ and $V_i$ of
\Cref{lem:compress} are $K$-subspaces of $F$ of dimensions $r-s_i$ and $s_i$,
both at most $2^{n-1}$.  By \Cref{lem:compress}, the induction hypothesis, and
\Cref{lem:cube}(b) with $x=r-s_i$, $y=s_i$,
\[
  \Delta(W)\ge\frac13\sum_ih\bigl(\beta_{n-1}(r-s_i)+\beta_{n-1}(s_i)+|r-2s_i|\bigr)
  \ge h\,\beta_n(r).
\]

\emph{Attainment.}  By \Cref{lem:cube}(c), \Cref{lem:downset} and
\Cref{thm:cube}, $\Delta(W_D)=h\beta_n(r)$ for every down-set $D$ with $|D|=r$
and $|\partial D|=\beta_n(r)$, in particular for $D=I_r^{(n)}$.

\emph{Classification and gap.}  For each $m$, permuting factors
(\Cref{lem:tensor}(iv)) writes $E^{\otimes n}=E_m\otimes F_m$ with $E_m$ the
$m$-th factor and $F_m$ the product of the others, and \Cref{lem:compress}
applies.  Suppose first that for some $m$ neither exceptional case of
\Cref{lem:compress} occurs.  Then $\Delta(W)$ exceeds the right side
of~\eqref{eq:compress} by at least $\tfrac23h$, and that right side is at
least $h\beta_n(r)$ by the argument just given; so $\Delta(W)\ge
h\beta_n(r)+\tfrac23h$.

Otherwise, for every $m$, either $W=E_m\otimes K_m$, or $W=E_m\otimes K_m+
\ell_{j_m}\otimes U$ for some $j_m$ and some $U\supset K_m$ in $F_m$.  In the first
case put $j_m=0$.  In the basis $(b_0,b_1)$ attached to $j_m$, let $\pi_0$ and
$\pi_1$ be the coordinate projections and $\rho$ the map with $\rho(b_1)=b_0$,
$\rho(b_0)=0$, acting on the $m$-th factor.  In the first case $W$ is stable
under all endomorphisms of the $m$-th factor.  In the second,
$W=b_0\otimes U+b_1\otimes K_m$, and $\pi_0W=b_0\otimes U$, $\pi_1W=b_1\otimes
K_m$ and $\rho W=b_0\otimes K_m$ lie in $W$.  The operators
$\pi_w=\bigotimes_m\pi_{w_m}$, $w\in Q_n$, are commuting idempotents with sum
one and $\pi_w(E^{\otimes n})=Kb_w$; since $W$ is stable under all of them,
$W=\bigoplus_w\pi_wW$, and therefore $W=W_D$ with $D=\{w:b_w\in W\}$.  Stability
under $\rho$ in each factor shows that $D$ is a down-set.  By
\Cref{lem:downset}, $\Delta(W)=h|\partial D|$, where $|\partial D|$ is an
integer at least $\beta_n(r)$.  So either $|\partial D|=\beta_n(r)$ and $W$ is
one of the subspaces described, or $\Delta(W)\ge h(\beta_n(r)+1)$.
\end{proof}

Let $\mathcal T(t)=\sum_{j\ge0}2^{-j}\dist(2^jt,\Z)$ be the Takagi
function~\cite{Takagi}.  The identity $2^{-n}\beta_n(r)=\mathcal T(r/2^n)$, in
the equivalent form $\sum_{a<r}s_2(a)=\tfrac{nr}2-2^{n-1}\mathcal T(r/2^n)$ for
$r\le2^n$, is classical: it goes back to Trollope~\cite{Trollope} and
Delange~\cite{Delange}; see~\cite[\S8.1]{AllaartKawamura}.  We recall the short
inductive proof for completeness.

\begin{corollary}\label{cor:takagi}
For all $n\ge0$ and $0\le r\le2^n$, $2^{-n}\beta_n(r)=\mathcal T(r/2^n)$.
Consequently
\[
  2^{-n}\min_{\dim W=r}\Delta(W)=h\,\mathcal T(r/2^n),
\]
the minimum being over subspaces of $E^{\otimes n}$ defined over $\Qbar$.
\end{corollary}

\begin{proof}
The first assertion is the classical identity just cited; we prove it by
induction on $n$.  For $n=0$ both sides vanish.  Let $n\ge1$.  For $r\le
2^{n-1}$, \Cref{thm:cube} gives $\beta_n(r)=\beta_{n-1}(r)+r$.  For $t\in[0,1]$
we have $\mathcal T(t/2)=t/2+\mathcal T(t)/2$, since $\dist(t/2,\Z)=t/2$ and the
remaining terms form $\tfrac12\mathcal T(t)$.  With $t=r/2^{n-1}$ and the
induction hypothesis,
$2^{-n}\beta_n(r)=\tfrac12\mathcal T(t)+\tfrac t2=\mathcal T(r/2^n)$.  For
$r>2^{n-1}$ use $\beta_n(r)=\beta_n(2^n-r)$ (\Cref{lem:cube}(a)) and $\mathcal
T(1-t)=\mathcal T(t)$.  The second statement follows from \Cref{thm:harper}.
\end{proof}

\begin{corollary}\label{cor:harper}
\begin{enumerate}[label=(\alph*)]
\item For every $n\ge1$, the least height $\sum_vn_v\log\|x\|_v$ of a nonzero
vector $x$ of $E^{\otimes n}$ defined over $\Qbar$ is $nh$.
\item For every $n\ge1$, $E^{\otimes n}$ is absolutely stable.  In particular
the hexagonal lattice $E$ is absolutely stable.
\item For $1\le r\le2^n$, the least Gram determinant, for the form
$G^{\otimes n}$, of a sublattice of rank $r$ of $\Z^{2^n}$ is
$(4/3)^{\beta_n(r)/2}$.  Equivalently, the least determinant of a sublattice of
rank $r$ of $A_2^{\otimes n}$, where $A_2$ is the root lattice with Gram matrix
$\bigl(\begin{smallmatrix}2&1\\1&2\end{smallmatrix}\bigr)$, is
$2^{\beta_n(r)}\,3^{\sum_{a<r}s_2(a)}$.
\item If $t\in(0,1)$ and $r_n/2^n\to t$, then $2^{-n}\min_{\dim
W=r_n}\Delta(W)\to h\,\mathcal T(t)>0$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) The height of $x$ is $\Delta(Kx)$, and $\beta_n(1)=n$.  (b) Let $K'$ be a
finite extension of $K$.  By \Cref{lem:hex}(a) and \Cref{lem:tensor}(iii),
$E^{\otimes n}$ has degree, hence slope, zero over $K'$.  By \Cref{thm:harper},
applied over $K'$, and \Cref{lem:cube}(a), every subspace $W$ defined over $K'$
with $0<\dim W<2^n$ has $\Delta(W)\ge h\beta_n(\dim W)\ge h>0$, that is,
$\hmu(W)<0$.  So $E^{\otimes n}$ is stable over $K'$, and $K'$ was arbitrary.  (c) For $K=\Q$, $\Delta(W)=\tfrac12\log\det$ of the Gram
matrix of a basis of the primitive sublattice $W\cap\Z^{2^n}$, primitive
sublattices correspond to subspaces, and a sublattice has Gram determinant at
least that of its saturation; the minimum over $\Q$ equals the minimum over
$\Qbar$ by \Cref{thm:harper}.  The Gram matrix of $A_2$ is $\sqrt3\,G$, so the
determinants for $A_2^{\otimes n}$ are $3^{nr/2}$ times those for $G^{\otimes n}$,
and $3^{nr/2}(4/3)^{\beta_n(r)/2}=2^{\beta_n(r)}3^{(nr-\beta_n(r))/2}$, where
$(nr-\beta_n(r))/2=\sum_{a<r}s_2(a)$ by \Cref{thm:cube}.  (d) $\mathcal T$ is continuous, as a
uniformly convergent series of continuous functions, and $\mathcal T(t)\ge
\dist(t,\Z)>0$ for $t\in(0,1)$; apply \Cref{cor:takagi}.
\end{proof}

\subsection{Other lattices of rank two}
\label{subsec:weighted}

A Euclidean lattice of rank two and covolume one is semistable exactly when its
nonzero vectors have length at least one.  Such a lattice has a basis $(u,v)$
of the lattice with
\[
  g_{11}=\|u\|^2,\quad g_{22}=\|v\|^2,\quad g_{12}=\langle u,v\rangle,\qquad
  1\le g_{11}\le g_{22},\quad 0\le g_{12}\le g_{11}/2,\quad
  g_{11}g_{22}-g_{12}^2=1,
\]
obtained by Gauss reduction and, if necessary, replacing $v$ by $-v$; then $u$
is a shortest nonzero vector.  We consider it, after base change, as a
Hermitian vector bundle over $\operatorname{Spec}\OK$ for every number field
$K$, with the lattice $\OK u+\OK v$.  Writing vectors as $xu+yv$, let
\[
  \kappa_1=y,\quad\kappa_2=x,\quad\kappa_3=x+y;\qquad
  L_1=Ku,\quad L_2=Kv,\quad L_3=K(u-v),
\]
so that $\ker\kappa_i=L_i$, and put $h_i=\Delta(L_i)$, $h=h_1=\tfrac12\log
g_{11}=\log\lambda_1$, where $\lambda_1$ is the length of a shortest nonzero
vector.  Let
\[
  c_1=g_{22}-g_{12},\quad c_2=g_{11}-g_{12},\quad c_3=g_{12},\qquad
  C=c_1+c_2+c_3 .
\]

\begin{lemma}\label{lem:wframe}
\begin{enumerate}[label=(\alph*)]
\item $h_1=h$, $h_2=\tfrac12\log g_{22}$, $h_3=\tfrac12\log(g_{11}+g_{22}-2g_{12})$,
and $h_i\ge h\ge0$.
\item Each $\kappa_i$ has operator norm $1$ at every finite place and $e^{h_i}$ at
every archimedean place.
\item The weights $c_i$ are nonnegative, and at every archimedean place
$\sum_ic_i\,\kappa_i^\sharp\kappa_i=\mathrm{id}$.
\item $C-\max_ic_i=g_{11}=e^{2h}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The generators $u$, $v$, $u-v$ are primitive, and $g_{22}\ge g_{11}$,
$g_{11}+g_{22}-2g_{12}\ge g_{22}$ because $g_{11}\ge2g_{12}$.  (b) The $\kappa_i$
are primitive in the dual lattice; the dual Gram matrix is
$\bigl(\begin{smallmatrix}g_{22}&-g_{12}\\-g_{12}&g_{11}\end{smallmatrix}\bigr)$,
which gives $\|\kappa_1\|^2=g_{11}$, $\|\kappa_2\|^2=g_{22}$ and
$\|\kappa_3\|^2=g_{11}+g_{22}-2g_{12}$.  (c) $c_1,c_2\ge g_{11}/2>0$ and $c_3\ge0$;
the identity of quadratic forms
$(g_{22}-g_{12})y^2+(g_{11}-g_{12})x^2+g_{12}(x+y)^2=g_{11}x^2+2g_{12}xy+g_{22}y^2$
gives the operator identity, over $\R$ and, the $\kappa_i$ being real, over
$\C$.  (d) $\max_ic_i=c_1$, since $g_{22}\ge g_{11}$ and $g_{22}-g_{12}\ge
g_{11}/2\ge g_{12}$; and $C-c_1=g_{11}$.
\end{proof}

For the hexagonal lattice of \Cref{lem:hex}, in the basis $(e_0,e_1)$ one has
$g_{11}=g_{22}=2/\sqrt3$, $g_{12}=1/\sqrt3$, all $c_i$ equal and all $h_i=h$.

For a Hermitian vector bundle $\Fbar$ and $W\subset E\otimes F$ of dimension $r$
we use the notation of \Cref{lem:compress}, with the lines $L_i$ and the forms
$\kappa_i$: $U_i=\{y:L_i\otimes y\subset W\}$, $V_i=(\kappa_i\otimes1)(W)$,
$s_i=\dim V_i$, $K_W$, $k$, $r_0=r-2k$, $s_i'=s_i-k$, and $k_i'=r_0-s_i'$.

\begin{lemma}[Weighted compression]\label{lem:wcompress}
\[
  \Delta(W)\ge\sum_{i=1}^3\frac{c_i}C\bigl(\Delta(U_i)+\Delta(V_i)\bigr)+h\,r_0
  \ge\sum_{i=1}^3\frac{c_i}C\Bigl(\Delta(U_i)+\Delta(V_i)+h|r-2s_i|\Bigr).
\]
\end{lemma}

\begin{proof}
As in the proof of \Cref{lem:compress} (which uses only that the three lines
are distinct), $0\le s_i'\le r_0$ and $\sum_ik_i'\le r_0$.  Hence, by
\Cref{lem:wframe}(d),
\begin{equation}
  \sum_ic_is_i'=Cr_0-\sum_ic_ik_i'\ge Cr_0-(\max_ic_i)\sum_ik_i'\ge g_{11}r_0 .
  \label{eq:wS}
\end{equation}
As there, $\Delta(W)=\Delta(U_i)+(r-s_i)h_i+\Delta(V_i)-J_i$, the finite part of
$J_i$ is at most zero, and at an archimedean place the map
$\kappa_i\otimes1$ restricted to $W$ has $k$ singular values $e^{h_i}$ on
$E\otimes K_W$ and $s_i'$ further nonzero singular values $z$ on the orthogonal
complement $W'$.  By \Cref{lem:wframe}(c), $\sum_ic_i\sum z^2=\dim W'=r_0$.
Since $\log z\le-h+\tfrac12(g_{11}z^2-1)$ (put $w=g_{11}z^2=e^{2h}z^2$ and use
$\log w\le w-1$),
\[
  \sum_ic_iJ_i\le\sum_ic_ikh_i-h\sum_ic_is_i'+\tfrac12\Bigl(g_{11}r_0-\sum_ic_is_i'\Bigr).
\]
Averaging the degree identity with the weights $c_i/C$, and using
$r-s_i-k=k_i'$,
\[
  \Delta(W)\ge\sum_i\frac{c_i}C\bigl(\Delta(U_i)+\Delta(V_i)\bigr)
  +\frac1C\sum_ic_i\bigl(k_i'h_i+s_i'h\bigr)
  +\frac1{2C}\Bigl(\sum_ic_is_i'-g_{11}r_0\Bigr).
\]
The last term is nonnegative by~\eqref{eq:wS}, and $k_i'h_i+s_i'h\ge r_0h$ by
\Cref{lem:wframe}(a).  This gives the first inequality, and the second follows
from $|r-2s_i|=|r_0-2s_i'|\le r_0$.
\end{proof}

\emph{The weighted cube.}  For weights $0=h_0\le h_1\le\cdots\le h_n$ and
$S\subset Q_n$ let $\partial_jS$ be the set of edges of $\partial S$ in the
direction $j$, and
\[
  B_{h_1,\dots,h_n}(r)=\min_{|S|=r}\ \sum_{j=1}^nh_j|\partial_jS| .
\]
Let $\Lambda_r\subset Q_n$ be the set of the $r$ words with the smallest values of
$\sum_jw_j2^{n-j}$ (the first coordinate is the most significant).

\begin{lemma}\label{lem:wcube}
\begin{enumerate}[label=(\alph*)]
\item $B_{h_1,\dots,h_n}(r)=\sum_{j=1}^n(h_j-h_{j-1})\,\beta_{n-j+1}\bigl(r\bmod
2^{n-j+1}\bigr)$, and $\Lambda_r$ attains the minimum.
\item $B_{h_1,\dots,h_n}(a+b)\le B_{h_2,\dots,h_n}(a)+B_{h_2,\dots,h_n}(b)+h_1|a-b|$
for $0\le a,b\le2^{n-1}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By Abel summation, $\sum_jh_j|\partial_jS|=\sum_j(h_j-h_{j-1})\sum_{i\ge
j}|\partial_iS|$, with nonnegative coefficients.  An edge in a direction $i\ge
j$ joins two words that agree in the coordinates $1,\dots,j-1$, so it lies in one
of the $2^{j-1}$ faces of dimension $n-j+1$ obtained by fixing those
coordinates; hence $\sum_{i\ge j}|\partial_iS|\ge\sum_\sigma\beta_{n-j+1}(s_\sigma)$,
where $s_\sigma$ is the size of $S$ in the face $\sigma$.  For $0\le s_l\le2^k$,
\[
  \sum_l\beta_k(s_l)\ge\beta_k\Bigl(\bigl(\textstyle\sum_ls_l\bigr)\bmod2^k\Bigr),
\]
because $\beta_k(s)=2^k\mathcal T(s/2^k)$ (\Cref{cor:takagi}) and $\mathcal T$ is
$1$-periodic and subadditive, each term $\dist(2^jx,\Z)$ being so.  This gives
the lower bound.  For $\Lambda_r$, the faces fixing the first $j-1$ coordinates
are consecutive blocks of $2^{n-j+1}$ binary values; $\Lambda_r$ fills some of
them completely and one partially, by an initial segment of size $r\bmod
2^{n-j+1}$ for the induced order, so every inequality above is an equality, by
\Cref{thm:cube} applied after reversing the order of the coordinates.  (b) Take $S=\{0\}\times\Lambda'_a\cup\{1\}\times\Lambda'_b$, where
$\Lambda'$ denotes the corresponding segments for $h_2,\dots,h_n$; they are
nested, so $S$ has $h_1|a-b|$ weighted edges in the first direction, and by (a)
for $h_2,\dots,h_n$ the remaining boundary has weight
$B_{h_2,\dots,h_n}(a)+B_{h_2,\dots,h_n}(b)$.
\end{proof}

\begin{theorem}\label{thm:weighted}
Let $\Ebar_1,\dots,\Ebar_n$ be semistable Euclidean lattices of rank two and
covolume one, and let $h_j=\log\lambda_1(\Ebar_j)$, numbered so that $0\le
h_1\le\cdots\le h_n$; put $h_0=0$.  For $0\le r\le2^n$, the least value of
$-\hdeg W$ over the $r$-dimensional subspaces $W$ of
$\Ebar_1\otimes\cdots\otimes\Ebar_n$ defined over $\Qbar$ is
\[
  \min_{|S|=r}\sum_{j=1}^nh_j|\partial_jS|
  =\sum_{j=1}^n(h_j-h_{j-1})\,\beta_{n-j+1}\bigl(r\bmod2^{n-j+1}\bigr).
\]
It is attained over $\Q$, by the span of $\{u_{w}:w\in\Lambda_r\}$, where
$u_w$ is the tensor product of $u_j$ (if $w_j=0$) and $v_j$ (if $w_j=1$) for
reduced bases $(u_j,v_j)$ of the $\Ebar_j$.
\end{theorem}

\begin{proof}
\emph{Lower bound}, by induction on $n$ over all number fields at once.  For
$n=0$ both sides vanish.  For $n\ge1$ write the product as $\Ebar_1\otimes F$
with $F=\Ebar_2\otimes\cdots\otimes\Ebar_n$ (\Cref{lem:tensor}(iv)).  By
\Cref{lem:wcompress} with $h=h_1$, the induction hypothesis applied to the
subspaces $U_i$ and $V_i$ of $F$, of dimensions $r-s_i$ and $s_i$, and
\Cref{lem:wcube}(b),
\[
  \Delta(W)\ge\sum_i\frac{c_i}C\Bigl(B_{h_2,\dots,h_n}(r-s_i)+B_{h_2,\dots,h_n}(s_i)
  +h_1|r-2s_i|\Bigr)\ge B_{h_1,\dots,h_n}(r).
\]
\emph{Attainment.}  As in \Cref{lem:downset}, with $b_0=u_j$ and $b_1=v_j$ in
the factor $j$, $\|u_j\|=e^{h_j}$, and $\|v_j^\perp\|=e^{-h_j}$ since the
covolume is one, the span $W_D$ of $\{u_w:w\in D\}$ for a down-set $D$ satisfies
$\Delta(W_D)=\sum_{w\in D}\sum_jh_j(1-2w_j)$.  For a down-set,
$|\partial_jD|$ equals the number of $w\in D$ with $w_j=0$ minus the number with
$w_j=1$, because every $w\in D$ with $w_j=1$ has its lower neighbour in
direction $j$ in $D$.  So $\Delta(W_D)=\sum_jh_j|\partial_jD|$.  The set
$\Lambda_r$ is a down-set, and \Cref{lem:wcube}(a) completes the proof.
\end{proof}

When all $\Ebar_j$ are hexagonal, \Cref{thm:weighted} gives the value
$h\beta_n(r)$ of \Cref{thm:harper}; the classification of the minimizers and
the gap $\tfrac23h$ in \Cref{thm:harper} are proved there only for the
hexagonal lattice.  The combinatorial half of \Cref{thm:weighted} is
\Cref{lem:wcube}; for equal weights it is the theorem of Harper, Lindsey,
Bernstein and Hart (\Cref{thm:cube}).  For edge-isoperimetric problems on
products of graphs see the survey of Bezrukov~\cite{Bezrukov}, and for powers of
one graph Ahlswede and Cai~\cite{AhlswedeCai}.

\subsection{Subspaces close to the minimum}
\label{subsec:inverse}

We return to the hexagonal lattice $E$.  For subspaces $X,Y$ of a common space
put $\dist(X,Y)=\dim X+\dim Y-2\dim(X\cap Y)$.  It satisfies the triangle
inequality: for subspaces $X,Y,Y'$, the inequalities $\dim(X\cap Y)+\dim(Y\cap
Y')-\dim Y\le\dim(X\cap Y\cap Y')\le\dim(X\cap Y')$ give
$\dist(X,Y')\le\dist(X,Y)+\dist(Y,Y')$.  A \emph{lexicographic
minimizer} of rank $r$ in $E^{\otimes n}$ is a subspace $W_D$ as in
\Cref{lem:downset}, for some choice of the lines $(j_m)$, where $D$ is the image
of the initial segment $I_r^{(n)}$ under a permutation of the coordinates.

\begin{theorem}\label{thm:inverse}
For every $\eps>0$ there is $\delta>0$ such that, for every $n\ge0$, every
$0\le r\le2^n$, every number field $K$ and every $r$-dimensional $K$-subspace
$W$ of $E^{\otimes n}$ with
\[
  -\hdeg W\le h\,\beta_n(r)+\delta\,2^n,
\]
there is a lexicographic minimizer $Z$ of rank $r$ with $\dist(W,Z)\le\eps\,2^n$.
The number $\delta$ depends only on $\eps$; the proof below obtains it by
compactness, and an explicit value is given in \Cref{thm:explicit}.
\end{theorem}

The statement has content only when $r/2^n$ stays away from $0$ and $1$, since
any two subspaces of dimension $r$ are at distance at most $2\min(r,2^n-r)$;
it says nothing at the scale $r=o(2^n)$.  Its combinatorial counterpart,
stability for the edge-isoperimetric inequality of the cube, is known in a much
stronger form: Ellis, Keller and Lifshitz~\cite[Theorem~1.5]{EKL} prove it at
every size, with an absolute constant linear in the excess (see also
Ellis~\cite{Ellis}, whose theorem is restated as~\cite[Theorem~1.4]{EKL}),
whereas the explicit $\delta$ of \Cref{thm:explicit} is doubly exponential in
$1/\eps$.

\subsubsection*{The Takagi function near equality}
For $0\le x\le y\le1$ put
\[
  \Theta(x,y)=\frac{\mathcal T(x)+\mathcal T(y)+y-x}2-\mathcal T\Bigl(\frac{x+y}2\Bigr).
\]

\begin{lemma}\label{lem:theta}
\begin{enumerate}[label=(\alph*)]
\item $\Theta\ge0$, and $\Theta$ is continuous.
\item If $x<y$ and $\Theta(x,y)=0$, then at least one of $x,y$ is a dyadic
rational; if $(x+y)/2$ is a dyadic rational with exact denominator $2^k$, $k\ge1$,
then the denominators of $x$ and $y$ divide $2^{k-1}$; and if $(x+y)/2\le\tfrac12$,
then $x=0$ or $y\le\tfrac12$.
\item $\mathcal T$ has a strict local minimum at every dyadic rational in
$(0,1)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) On the grid $x=a/2^m$, $y=b/2^m$, \Cref{cor:takagi} gives
$2^{m+1}\Theta(x,y)=\beta_m(a)+\beta_m(b)+(b-a)-\beta_{m+1}(a+b)$, which is
nonnegative by \Cref{lem:cube}(b); $\mathcal T$ is continuous, and dyadic points
are dense.  This inequality for $\mathcal T$ is due to Boros~\cite{Boros}.

(b) From $\mathcal T(s)=s+\tfrac12\mathcal T(2s)$ on $[0,\tfrac12]$ and
$\mathcal T(s)=1-s+\tfrac12\mathcal T(2s-1)$ on $[\tfrac12,1]$ one computes:
$\Theta(x,y)=\tfrac12\Theta(2x,2y)$ if $y\le\tfrac12$;
$\Theta(x,y)=\tfrac12\Theta(2x-1,2y-1)$ if $x\ge\tfrac12$; and, if
$x\le\tfrac12\le y$ and $x+y\le1$, then with $u=2x$, $v=2y-1$,
\[
  \Theta(x,y)=\tfrac14\bigl(\mathcal T(u)+\mathcal T(v)-\mathcal T(u+v)\bigr);
\]
finally $\Theta(x,y)=\Theta(1-y,1-x)$.  We claim that $\mathcal T(u)+\mathcal
T(v)=\mathcal T(u+v)$ with $u,v\in[0,1]$ and $u+v\le1$ forces $u$ or $v$ to lie
in $\{0,1\}$.  Since $\dist(a,\Z)+\dist(b,\Z)\ge\dist(a+b,\Z)$, equality holds in
every term $j$ of the series.  Writing $2^ju=n_j+\alpha_j$ and $2^jv=m_j+\beta_j$
with $n_j,m_j\in\Z$ and $|\alpha_j|,|\beta_j|\le\tfrac12$, equality in the term $j$
means $\alpha_j\beta_j\ge0$ and $|\alpha_j|+|\beta_j|\le\tfrac12$.  If $u\notin\Z$
is dyadic, take the last $j$ with $|\alpha_j|=\tfrac12$; then $\beta_j=0$, so $v$
is dyadic with a smaller denominator, and if $v\notin\Z$ the same argument at
the last $j'$ with $|\beta_{j'}|=\tfrac12$ gives $\alpha_{j'}=0$ with $j'<j$,
which is absurd; so $v\in\Z$.  The same argument with $u$ and $v$ exchanged covers the case in which $v$ is dyadic and not an integer.  If neither $u$ nor $v$ is dyadic, the signs of
$\alpha_j$ and $\beta_j$ agree for all $j$, so $u$ and $v$ have the same binary
digits and $u=v$; then $|\alpha_j|\le\tfrac14$ for all $j$, which forces
consecutive binary digits to agree, so $u\in\{0,1\}$.  This proves the claim.
Now let $x<y$ with $\Theta(x,y)=0$, and rescale by the first two identities
until, in the first dyadic interval $I$ in which $x$ and $y$ lie on the two sides
of the midpoint, the claim applies: if the mean of $x,y$ is at most the
midpoint of $I$, then $x$ is the left end of $I$ or $y$ is its midpoint;
otherwise $y$ is the right end of $I$ or $x$ is its midpoint.  In each case one
of $x,y$ is an end or the midpoint of $I$, hence dyadic.  If $x$ is the left
end $c/2^{k'}$ of $I$, the mean lies in $(c/2^{k'},(2c+1)/2^{k'+1}]$, so its
exact denominator is $2^k$ with $k\ge k'+1$, and $y=2\cdot\mathrm{mean}-x$ has
denominator dividing $2^{k-1}$; if $y$ is the midpoint $(2c+1)/2^{k'+1}$, the
mean lies in $[(4c+1)/2^{k'+2},(4c+2)/2^{k'+2})$, so $k\ge k'+2$, and again both
denominators divide $2^{k-1}$; the other two cases follow by the reflection.
Finally, if the mean is at most $\tfrac12$ and $y>\tfrac12$, then $I=[0,1]$ and
$x=0$.

(c) Let $t=c/2^k\in(0,1)$.  For $|s-t|\le2^{-2k-1}$ write
$\mathcal T(s)=\sum_{j<k}2^{-j}\dist(2^js,\Z)+2^{-k}\mathcal T(2^k(s-t))$, using
$2^kt\in\Z$ and the periodicity and symmetry of $\mathcal T$.  The finite sum
is piecewise linear with slopes of absolute value at most $k$.  For
$0\le\sigma\le2^{-m}$ the first $m$ terms of $\mathcal T(\sigma)$ equal
$\sigma$, so $\mathcal T(\sigma)\ge m\sigma$; with $m=k+1$ the tail is at least
$(k+1)|s-t|$.  Hence $\mathcal T(s)\ge\mathcal T(t)+|s-t|$.
\end{proof}

\begin{lemma}\label{lem:lexclass}
Every down-set $S\subset Q_n$ with $|\partial S|=\beta_n(|S|)$ is the image of
$I_{|S|}^{(n)}$ under a permutation of the coordinates.  Consequently the
subspaces attaining the bound in \Cref{thm:harper} are exactly the
lexicographic minimizers.
\end{lemma}

\begin{proof}
Induction on $n$; for $n\le1$ every down-set is an initial segment.  Let
$r=|S|$ with $0<r<2^n$.  If $r>2^{n-1}$, apply the result to the down-set
obtained from $Q_n\setminus S$ by exchanging $0$ and $1$ in every coordinate,
which has the same boundary and size $2^n-r$; the same operation maps a
permuted initial segment of size $2^n-r$ to one of size $r$.  So let $r\le
2^{n-1}$.  For a coordinate $m$ let $S^m_0,S^m_1\subset Q_{n-1}$ be the two
sections; they are down-sets with $S^m_1\subset S^m_0$, and
$|\partial S|=|\partial S^m_0|+|\partial S^m_1|+|S^m_0|-|S^m_1|$.  By
\Cref{lem:cube}(b) equality $|\partial S|=\beta_n(r)$ forces both sections to be
minimum-boundary down-sets and $\Theta(x,y)=0$ for $x=|S^m_1|/2^{n-1}$,
$y=|S^m_0|/2^{n-1}$.  If $S^m_1=\varnothing$ for some $m$, then $S$ lies in the
half-cube $\{w_m=0\}$, and since $\beta_n(r)=\beta_{n-1}(r)+r$ for $r\le2^{n-1}$
(\Cref{thm:cube}), $S$ is a minimum-boundary down-set of that half-cube, and the
induction hypothesis applies.  Otherwise choose $m$ with $|S^m_1|<|S^m_0|$, which
exists because $S\ne\varnothing,Q_n$.  The mean $(x+y)/2=r/2^n\le\tfrac12$ and
$x>0$, so $y\le\tfrac12$ by \Cref{lem:theta}(b).  By the induction hypothesis
$S^m_0$ is a permuted initial segment of size at most $2^{n-2}$ in $Q_{n-1}$, so
it lies in a half-cube $\{w_{m'}=0\}$; then so does $S^m_1\subset S^m_0$, hence
$S\subset\{w_{m'}=0\}$, and $S^{m'}_1=\varnothing$, the case already treated.
The second statement follows from \Cref{thm:harper}.
\end{proof}

\subsubsection*{Normalized quantities}
For a subspace $W$ of $E^{\otimes n}$ defined over a number field, with
$r=\dim W$, put
\[
  t(W)=\frac r{2^n},\qquad\gamma(W)=\frac{\Delta(W)}{h\,2^n},\qquad
  \mathrm{ex}(W)=\gamma(W)-\mathcal T(t(W))\ge0,
\]
the last inequality by \Cref{cor:takagi}.  For a tensor factor (a \emph{site})
$j$ write $E^{\otimes n}=E_j\otimes F_j$ with $F_j\cong E^{\otimes(n-1)}$, let
$K_j(W)=\{y\in F_j:E_j\otimes y\subset W\}$, and define the \emph{influence}
\[
  \alpha_j(W)=\frac{\dim W-2\dim K_j(W)}{2^n}\ \ge0 .
\]
The six \emph{children} of $W$ at the site $j$ are the subspaces $U_i$ and
$V_i$, $i=0,1,2$, of $F_j$ given by \Cref{lem:compress} with $E=E_j$ and
$F=F_j$; for a subspace $X$ of $F_j$ we use $t$, $\gamma$, $\mathrm{ex}$ and the
influences normalized by $2^{n-1}$, and we write $E_j\otimes X\subset
E^{\otimes n}$ for the \emph{padding} of $X$.  Padding does not change $t$,
$\gamma$, $\mathrm{ex}$, the influences at the other sites, or normalized
distances: $\Delta(E\otimes X)=2\Delta(X)$ by \Cref{lem:tensor}(iii),
$K_{j'}(E_j\otimes X)=E_j\otimes K_{j'}(X)$, and $\dist(E\otimes X,E\otimes
Y)=2\dist(X,Y)$.  The quantities $a=\alpha_j(W)$, $r_0=a2^n$, $s_i'$ and $S$
are those of \Cref{lem:compress} at the site $j$.

\begin{lemma}[One step]\label{lem:onestep}
Let $a=\alpha_j(W)$, and for each $i$ let $x_i\le y_i$ be $t(U_i)$ and $t(V_i)$
in increasing order.
\begin{enumerate}[label=(\alph*)]
\item $\tfrac12\bigl(t(U_i)+t(V_i)\bigr)=t(W)$ and $y_i-x_i=2|r_0-2s_i'|/2^n\le2a$
for each $i$.
\item $\gamma(W)\ge\tfrac16\sum_i\bigl(\gamma(U_i)+\gamma(V_i)\bigr)+a$.
\item With $g$ as in~\eqref{eq:gt} and the middle term read as zero when
$r_0=0$,
\[
  \mathrm{ex}(W)-\tfrac16\sum_i\bigl(\mathrm{ex}(U_i)+\mathrm{ex}(V_i)\bigr)
  \ge\tfrac13\sum_i\Theta(x_i,y_i)+a\Bigl(\frac{g(S/3r_0)}h-1\Bigr)
  +\tfrac13\sum_i\frac{r_0-|r_0-2s_i'|}{2^n}\ \ge0 .
\]
In particular every child has excess at most $6\,\mathrm{ex}(W)$.
\item $\dist(W,E_j\otimes U_i)\le r_0$ and $\dist(W,E_j\otimes V_i)\le3r_0$.
\item For subspaces $X,Y$ of $E^{\otimes n}$, $|\alpha_j(X)-\alpha_j(Y)|\le
3\dist(X,Y)/2^n$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $t(U_i)=2(r-s_i)/2^n$, $t(V_i)=2s_i/2^n$, and $r-2s_i=r_0-2s_i'$.  (b) and
(c): by~\eqref{eq:gt} and $g\ge h$, $\gamma(W)\ge\tfrac16\sum_i(\gamma(U_i)+
\gamma(V_i))+a\,g(S/3r_0)/h\ge\ldots+a$.  Since $t(W)$ is the midpoint of $x_i$
and $y_i$, $\mathcal T(t(W))=\tfrac12(\mathcal T(x_i)+\mathcal T(y_i))+
\tfrac12(y_i-x_i)-\Theta(x_i,y_i)$; average over $i$, subtract, and use
$\tfrac12(y_i-x_i)=|r_0-2s_i'|/2^n$ and $a=r_0/2^n$.  The three terms are
nonnegative by \Cref{lem:theta}(a), $g\ge h$ and $|r_0-2s_i'|\le r_0$.  (d) Both
$W$ and $E\otimes U_i$ contain $E\otimes K_W+\ell_i\otimes U_i$, which has
dimension $2k+(r-s_i-k)=r-s_i'$, and $\dim E\otimes U_i=2(r-s_i)$; this gives
$\dist(W,E\otimes U_i)\le r+2(r-s_i)-2(r-s_i')=r_0$.  Both $W$ and $E\otimes V_i$
contain $E\otimes K_W$, of dimension $2k$, so $\dist(W,E\otimes V_i)\le
r+2s_i-4k=r_0+2s_i'\le3r_0$.  (e) We have $K_j(X\cap Y)\subset K_j(X)$, and the
map $K_j(X)\to(X/(X\cap Y))^2$, $y\mapsto(e_0\otimes y,e_1\otimes y)$ modulo
$X\cap Y$, has kernel $K_j(X\cap Y)$; so $0\le\dim K_j(X)-\dim K_j(X\cap Y)\le
2m$ with $m=\dim X-\dim(X\cap Y)$, and $|\alpha_j(X)-\alpha_j(X\cap Y)|\le
3m/2^n$.  The same holds with $X$ and $Y$ exchanged, and the two values of $m$
add up to $\dist(X,Y)$.
\end{proof}

\begin{lemma}[Assemblies]\label{lem:assembly}
Let $Z_x\subset Z_y$ be subspaces of $F_j$ and $\ell$ one of the three lines
$\ell_i$ of $E_j$, and put $X=\ell\otimes Z_y+E_j\otimes Z_x$.  Then
\begin{enumerate}[label=(\alph*)]
\item $\Delta(X)=\Delta(Z_y)+\Delta(Z_x)+h(\dim Z_y-\dim Z_x)$;
\item for every site $j'\ne j$,
$\alpha_{j'}(X)=\tfrac12\bigl(\alpha_{j'}(Z_y)+\alpha_{j'}(Z_x)\bigr)$;
\item for subspaces $Z'_x\subset Z'_y$ of $F_j$ and
$X'=\ell\otimes Z'_y+E_j\otimes Z'_x$, $\dist(X,X')\le\dist(Z_x,Z'_x)+\dist(Z_y,Z'_y)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $(b_0,b_1)$ be the basis of the lattice attached to $\ell$ as in
\Cref{lem:downset}.  Since $Z_x\subset Z_y$, $X=b_0\otimes Z_y\oplus b_1\otimes
Z_x$.  (a) This is the computation at the end of the proof of
\Cref{lem:compress}: the sequence $0\to E\otimes Z_x\to X\to\ell\otimes(Z_y/Z_x)
\to0$ gives $\Delta(X)=2\Delta(Z_x)+h(\dim Z_y-\dim Z_x)+\Delta(Z_y)-\Delta(Z_x)$.
(b) $X$ is stable under the coordinate projections of the site $j$, so
$E_{j'}\otimes(b_0\otimes y_0+b_1\otimes y_1)\subset X$ if and only if
$E_{j'}\otimes y_0\subset Z_y$ and $E_{j'}\otimes y_1\subset Z_x$; hence
$\dim K_{j'}(X)=\dim K_{j'}(Z_y)+\dim K_{j'}(Z_x)$, and (b) follows after
normalizing.  (c) $X\cap X'\supset b_0\otimes(Z_y\cap Z'_y)\oplus b_1\otimes
(Z_x\cap Z'_x)$.
\end{proof}

\subsubsection*{Proof of \Cref{thm:inverse}}
By compactness of $[0,1]$, \Cref{thm:inverse} follows from the following
sequential statement $(\mathrm S_t)$ for every $t\in[0,1]$: \emph{for every
sequence of subspaces $W_m\subset E^{\otimes n_m}$, defined over number fields
$K_m$, with $\mathrm{ex}(W_m)\to0$ and $t(W_m)\to t$, the distance from $W_m$ to
the nearest lexicographic minimizer of rank $\dim W_m$, divided by $2^{n_m}$,
tends to $0$.}  Indeed, if \Cref{thm:inverse} failed for some $\eps$, there
would be $W_m$ with $h\,\mathrm{ex}(W_m)\le1/m$ at normalized distance more than
$\eps$ from every lexicographic minimizer; a subsequence has $t(W_m)\to t$,
contradicting $(\mathrm S_t)$.  We fix such a sequence.  If $n_m$ is bounded on a
subsequence, then $\mathrm{ex}(W_m)<\tfrac23h/(h2^{n_m})$ eventually, so $W_m$
attains the bound of \Cref{thm:harper} and is a lexicographic minimizer by
\Cref{lem:lexclass}; so we may assume $n_m\to\infty$.  For $t\in\{0,1\}$,
$(\mathrm S_t)$ holds because $\dist(W,Z)\le2\min(r,2^n-r)$.  All limits below
are taken along subsequences, which we do not rename.

\emph{Step 1: a site of positive influence.}  Suppose $t\in(0,1)$ and that
sites $j_m$ satisfy $\alpha_{j_m}(W_m)\to a>0$.  We show: for some fixed $i$,
the children $V=V_i$ and $U=U_i$ at $j_m$ satisfy $t(V)\to t-a$, $t(U)\to t+a$,
$\Theta(t-a,t+a)=0$, $\mathrm{ex}(U),\mathrm{ex}(V)\to0$, $K_W\subset U$,
$\dist(V,K_W)=o(2^{n_m})$, $\dist\bigl(W_m,\ell_i\otimes U+E\otimes K_W\bigr)=
o(2^{n_m})$, and $\alpha_{j'}(W_m)=\tfrac12(\alpha_{j'}(U)+\alpha_{j'}(V))+o(1)$
uniformly in the sites $j'\ne j_m$.  Indeed, the three nonnegative terms of
\Cref{lem:onestep}(c) tend to zero.  Since $a>0$ and $g$ is strictly increasing
on $[\tfrac23,1]$ with $g(\tfrac23)=h$, $S/3r_0\to\tfrac23$; since
$r_0/2^n\to a>0$, each $s_i'/r_0$ tends to $0$ or $1$; and since $\sum_is_i'/r_0\to
2$, exactly one of them, say for the index $i$, tends to $0$.  Then
$t(V_i)=(r-r_0+2s_i')/2^n\to t-a$ and $t(U_i)\to t+a$, and $\Theta(t-a,t+a)=0$ by
continuity.  The children have excess at most $6\,\mathrm{ex}(W_m)$.  We have
$K_W\subset U_i$ and $K_W\subset V_i$ with $\dim V_i-\dim K_W=s_i'$.  The
assembly $\ell_i\otimes U_i+E\otimes K_W$ is contained in $W_m$ and has
dimension $r-s_i'$, so it is at distance $s_i'=o(2^n)$ from $W_m$.  The last
assertion follows from \Cref{lem:assembly}(b) and \Cref{lem:onestep}(e).

\emph{Step 2: $(\mathrm S_t)$ for dyadic $t$.}  We argue by induction on the
denominator $2^k$ of $t=c/2^k\in(0,1)$, $c$ odd.  By \Cref{lem:theta}(c) choose
$\rho>0$ with $[t-2\rho,t+2\rho]\subset(0,1)$ and $\mathcal T(s)>\mathcal T(t)$ for
$0<|s-t|\le2\rho$, and let $\gamma_0>0$ be the minimum of $\mathcal T-\mathcal
T(t)$ on $\rho\le|s-t|\le2\rho$.  Fix $\eta\in(0,\rho)$.  Starting from $W_m$, as
long as every remaining site has influence less than $\eta$, delete a site:
replace the current subspace by one of its six children at that site with the
least value of $\gamma$.  By \Cref{lem:onestep}(b), $\gamma$ drops by at least
the influence of the deleted site, and by \Cref{lem:onestep}(a) the density
moves by less than $\eta$.  For large $m$, $\gamma(W_m)<\mathcal T(t)+\gamma_0$;
since $\gamma\ge\mathcal T(t(\cdot))$, the density can never reach the annulus
$\rho\le|s-t|\le2\rho$, so it stays within $\rho$ of $t$.  The process cannot
delete every site, because $E^{\otimes0}$ has only the densities $0$ and $1$; it
stops at a subspace $W'_m$ with a site of influence at least $\eta$.  The sum of
the deleted influences is at most $\gamma(W_m)-\mathcal T(t(W'_m))\le
\mathcal T(t(W_m))+\mathrm{ex}(W_m)-\mathcal T(t)\to0$, by the local minimality;
hence $t(W'_m)\to t$ and $\mathrm{ex}(W'_m)\to0$, and by
\Cref{lem:onestep}(d) and the invariance of normalized distances under padding,
the padding of $W'_m$ back to $E^{\otimes n_m}$ is at normalized distance
$o(1)$ from $W_m$.  Apply Step~1 to $W'_m$ at a site of influence at least
$\eta$: we obtain children $V$, $U$ of densities tending to $x=t-a<y=t+a$ with
$\Theta(x,y)=0$.  By \Cref{lem:theta}(b), $x$ and $y$ are dyadic with
denominators dividing $2^{k-1}$.  By the induction hypothesis (or trivially, if
$x=0$ or $y=1$), $V$ and $U$ are at normalized distance $o(1)$ from
lexicographic minimizers $Z_x$ and $Z_y$, which we may take of ranks exactly
$x2^{n'-1}$ and $y2^{n'-1}$ (these are integers for large $m$, since $t(W'_m)\to t$ forces $n'\ge k$), where $n'$ is the number of factors of $W'_m$,
because lexicographic minimizers of different ranks for the same order and
lines are nested.  A lexicographic minimizer of density $c'/2^{k'}$ is of the
form $X\otimes E^{\otimes(\text{other sites})}$ with $X$ supported on $k'$
sites.  Since $\dist(V,K_W)=o(2^{n'})$ and $K_W\subset U$, we have $\dim Z_x-
\dim(Z_x\cap Z_y)=o(2^{n'})$; but if $Z_x\not\subset Z_y$, this number is at
least $2^{n'-1-2(k-1)}$, because both are products of subspaces on a common set
of at most $2(k-1)$ sites with full factors elsewhere.  So $Z_x\subset Z_y$ for
large $m$.  By \Cref{lem:assembly}(a), the assembly $A_m=\ell_i\otimes Z_y+E\otimes
Z_x$ has
\[
  \gamma(A_m)=\tfrac12\bigl(\mathcal T(x)+\mathcal T(y)\bigr)+\tfrac12(y-x)
  =\mathcal T(t)+\Theta(x,y)=\mathcal T(t),
\]
and dimension $t2^{n'}$, so it attains the bound of \Cref{thm:harper} and is a
lexicographic minimizer by \Cref{lem:lexclass}.  By Step~1 and
\Cref{lem:assembly}(c), $W'_m$ is at normalized distance $o(1)$ from $A_m$.
Padding $A_m$ back gives a lexicographic minimizer (the deleted sites become
the least significant coordinates), and adjusting its rank to $\dim W_m$ costs
$o(2^{n_m})$.  This proves $(\mathrm S_t)$.

\emph{Step 3: a site of large influence.}  Let $t\in(0,1)$, $\tau=\min(t,1-t)$
and $A(W)=\max_j\alpha_j(W)$.  We show that $\liminf_mA(W_m)\ge\tau/3$.

First suppose $A(W_m)\to a>0$.  Apply Step~1 at a site of maximal influence.
One of $x=t-a$, $y=t+a$ is dyadic (\Cref{lem:theta}(b)); call it $z$.  If $z=x=0$
then $a=t$, and if $z=y=1$ then $a=1-t$; in both cases $a\ge\tau$.  Otherwise
$z\in(0,1)$, and by Step~2 the corresponding child is at normalized distance
$o(1)$ from a lexicographic minimizer of density close to $z$.  The most
significant site of a lexicographic minimizer of density $z'$ has influence
$\min(z',1-z')$: if $z'\le\tfrac12$ the minimizer lies in $\ell\otimes F$ at that
site and its $K$ is zero, and if $z'>\tfrac12$ it contains $\ell\otimes F$ and its
$K$ is the second section.  By \Cref{lem:onestep}(e) the child therefore has a
site of influence at least $\min(z,1-z)-o(1)\ge\tau-a-o(1)$, and by the last
assertion of Step~1 the parent has influence at least half of that at the same
site.  So $a\ge(\tau-a)/2$, that is, $a\ge\tau/3$.

It remains to exclude $A(W_m)\to0$.  Put $\theta=\tau/100$, choose $\rho>0$ with
$|\mathcal T(s)-\mathcal T(s')|\le\theta/10$ for $|s-s'|\le\rho$, and then
$\eta>0$ with $\eta/\rho^2\le\theta/10$ and $4\eta/\tau^2\le1/10$.  Run the
following random process from $W=W_m$: while some site remains and all remaining
sites have influence less than $\eta$, choose a remaining site and replace the
current subspace by one of its six children there, chosen uniformly at random.
Let $W^\ast$ be the final subspace and $\Sigma$ the sum of the deleted influences.
By \Cref{lem:onestep}(a) the densities form a martingale whose increments are
bounded by the deleted influences, so $\mathbb E|t(W^\ast)-t(W)|^2\le\eta\,
\mathbb E\Sigma$; by \Cref{lem:onestep}(b),
$\mathbb E\Sigma\le\gamma(W)-\mathbb E\gamma(W^\ast)\le\gamma(W)-\mathbb E\mathcal
T(t(W^\ast))$; and by \Cref{lem:onestep}(c), $\mathbb E\,\mathrm{ex}(W^\ast)\le
\mathrm{ex}(W)$.  Since $\gamma(W)=\mathcal T(t(W))+\mathrm{ex}(W)\le1$ for large
$m$, and $0\le\mathcal T\le\tfrac23$,
\[
  \mathbb E\Sigma\le\mathrm{ex}(W)+\frac\theta{10}+\frac23\,\mathbb P\bigl(|t(W^\ast)
  -t(W)|>\rho\bigr)\le\mathrm{ex}(W)+\frac\theta{10}+\frac{2\eta}{3\rho^2}
  \le\mathrm{ex}(W)+\frac\theta5 .
\]
By Markov's inequality, for large $m$ there is an outcome with $\Sigma<\theta$,
$|t(W^\ast)-t(W)|<\tau/2$ and $\mathrm{ex}(W^\ast)\le\mathrm{ex}(W)^{1/2}$; fix
it.  Its density stays away from $0$ and $1$, so the process stopped at a site
of influence at least $\eta$, and $A(W^\ast_m)\ge\eta$.  The sequence $W_m^\ast$
satisfies the hypotheses of the first part, with a limit density $t^\ast$ such that
$\min(t^\ast,1-t^\ast)\ge\tau/2$, so $\liminf A(W^\ast_m)\ge\tau/6$.  Padding $W^\ast_m$
back changes no influence at the remaining sites and moves it by normalized
distance at most $3\Sigma<3\theta$ from $W_m$ (\Cref{lem:onestep}(d)).  By
\Cref{lem:onestep}(e), $A(W_m)\ge\tau/6-9\theta-o(1)>0$, a contradiction.  The
order of choices ($\theta$, then $\rho$, then $\eta$) is consistent because the
bound $\tau/6$ does not depend on $\eta$.

\emph{Step 4: the lexicographic recursion.}  Let $t\in(0,\tfrac12]$.  By Step~3,
after passing to a subsequence, a site of maximal influence has
$\alpha\to a\ge t/3$; apply Step~1 there, with children $V$, $U$ of densities
tending to $x=t-a$ and $y=t+a$.  By \Cref{lem:theta}(b), $x=0$ or $y\le\tfrac12$.
If $x>0$, the child $U$ has density $y\ge\tfrac43t$, at most $\tfrac12$, and
excess tending to zero, and we repeat the argument with $U$; this can happen
only boundedly many times.  The chain stops at a child whose smaller child has
density $0$, or whose density is $\tfrac12$; in the latter case Step~2 shows that
it is close to a lexicographic minimizer of density $\tfrac12$, that is, to
$\ell\otimes F$ at some site.  In both cases the last child of the chain lies,
up to normalized distance $o(1)$, in a subspace $\ell'\otimes F_{s}$ for a site
$s$ and a line $\ell'$ (a \emph{half-cube}); that is, its dimension minus that of its
intersection with the half-cube is $o(2^{n'})$.  Going back up the chain, each parent
is at normalized distance $o(1)$ from $\ell\otimes U+E\otimes K_W$ with $K_W\subset
U$; if $U$ lies in a half-cube up to $o(1)$, then so does $K_W$, and so does this
assembly.  Hence $W_m$ itself lies in a half-cube $H=\ell'\otimes F_s$ up to
normalized distance $o(1)$.  Since $E\otimes K_s(W_m)$ meets $H$ in
$\ell'\otimes K_s(W_m)$, $\dim K_s(W_m)=o(2^n)$ and $\alpha_s(W_m)\to t$.  Step~1
at the site $s$ gives children of densities tending to $0$ and $2t$, and shows
that $W_m$ is at normalized distance $o(1)$ from $\ell''\otimes Y_m$ for a line
$\ell''$ at $s$ and a child $Y_m$ with $t(Y_m)\to2t$ and $\mathrm{ex}(Y_m)\to0$.

For $t\in(\tfrac12,1)$ we pass to annihilators.  The isomorphism $\psi\colon
E^\vee\to E$ with $\psi(e_0^*)=e_0$ and $\psi(e_1^*)=-e_1$ is an isometry of
Hermitian vector bundles (it carries $G^{-1}$ to $G$ and $\Z^2$ to $\Z^2$), and it
carries the three lines spanned by the $\lambda_i$ to the three lines $\ell_i$.
Through $\psi^{\otimes n}$, the annihilator $W^\perp$ of $W$ is a subspace of
$E^{\otimes n}$ of dimension $2^n-r$ with $\Delta(W^\perp)=\Delta(W)$: by
\Cref{lem:dualannih}(a), $(E^{\otimes n})^\vee=(E^\vee)^{\otimes n}$ and
$\psi^{\otimes n}$ is an isometry from it onto $E^{\otimes n}$, and by
\Cref{lem:dualannih}(b), $\hdeg W^\perp=\hdeg W-\hdeg E^{\otimes n}=\hdeg W$; moreover
$\beta_n(2^n-r)=\beta_n(r)$ and $\dist(W_1^\perp,W_2^\perp)=\dist(W_1,W_2)$.  The
annihilator of a lexicographic minimizer $W_D$ is spanned by the dual basis
vectors indexed by $Q_n\setminus D$; after exchanging the roles of $b_0^*$ and
$b_1^*$, whose span $Kb_1^*$ is the annihilator of $\ell$, it is the span
indexed by the down-set obtained from $Q_n\setminus D$ by exchanging $0$ and $1$,
which is again a permuted initial segment (as in the proof of
\Cref{lem:lexclass}); since for a down-set $D$ the span $W_D$ depends only on
the lines and not on the choice of $b_1$, it is a lexicographic minimizer.  So
$\mathrm{ex}(W^\perp)=\mathrm{ex}(W)$, and the case $t<\tfrac12$ applied to
$W_m^\perp$ shows that $W_m$ is at normalized distance $o(1)$ from $\ell\otimes
F_s+E\otimes Y_m$ for a site $s$, a line $\ell$ and a subspace $Y_m$ with
$t(Y_m)\to2t-1$ and $\mathrm{ex}(Y_m)\to0$.

In both cases $W_m$ is approximated by the first step of the lexicographic
rule.  To iterate it, fix a site $s$ and a line $\ell$ at $s$, with the basis
$(b_0,b_1)$ attached to $\ell$ as in \Cref{lem:downset}, and for $Y\subset F_s$
put
\[
  \Phi^0_{s,\ell}(Y)=\ell\otimes Y=b_0\otimes Y,\qquad
  \Phi^1_{s,\ell}(Y)=\ell\otimes F_s+E\otimes Y=b_0\otimes F_s\oplus b_1\otimes Y .
\]
These are the assemblies of \Cref{lem:assembly} with $(Z_x,Z_y)=(0,Y)$ and
$(Y,F_s)$, so, by \Cref{lem:assembly}(c),
$\dist(\Phi^\omega_{s,\ell}(Y),\Phi^\omega_{s,\ell}(Y'))\le\dist(Y,Y')$ for
$\omega\in\{0,1\}$.  We have shown: \emph{for
every $t\in(0,1)$ and every sequence as in $(\mathrm S_t)$ there are, along a
subsequence, sites $s_m$, lines $\ell_m$ at $s_m$ and subspaces $Y_m\subset
F_{s_m}$ with $\mathrm{ex}(Y_m)\to0$, $t(Y_m)\to2t-\omega$ and
$\dist(W_m,\Phi^{\omega}_{s_m,\ell_m}(Y_m))=o(2^{n_m})$, where $\omega=0$ if
$t\le\tfrac12$ and $\omega=1$ if $t>\tfrac12$.}

Let $t\in(0,1)$ be non-dyadic; dyadic $t$ was treated in Step~2.  Write
$t=\sum_{c\ge1}\omega_c2^{-c}$ in binary and $t_q=2^qt-\lfloor2^qt\rfloor$.  Then
every $t_q$ lies in $(0,1)$ and is non-dyadic, $t_{q+1}=2t_q-\omega_{q+1}$, and
$\omega_{q+1}=0$ exactly when $t_q<\tfrac12$.  We show by induction on $q\ge0$:
\emph{along a subsequence there are distinct sites $s_1,\dots,s_q$, lines
$\ell_c$ at $s_c$, and subspaces $Y^{(q)}_m$ of the tensor product $F^{(q)}$ of
the other $n_m-q$ factors, with $\mathrm{ex}(Y^{(q)}_m)\to0$,
$t(Y^{(q)}_m)\to t_q$ and $\dist(W_m,X^{(q)}_m)=o(2^{n_m})$, where}
\[
  X^{(q)}_m=\Phi^{\omega_1}_{s_1,\ell_1}\Phi^{\omega_2}_{s_2,\ell_2}\cdots
  \Phi^{\omega_q}_{s_q,\ell_q}\bigl(Y^{(q)}_m\bigr).
\]
For $q=0$ take $X^{(0)}_m=Y^{(0)}_m=W_m$.  Given the claim for $q$, apply the
statement above to the sequence $Y^{(q)}_m$, whose density tends to
$t_q\in(0,1)$.  It gives a site $s_{q+1}$ of $F^{(q)}$, a line $\ell_{q+1}$ and
subspaces $Y^{(q+1)}_m$ with $\mathrm{ex}(Y^{(q+1)}_m)\to0$,
$t(Y^{(q+1)}_m)\to t_{q+1}$ and
$\dist\bigl(Y^{(q)}_m,\Phi^{\omega_{q+1}}_{s_{q+1},\ell_{q+1}}(Y^{(q+1)}_m)\bigr)
=o(2^{n_m-q})$.  Since each $\Phi$ is $1$-Lipschitz for $\dist$, we get
$\dist(X^{(q)}_m,X^{(q+1)}_m)=o(2^{n_m})$, and the triangle inequality gives the
claim for $q+1$.

Now expand the $\Phi$'s in the bases $(b^{(c)}_0,b^{(c)}_1)$ at the sites $s_c$,
with $b_u=\bigotimes_cb^{(c)}_{u_c}$ for $u\in\{0,1\}^q$.  By induction on $q$,
$X^{(q)}_m=C\oplus b_\omega\otimes Y^{(q)}_m$, where
$\omega=(\omega_1,\dots,\omega_q)$ and $C=\bigoplus_{u<\omega}b_u\otimes F^{(q)}$,
the sum being over the $u$ that are smaller than $\omega$ in the lexicographic
order with $s_1$ most significant.  So $\dim C=\lfloor2^qt\rfloor\,2^{n_m-q}$.
We have $\dim X^{(q)}_m=\dim W_m+o(2^{n_m})$ and $t(Y^{(q)}_m)\to t_q\in(0,1)$, so
for large $m$ the number $r'_m=\dim W_m-\dim C$ lies in $(0,2^{n_m-q})$.  Let
$\Xi_m$ be a lexicographic minimizer of rank $r'_m$ in $F^{(q)}$, for some order
of its factors and some lines.  Then $L_m=C\oplus b_\omega\otimes\Xi_m$ is the
span of the initial segment of size $\dim W_m$ for the order $s_1,\dots,s_q$
followed by that order, with the lines $\ell_c$ at the $s_c$.  It is therefore a
lexicographic minimizer of rank $\dim W_m$, and
$\dist(X^{(q)}_m,L_m)=\dist(Y^{(q)}_m,\Xi_m)\le2\cdot2^{n_m-q}$.  Hence
$\limsup_m\dist(W_m,L_m)/2^{n_m}\le2^{1-q}$.  This holds along a further
subsequence of every subsequence.  So the normalized distance from $W_m$ to the
nearest lexicographic minimizer of rank $\dim W_m$ has $\limsup$ at most
$2^{1-q}$ for every $q$.  This proves $(\mathrm S_t)$ and \Cref{thm:inverse}.
\qed

\subsection{An explicit constant}
\label{subsec:explicit}

The number $\delta$ of \Cref{thm:inverse} comes from compactness.  In this
subsection we give an explicit value, by a different argument which does not use
\Cref{lem:theta,lem:onestep,lem:assembly} or the compactness step.  It uses the
one-factor inequality (\Cref{lem:compress}, through~\eqref{eq:gt}), the
isoperimetric inequality of the cube (\Cref{thm:cube}, \Cref{lem:cube}),
\Cref{cor:takagi} for the excess, \Cref{lem:downset} for the definition of
lexicographic minimizers, and the passage to annihilators at the end of the
proof of \Cref{thm:inverse}.

For $0<\eps\le1$ put
\begin{gather*}
  \kappa=\frac\eps8,\quad d_0=\Bigl\lceil\frac8\kappa\Bigr\rceil,\quad
  \varrho=\frac{\kappa^2}{128\cdot9^{d_0}},\quad M=\Bigl\lceil\frac1\varrho\Bigr\rceil+1,\\
  \Lambda=(M+1)2^M,\quad \Gamma=\Lambda+6h+2,\quad
  J=\Bigl\lceil\log_2\frac4\eps\Bigr\rceil ,
\end{gather*}
\[
  \delta(\eps)=h\min\Bigl\{\frac{2^{-J}}{4\Lambda},\ \frac{\eps}{8\Gamma J}\Bigr\},
\]
and for $\eps>1$ put $\delta(\eps)=\delta(1)$.  The letters $\kappa,d_0,\varrho,M,
\Lambda,\Gamma,J$ have this meaning in this subsection only.

\begin{theorem}[Explicit form of \Cref{thm:inverse}]\label{thm:explicit}
Let $\eps>0$ and $\delta=\delta(\eps)$.  For every $n\ge0$, every $0\le r\le2^n$,
every number field $K$ and every $r$-dimensional $K$-subspace $W$ of
$E^{\otimes n}$ with
\[
  -\hdeg W\le h\,\beta_n(r)+\delta\,2^n,
\]
there is a lexicographic minimizer $Z$ of rank $r$ with $\dist(W,Z)<\eps\,2^n$.
\end{theorem}

The constant is doubly exponential in $1/\eps$.  Indeed $M\ge1/\varrho=2^{13}
\eps^{-2}9^{d_0}$ with $d_0\ge64/\eps$, and $\delta(\eps)\le h/(16\Gamma)<2^{-M}$,
so $\log(1/\delta(\eps))\ge(\log2)\,2^{13}\eps^{-2}9^{64/\eps}$; on the other hand
$1/\eps\le M$, $J=O(\log M)$ and $\Gamma=\Lambda+O(1)$ give $\log(1/\delta(\eps))=
(\log2)M+O(\log M)$.  For $\eps=1$ this is already below $10^{-10^{64}}$.  We
have not tried to optimize it.

\Cref{thm:explicit} implies \Cref{thm:inverse} with $\delta=\delta(\eps)$.  For
$\eps>1$ it is immediate, since any two subspaces of dimension $r$ are at
distance at most $2\min(r,2^n-r)\le2^n$; this is why $\delta(1)$ may be used.
So let $0<\eps\le1$ from now on; then $\kappa\le\tfrac18$ and $J\ge2$.  For a
subspace $W$ of $E^{\otimes n}$ we use $\mathrm{ex}(W)$ as defined above, so that
$-\hdeg W\le h\beta_n(r)+\delta2^n$ means $\mathrm{ex}(W)\le\delta/h$.

\subsubsection*{The one-factor inequality, with a tangent term}
Let $W\subset E\otimes F$ be as in \Cref{lem:compress}, with $k$, $r_0=r-2k$, $s_i'$
and $S$ as there, and put
\[
  p_i=r_0-s_i'=\dim U_i-k,\qquad\xi=S-2r_0 .
\]
Then $p_i\ge0$ because $s_i'\le r_0$, $\xi\ge0$ by~\eqref{eq:S}, and $\xi+\sum_ip_i=r_0$.

\begin{lemma}\label{lem:tangent}
$\displaystyle\Delta(W)\ge\frac13\sum_{i=0}^2\bigl(\Delta(U_i)+\Delta(V_i)\bigr)+h\,r_0+\frac\xi6 .$
\end{lemma}

\begin{proof}
If $r_0=0$, then $s_i'=0$, $\xi=0$, $U_i=V_i=K_W$, and $\Delta(W)=2\Delta(K_W)$, which
is the right side.  If $r_0>0$, \eqref{eq:gt} gives $\Delta(W)\ge\tfrac13\sum_i
(\Delta(U_i)+\Delta(V_i))+r_0\,g(S/3r_0)$.  The function $g$ is convex with
$g(\tfrac23)=h$ and $g'(\tfrac23)=\tfrac12$, so $g(u)\ge h+\tfrac12(u-\tfrac23)$,
and with $u=S/3r_0$ we get $r_0g(u)\ge hr_0+\tfrac16(S-2r_0)$.
\end{proof}

\begin{lemma}\label{lem:children}
In the situation of \Cref{lem:compress}, suppose $F=E^{\otimes(n-1)}$, so that
$W\subset E^{\otimes n}$ and $r=\dim W$.  Then for $i=0,1,2$ the children $U_i,V_i$
of $W$ at the first factor have $\dim U_i=k+p_i$, $\dim V_i=k+r_0-p_i$, both at
most $2^{n-1}$, and, with $\mathrm{ex}$ normalized by $2^{n-1}$ for subspaces of $F$,
\[
  \mathrm{ex}(W)\ge\frac16\sum_{i}\bigl(\mathrm{ex}(U_i)+\mathrm{ex}(V_i)\bigr)
  +\frac{\xi}{6h\,2^n}+\frac2{3\cdot2^n}\sum_i\min(p_i,r_0-p_i).
\]
In particular every child has excess at most $6\,\mathrm{ex}(W)$.
\end{lemma}

\begin{proof}
Put $u_i=\dim U_i=k+p_i$ and $v_i=\dim V_i=s_i=k+r_0-p_i$; then $u_i+v_i=r$ and
$|u_i-v_i|=|r_0-2p_i|$.  By definition of $\mathrm{ex}$ and \Cref{cor:takagi},
$\Delta(U_i)=h\bigl(2^{n-1}\mathrm{ex}(U_i)+\beta_{n-1}(u_i)\bigr)$, and the same for $V_i$.
By \Cref{lem:cube}(b), $\beta_{n-1}(u_i)+\beta_{n-1}(v_i)\ge\beta_n(r)-|r_0-2p_i|$.
Insert this in \Cref{lem:tangent}, divide by $h$, and subtract $\beta_n(r)$:
\[
  \frac{\Delta(W)}h-\beta_n(r)\ge\frac{2^{n-1}}3\sum_i\bigl(\mathrm{ex}(U_i)+\mathrm{ex}(V_i)\bigr)
  +r_0-\frac13\sum_i|r_0-2p_i|+\frac\xi{6h}.
\]
Since $0\le p_i\le r_0$, $r_0-|r_0-2p_i|=2\min(p_i,r_0-p_i)$.  Dividing by $2^n$ gives
the displayed inequality.  The last assertion holds because all terms are
nonnegative.
\end{proof}

\subsubsection*{The shadow of a subspace}
For $A\subset Q_n$ and $1\le m\le n$ let $\partial_mA$ be the set of edges of $\partial A$
in direction $m$.  For a subspace $X$ of $E^{\otimes n}$ and a site $m$ put
$s_m(X)=\dim X-2\dim K_m(X)$.  For $X\subset E\otimes F$, $F=E^{\otimes(n-1)}$,
write $U_i(X)=\{y\in F:a_i\otimes y\in X\}$ and $V_i(X)=(\lambda_i\otimes1)(X)$, and recall
from the proof of \Cref{lem:compress} that
\begin{equation}
  \dim U_i(X)+\dim V_i(X)=\dim X,\qquad K_1(X)\subset U_i(X)\cap V_i(X).
  \label{eq:UVK}
\end{equation}
For $\iota=(i_1,\dots,i_n)\in\{0,1,2\}^n$ define $A_\iota(X)\subset Q_n$ by
recursion on $n$: for $n=0$, $A_\iota(X)$ is the one-point set if $X\ne0$ and is empty
otherwise; for $n\ge1$,
\[
  A_\iota(X)=\{(0,w):w\in A_{\iota'}(U_{i_1}(X))\}\cup\{(1,w):w\in A_{\iota'}(V_{i_1}(X))\},
  \qquad\iota'=(i_2,\dots,i_n).
\]
(The first coordinate of a word corresponds to the first tensor factor.)  The
same line $i_1$ is used for both children, and the same $\iota'$ for all
descendants.  Put $\Sigma_\iota(X)=0$ for $n=0$ and, for $n\ge1$,
\[
  \Sigma_\iota(X)=s_1(X)+\Sigma_{\iota'}(U_{i_1}(X))+\Sigma_{\iota'}(V_{i_1}(X)).
\]

\begin{lemma}\label{lem:shadow}
Let $K$ be a number field and $W$ an $r$-dimensional $K$-subspace of $E^{\otimes n}$.
There is a down-set $A\subset Q_n$ with $|A|=r$,
\[
  |\partial A|\le\Delta(W)/h,\qquad |\partial_mA|\le s_m(W)\quad(1\le m\le n).
\]
\end{lemma}

\begin{proof}
\emph{(a) Properties of $A_\iota$.}  For subspaces $X\subset Y$ of $E^{\otimes n}$ we
have $U_i(X)\subset U_i(Y)$ and $V_i(X)\subset V_i(Y)$, so by induction on $n$,
$A_\iota(X)\subset A_\iota(Y)$.  By~\eqref{eq:UVK} and induction,
$|A_\iota(X)|=\dim X$.  For two subspaces $X,Y$, $X\cap Y\subset X,Y\subset X+Y$
gives $A_\iota(X\cap Y)\subset A_\iota(X)\cap A_\iota(Y)$ and $A_\iota(X)\cup
A_\iota(Y)\subset A_\iota(X+Y)$, hence
\begin{equation}
  |A_\iota(X)\,\triangle\,A_\iota(Y)|\le\dim(X+Y)-\dim(X\cap Y)=\dist(X,Y).
  \label{eq:symdiff}
\end{equation}

\emph{(b) Boundaries.}  We show, by induction on $n$, that for every $X$ and $\iota$,
$|\partial A_\iota(X)|\le\Sigma_\iota(X)$ and $|\partial_mA_\iota(X)|\le s_m(X)$ for all
$m$.  The case $n=0$ is empty.  Let $n\ge1$, $U=U_{i_1}(X)$, $V=V_{i_1}(X)$,
$A=A_\iota(X)$.  The edges of $\partial A$ in direction $1$ join $(0,w)$ and $(1,w)$
with $w\in A_{\iota'}(U)\triangle A_{\iota'}(V)$; by~\eqref{eq:symdiff}
and~\eqref{eq:UVK} there are at most $\dist(U,V)=\dim X-2\dim(U\cap V)\le s_1(X)$ of
them.  The other edges of $\partial A$ lie in one of the layers, and those in
direction $m\ge2$ in the layer $0$, resp.\ $1$, form $\partial_{m-1}A_{\iota'}(U)$,
resp.\ $\partial_{m-1}A_{\iota'}(V)$.  So $|\partial A|\le s_1(X)+|\partial A_{\iota'}(U)|+
|\partial A_{\iota'}(V)|\le\Sigma_\iota(X)$, and $|\partial_1A|\le s_1(X)$.  For
$m\ge2$, $|\partial_mA|\le s_{m-1}(U)+s_{m-1}(V)$ by induction, where the site $m$
of $E^{\otimes n}$ is the site $m-1$ of $F$.  It remains to see
$\dim K_{m-1}(U)+\dim K_{m-1}(V)\ge\dim K_m(X)$, which with~\eqref{eq:UVK} gives
$s_{m-1}(U)+s_{m-1}(V)\le s_m(X)$.  Write $E^{\otimes n}=E_1\otimes E_m\otimes G$.
The map $z\mapsto(\lambda_{i_1}\otimes1)(z)$ takes $K_m(X)=\{z\in E_1\otimes G:
E_m\otimes z\subset X\}$ into $K(V)=\{g\in G:E_m\otimes g\subset V\}$, and its
kernel consists of the elements $a_{i_1}\otimes g$ with $E_m\otimes g\subset U$, that
is, of a space of dimension $\dim K(U)$.  This proves the claim.

\emph{(c) Expected cost.}  Let $\iota$ be uniformly distributed on $\{0,1,2\}^n$.  We
show $h\,\mathbb E\,\Sigma_\iota(X)\le\Delta(X)$ for every subspace $X$ of
$E^{\otimes n}$, by induction on $n$; for $n=0$ both sides vanish.  For $n\ge1$,
$i_1$ and $\iota'$ are independent, so
\[
  h\,\mathbb E\,\Sigma_\iota(X)=h\,s_1(X)+\frac h3\sum_i\mathbb E\bigl[\Sigma_{\iota'}(U_i)+
  \Sigma_{\iota'}(V_i)\bigr]\le h\,s_1(X)+\frac13\sum_i\bigl(\Delta(U_i)+\Delta(V_i)\bigr)
  \le\Delta(X)
\]
by the induction hypothesis and \Cref{lem:tangent}, since $s_1(X)=r_0$.

\emph{(d) Compression.}  Choose $\iota$ with $\Sigma_\iota(W)\le\Delta(W)/h$ by (c),
and let $A_1=A_\iota(W)$.  Then $|A_1|=r$, $|\partial A_1|\le\Delta(W)/h$ and
$|\partial_mA_1|\le s_m(W)$ by (a) and (b).  For a site $m$, the \emph{compression}
$C_m(B)$ of a set $B\subset Q_n$ is obtained by replacing, on every line of
direction $m$, the points of $B$ by the same number of points taken from the
bottom, that is, with $w_m=0$ first.  Let $c$ and $c'$ be the numbers of points of $B$ on two
lines of direction $m$ whose points differ in exactly one other coordinate $m'$.
Before compression, the edges in direction $m'$ between these two lines that
belong to $\partial B$ number at least $|c-c'|$; after, exactly $|c-c'|$.  The edges
of direction $m$ in $\partial B$ number one for each line with $c=1$, before
and after.  So $C_m$ preserves $|B|$ and $|\partial_mB|$ and does not increase
$|\partial_{m'}B|$, for every $m'\ne m$; it does not increase $\sum_{w\in B}|w|$, and
decreases it unless $C_m(B)=B$.  Applying the compressions until none changes the
set (this terminates because $\sum_{w\in B}|w|$ decreases) gives a set $A$ fixed by
all of them, that is, a down-set, with $|A|=r$, $|\partial A|\le|\partial A_1|$ and
$|\partial_mA|\le|\partial_mA_1|\le s_m(W)$ for every $m$.
\end{proof}

\subsubsection*{The cube}
For a down-set $A\subset Q_n$ put $\mathcal E(A)=|\partial A|-\beta_n(|A|)\ge0$.  For a site
$b$, the two sections $A_0,A_1\subset Q_{n-1}$ of $A$ (the words of $A$ with $w_b=0$,
resp.\ $w_b=1$, with the coordinate $b$ removed) are down-sets with $A_1\subset A_0$,
and
\begin{equation}
  |\partial A|=|\partial A_0|+|\partial A_1|+|A_0|-|A_1|,\qquad |\partial_bA|=|A_0|-|A_1|=|A|-2|A\cap\{w_b=1\}|.
  \label{eq:sections}
\end{equation}
Write $S(a)=\sum_{j<a}s_2(j)$, so that $\beta_n(a)=na-2S(a)$ by \Cref{thm:cube}.

\begin{lemma}\label{lem:top}
Let $0<\eps\le1$, $A\subset Q_n$ any set with $\kappa\le|A|/2^n\le\tfrac34$ and
$|\partial A|\le2\cdot2^n$.  Then some site $b$ has $|\partial_bA|>\varrho\,2^n$.
\end{lemma}

\begin{proof}
Let $F=1_A$ and expand $F=\sum_{T\subset\{1,\dots,n\}}\widehat F(T)\chi_T$ with
$\chi_T(w)=(-1)^{\sum_{m\in T}w_m}$, orthonormal for the uniform measure.  For a site
$j$ let $D_jF(w)=\tfrac12(F(w)-F(w\oplus e_j))$, which takes the values $0,\pm\tfrac12$,
and put $I_j=\Pr[D_jF\ne0]=2|\partial_jA|/2^n$.  Then $D_jF=\sum_{T\ni j}
\widehat F(T)\chi_T$ and $\|D_jF\|_2^2=I_j/4$, so $\sum_j I_j=4\sum_T|T|\,
\widehat F(T)^2$.  Since $\sum_jI_j=2|\partial A|/2^n\le4$, we get
$\sum_T|T|\widehat F(T)^2\le1$.  The variance of $F$ is $x(1-x)\ge\kappa/4$ for $x=|A|/2^n\in
[\kappa,\tfrac34]$ (here $\kappa\le\tfrac18$), and it equals $\sum_{T\ne\varnothing}
\widehat F(T)^2$.  The terms with $|T|>d_0$ add up to at most $1/(d_0+1)<\kappa/8$, so
$\sum_{1\le|T|\le d_0}\widehat F(T)^2>\kappa/8$.

Let $f_j=\sum_{T\ni j,\,|T|\le d_0}\widehat F(T)\chi_T$.  Then $\sum_j\|f_j\|_2^2=
\sum_{1\le|T|\le d_0}|T|\widehat F(T)^2>\kappa/8$.  We use the inequality
\begin{equation}
  \|f\|_4\le3^{d/2}\|f\|_2\quad\text{for every }f\text{ of degree}\le d\text{ on }Q_n.
  \label{eq:bonami}
\end{equation}
(Proof by induction on $n$, in the form $\mathbb Ef^4\le9^d(\mathbb Ef^2)^2$; for
$n=0$, $f$ is constant and there is nothing to prove.  For $n\ge1$ write
$f=a+\chi_{\{n\}}b$ with $a,b$ functions of the first $n-1$ coordinates of degrees
$\le d$ and $\le d-1$ (with $b=0$ if $d=0$).  Then $\mathbb Ef^4=\mathbb Ea^4+6\,\mathbb E
a^2b^2+\mathbb Eb^4$, and by Cauchy--Schwarz and the induction hypothesis,
$\mathbb Ea^2b^2\le\sqrt{\mathbb Ea^4\,\mathbb Eb^4}\le\tfrac13 9^d\,\mathbb Ea^2\,\mathbb Eb^2$,
so $\mathbb Ef^4\le9^d\bigl((\mathbb Ea^2)^2+2\,\mathbb Ea^2\mathbb Eb^2+(\mathbb Eb^2)^2/9\bigr)
\le9^d(\mathbb Ea^2+\mathbb Eb^2)^2=9^d(\mathbb Ef^2)^2$.)
By orthogonality of the characters, H\"older's inequality with exponents $4$ and
$\tfrac43$, and~\eqref{eq:bonami},
\[
  \|f_j\|_2^2=\langle f_j,D_jF\rangle\le\|f_j\|_4\,\|D_jF\|_{4/3}\le3^{d_0/2}\|f_j\|_2\cdot
  \tfrac12I_j^{3/4},
\]
because $\|D_jF\|_{4/3}=(I_j2^{-4/3})^{3/4}$.  Hence $\|f_j\|_2^2\le\tfrac14 3^{d_0}
I_j^{3/2}$, and summing over $j$,
\[
  \frac\kappa8<\sum_j\|f_j\|_2^2\le\frac{3^{d_0}}4\,\max_jI_j^{1/2}\sum_jI_j\le
  3^{d_0}\max_jI_j^{1/2}.
\]
So $\max_jI_j>\kappa^2/(64\cdot9^{d_0})$ and $\max_j|\partial_jA|/2^n=\max_jI_j/2>\varrho$.
\end{proof}

\begin{lemma}\label{lem:split}
Let $n\ge1$, let $A\subset Q_n$ be a down-set with sections $A_0\supset A_1$ at a
site, of sizes $l\ge m$, and put $N=2^n$,
\[
  G=\beta_{n-1}(l)+\beta_{n-1}(m)+l-m-\beta_n(l+m),\qquad \vartheta=\frac GN,\qquad
  \eta=\max\Bigl(\frac{l+m}N-\frac12,0\Bigr).
\]
Then $G\ge0$, $\mathcal E(A)=\mathcal E(A_0)+\mathcal E(A_1)+G$, and at least one of
\[
  \frac mN\le\eta+\frac\vartheta2,\qquad\frac lN\le\frac14+\eta+\frac\vartheta2
\]
holds.
\end{lemma}

\begin{proof}
$G\ge0$ is \Cref{lem:cube}(b), and the identity for $\mathcal E$ follows from~\eqref{eq:sections}
and the definition of $\mathcal E$.  The remaining assertion concerns only the integers $l\ge m$.  By $\beta_n(a)=na-2S(a)$,
\begin{equation}
  G=2\bigl[S(l+m)-S(l)-S(m)-m\bigr].
  \label{eq:gapS}
\end{equation}
Since the right side does not involve $n$, \Cref{lem:cube}(b) applied at any level
$n'\ge1$ shows that $S(u+v)-S(u)-S(v)\ge\min(u,v)$ whenever $u,v\le2^{n'-1}$.

\emph{Case $l+m\le N/2$} (so $\eta=0$).  If $n=1$ then $m=0$ and the first alternative
holds.  Let $n\ge2$.  If $l\le N/4$, the second alternative holds.  Otherwise
write $l=N/4+u$ with $u>0$ and $u+m\le N/4$.  For $0\le y\le2^p$ one has
$S(2^p+y)=S(2^p)+S(y)+y$, since $s_2(2^p+a)=1+s_2(a)$ for $a<2^p$.  Applying this
with $2^p=N/4$ to $l$ and to $l+m$ in~\eqref{eq:gapS} gives $G=2[S(u+m)-S(u)-S(m)]\ge
2\min(u,m)$.  If $m\le u$, the first alternative holds; otherwise $u\le G/2$ and
$l/N\le\tfrac14+\vartheta/2$.

\emph{Case $l+m>N/2$.}  Put $l'=N/2-m\ge m'=N/2-l$, so $l'+m'=N-l-m<N/2$.  Since
$\beta_{n-1}(N/2-a)=\beta_{n-1}(a)$ and $\beta_n(N-a)=\beta_n(a)$
(\Cref{lem:cube}(a)), the number $G$ computed from $(l',m')$ equals the one from
$(l,m)$.  By the first case, $m'/N\le \vartheta/2$ or $l'/N\le\tfrac14+\vartheta/2$.  In the first
event $l/N\ge\tfrac12-\vartheta/2$, so $m/N=(l+m)/N-l/N\le\eta+\vartheta/2$.  In the second,
$m/N\ge\tfrac14-\vartheta/2$, so $l/N=(l+m)/N-m/N\le\tfrac14+\eta+\vartheta/2$.
\end{proof}

\begin{lemma}\label{lem:small}
Let $0<\eps\le1$ and let $A\subset Q_n$ be a down-set with $\kappa\le|A|/2^n\le\tfrac12$
and $\mathcal E(A)\le2^n/(4\Lambda)$.  Then some site $b$ has $|A\cap\{w_b=1\}|\le\Lambda\,\mathcal E(A)$.
\end{lemma}

\begin{proof}
Put $N=2^n$, $e_0=\mathcal E(A)/N$.  We define a chain of down-sets $A^{(0)}=A,A^{(1)},\dots$,
with $A^{(j+1)}$ the $0$-section of $A^{(j)}$ at a site $b_j$ of $Q_{n-j}$, chosen below.
The sites $b_j$ are defined, and the bounds below proved, by a joint recursion on
$j$, as long as $j\le M$ and the first alternative of \Cref{lem:split} has not
occurred at an earlier step.
Write $N_j=2^{n-j}$, $z_j=|A^{(j)}|$, $x_j=z_j/N_j$, $\mathcal E_j=\mathcal E(A^{(j)})$, $e_j=\mathcal E_j/N_j$, and let
$l_j\ge m_j$ be the sizes of the $0$- and $1$-sections of $A^{(j)}$ at $b_j$, so that
$z_{j+1}=l_j$; let $G_j$, $\vartheta_j=G_j/N_j$ and $\eta_j=(x_j-\tfrac12)_+$ be the
quantities of \Cref{lem:split} for $A^{(j)}$ at $b_j$.  By \Cref{lem:split}, $\mathcal E_{j+1}\le
\mathcal E_j-G_j\le\mathcal E_j$, so by induction
\begin{equation}
  e_j\le2^je_0,\qquad \vartheta_j\le e_j\le2^je_0,\qquad x_{j+1}-x_j=\frac{l_j-m_j}{N_j}=
  \frac{|\partial_{b_j}A^{(j)}|}{N_j}\ge0 .
  \label{eq:chain}
\end{equation}
Suppose the chain has been defined up to $A^{(j)}$ with $j\le M$, and that at each
earlier step the first alternative of \Cref{lem:split} did not hold, so that the second did.
Then $\eta_0=0$ and $x_{i+1}\le\tfrac12+2\eta_i+\vartheta_i$ gives $\eta_{i+1}\le2\eta_i+\vartheta_i\le
2\eta_i+2^ie_0$ for $i<j$, hence $\eta_j\le j2^{j-1}e_0$ by induction on $j$.  As $e_0\le
1/(4\Lambda)$ and $j\le M$, $\eta_j\le M2^{M-1}/(4(M+1)2^M)<\tfrac18$, so $x_j<\tfrac58$.
Also $x_j\ge x_0\ge\kappa$ by~\eqref{eq:chain}.  Moreover, by \Cref{cor:takagi} and
$\mathcal T\le\sum_{i\ge0}2^{-i}\cdot\tfrac12=1$,
$|\partial A^{(j)}|/N_j=\beta_{n-j}(z_j)/N_j+e_j\le1+2^Me_0<2$.  In particular $N_j\ge2$ (the
density $x_j$ is not $0$ or $1$), and \Cref{lem:top} applies to $A^{(j)}$: we choose
$b_j$ with $l_j-m_j=|\partial_{b_j}A^{(j)}|>\varrho N_j$, so $x_{j+1}-x_j>\varrho$.
Now \Cref{lem:split} gives either $m_j/N_j\le\eta_j+\vartheta_j/2$ (the first alternative) or
$l_j/N_j\le\tfrac14+\eta_j+\vartheta_j/2$ (the second).

If the second alternative held at the steps $0,\dots,M-2$, then $x_{M-1}>(M-1)\varrho
\ge1$, contradicting $x_{M-1}<\tfrac58$.  So there is a first $j^\ast\le M-2$ at which
the first alternative holds, and the above applies to all $j\le j^\ast$.  Then
\[
  m_{j^\ast}\le N_{j^\ast}\Bigl(\eta_{j^\ast}+\frac{\vartheta_{j^\ast}}2\Bigr)\le N_{j^\ast}
  (j^\ast+1)2^{j^\ast-1}e_0 .
\]
Let $b^\ast$ be the site $b_{j^\ast}$, seen as a site of $Q_n$.  Split $A\cap\{w_{b^\ast}=1\}$
according to the values of the coordinates $b_0,\dots,b_{j^\ast-1}$, in $2^{j^\ast}$
pieces.  The piece with all these values $0$ is the $1$-section of $A^{(j^\ast)}$ at
$b^\ast$, of size $m_{j^\ast}$; every other piece is contained in it, because $A$ is a
down-set (set the coordinates $b_0,\dots,b_{j^\ast-1}$ to $0$).  Therefore
\[
  |A\cap\{w_{b^\ast}=1\}|\le2^{j^\ast}m_{j^\ast}\le(j^\ast+1)2^{j^\ast-1}e_0N\le\Lambda\,e_0N=
  \Lambda \mathcal E(A).\qedhere
\]
\end{proof}

\subsubsection*{Annihilators and one level of the recursion}

\begin{lemma}\label{lem:annih}
For every number field $K$ and every $K$-subspace $X$ of $E^{\otimes n}$ of dimension $r$
there is a $K$-subspace $X^\perp$ of $E^{\otimes n}$ of dimension $2^n-r$ such that
$X\mapsto X^\perp$ is a bijection from the subspaces of dimension $r$ to those of
dimension $2^n-r$, and
\[
  \mathrm{ex}(X^\perp)=\mathrm{ex}(X),\qquad\dist(X_1^\perp,X_2^\perp)=\dist(X_1,X_2),
\]
and $X\mapsto X^\perp$ restricts to a bijection from the lexicographic minimizers of
rank $r$ to those of rank $2^n-r$.
\end{lemma}

\begin{proof}
This is the annihilator paragraph at the end of the proof of \Cref{thm:inverse}; we
recall the points used.  With $\psi\colon E^\vee\to E$ as there, let $X^\perp$ be the
image under $\psi^{\otimes n}$ of the annihilator of $X$.  Annihilation is a bijection
between subspaces of dimension $r$ and subspaces of dimension $2^n-r$ of the dual,
and $\psi$ is an isomorphism, so $X\mapsto X^\perp$ is a bijection.
By \Cref{lem:dualannih}(a), $\psi^{\otimes n}$ is an isometry from
$(E^{\otimes n})^\vee=(E^\vee)^{\otimes n}$ onto $E^{\otimes n}$, and by
\Cref{lem:dualannih}(b) the annihilator of $X$ has degree $\hdeg X-\hdeg
E^{\otimes n}=\hdeg X$.  So $\Delta(X^\perp)=\Delta(X)$, and
$\mathrm{ex}(X^\perp)=\mathrm{ex}(X)$ because $\beta_n(2^n-r)=\beta_n(r)$.  Annihilators
preserve $\dist$, since $\dim(X_1^\perp\cap X_2^\perp)=2^n-\dim(X_1+X_2)$.

Let $X=W_D$ for a down-set $D$, bases $(b_0,b_1)$ attached to lines $\ell_{j_m}$ and
$D$ a permuted initial segment.  Then $X^\perp$ is spanned by the vectors
$\psi^{\otimes n}(b_w^\ast)$, $w\notin D$, where $(b_0^\ast,b_1^\ast)$ is the dual basis in
each factor.  The form $b_1^\ast$ spans the annihilator $K\lambda_{j}$ of
$\ell_{j}$ ($j=j_m$), and $\psi$ carries $K\lambda_j$ to the line $\ell_{\sigma(j)}$,
where $\sigma$ exchanges $0$ and $1$ and fixes $2$ (as $\psi(\lambda_0)=-e_1$,
$\psi(\lambda_1)=e_0$, $\psi(\lambda_2)=e_0-e_1$).  So in each factor
$(\psi(b_1^\ast),\psi(b_0^\ast))$ is a basis of the lattice whose first vector spans
$\ell_{\sigma(j_m)}$, and since for a down-set the span depends only on the lines,
$X^\perp$ is the span, for the lines $\ell_{\sigma(j_m)}$, of the basis vectors indexed
by $\{\bar w:w\notin D\}$, where $\bar w$ exchanges $0$ and $1$ in every coordinate.
This index set is a down-set, and it is a permuted initial segment, for the same
permutation of the coordinates, if $D$ is, as in the proof of \Cref{lem:lexclass}.
So $X^\perp$ is a lexicographic minimizer.  Conversely the passage from $(D,(j_m))$
to $(\{\bar w:w\notin D\},(\sigma(j_m)))$ is an involution on the data defining
lexicographic minimizers of rank $r$ and $2^n-r$, so every lexicographic minimizer of
rank $2^n-r$ is $X^\perp$ for a lexicographic minimizer $X$ of rank $r$.
\end{proof}

\begin{proposition}\label{prop:level}
Let $0<\eps\le1$, $n\ge1$, and let $W$ be a $K$-subspace of $E^{\otimes n}$ of
dimension $r$ with $\kappa\le r/2^n\le\tfrac12$ and $e:=\mathrm{ex}(W)\le1/(4\Lambda)$.
Then there are a site $b$, a line $\ell$ of the factor $E_b$ among the three lines
$\ell_i$, and a $K$-subspace $Z'$ of $F_b$ with
\[
  \mathrm{ex}(Z')\le2e,\qquad\dim Z'\le r,\qquad
  \dim\bigl(W\cap(\ell\otimes Z')\bigr)\ge r-\Gamma e2^n\ \ (\ge\dim Z'-\Gamma e2^n),
\]
such that for every lexicographic minimizer $Z''$ of $F_b$ of rank $\dim Z'$ there is a
lexicographic minimizer $Z$ of $E^{\otimes n}$ of rank $r$ with
\[
  \dist(W,Z)\le2\Gamma e\,2^n+\dist(Z',Z'').
\]
\end{proposition}

\begin{proof}
Let $A$ be the down-set of \Cref{lem:shadow} for $W$.  Then $\mathcal E(A)\le|\partial A|-\beta_n(r)\le
\Delta(W)/h-\beta_n(r)=e2^n\le2^n/(4\Lambda)$, and $\kappa\le|A|/2^n\le\tfrac12$, so
\Cref{lem:small} gives a site $b$ with $|A\cap\{w_b=1\}|\le\Lambda \mathcal E(A)\le\Lambda e2^n$.  By
\Cref{lem:shadow} and~\eqref{eq:sections}, $r-2|A\cap\{w_b=1\}|=|\partial_bA|\le r-2\dim K_b(W)$,
so $k:=\dim K_b(W)\le\Lambda e2^n$.  Permute the factors so that $b$ is the first
(\Cref{lem:tensor}(iv)), and let $U_i,V_i,r_0,p_i,\xi$ be as above.

Choose $i$ with $p_i$ maximal and let $j,j'$ be the other two indices.  Since $p_i\ge p_j$
and $p_i+p_j\le r_0$, we have $p_j\le r_0/2$ and $\min(p_j,r_0-p_j)=p_j$, and likewise for
$j'$.  All children have $\mathrm{ex}\ge0$ (\Cref{cor:takagi}), so \Cref{lem:children} gives
$\xi\le6h\,e2^n$ and $p_j+p_{j'}\le\tfrac32e2^n$.  Now
\[
  m:=r-\dim U_i=r-k-p_i=k+(r_0-p_i)=k+\xi+p_j+p_{j'}\le(\Lambda+6h+\tfrac32)e2^n\le\Gamma e2^n .
\]
For $y\in U_i$, $(\lambda_j\otimes1)(a_i\otimes y)=\lambda_j(a_i)y$ with $\lambda_j(a_i)\ne0$
for $j\ne i$ (\Cref{lem:hex}(a)); so $U_i\subset V_j$ and $U_i\subset V_{j'}$.
Hence $U_i,V_j,V_{j'}$ all contain $U_i$, and have dimensions in $[r-m,r]$.  By
\Cref{lem:children}, the sum of the excesses of these three subspaces is at most
$6e$, so one of them, which we call $Z'$, has $\mathrm{ex}(Z')\le2e$.  Since
$U_i\subset Z'$, $W\cap(\ell_i\otimes Z')\supset\ell_i\otimes U_i$ has dimension at
least $r-m$.  Put $\ell=\ell_i$.

Let $Z''$ be a lexicographic minimizer of $F_b$ of rank $\rho'=\dim Z'$, for some order of the
factors of $F_b$ and lines $(j_c)$.  Since $r\le2^{n-1}$, there is a lexicographic
minimizer $Z'''\supset Z''$ of $F_b$ of rank $r$ for the same order and lines (initial
segments are nested).  Put $Z=\ell\otimes Z'''$.  For the order in which $b$ is the most
significant factor, with the line $\ell$ at $b$ and the given lines elsewhere, the initial
segment of size $r\le2^{n-1}$ is $\{0\}\times I_r^{(n-1)}$, so $Z$ is a lexicographic
minimizer of rank $r$.  Now $\dist(W,\ell\otimes Z')\le r+\rho'-2(r-m)=
2m-(r-\rho')$, $\dist(\ell\otimes Z',\ell\otimes Z'')=\dist(Z',Z'')$ and
$\dist(\ell\otimes Z'',\ell\otimes Z''')=r-\rho'$, so, by the triangle inequality
for $\dist$ (\Cref{subsec:inverse}),
$\dist(W,Z)\le2m+\dist(Z',Z'')\le2\Gamma e2^n+\dist(Z',Z'')$.
\end{proof}

\subsubsection*{Proof of \Cref{thm:explicit}}
As noted above, it suffices to take $0<\eps\le1$.  Put $e^\ast=\delta/h$,
and let $W\subset E^{\otimes n}$, of dimension $r$, satisfy $\mathrm{ex}(W)\le e^\ast$.  Note
$e^\ast\le2^{-J}/(4\Lambda)$ and $e^\ast\le\eps/(8\Gamma J)$.  Write $d(X,Y)=\dist(X,Y)/2^{n'}$
for subspaces of $E^{\otimes n'}$.  We construct subspaces $W_0=W,W_1,\dots,W_T$, with
$W_k\subset E^{\otimes(n-k)}$, $\dim W_k=r_k$, $x_k=r_k/2^{n-k}$, and $T\le J$.

Suppose $W_k$ is defined, with $\mathrm{ex}(W_k)\le2^ke^\ast$.  We stop, and put $T=k$, if
$\min(x_k,1-x_k)<\kappa$ or if $k=J$.  Otherwise let $W_k^\sharp=W_k$ if $x_k\le\tfrac12$ and
$W_k^\sharp=W_k^\perp$ (\Cref{lem:annih}) if $x_k>\tfrac12$.  Then $\kappa\le\dim W_k^\sharp/2^{n-k}
\le\tfrac12$, in particular $n-k\ge1$, and $\mathrm{ex}(W_k^\sharp)=\mathrm{ex}(W_k)\le2^{J-1}e^\ast\le
1/(8\Lambda)$.  Apply \Cref{prop:level} to $W_k^\sharp$, and let $W_{k+1}$ be the
subspace $Z'$ it provides.  Then $\mathrm{ex}(W_{k+1})\le2\,\mathrm{ex}(W_k)\le2^{k+1}e^\ast$.

Let $Z_T$ be any lexicographic minimizer of rank $r_T$ in $E^{\otimes(n-T)}$.  For
$k=T-1,\dots,0$, given a lexicographic minimizer $Z_{k+1}$ of rank $r_{k+1}$, the
proposition (applied to $W_k^\sharp$, with $Z''=Z_{k+1}$) gives a lexicographic minimizer
$Z_k^\sharp$ of rank $\dim W_k^\sharp$ with $\dist(W_k^\sharp,Z_k^\sharp)\le2\Gamma\,\mathrm{ex}(W_k)2^{n-k}+
\dist(W_{k+1},Z_{k+1})$; put $Z_k=Z_k^\sharp$ if $x_k\le\tfrac12$, and otherwise let $Z_k$ be
the lexicographic minimizer with $Z_k^\perp=Z_k^\sharp$.  By \Cref{lem:annih}, $Z_k$ is a
lexicographic minimizer of rank $r_k$ and the same inequality holds for
$\dist(W_k,Z_k)$.  Dividing by $2^{n-k}$,
\[
  d(W_k,Z_k)\le2\Gamma\,\mathrm{ex}(W_k)+\tfrac12\,d(W_{k+1},Z_{k+1})\le2\Gamma2^ke^\ast+
  \tfrac12\,d(W_{k+1},Z_{k+1}).
\]
Unrolling,
\[
  d(W,Z_0)\le\sum_{k<T}2^{-k}\,2\Gamma2^ke^\ast+2^{-T}d(W_T,Z_T)\le2\Gamma Je^\ast+
  2^{-T}d(W_T,Z_T).
\]
If we stopped because $\min(x_T,1-x_T)<\kappa$, then $d(W_T,Z_T)\le2\min(x_T,1-x_T)<2\kappa$,
since any two subspaces of the same dimension $r'$ in a space of dimension $N'$ are at distance
at most $2\min(r',N'-r')$.  If we stopped because $T=J$, then $d(W_T,Z_T)\le1$
and $2^{-T}=2^{-J}$.  In either case $2^{-T}d(W_T,Z_T)\le2\kappa+2^{-J}$.  So
\[
  d(W,Z_0)\le2\Gamma Je^\ast+2\kappa+2^{-J}\le\frac\eps4+\frac\eps4+\frac\eps4<\eps,
\]
using $2\Gamma Je^\ast\le\eps/4$, $2\kappa=\eps/4$ and $2^{J}\ge4/\eps$.  Thus
$Z=Z_0$ is a lexicographic minimizer of rank $r$ with $\dist(W,Z)<\eps2^n$.  \qed

\section{Equality in supermodularity}
\label{sec:equality}

\begin{proposition}\label{prop:commute}
Let $\overline G$ be a semistable Hermitian vector bundle of slope zero over
$\operatorname{Spec}\OK$, and let $U,V\subset G$ be $K$-subspaces with
$\hdeg U=\hdeg V=0$.  Then:
\begin{enumerate}[label=(\alph*)]
\item $\hdeg(U+V)=\hdeg(U\cap V)=0$;
\item the natural map $U/(U\cap V)\to(U+V)/V$ is an isometry at every place,
and $L_G\cap(U+V)=(L_G\cap U)+(L_G\cap V)$;
\item for every embedding $\sigma\colon K\to\C$,
$P_{U,\sigma}P_{V,\sigma}=P_{V,\sigma}P_{U,\sigma}=P_{U\cap V,\sigma}$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) By semistability $\hdeg(U+V)\le0$ and $\hdeg(U\cap V)\le0$ (the second is
$0$ if $U\cap V=0$), while their sum is at least $\hdeg U+\hdeg V=0$ by
\Cref{lem:supermod}.  So both vanish.

(b) In \Cref{lem:supermod} the sum $\sum_vn_v\ell_v(U,V)$ is therefore zero,
and every term is nonnegative, so $|\det\varphi|_v=1$ at every place, and by
\Cref{lem:basic}(b) $\varphi$ is an isometry at every place.  At a finite
place $v$ the isometry carries the unit ball of $U/(U\cap V)$, which is the
image of $L_{U,v}$ with $L_U=L_G\cap U$, onto the unit ball of $(U+V)/V$, the
image of $L_{U+V,v}$.  So the images of $L_U$ and of $L_{U+V}$ in $(U+V)/V$
agree at every finite place, and hence are equal, an $\OK$-lattice being the
intersection of its localizations.  Hence every $x\in L_{U+V}$ can be written
$x=u+w$ with $u\in L_U$ and $w\in V$; then $w=x-u\in L_G\cap V$.

(c) Fix $\sigma$ and write $P_X$ for $P_{X,\sigma}$.  Let $N=U_\sigma\cap
V_\sigma$, which is $(U\cap V)_\sigma$, and let $U'$ be the orthogonal
complement of $N$ in $U_\sigma$.  Realize $(U+V)/V$ at $\sigma$ as the
orthogonal complement of $V_\sigma$ in $U_\sigma+V_\sigma$, so that the map of
(b) becomes $u'\mapsto(1-P_V)u'$ on $U'$.  It is an isometry by (b), so
$\|(1-P_V)u'\|=\|u'\|$, that is, $P_Vu'=0$ for every $u'\in U'$, and $U'$ is
orthogonal to $V_\sigma$.  Since $P_U=P_N+P_{U'}$, $P_VP_N=P_NP_V=P_N$ and
$P_VP_{U'}=P_{U'}P_V=0$, we get $P_UP_V=P_VP_U=P_N$.
\end{proof}

For $K$-subspaces $U,V$ and an archimedean place $v$ we write
$\|[P_{U},P_{V}]\|_v$ for the Hilbert--Schmidt norm of the commutator at an
embedding $\sigma$ over $v$; it does not depend on the choice of $\sigma$.

\begin{proposition}\label{prop:price}
Let $\overline G$ be semistable of slope zero, and let $U,V\subset G$ be
$K$-subspaces.  Then
\[
  \sum_{v\mid\infty}n_v\,\|[P_U,P_V]\|_v^2\;\le\;4\bigl(-\hdeg U-\hdeg V\bigr).
\]
\end{proposition}

\begin{proof}
Fix an embedding $\sigma$ over the archimedean place $v$, let $N=U_\sigma\cap
V_\sigma$, and let $U'$ and $V'$ be the orthogonal complements of $N$ in
$U_\sigma$ and $V_\sigma$.  Then $[P_U,P_V]=[P_{U'},P_{V'}]$ and $U'\cap
V'=0$.  By \Cref{lem:twosub}, $U'+V'$ is the
orthogonal sum of planes, in each of which $U'$ and $V'$ are lines at an angle
$\vartheta_i\in(0,\pi/2)$, and of a part on which $P_{U'}$ and $P_{V'}$ are
orthogonal projections onto orthogonal subspaces.  In a plane with angle
$\vartheta$, in a suitable orthonormal basis $P_{U'}=\bigl(\begin{smallmatrix}1&0\\0&0
\end{smallmatrix}\bigr)$ and $P_{V'}=\bigl(\begin{smallmatrix}c^2&cs\\cs&s^2
\end{smallmatrix}\bigr)$ with $c=\cos\vartheta$, $s=\sin\vartheta$, and the
commutator $\bigl(\begin{smallmatrix}0&cs\\-cs&0\end{smallmatrix}\bigr)$ has
squared Hilbert--Schmidt norm $2c^2s^2$.  So
$\|[P_U,P_V]\|_v^2=2\sum_i\sin^2\vartheta_i\cos^2\vartheta_i$.  As in the proof of
\Cref{prop:commute}(c), the map $\varphi$ of \Cref{lem:supermod} is
$u'\mapsto(1-P_V)u'$ on $U'$; its singular values are the $\sin\vartheta_i$
and, on the part of $U'$ orthogonal to $V'$, the value $1$.  Hence
$\ell_v(U,V)=-\sum_i\log\sin\vartheta_i$.  With $x=\sin^2\vartheta\in(0,1]$ we
have $2x(1-x)\le2(1-x)\le-2\log x$, so
$\|[P_U,P_V]\|_v^2\le4\ell_v(U,V)$.  Summing with the weights $n_v$, using
$\ell_v\ge0$ at the finite places and \Cref{lem:supermod},
\[
  \sum_{v\mid\infty}n_v\|[P_U,P_V]\|_v^2\le4\sum_{v}n_v\ell_v(U,V)
  =4\bigl(\hdeg(U+V)+\hdeg(U\cap V)-\hdeg U-\hdeg V\bigr),
\]
and $\hdeg(U+V)$, $\hdeg(U\cap V)\le0$ by semistability.
\end{proof}

For a subspace $W\subset E\otimes F$ we write
$W_{12}=W\otimes E\subset E\otimes F\otimes E$, and $W_{32}=\tau(E\otimes W)$,
where $\tau\colon E\otimes E\otimes F\to E\otimes F\otimes E$,
$x\otimes y\otimes f\mapsto x\otimes f\otimes y$.  Thus $W$ sits in the factors
$1,2$ of $W_{12}$ and in the factors $3,2$ of $W_{32}$.

\begin{corollary}\label{cor:price}
Let $\Ebar$ and $\Fbar$ be semistable of slope zero, $e=\rk E$, and let
$W\subset E\otimes F$ have dimension $r$ and degree $-r\delta$.  Then
\[
  \sum_{v\mid\infty}n_v\,\|[P_{W_{12}},P_{W_{32}}]\|_v^2\le 8er\delta .
\]
\end{corollary}

\begin{proof}
By \Cref{thm:CY} applied twice, $\Ebar\otimes\Fbar\otimes\Ebar$ is semistable of
slope zero.  By \Cref{lem:tensor}(i), (iii), (iv), both $W_{12}$ and $W_{32}$
have degree $e\,\hdeg W+r\,\hdeg\Ebar=-er\delta$.  Apply \Cref{prop:price}.
\end{proof}

\section{Absolute stability of tensor products}
\label{sec:abs}

The following statement is a consequence of the theorem of Chen and Yuan
(\Cref{thm:CY}) and of \Cref{prop:commute}.  We give the proof in full because
\Cref{sec:rect} uses it.  Related statements, under the hypothesis that an
absolutely irreducible group acts on one factor, are due to Bost and
Chen~\cite[Proposition~1.14]{BostChen} and to Gaudron and
R\'emond~\cite[Proposition~5.1, Lemme~5.2]{GaudronRemond}.

\begin{corollary}\label{thm:abs}
Let $\Ebar$ and $\Fbar$ be absolutely stable Hermitian vector bundles over
$\operatorname{Spec}\OK$.  Then $\Ebar\otimes\Fbar$ is absolutely stable.
\end{corollary}

\begin{proof}
Normalize both slopes to zero.  Write $e=\rk E$ and $b=\rk F$.  Let $K'/K$ be
a finite extension.  Since stability, slopes and degrees are compatible with
base change, and base change is compatible with tensor products at every
place, $(\Ebar\otimes\Fbar)_{K'}=\Ebar_{K'}\otimes\Fbar_{K'}$, we may replace $K$ by $K'$, $\Ebar$ by $\Ebar_{K'}$ and $\Fbar$
by $\Fbar_{K'}$; the hypotheses are unchanged.  So it suffices to prove that
$\Ebar\otimes\Fbar$ is stable over $K$.

By \Cref{thm:CY}, $\Ebar\otimes\Fbar$ is semistable of slope zero.  Suppose it is
not stable.  Then there is a nonzero proper $K$-subspace $W\subset E\otimes F$
with $\hdeg W=0$.  Let $r=\dim W$, so $0<r<eb$.  Fix an embedding
$\sigma\colon K\to\C$ over an archimedean place $v$, and let $P$ be the
orthogonal projection of $E_\sigma\otimes F_\sigma$ onto $W_\sigma$.

\emph{Step 1: the partial trace of $P$ over $E$ is scalar.}  Let $H$ be a
self-adjoint operator of trace zero on $F_v$, real symmetric if $v$ is real,
and let $\Fbar_t$ be as in \Cref{lem:open}.  By that lemma there is $t_0>0$
such that $\Fbar_t$ is stable, in particular semistable, of slope zero for
$|t|<t_0$.  By \Cref{thm:CY}, $\Ebar\otimes\Fbar_t$ is semistable of slope zero,
so $\hdeg_t W\le0=\hdeg_0W$ for $|t|<t_0$: the function $t\mapsto\hdeg_tW$ has a
local maximum at $t=0$.  The inner product of $\Ebar\otimes\Fbar_t$ at $v$ is
$\langle(1\otimes e^{tH})x,y\rangle_v$.  If $w_1,\dots,w_r$ is an orthonormal
basis of $W_v$ for $t=0$ and $G_t$ is the Gram matrix of the $w_i$ for the
deformed inner product, then
$\hdeg_tW=\hdeg W-\tfrac12n_v\log\det G_t$, and
\[
  \frac{d}{dt}\Big|_{t=0}\log\det G_t=\sum_i\langle(1\otimes H)w_i,w_i\rangle_v
  =\Tr\bigl(P(1\otimes H)\bigr)=\Tr_F\bigl((\Tr_EP)\,H\bigr),
\]
where $\Tr_EP$ is the partial trace over $E$.  At a real place we compute in
the real space $W_v$ and complexify afterwards.  So
$\Tr\bigl((\Tr_EP)H\bigr)=0$ for every trace-free self-adjoint $H$, real
symmetric if $v$ is real.  The operator $\Tr_EP$ is self-adjoint, and real
symmetric if $v$ is real, because $P$ is.  On the real vector space of
self-adjoint (respectively real symmetric) operators the form
$(X,H)\mapsto\Tr(XH)$ is a nondegenerate inner product, and the orthogonal
complement of the trace-free operators consists of the scalars.  Hence
$\Tr_EP$ is scalar, and taking traces,
\begin{equation}
  \Tr_EP=\frac rb\,I_{F_\sigma}.
  \label{eq:marginal}
\end{equation}

\emph{Step 2: two overlapping copies commute.}  The bundle
$\Ebar\otimes\Fbar\otimes\Ebar$ is semistable of slope zero by \Cref{thm:CY}
applied twice.  The subspaces $W_{12}$ and $W_{32}$ defined before
\Cref{cor:price} have degree $e\,\hdeg W+r\,\hdeg\Ebar=0$.  By
\Cref{prop:commute}(c) their projections commute at $\sigma$.  These
projections are $P_{12}=P\otimes1$ and $P_{32}=\tau(1\otimes P)\tau^{-1}$.

\emph{Step 3: the coefficients of $P$ commute.}  Let $A_1,\dots,A_{e^2}$ be a
basis of the real vector space of self-adjoint operators on $E_\sigma$; it is a
basis of $\End(E_\sigma)$ over $\C$.  Write $P=\sum_\alpha A_\alpha\otimes
B_\alpha$ with $B_\alpha\in\End(F_\sigma)$; the $B_\alpha$ are unique, and
$P^*=P$ together with $A_\alpha^*=A_\alpha$ gives $B_\alpha^*=B_\alpha$.  In
the order of factors $1,2,3$,
\[
  P_{12}=\sum_\alpha A_\alpha\otimes B_\alpha\otimes1,\qquad
  P_{32}=\sum_\beta1\otimes B_\beta\otimes A_\beta,
\]
so that
\[
  0=[P_{12},P_{32}]=\sum_{\alpha,\beta}A_\alpha\otimes[B_\alpha,B_\beta]\otimes A_\beta .
\]
Since the $A_\alpha\otimes A_\beta$ are linearly independent in
$\End(E_\sigma)\otimes\End(E_\sigma)$, every $[B_\alpha,B_\beta]$ vanishes.

\emph{Step 4: a block decomposition at $\sigma$.}  The commuting self-adjoint
operators $B_\alpha$ have a common orthonormal eigenbasis $f_1,\dots,f_b$ of
$F_\sigma$.  Writing $B_\alpha=\sum_j\beta_{\alpha j}\,f_jf_j^*$ with real
$\beta_{\alpha j}$, we get $P=\sum_jQ_j\otimes f_jf_j^*$ with $Q_j=\sum_\alpha
\beta_{\alpha j}A_\alpha$ self-adjoint.  Since $P^2=P$, each $Q_j$ satisfies
$Q_j^2=Q_j$, so $Q_j$ is the orthogonal projection onto a subspace
$U_j\subset E_\sigma$, and
\begin{equation}
  W_\sigma=\bigoplus_{j=1}^bU_j\otimes f_j .
  \label{eq:blocks}
\end{equation}
Then $\Tr_EP=\sum_j(\dim U_j)\,f_jf_j^*$, and~\eqref{eq:marginal} gives
$\dim U_j=c$ for every $j$, where $c=r/b$.  So $c$ is an integer, and $0<r<eb$
gives $0<c<e$.

\emph{Step 5: the existence of such a decomposition descends.}  Let $X$ be the
$K$-scheme of tuples $(f_1,\dots,f_b;U_1,\dots,U_b)$ in
$F^b\times\Gr(c,E)^b$ such that $\det(f_1,\dots,f_b)\ne0$ and $U_j\otimes
f_j\subset W$ for every $j$.  It is of finite type over $K$, and Step~4 gives a
$\C$-point of $X$ over $\sigma$.  So $X$ is not empty, and by the
Nullstellensatz it has a point with values in a finite extension $K''$ of $K$.
This gives a basis $f_1,\dots,f_b$ of $F\otimes_KK''$ and $c$-dimensional
subspaces $U_j$ of $E\otimes_KK''$ with $U_j\otimes f_j\subset W\otimes_KK''$.
Since the $f_j$ are linearly independent, the sum of the $U_j\otimes f_j$ is
direct, of dimension $bc=r$, and therefore
\[
  W\otimes_KK''=\bigoplus_{j=1}^bU_j\otimes f_j .
\]
This decomposition need not be orthogonal at any place.

\emph{Step 6: the degree of $W$ is negative.}  Work over $K''$.  Let
$F_j=K''f_1+\cdots+K''f_j$, so $F_0=0$ and $F_b=F$, and let
$\Lambda_j=F_j/F_{j-1}$ with its subquotient structure.  Since the $f_j$ are
independent, $W\cap(E\otimes F_j)=\bigoplus_{i\le j}U_i\otimes f_i$.  The
successive quotient
$\bigl(W\cap(E\otimes F_j)\bigr)/\bigl(W\cap(E\otimes F_{j-1})\bigr)$ maps
injectively into $(E\otimes F_j)/(E\otimes F_{j-1})$, which is isometric to
$\Ebar\otimes\overline\Lambda_j$ by \Cref{lem:tensor}(ii), with image
$U_j\otimes\Lambda_j$.  This map has norm at most one at every place, because a
quotient norm over a larger subspace is smaller.  By \Cref{lem:basic} and
\Cref{lem:tensor}(i), (iii),
\[
  \hdeg W=\sum_{j=1}^b\hdeg\Bigl(\frac{W\cap(E\otimes F_j)}{W\cap(E\otimes F_{j-1})}\Bigr)
  \le\sum_{j=1}^b\hdeg(U_j\otimes\Lambda_j)
  =\sum_{j=1}^b\bigl(\hdeg U_j+c\,\hdeg\overline\Lambda_j\bigr)
  =\sum_{j=1}^b\hdeg U_j+c\,\hdeg\Fbar .
\]
Here $\hdeg\Fbar=0$, and each $U_j$ is a nonzero proper subspace of
$E\otimes_KK''$, so $\hdeg U_j<0$ because $\Ebar$ is stable over $K''$.  Hence
$\hdeg W<0$, which contradicts $\hdeg W=0$.  So $\Ebar\otimes\Fbar$ is stable
over $K$.
\end{proof}

The proof uses that $\Fbar$ is stable over the field of definition of $W$
(Step~1) and that $\Ebar$ is stable over the extension $K''$ produced in
Step~5, which is not known in advance; this is where absolute stability
enters.  If $e=1$, Step~4 already gives a contradiction, since no integer lies
strictly between $0$ and $1$.

\begin{remark}[The identity line]\label{rem:identity}
Let $\Ebar$ be a Hermitian vector bundle of rank $r\ge2$ over
$\operatorname{Spec}\OK$, and consider
$\End(\Ebar)=\Ebar\otimes\Ebar^\vee$, whose lattice is $\End_{\OK}(L_E)$ and
whose archimedean norms are the Hilbert--Schmidt norms.  If $a\in K$ and
$a\cdot\mathrm{id}\in\End_{\OK}(L_E)$, then $aL_E\subset L_E$, so $a$ is
integral over $\OK$; hence $K\cdot\mathrm{id}\cap\End_{\OK}(L_E)=\OK\cdot
\mathrm{id}$ and $\|\mathrm{id}\|_v=1$ at every finite place.  At every
archimedean place $\|\mathrm{id}\|_v=\sqrt r$.  Therefore
\[
  \hdeg(K\cdot\mathrm{id})=-\sum_{v\mid\infty}n_v\log\sqrt r=-\tfrac12\log r<0 .
\]
The bundle $\End(\Ebar)$ has slope zero by \Cref{lem:tensor}(iii).  When
$\Ebar$ and $\Ebar^\vee$ are absolutely stable, \Cref{thm:abs} says that
$\End(\Ebar)$ is absolutely stable, and the identity line is one of its
subspaces of strictly negative slope, in accordance with that theorem.
\end{remark}

\begin{remark}[Comparison with curves]\label{rem:curves}
For a stable vector bundle $E$ of rank $r\ge2$ on a smooth projective curve
over $\C$, the identity spans a trivial line subbundle of $\End(E)$ of degree
zero, equal to the slope of $\End(E)$, and the trace splits it off as a direct
summand.  So $\End(E)$ is not stable, and the analogue of \Cref{thm:abs}
fails; on a curve of genus at least two, the tensor product of two stable
bundles of degree zero is polystable, by the theorem of Narasimhan and
Seshadri~\cite{NarasimhanSeshadri} (see~\cite[Main Theorem~6.1]{Nitsure}),
as recalled in the introduction.
Over a number field the norm of the identity at the archimedean places costs
the degree $\tfrac12\log r$ computed in \Cref{rem:identity}.  The proof of
\Cref{thm:abs} uses the archimedean places through \Cref{prop:commute}(c): at
a finite place the equality case of supermodularity only says that a map of
lattices is an isomorphism, and imposes no commutation.
\end{remark}

\section{Subspaces of slope zero in a tensor product}
\label{sec:rect}

Fix an algebraic closure $\Qbar$ of $K$ and an embedding $\sigma\colon\Qbar\to
\C$.  For a finite extension $K'\subset\Qbar$ of $K$ we use the restriction of
$\sigma$ to $K'$, and for a subspace $U$ defined over $K'$ we write
$U_\sigma$ and $P_U=P_{U,\sigma}$ as in \Cref{sec:prelim}.

\begin{definition}\label{def:L}
Let $\Ebar$ be a semistable Hermitian vector bundle of slope zero over
$\operatorname{Spec}\OK$.  We denote by $\Lz(\Ebar)$ the set of subspaces of
$E\otimes_K\Qbar$ that are defined over some finite extension of $K$ in $\Qbar$
(every subspace of $E\otimes_K\Qbar$ is) and have degree zero.  It contains $0$
and $E\otimes_K\Qbar$.
\end{definition}

By \Cref{lem:basechange}, $\Ebar_{K'}$ is semistable of slope zero for every
finite extension $K'$, so every subspace defined over $K'$ has degree at most
zero.  Two subspaces defined over a common finite extension with the same image
in $E_\sigma$ are equal, since $\sigma$ is injective on that extension.

\begin{lemma}\label{lem:L-basic}
Let $\Ebar$ be semistable of slope zero.
\begin{enumerate}[label=(\alph*)]
\item If $U,V\in\Lz(\Ebar)$, then $U+V$ and $U\cap V$ belong to $\Lz(\Ebar)$, and
$P_U$ and $P_V$ commute.
\item If $U\in\Lz(\Ebar)$ is defined over $K'$, then $\overline U$ and
$\overline{E_{K'}/U}$ are semistable of slope zero over $K'$, and the
subspaces of degree zero of $E_{K'}/U$ correspond to the elements of
$\Lz(\Ebar)$ containing $U$.
\item A nonzero element of $\Lz(\Ebar)$ of least dimension, with the induced
structure over a field of definition, is absolutely stable.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) is \Cref{prop:commute} over a common field of definition.  (b) Subspaces of
$U$ are subspaces of $E_{K'}$, so $\overline U$ is semistable of slope zero.  If
$V/U$ is a subspace of $E_{K'}/U$ then $\hdeg V=\hdeg U+\hdeg(V/U)=\hdeg(V/U)$ by
\Cref{lem:basic}(a), which is at most zero, with equality exactly when $V\in
\Lz(\Ebar)$; this holds over every finite extension.  (c) Let $U$ be such an
element, defined over $K'$, and let $X$ be a nonzero proper subspace of $U$
defined over a finite extension of $K'$.  Then $\hdeg X\le0$, and $\hdeg X=0$
would contradict the minimality of $\dim U$.  So $\hmu(X)<0=\hmu(U)$.
\end{proof}

\begin{lemma}\label{lem:filtration}
Let $\Ebar$ be semistable of slope zero.  There are a finite extension $K_1$ of
$K$ and a filtration $0=E_0\subsetneq E_1\subsetneq\cdots\subsetneq E_k=
E\otimes_KK_1$ by elements of $\Lz(\Ebar)$ defined over $K_1$, whose successive
quotients $\overline G_i=\overline{E_i/E_{i-1}}$ are absolutely stable of slope
zero.
\end{lemma}

\begin{proof}
Induction on $\rk E$, for all number fields at once.  Choose a nonzero
$E_1\in\Lz(\Ebar)$ of least dimension; it is absolutely stable by
\Cref{lem:L-basic}(c).  Let $K'$ be a field of definition.  If
$E_1=E\otimes_KK'$, stop.  Otherwise, by \Cref{lem:L-basic}(b),
$\Ebar_{K'}/E_1$ is semistable of slope zero and of smaller rank; apply the
induction hypothesis to it over $K'$ and pull the filtration back.
\end{proof}

We keep the notation of \Cref{lem:filtration} and write $A_i$ for the
orthogonal complement of $E_{i-1,\sigma}$ in $E_{i,\sigma}$, so that
$E_\sigma=\bigoplus_iA_i$ orthogonally, and $A_i$ represents $G_{i,\sigma}$.

\begin{lemma}\label{lem:lattice}
For every $U\in\Lz(\Ebar)$ there is a unique subset $I(U)\subset\{1,\dots,k\}$
with $U_\sigma=\bigoplus_{i\in I(U)}A_i$.  The map $U\mapsto I(U)$ is injective,
and $I(U+V)=I(U)\cup I(V)$ and $I(U\cap V)=I(U)\cap I(V)$.  In particular
$\Lz(\Ebar)$ is a finite distributive lattice.
\end{lemma}

\begin{proof}
Work over a finite extension containing $K_1$ and a field of definition of
$U$.  By \Cref{lem:L-basic}(a), $P_U$ commutes with every $P_{E_i}$, hence with
every $P_{A_i}=P_{E_i}-P_{E_{i-1}}$; these are orthogonal projections summing to
one, so $U_\sigma=\bigoplus_i(U_\sigma\cap A_i)$.  Fix $i$.  The subspaces
$X=U\cap E_i$ and $Y=U\cap E_{i-1}$ lie in $\Lz(\Ebar)$, so $X/Y$ has degree
zero.  The natural map $X/Y\to E_i/E_{i-1}=G_i$ is injective and has norm at
most one at every place; by \Cref{lem:basic}(b) its image $Z$ has $\hdeg Z\ge0$.
Since $\overline G_i$ is stable of slope zero over the current field, $Z=0$ or
$Z=G_i$.  At $\sigma$, $X_\sigma=\bigoplus_{i'\le i}(U_\sigma\cap A_{i'})$ and
$Y_\sigma=\bigoplus_{i'<i}(U_\sigma\cap A_{i'})$, and realizing $G_{i,\sigma}$
as $A_i$, the image $Z_\sigma$ is $U_\sigma\cap A_i$.  Hence $U_\sigma\cap A_i$
is $0$ or $A_i$, which gives $I(U)$.  It is unique because the $A_i$ are
nonzero and orthogonal, and $U\mapsto I(U)$ is injective because $U$ is
determined by $U_\sigma$.  Finally $(U+V)_\sigma=U_\sigma+V_\sigma$ and
$(U\cap V)_\sigma=U_\sigma\cap V_\sigma$, which correspond to the union and the
intersection of the index sets.  A family of subsets of a finite set closed
under unions and intersections is a finite distributive lattice.
\end{proof}

\begin{theorem}\label{thm:rect}
Let $\Ebar$ and $\Fbar$ be semistable Hermitian vector bundles of slope zero over
$\operatorname{Spec}\OK$.  Then
\[
  \Lz(\Ebar\otimes\Fbar)=\Bigl\{\,\sum_{\ell=1}^NU_\ell\otimes V_\ell\;:\;
  N\ge0,\ U_\ell\in\Lz(\Ebar),\ V_\ell\in\Lz(\Fbar)\Bigr\}.
\]
\end{theorem}

\begin{proof}
By \Cref{thm:CY}, $\Ebar\otimes\Fbar$ is semistable of slope zero, so
$\Lz(\Ebar\otimes\Fbar)$ is defined.  If $U\in\Lz(\Ebar)$ and $V\in\Lz(\Fbar)$, then
$\hdeg(U\otimes V)=\dim V\cdot\hdeg U+\dim U\cdot\hdeg V=0$ by
\Cref{lem:tensor}(i), (iii); since $\Lz(\Ebar\otimes\Fbar)$ is closed under sums
(\Cref{lem:L-basic}(a)), every finite sum of such products belongs to it.

Conversely, let $W\in\Lz(\Ebar\otimes\Fbar)$.  Choose filtrations $(E_i)_{i\le k}$
of $E$ and $(F_j)_{j\le l}$ of $F$ as in \Cref{lem:filtration}, with absolutely
stable graded pieces $\overline G_i$ and $\overline H_j$ of slope zero, and
orthogonal complements $A_i$ and $B_j$ at $\sigma$.  Work over a finite
extension $K'$ containing the fields of definition of all of these and of $W$.

\emph{Step 1: $W_\sigma$ is a sum of blocks.}  The subspaces $E_i\otimes F$ and
$E\otimes F_j$ have degree zero by \Cref{lem:tensor}(i), (iii), so by
\Cref{lem:L-basic}(a) the projection $P_W$ commutes with $P_{E_i}\otimes1$ and
with $1\otimes P_{F_j}$, hence with the mutually orthogonal projections
$P_{A_i}\otimes P_{B_j}$, which sum to one.  So
$W_\sigma=\bigoplus_{i,j}W_{ij}$ with $W_{ij}=W_\sigma\cap(A_i\otimes B_j)$.

\emph{Step 2: each block is empty or full.}  Fix $(i,j)$ and put
$S_{ij}=E_{i-1}\otimes F_j+E_i\otimes F_{j-1}$.  The subspaces
$X=W\cap(E_i\otimes F_j)$ and $Y=W\cap S_{ij}$ belong to $\Lz(\Ebar\otimes\Fbar)$,
so $X/Y$ has degree zero.  The natural map $X/Y\to(E_i\otimes F_j)/S_{ij}$ is
injective and has norm at most one at every place, and its target is isometric
to $\overline G_i\otimes\overline H_j$ by \Cref{lem:tensor}(ii).  Its image $Z$
therefore has $\hdeg Z\ge0$.  By \Cref{thm:abs}, $\overline G_i\otimes\overline H_j$
is absolutely stable of slope zero, so $Z=0$ or $Z=G_i\otimes H_j$.  At
$\sigma$, by Step~1, $X_\sigma$ and $Y_\sigma$ are the sums of the blocks
$W_{i'j'}$ with $i'\le i$, $j'\le j$, respectively with in addition
$(i',j')\ne(i,j)$, and $Z_\sigma$ is identified with $W_{ij}$ inside
$A_i\otimes B_j$.  So $W_{ij}\in\{0,A_i\otimes B_j\}$.  Let $S$ be the set of
pairs $(i,j)$ with $W_{ij}\ne0$, so that
$W_\sigma=\bigoplus_{(i,j)\in S}A_i\otimes B_j$.

\emph{Step 3: columns and rows.}  Fix $j$.  The subspaces
$W\cap(E\otimes F_j)$ and $W\cap(E\otimes F_{j-1})$ belong to
$\Lz(\Ebar\otimes\Fbar)$, so their quotient has degree zero, and it maps injectively
and with norm at most one into $(E\otimes F_j)/(E\otimes F_{j-1})$, which is
isometric to $\Ebar\otimes\overline H_j$.  The image $Z_j$ has $\hdeg Z_j\ge0$,
and $\Ebar\otimes\overline H_j$ is semistable of slope zero by \Cref{thm:CY}, so
$\hdeg Z_j=0$.  At $\sigma$, $Z_{j,\sigma}=\bigl(\bigoplus_{i:(i,j)\in S}A_i\bigr)
\otimes B_j$.  Choose a nonzero linear form $\lambda$ on $H_j$ defined over
$K'$; then $U_j=(1\otimes\lambda)(Z_j)$ is a subspace of $E\otimes_KK'$ with
$U_{j,\sigma}=\bigoplus_{i:(i,j)\in S}A_i$, and $Z_j=U_j\otimes H_j$ because
the two subspaces have the same image at $\sigma$.  By \Cref{lem:tensor}(i),
(iii), $0=\hdeg Z_j=\dim H_j\cdot\hdeg U_j$, so $U_j\in\Lz(\Ebar)$ and the column
$C_j=\{i:(i,j)\in S\}$ equals $I(U_j)$.  In the same way each row
$R_i=\{j:(i,j)\in S\}$ is of the form $I(V)$ for some $V\in\Lz(\Fbar)$.

\emph{Step 4: rectangles.}  Let $\mathcal I_E$ and $\mathcal I_F$ be the
families of subsets $I(U)$, $U\in\Lz(\Ebar)$, and $I(V)$, $V\in\Lz(\Fbar)$.  By
\Cref{lem:lattice} they are closed under unions and intersections and contain
the whole index sets, so every $i$ lies in a smallest member $\langle
i\rangle$ of $\mathcal I_E$, and every $j$ in a smallest member $\langle
j\rangle$ of $\mathcal I_F$.  Let $(i,j)\in S$.  The row $R_i$ belongs to
$\mathcal I_F$ and contains $j$, so $\langle j\rangle\subset R_i$; and for each
$j'\in\langle j\rangle$ the column $C_{j'}$ belongs to $\mathcal I_E$ and contains
$i$, so $\langle i\rangle\subset C_{j'}$.  Hence $\langle i\rangle\times\langle
j\rangle\subset S$, and $S$ is the union of the rectangles $\langle
i\rangle\times\langle j\rangle$ over $(i,j)\in S$.  Let $U_{\langle i\rangle}\in
\Lz(\Ebar)$ and $V_{\langle j\rangle}\in\Lz(\Fbar)$ be the elements with these index
sets.  The subspaces $W$ and $\sum_{(i,j)\in S}U_{\langle i\rangle}\otimes
V_{\langle j\rangle}$ have the same image at $\sigma$, so they are equal.
\end{proof}

\begin{corollary}\label{cor:galois}
Let $\Ebar$ and $\Fbar$ be stable Hermitian vector bundles over
$\operatorname{Spec}\OK$, and let $G_K=\operatorname{Gal}(\Qbar/K)$.
\begin{enumerate}[label=(\alph*)]
\item Let $M_1,\dots,M_k$ be the minimal nonzero elements of $\Lz(\Ebar)$, after
normalizing $\hmu(\Ebar)=0$.  Over a finite Galois extension $K'$ of $K$
containing their fields of definition, $E\otimes_KK'=M_1\oplus\cdots\oplus M_k$,
the summands are orthogonal at every archimedean place, the lattice is the
direct sum $\bigoplus_a(L_{E_{K'}}\cap M_a)$, each $\overline M_a$ is absolutely
stable, and $G_K$ permutes $M_1,\dots,M_k$ transitively.  The same holds for
$\Fbar$, with summands $N_1,\dots,N_l$.
\item $\Ebar\otimes\Fbar$ is stable over $K$ if and only if $G_K$ acts
transitively on the set of pairs $\{(M_a,N_b)\}$.
\end{enumerate}
\end{corollary}

\begin{proof}
Normalize both slopes to zero.  By \Cref{lem:basechange}, $\Ebar$ and $\Fbar$ are
semistable over every finite extension.

(a) $\Lz(\Ebar)$ is finite by \Cref{lem:lattice}, so it has minimal nonzero
elements.  For distinct minimal $M_a,M_{a'}$, the intersection lies in
$\Lz(\Ebar)$ and is properly contained in each, so it is zero, and
$P_{M_a}P_{M_{a'}}=P_{M_a\cap M_{a'}}=0$ by \Cref{prop:commute}(c).  The $M_a$
are pairwise orthogonal at $\sigma$, hence at every archimedean place (apply
the same argument with any embedding), so their sum is direct.  Each
$\overline M_a$ is absolutely stable: a nonzero proper subspace defined over a
finite extension has degree at most zero, and degree zero would contradict
minimality.  An element $g\in G_K$ maps a subspace defined over $K''$ to one
defined over $g(K'')$ and, as in the proof of \Cref{lem:basechange} applied
to a finite Galois extension of $K$ containing $K''$ and $g(K'')$, preserves
degrees; so $G_K$ permutes the $M_a$.  The sum of the $M_a$ in one $G_K$-orbit is
$G_K$-stable and belongs to $\Lz(\Ebar)$, so by Galois descent it is $U\otimes_K
\Qbar$ for a $K$-subspace $U$ of degree zero; since $\Ebar$ is stable over $K$
and $U\ne0$, $U=E$.  If there were a second orbit, its members would be
orthogonal at $\sigma$ to the whole of $E_\sigma$, which is absurd.  So the
action is transitive and $E\otimes_KK'=\bigoplus_aM_a$.  The lattice splits by
\Cref{prop:commute}(b), applied successively to $M_1+\cdots+M_{t-1}$ and $M_t$,
which both lie in $\Lz(\Ebar)$ and meet in zero.

(b) For $U\in\Lz(\Ebar)$, the projection $P_U$ commutes with every $P_{M_a}$, so
$U_\sigma=\bigoplus_a(U_\sigma\cap M_{a,\sigma})$, and $U\cap M_a\in\Lz(\Ebar)$ is
$0$ or $M_a$ by minimality.  So $\Lz(\Ebar)$ consists of the sums of subsets of
the $M_a$, and likewise for $\Fbar$.  By \Cref{thm:rect},
$\Lz(\Ebar\otimes\Fbar)$ consists of the subspaces $W_T=\sum_{(a,b)\in T}M_a\otimes
N_b$ for subsets $T$ of the set of pairs, and $T$ is determined by $W_T$
because the $M_a\otimes N_b$ are nonzero and orthogonal at $\sigma$.  For $g\in
G_K$ we have $g(W_T)=W_{gT}$ for the diagonal action.  By \Cref{thm:CY},
$\Ebar\otimes\Fbar$ is semistable of slope zero over $K$, so it fails to be stable
exactly when it has a nonzero proper $K$-subspace of degree zero.  By Galois
descent such subspaces correspond to the nonempty proper $G_K$-stable sets
$T$, which exist exactly when the action on pairs is not transitive.
\end{proof}

\Cref{cor:galois}(b) with $k=l=1$, applied over every finite extension,
recovers \Cref{thm:abs}, which its proof uses.

\begin{remark}\label{rem:pullagurla}
Suppose that $k=l=2$ and that both pairs of summands are exchanged by the
nontrivial automorphism of a quadratic extension $K'/K$, so that $G_K$ acts on
the four pairs with the two orbits $\{(1,1),(2,2)\}$ and $\{(1,2),(2,1)\}$.  By
\Cref{cor:galois}, $\Ebar\otimes\Fbar$ is then not stable over $K$: it is the direct
sum, orthogonal at the archimedean places and lattice-direct at the finite
places, of the descents $W_1$ and $W_2$ of $M_1\otimes
N_1+M_2\otimes N_2$ and of $M_1\otimes N_2+M_2\otimes N_1$.  Neither $W_1$ nor
$W_2$ is of the form $U\otimes V$ with $U$ and $V$ defined over $K$, since
$\Ebar$ and $\Fbar$ have no nonzero proper $K$-subspaces of slope
$\hmu(\Ebar)$ and $\hmu(\Fbar)$; over $\Qbar$ each is a sum of two products, as
\Cref{thm:rect} requires.  Pullagurla describes splittings of a stable tensor
product into two such pieces, when both factors split over a common unramified
quadratic extension~\cite[Theorem~3]{Pullagurla}.
\end{remark}

\section{Rigidity}
\label{sec:claims}

Theorem~D of the introduction describes the subspaces of
$\Ebar\otimes\Fbar$ of slope exactly zero.  In this section the slope
conditions are relaxed on both sides, and the factor $\Fbar$ is arbitrary.

\subsection{Conventions and local facts}
A Hermitian vector bundle $\overline V$ is \emph{nonpositive} if
$\mumax(\overline V)\le0$.  We put $p(\overline V)=\max_{U\subset V}\hdeg U\ge0$, the
maximum over all subspaces, the zero subspace included; it is the sum of the
positive Harder--Narasimhan slopes of $\overline V$ counted with multiplicity.
We use the conventions $\mumax(0)=-\infty$ and $\mumin(0)=+\infty$, and the
rank distance $\dist(U,V)=\dim U+\dim V-2\dim(U\cap V)=\dim(U+V)-\dim(U\cap V)$,
which satisfies the triangle inequality: $\dim(U+W)\le\dim(U+V)+\dim(V+W)-\dim V$,
because $U+W$ lies in $(U+V)+(V+W)$ and $V$ lies in $(U+V)\cap(V+W)$; and
$\dim(U\cap W)\ge\dim(U\cap V)+\dim(V\cap W)-\dim V$, because
$(U\cap V)\cap(V\cap W)$ lies in $U\cap W$ and $(U\cap V)+(V\cap W)$ lies in $V$;
subtracting gives $\dist(U,W)\le\dist(U,V)+\dist(V,W)$.
By \Cref{lem:northcott}(c), applied to $\overline X^\vee$, whose dual is
$\overline X$, we have $\mumin(\overline X^\vee)=-\mumax(\overline X)$; by
\Cref{lem:dualannih}(b), the annihilator $W^\perp\subset X^\vee$ of a subspace
$W$, with the induced structure, is the dual of $\overline{X/W}$.  We also use the
\emph{slope inequality}: a nonzero linear
map $\varphi\colon X\to Y$ of norm at most one at every place satisfies
$\mumin(\overline X)\le\mumax(\overline Y)$, because its image $Z$ receives a
bijection of norm at most one from the nonzero quotient $X/\ker\varphi$, so that
$\mumin(\overline X)\dim Z\le\hdeg Z\le\mumax(\overline Y)\dim Z$
(\Cref{lem:basic}).

\emph{Singular values.}  At an archimedean place the singular values
$s_1(M)\ge s_2(M)\ge\cdots$ of a linear map $M$ are the usual ones.  At a finite
place $v$, for spaces with lattice norms, the elementary divisor theorem gives
bases $(x_k)$ and $(y_k)$ of the two lattices and scalars $c_k$ with $Mx_k=c_ky_k$
for $k\le\rk M$ and $Mx_k=0$ otherwise, $|c_1|_v\ge|c_2|_v\ge\cdots$; we put
$s_k(M)=|c_k|_v$ for $k\le\rk M$ and $s_k(M)=0$ otherwise.  In both cases
$s_k(M)$ is the minimum, over subspaces of codimension $k-1$, of the norm of the
restriction of $M$.
Indeed, take at an archimedean place orthonormal bases $(x_k)$, $(y_k)$ with
$Mx_k=s_k(M)y_k$ (a singular value decomposition), in which the norms are the
$\ell^2$-norms of the coordinates, and at a finite place the bases above, in which
the norms are the maxima of the absolute values of the coordinates.  Then the
restriction of $M$ to the span of $x_k,x_{k+1},\dots$ has norm $s_k(M)$, and every
subspace of codimension $k-1$ contains a nonzero $x=\sum_{i\le k}a_ix_i$, for which
$\|Mx\|\ge s_k(M)\|x\|$ because $s_i(M)\ge s_k(M)$ for $i\le k$.  Therefore
\begin{equation}
  \begin{gathered}
  s_{i+j-1}(M_1+M_2)\le\begin{cases}s_i(M_1)+s_j(M_2)&(v\mid\infty),\\
  \max\bigl(s_i(M_1),s_j(M_2)\bigr)&(v\nmid\infty),\end{cases}
  \\ s_i(M_1M_2M_3)\le\|M_1\|\,s_i(M_2)\,\|M_3\| .
  \end{gathered}
  \label{eq:weyl}
\end{equation}
If $q=\rk M$, then $\prod_{k\le q}s_k(M)=|\det\varphi|_v$ for the isomorphism
$\varphi\colon X/\ker M\to\im M$, with the quotient and induced norms.  Hence, by
\Cref{lem:basic}, for $M$ defined over the base field,
\begin{equation}
  \sum_vn_v\sum_{k\le q}\log s_k(M_v)=\hdeg(X/\ker M)-\hdeg(\im M)
  \ge\bigl(\hdeg X-p(\overline X)\bigr)-p(\overline Y).
  \label{eq:det14}
\end{equation}
For a place $v$ and a map $M$ at $v$ put $I_v(M)=\tfrac12\sum_k\log(1+s_k(M)^2)$
if $v\mid\infty$ and $I_v(M)=\sum_k\log^+s_k(M)$ if $v\nmid\infty$.  We use
the following \emph{graph identity}, which is local.  Let $\overline X_0$ be a
Hermitian vector bundle, $\Gamma$ a subspace of a Hermitian vector bundle
$\overline Z$, and $\varphi\colon X_0\to\Gamma$ an isomorphism defined over the base
field.  Suppose that at each place $v$
there are a decomposition $Z_v=X'_v\oplus Y_v$, orthogonal if $v$ is archimedean
and a direct sum of lattices if $v$ is finite, a map $\iota_v\colon X_{0,v}\to X'_v$
that is an isometry onto its image (for the norms of $\overline X_0$ and
$\overline Z$ at $v$), and a map $M_v\colon X_{0,v}\to Y_v$, with
$\varphi=\iota_v+M_v$ at $v$; the decomposition may depend on $v$.  Then
$|\det\varphi|_v=\exp I_v(M_v)$ at every place: at an archimedean place the Gram
matrix of the images of an orthonormal basis is $1+M_v^*M_v$; at a finite place,
in elementary-divisor bases $(x_k)$, $(y_k)$ for $M_v$ (with $c_k=0$ for
$k>\rk M_v$), the lattice of $\Gamma_v$ is spanned by the vectors
$\iota_vx_k+c_ky_k$ for $|c_k|_v\le1$ and $c_k^{-1}\iota_vx_k+y_k$ for $|c_k|_v>1$.
Hence, by \Cref{lem:basic}(b), $\hdeg X_0-\hdeg\Gamma=\sum_vn_vI_v(M_v)$.

\begin{lemma}\label{lem:angles}
Let $\overline G$ be a Hermitian vector bundle and $U,V\subset G$, and let
$\ell_v=\ell_v(U,V)$ be as in \Cref{lem:supermod}.  Then at every archimedean
place
\[
  \|P_UP_V-P_{U\cap V}\|_{\mathrm{HS}}^2=\Tr(P_UP_V)-\dim(U\cap V)\le2\ell_v .
\]
If $\overline G$ is nonpositive, then
$\sum_{v\mid\infty}n_v\|P_UP_V-P_{U\cap V}\|_{\mathrm{HS},v}^2\le2\sum_vn_v\ell_v
\le2\bigl(-\hdeg U-\hdeg V\bigr)$.
\end{lemma}

\begin{proof}
In the canonical form of the pair (\Cref{lem:twosub}, as in the proof of
\Cref{prop:price}), a plane with
angle $\vartheta$ contributes $\cos^2\vartheta$ to both $\|P_UP_V-P_{U\cap
V}\|_{\mathrm{HS}}^2$ and $\Tr(P_UP_V)-\dim(U\cap V)$, and $\cos^2\vartheta\le-2\log
\sin\vartheta$ because $1-x\le-\log x$.  Sum with $\ell_v=-\sum\log\sin\vartheta_i$;
the finite $\ell_v$ are nonnegative, and \Cref{lem:supermod} gives
$\sum_vn_v\ell_v=\hdeg(U+V)+\hdeg(U\cap V)-\hdeg U-\hdeg V$, where the first two
terms are at most zero because $\overline G$ is nonpositive.
\end{proof}

\subsection{The poset of an object of slope zero}
Let $\Ebar$ be semistable of slope zero.  By \Cref{lem:lattice} and Birkhoff's
representation theorem~\cite{Birkhoff}, $\Lz(\Ebar)$ is isomorphic to the
lattice of down-sets of the finite poset $P=P(\Ebar)$ of its nonzero
join-irreducible elements.
We recall the proof.  Let $\mathcal L$ be a finite distributive lattice, $P$ the
set of its join-irreducible elements (those $j\ne0$ such that $j=a\vee b$ implies
$j\in\{a,b\}$), and $\phi(a)=\{j\in P:j\le a\}$, a down-set of $P$.  Every $a$ is
the join of $\phi(a)$, by induction on the number of elements below $a$: this is
clear if $a=0$ or $a\in P$, and otherwise $a=b\vee c$ with $b,c<a$, so that
$a=\bigvee\phi(b)\vee\bigvee\phi(c)\le\bigvee\phi(a)\le a$.  So $\phi$ is
injective, and $a\le b$ if and only if $\phi(a)\subset\phi(b)$.  For a down-set
$D$ put $a=\bigvee D$.  If $j\in P$ and $j\le a$, then $j=\bigvee_{d\in D}(j\wedge
d)$ by distributivity, so $j=j\wedge d\le d$ for some $d\in D$, by
join-irreducibility and induction on $|D|$, and $j\in D$.  Hence $\phi(a)=D$, and
$\phi$ is an isomorphism of ordered sets, hence of lattices, onto the down-sets
of $P$.
For $i\in P$ we write $D_i\in\Lz(\Ebar)$ for the element itself, $D_i^-$ for the
largest element of $\Lz(\Ebar)$ properly contained in $D_i$, $\overline B_i=
\overline{D_i/D_i^-}$, and $b_i=\dim B_i$, the \emph{weight} of $i$; for a down-set
$J$ we write $E_J=\sum_{i\in J}D_i$, so that $E_{\downarrow i}=D_i$,
$E_{\downarrow i\setminus\{i\}}=D_i^-$, $E_J\cap E_{J'}=E_{J\cap J'}$ and
$E_J+E_{J'}=E_{J\cup J'}$.  All these subspaces are defined over a common finite
extension $K_E$ of $K$.

\begin{lemma}\label{lem:poset}
\begin{enumerate}[label=(\alph*)]
\item Each $\overline B_i$ is absolutely stable of slope zero.
\item (Algebraic splittings.)  Over $K_E$ there are subspaces $A_i\subset D_i$
with $D_i=D_i^-\oplus A_i$, and then $E_J=\bigoplus_{i\in J}A_i$ for every down-set
$J$.
\item (Local splittings.)  At every place $v$ of $K_E$ there are subspaces
$A_{i,v}\subset D_{i,v}$ with $E_{J,v}=\bigoplus_{i\in J}A_{i,v}$ for every
down-set $J$, the sum being orthogonal if $v$ is archimedean and a direct sum of
lattices if $v$ is finite, such that $A_{i,v}\to B_{i,v}$ is an isometry.  These
local splittings need not come from one global splitting.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\overline B_i$ is semistable of slope zero by \Cref{lem:L-basic}(b).  A
nonzero proper subspace of $B_i$ of degree zero, over a finite extension, would
pull back to an element $Z$ of $\Lz(\Ebar)$ with $D_i^-\subsetneq Z\subsetneq D_i$,
which is impossible.  (b) Let $J$ be a down-set and $i$ a maximal element of
$J$, and $J'=J\setminus\{i\}$.  Then $E_J=E_{J'}+D_i$ and $E_{J'}\cap D_i=
E_{J'\cap\downarrow i}=D_i^-$, so $E_J=E_{J'}\oplus A_i$; induct along a linear
extension.  (c) At an archimedean place take $A_{i,v}$ to be the orthogonal
complement of $D_i^-$ in $D_i$.  By \Cref{prop:commute}(c) the projections onto
the $E_J$ commute, so $P_{E_J}=P_{E_{J'}}+P_{D_i}-P_{D_i^-}$ in the situation of
(b), and by induction $P_{E_J}=\sum_{i\in J}P_{A_{i,v}}$; for $J=P$ the sum is the
identity, so the $A_{i,v}$ are pairwise orthogonal.  At a finite place, write
$\Lambda(X)=L_E\cap X$; by \Cref{prop:commute}(b),
$\Lambda(E_J)=\Lambda(E_{J'})+\Lambda(D_i)$ and
$\Lambda(E_{J'})\cap\Lambda(D_i)=\Lambda(D_i^-)$.  Choose a complement $C_{i,v}$ of
$\Lambda(D_i^-)_v$ in $\Lambda(D_i)_v$, which exists because $\Lambda(D_i^-)$ is
saturated, and put $A_{i,v}=C_{i,v}\otimes K_{E,v}$; then by induction
$\Lambda(E_J)_v=\bigoplus_{i\in J}C_{i,v}$, and $C_{i,v}$ maps isomorphically onto
the lattice of $\overline B_i$ at $v$.
\end{proof}

\subsection{Two estimates}

\begin{lemma}[Stable cylinder estimate]\label{lem:cylinder}
Let $\overline B$ be absolutely stable of rank $b$ and slope zero.  There is a
constant $C_B$ such that for every finite extension $K'$ of $K$, every
nonpositive Hermitian vector bundle $\overline G$ over $\operatorname{Spec}
\mathcal O_{K'}$ and every subspace $X\subset B\otimes G$, with
$L=\{y\in G:B\otimes y\subset X\}$ and $\delta=-\hdeg X$,
\[
  \dim X-b\dim L\le C_B\,\delta,\qquad-\hdeg L\le C_B\,\delta .
\]
The constant depends only on $\overline B$.
\end{lemma}

\begin{proof}
If $b=1$, every subspace of $B\otimes G$ is $B\otimes L'$ for a subspace $L'$ of
$G$ (\Cref{lem:tensor}(v)), so $X=B\otimes L$, $\dim X=\dim L$ and $\hdeg X=\hdeg L$.
Let $b\ge2$, put $A=B^{\otimes b}$, of rank $D=b^b$, and $r'=\dim X-bk$ with
$k=\dim L$; note $B\otimes L\subset X$, so $r'\ge0$.  By \Cref{thm:abs} applied
$b-1$ times, $\overline A$ is absolutely stable of slope zero, and by \Cref{thm:CY}
the bundle $\overline A\otimes\overline G$ is nonpositive.

\emph{The intersection of $b$ copies.}  For $1\le i\le b$ let $X_i\subset
A\otimes G$ be the subspace obtained by placing $X$ in the $i$-th factor $B$ of
$A$ and in $G$, all other factors being free; by \Cref{lem:tensor},
$\hdeg X_i=b^{b-1}\hdeg X$.  Put $I_j=X_1\cap\cdots\cap X_j$ and $I=I_b$.  Since
the ambient bundle is nonpositive, \Cref{lem:supermod} gives $\hdeg I_j\ge\hdeg
I_{j-1}+\hdeg X_j$, hence
\begin{equation}
  -\hdeg I_j\le j\,b^{b-1}\delta .
  \label{eq:Ij}
\end{equation}

\emph{The alternating cut.}  Let $R\subset A$ be the kernel of the alternating map
$A\to\Lambda^bB$; it has rank $D-1$ and is a nonzero proper subspace of the
absolutely stable $\overline A$, so $\mumax(\overline R)=-\gamma$ with $\gamma>0$.
By \Cref{lem:basechange} this value does not change over finite extensions; so
$\gamma$ depends only on $\overline B$.
The symmetric group $S_b$ permutes the factors of $A$ and the $X_i$, so $I$ is
$S_b$-stable.  The sign-isotypic part of $A$ is the line $K\omega$ spanned by the
alternating tensor $\omega$ of $B$, and $R$ is the sum of the other isotypic
parts.  Since the contractions of $\omega$ on any $b-1$ of its factors span $B$,
$\omega\otimes y\in X_i$ if and only if $B\otimes y\subset X$; so the sign part of
$I$ is $\omega\otimes L$, and $A\otimes L\subset I$.  Hence the image $I'$ of $I$ in
$A\otimes(G/L)$, which is isometric to $(A\otimes G)/(A\otimes L)$ by
\Cref{lem:tensor}(ii), is $S_b$-stable with zero sign part, so
$I'\subset R\otimes(G/L)$.  Every subspace $Y/L$ of $G/L$ has
$\hdeg(Y/L)=\hdeg Y-\hdeg L\le-\hdeg L$, so $p(\overline{G/L})\le-\hdeg L$.  Filtering
$G/L$ by its Harder--Narasimhan filtration, with quotients $N_c$ of slopes
$\nu_c$, and using $\mumax(\overline R\otimes\overline N_c)=-\gamma+\nu_c$
(\Cref{thm:CY}), we get
$\hdeg I'\le-\gamma\dim I'+(D-1)\,p(\overline{G/L})\le-\gamma\dim I'-(D-1)\hdeg L$.
Since $\hdeg I=D\,\hdeg L+\hdeg I'$ and $\hdeg I\ge-D\delta$ by~\eqref{eq:Ij},
\begin{equation}
  -\hdeg L+\gamma\dim I'\le D\,\delta .
  \label{eq:alt25}
\end{equation}
As $\hdeg L\le0$, this gives $-\hdeg L\le D\delta$ and $\dim I'\le D\delta/\gamma$.

\emph{A lower bound for $\dim I'$.}  Fix an embedding $\sigma$, and write
$P=P_X$, $P_i=P_{X_i}$, $Q_j=P_{I_j}$ and $S=\Tr_BP$.  Writing $P=\sum_{\alpha,\beta}
e_{\alpha\beta}\otimes P_{\alpha\beta}$ with matrix units $e_{\alpha\beta}$ of $B$,
one finds
\begin{equation}
  \Tr(P_1P_2\cdots P_b)=\sum_{\alpha_1,\dots,\alpha_b}\Tr(P_{\alpha_1\alpha_1}\cdots
  P_{\alpha_b\alpha_b})=\Tr(S^b).
  \label{eq:trS}
\end{equation}
Let $X''$ be the orthogonal complement of $B\otimes L$ in $X$; then $X''\subset
B\otimes L^\perp$, because $x\perp B\otimes L$ means that the component of $x$
along $B\otimes L$ vanishes.
So $S=b\,P_L+S'$ with $S'=\Tr_BP_{X''}$ supported on $L^\perp$, $\Tr S'=r'$, and
$\rk S'\le br'$ because every vector of $B\otimes G$ has tensor rank at most $b$.
By the power-mean inequality,
\[
  \Tr(S^b)=b^bk+\Tr(S'^b)\ge Dk+\frac{(\Tr S')^b}{(\rk S')^{b-1}}\ge Dk+\frac{r'}{b^{b-1}}
\]
(trivially if $r'=0$).
Similarly every $X_j$ and every $I_j$ is the orthogonal sum of $A\otimes L$ and a
subspace of $A\otimes L^\perp$ (for $X_j$ by the argument just given for $X$,
applied in the $j$-th factor; for $I_j$ because $A\otimes L\subset I_j$ and an
intersection of subspaces invariant under $P_{A\otimes L}$ is invariant), so all
$P_j$ and $Q_j$ commute with $P_{A\otimes L}$.  With $Q_1=P_1$,
\[
  P_1\cdots P_b-Q_b=\sum_{j=2}^b(Q_{j-1}P_j-Q_j)P_{j+1}\cdots P_b ,
\]
and since $I_j\subset X_j$, $Q_{j-1}P_j-Q_j=(Q_{j-1}-Q_j)P_j$; this term vanishes
on $A\otimes L$ and factors through the projection onto the part of $X_j$
orthogonal to $A\otimes L$, of dimension $b^{b-1}r'$, so it has rank at most
$b^{b-1}r'$.  By \Cref{lem:angles} applied to $I_{j-1}$ and $X_j$ in the
nonpositive $\overline A\otimes\overline G$, and by~\eqref{eq:Ij},
$\sum_{v\mid\infty}n_v\|Q_{j-1}P_j-Q_j\|_{\mathrm{HS},v}^2\le2jb^{b-1}\delta$.
Using $|\Tr T|\le(\rk T)^{1/2}\|T\|_{\mathrm{HS}}$, $\Tr Q_b=\dim I=Dk+\dim I'$,
\eqref{eq:trS}, the average over the archimedean places with weights $n_v$, and
the Cauchy--Schwarz inequality,
\begin{equation}
  \frac{r'}{b^{b-1}}\le\dim I'+C_b\sqrt{r'\delta},\qquad
  C_b=b^{b-1}\sum_{j=2}^b\sqrt{2j}.
  \label{eq:r28}
\end{equation}
With $\dim I'\le D\delta/\gamma$, the inequality $x^2\le b^{b-1}(D\delta/\gamma)+
b^{b-1}C_b\sqrt\delta\,x$ for $x=\sqrt{r'}$ gives
$r'\le\bigl(2b^{2b-2}C_b^2+2b^{b-1}D/\gamma\bigr)\delta$.  Together with
$-\hdeg L\le D\delta$ this proves the lemma.
\end{proof}

\emph{Extensions.}  Let $0\to\overline C\to\overline J\to\overline B\to0$ be an exact
sequence of Hermitian vector bundles over $\operatorname{Spec}\OK$, with the
induced structure on $C$ and the quotient structure on $B$, which has no
algebraic section that is an isometry at every place.  Fix an algebraic section
$s_0$ and, at each place $v$, a section $s_v$ that is an isometry at $v$, and put
$\alpha_v=s_v-s_0\colon B_v\to C_v$; we may take $\alpha_v=0$ at almost all places.

\begin{lemma}[A Liouville-type inequality for extensions]\label{lem:liouville}
There is a constant $C_J$, depending only on the exact sequence and the chosen
sections, with the following property.  Let $K'$ be a finite extension of $K$,
let $\overline L$ and $\overline G$ be Hermitian vector bundles over
$\operatorname{Spec}\mathcal O_{K'}$, let $U\colon L\to G$ be a linear map of norm
at most one at every place, and let $A\colon B\otimes L\to C\otimes G$ be a
linear map.  If $b_0\ge0$ and
\[
  p(\overline G)\le b_0,\qquad p(\overline L)-\hdeg\overline L\le b_0,\qquad
  \sum_vn_v\,I_v(A-\alpha_v\otimes U)\le b_0,
\]
then $\rk U\le C_J\,b_0$.
\end{lemma}

\begin{proof}
For $b\in B$ and $\ell\in C^\vee$ defined over $K$ put
$A_{b,\ell}=(\ell\otimes1)\circ A\circ(b\otimes\cdot)\colon L\to G$ and
$\beta_v=\ell(\alpha_vb)\in K_v$.  Then $A_{b,\ell}-\beta_vU=(\ell\otimes1)\circ
D_v\circ(b\otimes\cdot)$ with $D_v=A-\alpha_v\otimes U$, so by~\eqref{eq:weyl}
\begin{equation}
  s_i(A_{b,\ell}-\beta_vU)\le c_v\,s_i(D_v),\qquad c_v=\|b\|_v\|\ell\|_v,
  \label{eq:compress34}
\end{equation}
and $c_v\le1$ and $|\beta_v|_v\le1$ for almost all $v$ (indeed $\beta_v=0$
there; after the change of $s_0$ in Case~2, $\beta_v=-\ell(\alpha_Kb)$ at these
places, which is integral at almost all of them).  By~\eqref{eq:det14}, every
algebraic $M\colon L\to G$ of rank $q$ satisfies
\begin{equation}
  \sum_vn_v\sum_{k\le q}\log s_k(M_v)\ge-2b_0 .
  \label{eq:lower35}
\end{equation}
Fix bases of $B$ and of $C^\vee$ over $K$.

\emph{Case 1: for some pair $(b,\ell)$ of basis vectors, the tuple
$(\beta_v)_{v\mid\infty}\in K\otimes_\Q\R$ is not the image of an element of $K$.}
For $\eps>0$, Dirichlet's argument in the compact torus $(K\otimes\R)/\OK$ gives
$l\in\Z_{>0}$ and $z\in\OK$ with $|l\beta_v-z|_v<\eps/2$ for all $v\mid\infty$, with
arbitrarily small error.  If $c\in K$ and $\eta_c=\max_{v\mid\infty}|\beta_v-c|_v$,
then $\eta_c>0$, and a pair with $z/l=c$ has error at least $l\eta_c\ge\eta_c$; so
there are two pairs $(l_1,z_1)$, $(l_2,z_2)$ with error less than $\eps/2$ and
$z_1/l_1\ne z_2/l_2$.
Let $M=lA_{b,\ell}-zU$ for one of them, and $q=\rk M$.  At a finite place,
$M=l(A_{b,\ell}-\beta_vU)+(l\beta_v-z)U$ with $|l|_v,|z|_v\le1$, and
\eqref{eq:weyl} and~\eqref{eq:compress34} give
$\sum_{k\le q}\log s_k(M_v)\le q\log\max(1,c_v,|\beta_v|_v)+I_v(D_v)$.  At an
archimedean place, $s_k(M_v)\le|l|c_vs_k(D_v)+\eps/2$, and for fixed $\eps,l,c_v$
there is a finite $C$ with $\log(\eps/2+|l|c_vt)\le\log\eps+C\log(1+t^2)$ for all
$t\ge0$ (the left side minus $\log\eps$ is negative for small $t$ and grows like
$\log t$), so $\sum_{k\le q}\log s_k(M_v)\le q\log\eps+2C\,I_v(D_v)$.  Summing,
\[
  \sum_vn_v\sum_{k\le q}\log s_k(M_v)\le q\kappa+(2C+1)\,b_0,\qquad
  \kappa=\log\eps+\sum_{v\nmid\infty}n_v\log\max(1,c_v,|\beta_v|_v).
\]
Choose $\eps$, depending only on the fixed data, so that $\kappa<0$.  Then
\eqref{eq:lower35} gives $q\le(2C+3)b_0/|\kappa|$ for both pairs.  Since
$l_2M_1-l_1M_2=(l_1z_2-l_2z_1)U$ with a nonzero scalar, $\rk U\le\rk M_1+\rk M_2$.

\emph{Case 2: for every pair of basis vectors the tuple $(\beta_v)_{v\mid\infty}$ comes
from $K$.}  Then there is an algebraic $\alpha_K\colon B\to C$ with
$\alpha_K=\alpha_v$ at every archimedean place.  Replace $s_0$ by $s_0+\alpha_K$
and $A$ by $A-\alpha_K\otimes U$; this does not change $D_v$, and now $\alpha_v=0$
at every archimedean place.  The estimate of Case~1 with $l=1$ and $z=0$ shows
that $\rk A_{b,\ell}\le C'b_0$ for every fixed pair $(b,\ell)$.  The new section
$s_0$ is not an isometry at every place, so it is not integral at some finite
place $v_0$ relative to $s_{v_0}$: there are $b\in B$ and $\ell\in C^\vee$, of norm at
most one at $v_0$, with $|\ell(\alpha_{v_0}b)|_{v_0}>1$, and by approximation we may
take them defined over $K$.  Let $\beta=\ell(\alpha_{v_0}b)$, $q=\rk A_{b,\ell}\le
C'b_0$ and $u=\rk U$.  At a place $w$ of $K'$ over $v_0$, \eqref{eq:weyl} with
$s_{q+1}(A_{b,\ell})=0$ gives $s_k(A_{b,\ell}-\beta U)\ge|\beta|s_{k+q}(U)$, and
by~\eqref{eq:compress34} $s_k(D_w)\ge|\beta|s_{k+q}(U_w)$.  Since $U$ has norm at
most one, all $\log s_k(U_w)\le0$, so
\[
  \sum_{w\mid v_0}n_wI_w(D_w)\ge(u-q)\,n_{v_0}\log|\beta|_{v_0}+\sum_wn_w\sum_{k\le u}
  \log s_k(U_w)\ge(u-q)\,n_{v_0}\log|\beta|_{v_0}-2b_0,
\]
the last step by~\eqref{eq:lower35} for $M=U$.  As all $I_v\ge0$, this gives
$u\le q+3b_0/(n_{v_0}\log|\beta|_{v_0})$.
\end{proof}

The proof gives $C_B$ explicitly in terms of $b$ and $\gamma=-\mumax(\overline R)$,
and $C_J$ in terms of the exact sequence, the sections, the bases fixed in the
proof and the auxiliary choices made in Case~1 or Case~2 (the number $\eps$, the
approximants and the constant $C$ of the archimedean estimate in Case~1; in
Case~2 the place $v_0$, the vectors $b$ and $\ell$ chosen there, the number
$\beta$, and the number $\eps$ and the constant $C$ of the estimate of Case~1
for that pair).  These constants can be very large: with
$a=|l|c_v/\eps$, the inequality $\log(\tfrac12+at)\le C\log(1+t^2)$ at $t=1/a$
gives $C\ge a^2\log\tfrac32$ for the constant of the archimedean estimate in
Case~1.

\subsection{Two-sided rigidity}

An element $\sigma$ of $\operatorname{Gal}(\Qbar/K)$ preserves degrees, as in the
proof of \Cref{lem:basechange}, so it permutes $\Lz(\Ebar)$ and its
join-irreducible elements; we define $\sigma(i)\in P(\Ebar)$ by
$\sigma(D_i)=D_{\sigma(i)}$.

\begin{theorem}\label{thm:A2}
Let $\Ebar$ be semistable of slope zero over $\operatorname{Spec}\OK$.  There is
$\eta_E>0$, depending only on $\Ebar$, with the following property.  Let $K'$ be
a finite extension of $K$, $\Fbar$ a Hermitian vector bundle of any rank over
$\operatorname{Spec}\mathcal O_{K'}$, not necessarily semistable, and $W\subset
E\otimes F$ a subspace such that, for some real number $a$,
\[
  \mumin(\overline W)\ge a-\eta_E\qquad\text{and}\qquad
  \mumax\bigl((E\otimes F)/W\bigr)\le a+\eta_E .
\]
Then, over the compositum $K'K_E$,
\[
  W=\sum_{i\in P(\Ebar)}D_i\otimes K_i
\]
for subspaces $K_i\subset F$ such that $i\le j$ implies $K_j\subset K_i$; if
$\sigma\in\operatorname{Gal}(\Qbar/K')$, then $\sigma(K_i)=K_{\sigma(i)}$.
\end{theorem}

The proof determines $\eta_E$ from the poset $P(\Ebar)$ with its weights, the
dimensions of the $Q_i$, the constants $C_{B_i}$ of \Cref{lem:cylinder}, and the
constants $C_J$ of \Cref{lem:liouville} for the extensions~\eqref{eq:47} with the
sections fixed in the proof.  We do not claim that these can be computed from
$\Ebar$: that would require, for instance, an effective form of
\Cref{lem:northcott}(a) for the maximal slopes in \Cref{lem:cylinder} and a way to
decide which case of the proof of \Cref{lem:liouville} applies.  The constants
can be very large (see the paragraph after \Cref{lem:liouville}), and we give no
value of $\eta_E$.

\begin{proof}
Throughout, $C$ denotes a constant depending only on $\Ebar$ and on fixed
choices made from it (one algebraic splitting $(A_k)$ as in
\Cref{lem:poset}(b), used for every covering relation, the local splittings
of \Cref{lem:poset}(c), and for each covering relation the sections and
approximants of \Cref{lem:liouville}); its
value may change from line to line.  Multiplying the archimedean metrics of
$\Fbar$ by a positive constant shifts all slopes of $E\otimes F$ and its
subquotients by the same amount, so we may assume $a=0$; put $\eps=\eta_E$, to
be chosen at the end.  We work over $K'K_E$; slopes, $\mumin$ and $\mumax$ do not
change (\Cref{lem:basechange}).  Write $P=P(\Ebar)$ and $H=E\otimes F$.  For
$i\in P$ let $\uparrow i=\{k\ge i\}$, so that $P\setminus\uparrow i$ is a down-set,
and put
\[
  K_i=\{y\in F:D_i\otimes y\subset W\},\qquad Q_i=E/E_{P\setminus\uparrow i},\qquad
  R_i=\operatorname{supp}_F\bigl(\im(W\to Q_i\otimes F)\bigr),
\]
where the support $\operatorname{supp}_F(Z)$ of $Z\subset Q\otimes F$ is the
smallest subspace $S$ of $F$ with $Z\subset Q\otimes S$.  Since $D_i\cap
E_{P\setminus\uparrow i}=D_i^-\ne D_i$, the image of $D_i$ in $Q_i$ is nonzero, so
$K_i\subset R_i$.  If $i\le j$ then $D_i\subset D_j$ and $Q_j$ is a quotient of
$Q_i$, so $K_j\subset K_i$ and $R_j\subset R_i$.  Put
\[
  H_-=\sum_iD_i\otimes K_i,\qquad H_+=\sum_iD_i\otimes R_i,\qquad G_i=R_i/K_i,
  \qquad M=H_+/H_-,\qquad W'=W/H_-,
\]
with the induced and quotient structures.  In an algebraic splitting
(\Cref{lem:poset}(b)), $D_i=\bigoplus_{k\le i}A_k$ and, the $R_i$ and $K_i$ being
decreasing, $H_+=\bigoplus_iA_i\otimes R_i$ and $H_-=\bigoplus_iA_i\otimes K_i$.
Since $Q_i\cong\bigoplus_{k\in\uparrow i}A_k$, the $A_i$-component of every $w\in W$
lies in $A_i\otimes R_i$; hence $H_-\subset W\subset H_+$, and
$s=\dim M=\sum_ib_i\dim G_i$.  We shall show $s=0$.

\emph{Claim 1: if $G_i\ne0$, then $-\eps\le\mumin(\overline G_i)\le\mumax(\overline
G_i)\le\eps$.}  The bundle $\overline Q_i$ is semistable of slope zero
(\Cref{lem:L-basic}(b)).  Let $\overline N$ be the last Harder--Narasimhan quotient of
$\overline R_i$.  The map $W\to Q_i\otimes R_i\to Q_i\otimes N$ has norm at most
one at every place and is nonzero, because the support of the image of $W$ is
all of $R_i$; by the slope inequality and \Cref{thm:CY},
$-\eps\le\mumin(\overline W)\le\mumax(\overline Q_i\otimes\overline N)=\hmu(\overline
N)=\mumin(\overline R_i)$.  Dually, $W^\perp\subset E^\vee\otimes F^\vee$ is the dual of
$\overline{H/W}$ (\Cref{lem:dualannih}), so $\mumin(\overline{W^\perp})\ge-\eps$
(\Cref{lem:northcott}(c)); its image under the
restriction $E^\vee\otimes F^\vee\to D_i^\vee\otimes F^\vee$ has $F^\vee$-support the
annihilator $K_i^\perp$ of $K_i$, because $y\in K_i$ if and only if every element of
$W^\perp$ vanishes on $D_i\otimes y$; and $\overline D_i^\vee$ is semistable of slope
zero.  The same argument gives $\mumin(\overline{K_i^\perp})\ge-\eps$, that is,
$\mumax(\overline{F/K_i})\le\eps$.  As $G_i$ is a quotient of $R_i$ and a subspace of
$F/K_i$, Claim~1 follows.

\emph{Claim 2: the interval $M$.}  For a down-set $J\subset P$ put
$M_J=\bigl((H_+\cap(E_J\otimes F))+H_-\bigr)/H_-\subset M$.  At each place $v$, the
local splitting of \Cref{lem:poset}(c) gives, by the same computation as for the
algebraic splitting, $H_{+,v}=\bigoplus_iA_{i,v}\otimes R_i$,
$H_{-,v}=\bigoplus_iA_{i,v}\otimes K_i$, and hence an isometry at $v$ of $M_{J,v}$
with $\bigoplus_{i\in J}B_{i,v}\otimes G_{i,v}$.  Globally, if $i$ is maximal in a
down-set $J$ and $J'=J\setminus\{i\}$, the algebraic map $D_i\otimes R_i\to
M_J/M_{J'}$ vanishes on $D_i^-\otimes R_i$ and on $D_i\otimes K_i$, and the induced
map $\overline B_i\otimes\overline G_i\to\overline{M_J/M_{J'}}$ is an isometry at
every place by the local computation.  Thus $M_J$ is filtered, along any linear
extension of $J$, with graded pieces canonically isometric to $\overline
B_i\otimes\overline G_i$.  The argument does not use a global isometry of $M_J$
with $\bigoplus_{i\in J}\overline B_i\otimes\overline G_i$: the local splittings
need not come from one global splitting (\Cref{lem:poset}(c)), and a priori $M_J$
is only an iterated extension.  Beyond this paragraph, the local splittings are
used only through three local statements, named below.  Moreover
$M_J\cap M_{J'}=M_{J\cap J'}$ and $M_J+M_{J'}=M_{J\cup J'}$.
By Claim~1 and \Cref{thm:CY}, $\mumax(\overline B_i\otimes\overline G_i)=
\mumax(\overline G_i)\le\eps$ and $\mumin(\overline B_i\otimes\overline G_i)=
\mumin(\overline G_i)\ge-\eps$, so every Harder--Narasimhan slope of every
$\overline{M_J/M_{J'}}$, $J'\subset J$, lies in $[-\eps,\eps]$.  Also
\begin{equation}
  \mumin(\overline{W'})\ge-\eps,\qquad\mumax(\overline{M/W'})\le\eps,
  \label{eq:41}
\end{equation}
since $W'$ is a quotient of $\overline W$ and $M/W'=H_+/W$ is a subspace of $H/W$.
Put $\delta=\eps s$ and, for a down-set $J$, $r(J)=\dim(W'\cap M_J)$.  Then
$\hdeg W'\ge-\eps\dim W'\ge-\delta$; the image of $W'$ in $M/M_J$ has degree at most
$\delta$ and receives a bijection of norm at most one from $W'/(W'\cap M_J)$; so
$\hdeg(W'\cap M_J)\ge-2\delta$, while $\hdeg(W'\cap M_J)\le\delta$.  By
\Cref{lem:supermod} the total local loss of $W'/(W'\cap M_J)\to(W'+M_J)/M_J$ is at
most $3\delta$.  The first assertion of \Cref{lem:angles}, which is local and
needs no hypothesis on the ambient bundle, applied at each archimedean place,
together with the nonnegativity of the finite local losses, gives
\[
  0\le\sum_{v\mid\infty}n_v\Tr(P_{W',v}P_{M_J,v})-r(J)\le6\delta .
\]
At each archimedean place $J\mapsto P_{M_J,v}$ is modular, by the local orthogonal
block decomposition (the first local use), while $r$ is supermodular, as
$W'\cap M_{J\cup J'}\supset(W'\cap M_J)+(W'\cap M_{J'})$ and
$W'\cap M_{J\cap J'}=(W'\cap M_J)\cap(W'\cap M_{J'})$.  Hence
\begin{equation}
  0\le r(J\cup J')+r(J\cap J')-r(J)-r(J')\le12\delta .
  \label{eq:44}
\end{equation}

\emph{Claim 3: for every $i\in P$, the image $X_i$ of $W'\cap M_{\downarrow i}$ in
$M_{\downarrow i}/M_{\downarrow i\setminus\{i\}}\cong\overline B_i\otimes\overline G_i$
has $\dim X_i\le C\delta$.}  First, $\hdeg X_i\ge-2\delta-\delta=-3\delta$.  Let
$L_i=\{y\in G_i:B_i\otimes y\subset X_i\}$.  Apply \Cref{lem:cylinder} to
$\overline B_i$ (absolutely stable by \Cref{lem:poset}(a)) and to $\overline G_i$
with its archimedean metrics rescaled so that all slopes drop by $\eps$, which
makes it nonpositive; the deficit of $X_i$ becomes at most
$3\delta+\eps\dim X_i\le4\delta$.  This gives
\begin{equation}
  \dim X_i-b_i\dim L_i\le C\delta,\qquad-\hdeg L_i\le C\delta .
  \label{eq:45}
\end{equation}
Note also that $p\le\eps\cdot\dim\le\delta$ for every subspace of a $G_i$ or of an
interval of $M$.  It therefore suffices to show $\dim L_i\le C\delta$, which we do
by induction over $P$.

If $i$ is minimal, then $D_i=B_i$ and $M_{\downarrow i}=(D_i\otimes R_i+H_-)/H_-$.
If $B_i\otimes\bar y\subset X_i$ with $\bar y\in G_i$ lifted to $y\in R_i$, then
$D_i\otimes y\subset W+H_-=W$, so $y\in K_i$ and $\bar y=0$.  So $L_i=0$.

Now let $i$ be arbitrary and assume the claim for all $k<i$.  Let $j$ be covered
by $i$, and put $I=\downarrow i$, $I^-=I\setminus\{i\}$, $J=I^-\setminus\{j\}$, a
down-set.  The exact sequence
\begin{equation}
  0\to\overline B_j\to\overline{D_i/E_J}\to\overline B_i\to0
  \label{eq:47}
\end{equation}
has no algebraic section that is an isometry at every place, over any finite
extension: the preimage $Z$ of the image of such a section would satisfy
$E_J\subset Z\subsetneq D_i$, $\hdeg Z=\hdeg E_J+\hdeg B_i=0$ and $Z\not\subset
D_i^-$, which is impossible.  With the algebraic splitting $(A_k)$ fixed at the
start of the proof, we fix, once for all and depending only on $\Ebar$, the
algebraic section
$s_0$ of~\eqref{eq:47} with image $(A_i+E_J)/E_J$, and as $s_v$ the local
isometric section with image $(A_{i,v}+E_{J,v})/E_{J,v}$, and put
$\alpha_v=s_v-s_0$.  Here, with $\Lambda(X)=L_E\cap X$ as in the proof of
\Cref{lem:poset}(c), the lattice $\Lambda(D_k)$ contains
$\Lambda(D_k^-)\oplus\Lambda(A_k)$ with finite index for every $k$; so we may, and
do, assume that the local splittings fixed at the start of the proof were chosen
with $C_{k,v}=\Lambda(A_k)_v$ in that proof, that is, $A_{k,v}=A_k\otimes
K_{E,v}$, at all but finitely many finite places $v$.  At these places
$s_v=s_0$, so $\alpha_v=0$ at almost all places, as in the setting of
\Cref{lem:liouville}.  The
interval $M_I/M_J$ is an extension of $\overline B_i\otimes\overline G_i$ by
$\overline B_j\otimes\overline G_j$.  Let $T_{ji}\colon G_i\to G_j$ be induced by
$R_i\subset R_j$ and $K_i\subset K_j$; it has norm at most one at every place.
The map $\sigma_0(b\otimes\bar y)=$ class of $\tilde s_0(b)\otimes y$, for lifts
$\tilde s_0(b)\in D_i$ of $s_0(b)$ and $y\in R_i$ of $\bar y$, is a well-defined
algebraic section of $M_I/M_J\to\overline B_i\otimes\overline G_i$: changing $y$ by
$K_i$ changes it by an element of $H_-$, and changing $\tilde s_0(b)$ by $E_J$
changes it by an element of $E_J\otimes R_i\subset H_+\cap(E_J\otimes F)$.  At a
place $v$, the same formula with $s_v$, a lift in $A_{i,v}$ and any lift $y$ of
$\bar y$ gives a section $\sigma_v$ that is an isometry at $v$ (the second local
use), and
\begin{equation}
  \sigma_v-\sigma_0=\alpha_v\otimes T_{ji}
  \label{eq:48}
\end{equation}
as maps $B_i\otimes G_i\to B_j\otimes G_j$, with the fixed $\alpha_v$ of~\eqref{eq:47}.
Indeed $\tilde s_v(b)-\tilde s_0(b)$ lies in $D_i^-=E_J+D_j$ and represents
$\alpha_v(b)$ in $D_i^-/E_J\cong B_j$; its part in $E_J$ contributes an element of
$M_J$, and its part in $D_j$ contributes the class of $\alpha_v(b)\otimes T_{ji}(\bar
y)$ in $M_{I^-}/M_J\cong B_j\otimes G_j$, since $y\in R_i\subset R_j$.

Let $Y$ be the image of $W'\cap M_I$ in $M_I/M_J$; then $\hdeg Y\ge-3\delta$, and
the image of $Y$ in $B_i\otimes G_i$ is $X_i$.  Its intersection $X$ with
$B_j\otimes G_j$ is $(W'\cap M_{I^-})/(W'\cap M_J)$, so $\hdeg X\ge-3\delta$, and
by~\eqref{eq:44} for the down-sets $J$ and $\downarrow j$, whose union is $I^-$
and whose intersection is $\downarrow j\setminus\{j\}$,
$\dim X=r(I^-)-r(J)\le\dim X_j+12\delta\le C\delta$ by the induction hypothesis.
The support $S_j\subset G_j$ of $X$ has $\dim S_j\le b_j\dim X\le C\delta$; it is the
image of the contraction $B_j^\vee\otimes X\to G_j$, which has norm at most
$\sqrt{b_j}$ at archimedean places and at most one at finite places, and the
source has degree at least $-3b_j\delta$ and $p$ at most $b_j\delta$;
by~\eqref{eq:det14}, $\hdeg S_j\ge-C\delta$.  Hence $p(\overline{G_j/S_j})\le
p(\overline G_j)-\hdeg S_j\le C\delta$.

Let $Y_1\subset Y$ be the inverse image of $B_i\otimes L_i\subset X_i$.  In the
quotient $\widetilde M$ of $M_I/M_J$ by $B_j\otimes S_j$, which is an extension of
$\overline B_i\otimes\overline G_i$ by $\overline B_j\otimes\overline{G_j/S_j}$, the image
$\Gamma$ of $Y_1$ meets $B_j\otimes(G_j/S_j)$ in zero, because $Y_1\cap(B_j\otimes
G_j)=X\subset B_j\otimes S_j$.  So $\Gamma$ is the graph, relative to $\sigma_0$, of an
algebraic map $A\colon B_i\otimes L_i\to B_j\otimes(G_j/S_j)$, and by~\eqref{eq:48},
relative to $\sigma_v$, the graph of
\[
  D_v=A-\alpha_v\otimes U,\qquad U\colon L_i\to G_j/S_j\ \text{induced by }T_{ji},
\]
a map of norm at most one.  The inverse of the projection $\Gamma\to B_i\otimes
L_i$ is $\sigma_0+A$, and at each place $v$ it equals $\sigma_v+D_v$.  Here
$\sigma_v$ is an isometry at $v$ from $\overline B_i\otimes\overline L_i$ into
$\sigma_v(B_i\otimes G_i)$, which is a complement of $B_j\otimes(G_j/S_j)$ in
$\widetilde M$, orthogonal (lattice-direct) at $v$ because $\sigma_v$ is an isometric
section at $v$; and $D_v$ takes values in $B_j\otimes(G_j/S_j)$.  The graph identity of \Cref{sec:claims}
therefore gives $\hdeg(B_i\otimes L_i)-\hdeg\Gamma=\sum_vn_vI_v(D_v)$.  Now
$\hdeg(B_i\otimes L_i)\le\delta$.  The map $Y_1/X\to\Gamma$ is a bijection of norm
at most one, so $\hdeg\Gamma\ge\hdeg Y_1-\hdeg X\ge\hdeg Y_1-\delta$.  And $Y/Y_1$
maps injectively with norm at most one into $\overline B_i\otimes\overline{G_i/L_i}$,
whose $p$ is at most $b_i\,p(\overline{G_i/L_i})\le b_i(p(\overline G_i)-\hdeg L_i)\le
C\delta$ by \Cref{thm:CY} and~\eqref{eq:45}; so $\hdeg Y_1\ge\hdeg Y-C\delta\ge
-C\delta$.  Hence $\sum_vn_vI_v(D_v)\le C\delta$.
Also $p(\overline{G_j/S_j})\le C\delta$ and $p(\overline L_i)-\hdeg L_i\le C\delta$.
\Cref{lem:liouville}, for the extension~\eqref{eq:47} over $K_E$ with the fixed
sections, gives $\rk U\le C\delta$, hence
\[
  \rk\bigl(T_{ji}|_{L_i}\bigr)\le\rk U+\dim S_j\le C\delta .
\]
Let $L_i^0$ be the intersection of the kernels of $T_{ji}|_{L_i}$ over the
elements $j$ covered by $i$.  It has codimension at most $C\delta$ in $L_i$, and
$\hdeg L_i^0\ge-C\delta$ by~\eqref{eq:det14} applied to the joint map $L_i\to
\bigoplus_jG_j$, which has norm at most $\sqrt{\#\{j\}}$ at archimedean places and
at most one at finite places, rank at most $C\delta$, and a target with $p\le
C\delta$.

If $\bar y\in L_i^0$ and $y\in R_i$ lifts it, then $y\in K_j$ for every $j$ covered
by $i$, and since $D_i^-=\sum_{j}D_j$ over these $j$, $D_i^-\otimes y\subset H_-$.
So $\lambda(b\otimes\bar y)=$ class of $x\otimes y$, for $x\in D_i$ lifting $b\in
B_i$, is a well-defined algebraic map $B_i\otimes L_i^0\to M_I$ lifting the
inclusion into $B_i\otimes G_i$; at each place, choosing $x\in A_{i,v}$ and $y$
orthogonal (or lattice-complementary) to $K_i$ shows that it is an isometry onto a
subspace orthogonal (lattice-complementary) to $M_{I^-}$ (the third local use).
Let $Z=\{z\in W'\cap M_I:\ \text{the image of }z\text{ in }B_i\otimes G_i\text{ lies in }
B_i\otimes L_i^0\}$.  Then $Z\cap M_{I^-}=W'\cap M_{I^-}$, and $Z/(W'\cap M_{I^-})$
is the graph over $B_i\otimes L_i^0$, relative to $\lambda$, of an algebraic map
\[
  N\colon B_i\otimes L_i^0\to\mathcal T:=M_{I^-}/(W'\cap M_{I^-}).
\]
As before, $\sum_vn_vI_v(N_v)=\hdeg(B_i\otimes L_i^0)-\hdeg(Z/(W'\cap M_{I^-}))\le
C\delta$, using $\hdeg Z\ge\hdeg(W'\cap M_I)-b_i\,p(\overline{G_i/L_i^0})$ and
$p(\overline{G_i/L_i^0})\le p(\overline G_i)-\hdeg L_i^0\le C\delta$.  On the other
hand $\mathcal T$ maps injectively with norm at most one into $M/W'$, so
$p(\mathcal T)\le\delta$ by~\eqref{eq:41}, and~\eqref{eq:det14} gives
$\sum_vn_v\sum_{k\le u}\log s_k(N_v)\ge\hdeg(B_i\otimes L_i^0)-\delta-\delta\ge-C\delta$,
where $u=\rk N$.  Since $\tfrac12\log(1+s^2)\ge\tfrac12\log2+\tfrac12\log s$ and
$\log^+s\ge\tfrac12\log s$,
\[
  C\delta\ge\sum_vn_vI_v(N_v)\ge\frac u2\log2+\frac12\sum_vn_v\sum_{k\le u}\log s_k(N_v)
  \ge\frac u2\log2-C\delta,
\]
so $u\le C\delta$.  For a basis $e_1,\dots,e_{b_i}$ of $B_i$, the maps
$\bar y\mapsto N(e_m\otimes\bar y)$ have rank at most $u$, so their common kernel
$L_i^{00}$ has codimension at most $b_iu$ in $L_i^0$.  If $\bar y\in L_i^{00}$,
then $\lambda(e_m\otimes\bar y)\in W'$ for every $m$, that is, $x_m\otimes y\in W$
for lifts $x_m$ of the $e_m$; together with $D_i^-\otimes y\subset H_-\subset W$
this gives $D_i\otimes y\subset W$, so $y\in K_i$ and $\bar y=0$.  Hence
$L_i^{00}=0$ and $\dim L_i\le C\delta$, and by~\eqref{eq:45}, $\dim X_i\le
C\delta$.  This completes the induction.

\emph{Claim 4: $s=0$.}  Let $i_1,\dots,i_m$ be a linear extension of $P$ and
$J_k=\{i_1,\dots,i_k\}$.  By~\eqref{eq:44} for $J_{k-1}$ and $\downarrow i_k$,
$r(J_k)-r(J_{k-1})\le\dim X_{i_k}+12\delta$, so
\[
  \dim W'=r(J_m)\le\sum_i\dim X_i+12|P|\delta\le C'\delta .
\]
Conversely, the map $W\to Q_i\otimes(F/K_i)$ vanishes on $H_-$ (for $k\ge i$,
$K_k\subset K_i$; for $k\notin\uparrow i$, $D_k$ maps to zero in $Q_i$), so it factors
through $W'$, and its support in $F/K_i$ is $G_i$.  Hence $\dim G_i\le\dim Q_i\cdot
\dim W'$ and $s\le C''\dim W'$ with $C''=\sum_ib_i\dim Q_i$.  Therefore
$s\le C''C'\delta=C''C'\eps s$.  Choosing $\eta_E=\eps$ with $C''C'\eta_E<1$,
which depends only on $\Ebar$, we get $s=0$, so $H_-=W=H_+$ and
$W=\sum_iD_i\otimes K_i$.  Finally, if $\sigma\in\operatorname{Gal}(\Qbar/K)$
fixes $K'$, then $\sigma(W)=W$ and $\sigma(D_i)=D_{\sigma(i)}$, so
$\sigma(K_i)=K_{\sigma(i)}$.
\end{proof}

Two special cases show what the theorem and its proof contain beyond the
theorem of Chen and Yuan and \Cref{thm:rect}.

\begin{remark}\label{rem:A2special}
(a) \emph{A gap uniform over $\Qbar$.}  Let $\overline B$ be absolutely stable of
rank $b\ge2$ and slope zero, and let $V$ be a nonzero proper subspace of $B$
defined over a finite extension.  Taking for $\overline G$ the trivial bundle of
rank one and $X=V$ in \Cref{lem:cylinder}, we have $L=0$, so
$\dim V\le-C_B\hdeg V$, that is, $\hmu(V)\le-1/C_B$.  Northcott's theorem gives
such a gap over each fixed number field, but not over $\Qbar$.

(b) \emph{A Liouville-type inequality.}  Let $\Ebar$ be semistable of rank two and
slope zero, with a line $C$ of degree zero, and suppose that $C$ is the only line
of degree zero of $E$ over $\Qbar$.  Then every line $W\ne C$ of $E$ defined over
a finite extension has $\hdeg W<-\eta_E$.  Indeed $\Lz(\Ebar)=\{0,C,E\}$, and
\Cref{thm:A2} with $\Fbar$ the trivial bundle of rank one and $a=0$ applies to
any line $W$ with $\hdeg W\ge-\eta_E$ (both conditions then read $\hdeg W\ge
-\eta_E$) and forces $W\in\{0,C,E\}$.
\end{remark}

\subsection{Words in a finite alphabet}

For a Hermitian vector bundle $\overline H$, real numbers $a$ and $t>0$, and a
subspace $Y$ of $H$, we say that $Y$ is \emph{$(a,t)$-balanced} if
$\mumin(\overline Y)\ge a-t$ and $\mumax(\overline{H/Y})\le a+t$.

\begin{lemma}\label{lem:maximizer}
Let $\overline H$ be a Hermitian vector bundle over $\operatorname{Spec}\OK$, $K'$ a
finite extension of $K$, $a\in\R$, $t>0$, and $\Phi$ a function on the subspaces
of $H\otimes_KK'$ that is $t$-Lipschitz for $\dist$.  Then $X\mapsto\hdeg
X-a\dim X+\Phi(X)$ attains its maximum over the subspaces defined over $K'$, and
every maximizer is $(a,t)$-balanced.
\end{lemma}

\begin{proof}
$\Phi$ is bounded, since $\dist\le2\dim H$, so the maximum exists by
\Cref{lem:northcott}(a).  If $Y$ is a maximizer and $Y'\subsetneq Y$, comparing
the values at $Y$ and $Y'$ and using $\dist(Y,Y')=\dim Y-\dim Y'$ gives
$\hdeg(Y/Y')\ge(a-t)\dim(Y/Y')$; so every nonzero quotient of $\overline Y$ has slope
at least $a-t$.  Comparing with $Y''\supsetneq Y$ gives $\hdeg(Y''/Y)\le(a+t)
\dim(Y''/Y)$.  By \Cref{lem:basechange} and duality (\Cref{lem:northcott}(c) and
\Cref{lem:dualannih}) these bounds hold for the slopes over every extension.
\end{proof}

\begin{theorem}\label{thm:A3}
Let $\mathcal A$ be a finite set of semistable Hermitian vector bundles of slope
zero over $\operatorname{Spec}\OK$, and $\eta_{\mathcal A}=\min_{\Ebar\in\mathcal
A}\eta_E$.  For every $n\ge1$ and every $H=\Ebar_1\otimes\cdots\otimes\Ebar_n$ with
all $\Ebar_j\in\mathcal A$:
\begin{enumerate}[label=(\alph*)]
\item every subspace of $H$ that is $(0,\eta_{\mathcal A})$-balanced belongs to
$\Lz(H)$, and $\Lz(H)$ consists of the subspaces $X_S=\sum_{\vec k\in
S}D_{k_1}\otimes\cdots\otimes D_{k_n}$ for the down-sets $S$ of $P(\Ebar_1)\times
\cdots\times P(\Ebar_n)$;
\item for every subspace $W$ of $H$ defined over a finite extension $K'$ of $K$,
\[
  -\hdeg W\ge\eta_{\mathcal A}\,\min_{Z\in\Lz(H)}\dist(W,Z),
\]
where the minimum may be taken over $Z$ defined over $K'$;
\item if $\Phi$ is a function on the subspaces of $H\otimes_KK'$ that is
$\eta_{\mathcal A}$-Lipschitz for $\dist$, then every subspace at which $X\mapsto
\hdeg X+\Phi(X)$ attains its maximum over the subspaces defined over $K'$ belongs
to $\Lz(H)$.
\end{enumerate}
The constant $\eta_{\mathcal A}$ does not depend on $n$.
\end{theorem}

\begin{proof}
(a) Let $Y$ be $(0,\eta_{\mathcal A})$-balanced, and work over a finite extension
over which all the $D_k$ of all letters and $Y$ are defined.  For each site $j$,
regroup $H=E_j\otimes F_j$ (\Cref{lem:tensor}(iv)) and apply \Cref{thm:A2} with
$\Ebar=\Ebar_j$ and $\Fbar=\overline F_j$: $Y=\sum_kD_k^{(j)}\otimes K_k^{(j)}$ with
$K^{(j)}$ decreasing.  In an algebraic splitting $E_j=\bigoplus_kA_k^{(j)}$ of
\Cref{lem:poset}(b) this reads $Y=\bigoplus_kA_k^{(j)}\otimes K_k^{(j)}$, so $Y$ is
stable under the projections onto the blocks $A_k^{(j)}\otimes F_j$ and under
$\End(A_k^{(j)})\otimes1$.  Operators at different sites commute.  The products of
block projections over all sites are commuting idempotents with sum one,
projecting onto the product blocks $A_{\vec k}=A_{k_1}^{(1)}\otimes\cdots\otimes
A_{k_n}^{(n)}$, so $Y=\bigoplus_{\vec k}(Y\cap A_{\vec k})$, and $Y\cap A_{\vec k}$ is
stable under $\End(A_{k_1}^{(1)})\otimes\cdots\otimes\End(A_{k_n}^{(n)})=
\End(A_{\vec k})$, hence is $0$ or $A_{\vec k}$.  Let $S$ be the set of $\vec k$ with
$A_{\vec k}\subset Y$.  If $\vec k\in S$ and $k'_j\le k_j$, then, at the site $j$,
$A_{\vec k}\subset A_{k_j}^{(j)}\otimes K_{k_j}^{(j)}$ and $K_{k_j}^{(j)}\subset
K_{k'_j}^{(j)}$, so the block with $k_j$ replaced by $k'_j$ also lies in $Y$; so
$S$ is a down-set and $Y=\bigoplus_{\vec k\in S}A_{\vec k}=X_S$.  Conversely, for a
down-set $S$, filtering $X_S$ along a linear extension of the product order gives
graded pieces isometric to $\overline B_{k_1}\otimes\cdots\otimes\overline B_{k_n}$
(\Cref{lem:poset}(c) and \Cref{lem:tensor}(ii)), of degree zero, so
$X_S\in\Lz(H)$; and every element of $\Lz(H)$ is $(0,t)$-balanced for every $t>0$,
since $\overline H$ is semistable of slope zero (\Cref{thm:CY}).

(b) Let $t=\eta_{\mathcal A}$ and let $Z$ maximize $X\mapsto\hdeg X-t\dist(X,W)$
over the subspaces defined over $K'$; the function $-t\dist(\cdot,W)$ is
$t$-Lipschitz by the triangle inequality.  By \Cref{lem:maximizer} with $a=0$, $Z$
is $(0,t)$-balanced, so $Z\in\Lz(H)$ by (a) and $\hdeg Z=0$.  Comparing with $X=W$,
$-t\dist(Z,W)\ge\hdeg W$.

(c) follows from \Cref{lem:maximizer} with $a=0$ and from (a).
\end{proof}

\begin{lemma}\label{lem:thinband}
Let $\overline A$ and $\overline B$ be Hermitian vector bundles and $V\subset
A\oplus B$ an $(a,t)$-balanced subspace of the orthogonal sum, where
$2t<\tfrac12\log2$.  Then $V=(V\cap A)\oplus(V\cap B)$.
\end{lemma}

\begin{proof}
Put $A'=A/(V\cap A)$, $B'=B/(V\cap B)$ and $V'=V/\bigl((V\cap A)\oplus(V\cap
B)\bigr)\subset A'\oplus B'$, all with the subquotient structures; $A'\oplus B'$
is the orthogonal sum.  Then $V'$ meets $A'$ and $B'$ in zero, so it is the graph
of an isomorphism $\varphi\colon U_A\to U_B$ between subspaces of $A'$ and
$B'$ of some dimension $q$; suppose $q>0$.  Since $A'$ meets $V'$ in zero, $U_A$
maps injectively, with norm at most one, into $(A'\oplus B')/V'=(A\oplus B)/V$, so
$\hdeg U_A\le q(a+t)$ by \Cref{lem:basic}; likewise $\hdeg U_B\le q(a+t)$.  As a
quotient of $\overline V$, $V'$ has $\hdeg V'\ge q(a-t)$.  Let $x_1,\dots,x_q$ be a
basis of $U_A$.  At an archimedean place, the Gram matrix of the vectors
$(x_i,\varphi x_i)$ is $G_A+G_B$, the sum of the Gram matrices of the $x_i$ and of
the $\varphi x_i$, and Minkowski's determinant inequality gives
$\det(G_A+G_B)\ge2^q(\det G_A\det G_B)^{1/2}$.  At a finite place the projection
of the graph onto $A'$ and onto $B'$ has norm at most one, so the norm of
$\bigwedge_i(x_i,\varphi x_i)$ is at least the larger, hence at least the
geometric mean, of the norms of $\bigwedge_ix_i$ and $\bigwedge_i\varphi x_i$.
Summing over the places,
$\hdeg V'\le\tfrac12(\hdeg U_A+\hdeg U_B)-\tfrac q2\log2\le q(a+t)-\tfrac
q2\log2$.  Hence $q(a-t)\le q(a+t)-\tfrac q2\log2$, that is,
$2t\ge\tfrac12\log2$, a contradiction.  So $q=0$.
\end{proof}

\emph{Refined posets.}  For a Hermitian vector bundle $\Ebar$ with
Harder--Narasimhan quotients $\overline{\mathrm{gr}}_1,\dots,\overline{\mathrm{gr}}_m$
of slopes $\nu_1>\cdots>\nu_m$, the \emph{refined poset} $P_{\mathrm{HN}}(\Ebar)$ is
the disjoint union of the posets $P(\overline{\mathrm{gr}}_c)$ of the quotients
normalized to slope zero, ordered by $x<y$ if $x\in P(\overline{\mathrm{gr}}_c)$ and
$y\in P(\overline{\mathrm{gr}}_{c'})$ with $c<c'$, or $c=c'$ and $x<y$ in
$P(\overline{\mathrm{gr}}_c)$; the element $x\in P(\overline{\mathrm{gr}}_c)$ carries the
slope $\nu_c$ and its weight.  A down-set of $P_{\mathrm{HN}}(\Ebar)$ consists of the
whole of $P(\overline{\mathrm{gr}}_1),\dots,P(\overline{\mathrm{gr}}_{c-1})$ and a down-set
$J$ of $P(\overline{\mathrm{gr}}_c)$, and defines the subspace $X$ of $E$ that contains
the $(c-1)$-st step of the Harder--Narasimhan filtration and maps onto the
subspace of $\mathrm{gr}_c$ defined by $J$.  For a word $H=\Ebar_1\otimes\cdots
\otimes\Ebar_n$, the product $\prod_jP_{\mathrm{HN}}(\Ebar_j)$ carries the sums of the
slopes and the products of the weights, and a down-set $I$ of it defines
$X_I=\sum_{\vec x\in I}X_{x_1}\otimes\cdots\otimes X_{x_n}$, where $X_{x_j}\subset
E_j$ is the subspace defined by the principal down-set of $x_j$.

\begin{theorem}\label{thm:A4}
Let $\mathcal A$ be a finite set of Hermitian vector bundles over
$\operatorname{Spec}\OK$.  There is $\eta>0$ such that:
\begin{enumerate}[label=(\alph*)]
\item for every word $H$ in $\mathcal A$, every $a\in\R$ and every function
$\Phi$ on the subspaces of $H$ that is $\eta$-Lipschitz for $\dist$,
\[
  \sup_X\bigl\{\hdeg X-a\dim X+\Phi(X)\bigr\}
  =\max_I\bigl\{\hdeg X_I-a\dim X_I+\Phi(X_I)\bigr\},
\]
where $X$ runs over the subspaces of $H$ defined over finite extensions of $K$
and $I$ over the down-sets of the product of the refined posets of the letters;
in particular the supremum is attained;
\item for $m\ge1$, positive numbers $c_1,\dots,c_m$, real $a_1,\dots,a_m$, and a
function $\Phi(X_1,\dots,X_m)$ that is $c_k\eta$-Lipschitz for $\dist$ in its
$k$-th variable, the supremum of $\sum_k\bigl(c_k\hdeg X_k-a_k\dim X_k\bigr)+
\Phi(X_1,\dots,X_m)$ over $m$-tuples of subspaces of $H$ is attained at an
$m$-tuple of subspaces of the form $X_I$.
\end{enumerate}
The constant $\eta$ does not depend on the word.
\end{theorem}

\begin{proof}
Choose $\eta>0$ with $2\eta$ smaller than every positive difference between two
Harder--Narasimhan slopes of one letter, $\eta\le\eta_{\mathrm{gr}}$ for the
normalized Harder--Narasimhan quotients $\mathrm{gr}$ of all letters
(\Cref{thm:A2}), and $2\eta<\tfrac12\log2$.

\emph{Claim: every $(a,\eta)$-balanced subspace $Y$ of a word $H$ is of the form
$X_I$.}  By \cite[Corollary~7.3]{ChenYuan}, applied repeatedly, the step of the
Harder--Narasimhan filtration of $\overline H$ with slopes at least $c$ is
$H^{\ge c}=\sum\bigotimes_jE_j^{\ge s_j}$ over the tuples with $\sum_js_j\ge c$.
A nonzero map from $H^{>a+\eta}$ to $H/Y$, or from $Y$ to $H/H^{\ge a-\eta}$, would
contradict the slope inequality, so $H^{>a+\eta}\subset Y\subset H^{\ge a-\eta}$.
Consider the tuples $\vec k=(k_1,\dots,k_n)$ of Harder--Narasimhan indices of the
letters whose total slope $\sum_j\nu_{k_j}(\Ebar_j)$ lies in $[a-\eta,a+\eta]$.  Two
distinct such tuples are incomparable, because comparable tuples differ in total
slope by at least one positive in-letter gap, which exceeds $2\eta$.  At each
place choose, for each letter, complements of the steps of its
Harder--Narasimhan filtration in the next step, orthogonal at archimedean places
and lattice complements at finite places; then $H_v$ is the direct sum of the
tensor products of these complements, indexed by the tuples, and by the formula
for $H^{\ge c}$ the steps $H^{\ge a-\eta}$ and $H^{>a+\eta}$ are the sums over
tuples of total slope at least $a-\eta$, respectively greater than $a+\eta$; a
tuple strictly below a band tuple has total slope greater than $a+\eta$.  Hence
the band $H^{\ge a-\eta}/H^{>a+\eta}$ is the direct sum, orthogonal at
archimedean places and lattice-direct at finite places, of the subspaces
$V_{\vec k}$ spanned by the images of $\bigotimes_jE_j^{(\le k_j)}$, where
$E_j^{(\le k)}$ is the $k$-th step of the filtration of $E_j$, and $\overline
V_{\vec k}$ is isometric to $\bigotimes_j\overline{\mathrm{gr}}_{k_j}(\Ebar_j)$.
The image $Y'$ of $Y$ in the band is $(a,\eta)$-balanced, and by
\Cref{lem:thinband}, applied repeatedly, $Y'=\bigoplus_{\vec k}(Y'\cap V_{\vec k})$;
each $Y'\cap V_{\vec k}$ is $(a,\eta)$-balanced in $V_{\vec k}$, since its quotients
are quotients of $Y'$ and $V_{\vec k}/(Y'\cap V_{\vec k})$ is an orthogonal summand of
the band modulo $Y'$.  Normalizing each $\overline{\mathrm{gr}}_{k_j}$ to slope zero
(which replaces $a$ by $a-\sum_j\nu_{k_j}$) and applying \Cref{thm:A2} at every
site, as in the proof of \Cref{thm:A3}(a), $Y'\cap V_{\vec k}$ is the span of the
product cells of a down-set of $\prod_jP(\overline{\mathrm{gr}}_{k_j})$.  The selected
cells, together with all cells of total slope greater than $a+\eta$, form a
down-set $I$ of the product of the refined posets, because a cell below a band
cell either lies in the same band block or has strictly larger total slope; and
$Y=X_I$.

(a) Given $X$ defined over a finite extension $K'$, enlarge $K'$ to contain the
fields of definition of all the subspaces $X_I$.  By \Cref{lem:maximizer} the
maximum over subspaces defined over $K'$ is attained at an $(a,\eta)$-balanced
subspace, which is an $X_I$ by the claim.  So the value at $X$ is at most
$\max_I$, and the finite list of the $X_I$ does not depend on $K'$.

(b) Over a fixed finite extension a maximizing $m$-tuple exists, by
\Cref{lem:northcott}(a) applied to products of Grassmannians, $\Phi$ being
bounded.  With the other variables fixed, $X_k$ maximizes $\hdeg X_k-(a_k/c_k)
\dim X_k+\Phi/c_k$, and $\Phi/c_k$ is $\eta$-Lipschitz in $X_k$; so $X_k$ is
$(a_k/c_k,\eta)$-balanced by \Cref{lem:maximizer}, hence of the form $X_I$.
Conclude as in (a).
\end{proof}

\subsection{Realization}

\begin{theorem}\label{thm:A5}
Every nonempty finite poset with positive integer weights is isomorphic, with its
weights, to $P(\Ebar)$ for a semistable Hermitian vector bundle $\Ebar$ of slope
zero over $\operatorname{Spec}\Z$.  More generally, let $K$ be a number field,
$L/K$ a finite Galois extension unramified at all finite places, and $P$ a nonempty
finite poset with positive integer weights on which $\operatorname{Gal}(L/K)$ acts by
weight-preserving automorphisms; then there is a semistable Hermitian vector
bundle $\Ebar$ of slope zero over $\operatorname{Spec}\OK$ such that $P(\Ebar)$ is
isomorphic to $P$, compatibly with the weights and the Galois actions.
\end{theorem}

\begin{proof}
\emph{Stable blocks.}  For $b\ge1$ let $\overline A_b$ be the root lattice
$\{x\in\Z^{b+1}:\sum_ix_i=0\}$ with the Euclidean metric scaled by
$(b+1)^{-1/(2b)}$.  Its Gram determinant before scaling is $b+1$, so it has degree
zero.  It is absolutely stable.  Indeed, let $V$ be a subspace of dimension
$0<r<b$ of $A_b\otimes\Qbar$, defined over a number field.  Choose a basis of $V$ in
row-reduced form, equal to the identity on a set $S$ of $r$ coordinates.  For
$s\in S$ the row $s$ has coordinate sum $1+\sum_{c\notin S}M[s,c]=0$, so
$M[s,c]\ne0$ for some $c\notin S$, and the minor on the columns
$(S\setminus\{s\})\cup\{c\}$ is $\pm M[s,c]\ne0$.  These $r$ minors and the minor on
$S$ are $r+1$ nonzero Pl\"ucker coordinates of $V$, on distinct sets of columns,
since the first $r$ omit different elements of $S$.
Since $A_b$ is saturated in $\Z^{b+1}$, the archimedean AM--GM inequality over these
$r+1$ coordinates, the inequality ``maximum $\ge$ geometric mean'' at the finite
places, and the product formula give $-\hdeg V\ge\tfrac12\log(r+1)$ before
scaling, hence after scaling
\[
  -\hdeg V\ge\tfrac12\Bigl(\log(r+1)-\frac rb\log(b+1)\Bigr)>0
\]
by the strict concavity of $\log(1+x)$.  So every nonzero proper subspace has
negative slope, over every number field.

\emph{The incidence shear.}  Let $P$ have weights $b_i$, and let $\overline
B_i=\overline A_{b_i}$ with a fixed basis of its lattice whose first vector we call
$f_i$.  On $E=\bigoplus_iB_i\otimes\Q$, with the block lattice, let $N$ be the
endomorphism whose $(i,j)$ block, for every covering relation $i<j$, is the map
$B_j\to B_i$ sending $f_j$ to $f_i$ and the other basis vectors to zero, all
other blocks being zero.  Put $g=1+\tfrac12N$ and give $E$ the archimedean norm
$\|x\|=\|gx\|_\oplus$, where $\|\cdot\|_\oplus$ is the orthogonal sum of the norms of
the $\overline B_i$.  For a down-set $J$, $E_J=\bigoplus_{i\in J}B_i$ is stable under
the unipotent $g$, so $\hdeg E_J=\sum_{i\in J}\hdeg\overline B_i=0$; and if $j$ is
maximal in $J$, the quotient norm of $x\in B_j$ modulo $E_{J\setminus\{j\}}$ is
$\|x\|_{B_j}$, because $Nx\in E_{J\setminus\{j\}}$.  So $\Ebar$ is filtered by the
$E_J$ with graded pieces the absolutely stable $\overline B_i$ of slope zero, hence is
semistable of slope zero, and the $E_J$ belong to $\Lz(\Ebar)$.

Conversely, let $W\in\Lz(\Ebar)$.  By \Cref{prop:commute}(c), $P_W$ commutes with
the projections onto the $E_J$, hence with the projections onto the orthogonal
complements $g^{-1}(B_j)$ of $E_{\downarrow j\setminus\{j\}}$ in $E_{\downarrow j}$;
as in the proof of \Cref{lem:lattice}, each $W\cap g^{-1}(B_j)$ is $0$ or
$g^{-1}(B_j)$.  Hence $W=g^{-1}\bigl(\bigoplus_{j\in S}B_j\bigr)$ for a set $S$, first
at one embedding and then over the field, $g$ being rational.  Suppose that $S$
is not a down-set: there is a covering relation $i<j$ with $j\in S$ and $i\notin
S$.  Take the basis of $W$ whose coordinates on the blocks of $S$ form the
identity matrix; its archimedean volume is one, because $g$ maps it to a basis of
$\bigoplus_{j\in S}B_j$ by a unipotent change of basis.  Its coordinates are, up to
sign, Pl\"ucker coordinates of $W$, the principal one being $1$.  This basis is
given by the columns of $g^{-1}T^{-1}$ on the coordinates of $S$, where $T$ is the
unitriangular block of $g^{-1}$ on those coordinates.  Its coordinate at the pair
($f_i$, $f_j$) is the corresponding entry of $g^{-1}T^{-1}$, which equals the entry
$-\tfrac12$ of $g^{-1}=1-\tfrac12N+\tfrac14N^2-\cdots$, because every correction
term would need a block $k\in S$, or a block $k$ in the expansion of $g^{-1}$,
with $i<k<j$, which the covering relation excludes.  So the norm of the exterior product is at
least $1$ at every finite place and at least $2$ at the places above $2$, and
$\hdeg W\le-\log2<0$, a contradiction.  Hence $\Lz(\Ebar)=\{E_J\}$, and
$P(\Ebar)\cong P$ with $D_i=E_{\downarrow i}$ and weights $b_i$.

\emph{Galois action.}  Carry out the construction over $\mathcal O_L$, using the
same integral model for blocks of equal weight.  The group
$\Gamma=\operatorname{Gal}(L/K)$ acts semilinearly on $\bigoplus_iB_i\otimes L$ by
permuting the blocks according to its action on $P$; this action commutes with
$N$, since covering relations and the vectors $f_i$ are preserved, hence with
$g$.  Since $L/K$ is unramified at all finite places, $\mathcal O_L$ is finite
\'etale over $\OK$, and the $\Gamma$-stable $\mathcal O_L$-lattice descends to an
$\OK$-lattice; the $\Gamma$-equivariant archimedean inner products descend to
inner products, real at the real places of $K$.  The resulting $\Ebar$ over
$\OK$ becomes the construction above after extension to $L$; it is semistable of
slope zero by \Cref{lem:basechange} and the invariance of degrees under base
change, and its subspaces of
degree zero over $\Qbar$ are the $E_J$, and $\Gamma$ acts on them through its
action on $P$.
\end{proof}

\begin{remark}\label{rem:witness}
Stability over $K$ is not preserved by finite extensions.  For example, let
$L/K$ be a quadratic extension unramified at all finite places, and let $P$
consist of two incomparable elements of weight one exchanged by
$\operatorname{Gal}(L/K)$.  The bundle $\Ebar$ given by \Cref{thm:A5} has rank two
and $\Lz(\Ebar)=\{0,D_1,D_2,E\}$, where $D_1$ and $D_2$ are lines, each fixed by
$\operatorname{Gal}(\Qbar/L)$ and exchanged by every element of
$\operatorname{Gal}(\Qbar/K)$ that is nontrivial on $L$.  So $D_1$ is defined over
$L$, and $\Ebar_L$ is not stable.  Since $\Ebar$ is semistable of slope zero, a
nonzero proper $K$-subspace $U$ with $\hmu(U)\ge\hmu(\Ebar)$ has degree zero, so
$U\otimes\Qbar$ is an element of $\Lz(\Ebar)$ of dimension one fixed by
$\operatorname{Gal}(\Qbar/K)$; there is none, so $\Ebar$ is stable over $K$.  Such
extensions exist, for instance $K=\Q(\sqrt{-5})$ and $L=K(i)$.  Indeed
$L=\Q(i,\sqrt5)$; a prime $p\ne2,5$ is unramified in $\Q(i)$ and in $\Q(\sqrt5)$,
hence in their compositum $L$; the prime $2$ is unramified in $\Q(\sqrt5)$ and
ramified in $\Q(i)$, so its ramification index in $L/\Q$ is $2$ (it is at least
its index $2$ in $\Q(i)$ and at most $[L:\Q(\sqrt5)]=2$ times its index $1$ in
$\Q(\sqrt5)$), and likewise for
$5$, with the two fields exchanged; and $2$ and $5$ both ramify in $K$, whose
discriminant is $-20$.  By the multiplicativity of ramification indices, $L/K$ is
unramified at every finite place.
\end{remark}

\section{A second proof of the tensor product theorem}
\label{sec:bost}

In this section we prove \Cref{thm:CY} again, for Hermitian vector bundles
over $\operatorname{Spec}\OK$, without using it.  The result is due to Chen and
Yuan~\cite{ChenYuan}.  Throughout, $K$ is a fixed number field, and all
bundles are Hermitian vector bundles over $\operatorname{Spec}\OK$.

\subsection{A matching inequality}
This subsection is linear algebra over $\C$.  Let $E_0$ and $F_0$ be Hermitian
spaces of dimensions $a$ and $b$, and $P$ an orthogonal projection of rank $r$
on $E_0\otimes F_0$ with $0<r<ab$; put $p=r/(ab)$.  We say that $P$ is
\emph{balanced} if
\begin{equation}
  \Tr_{F_0}P=\frac raI_{E_0}\qquad\text{and}\qquad\Tr_{E_0}P=\frac rbI_{F_0}.
  \label{eq:balanced}
\end{equation}
For $N\ge1$ let $\mathcal X_N=E_0^{\otimes N}\otimes F_0^{\otimes N}$, with $N$
\emph{left slots} carrying $E_0$ and $N$ \emph{right slots} carrying $F_0$, let
$D=(ab)^N$ and $\tau=D^{-1}\Tr$.  A \emph{matching} of size $n\le N$ is a set
$M$ of $n$ pairs (left slot, right slot) such that no slot occurs twice.  Let
$P_M$ be the product of the copies of $P$ acting on the pairs of $M$; these
copies commute, and $\tau(P_M)=p^n$.  We write $\mathbb E_M$ for the average
over all matchings of size $n$.

\begin{lemma}\label{lem:overlap}
If $P$ is balanced and $n<Np$, then
\[
  \mathbb E_{M,L}\,\tau(P_MP_L)\le\frac{p^{2n}}{1-(n/(Np))^2},
\]
the average being over independent uniform matchings $M,L$ of size $n$.
\end{lemma}

\begin{proof}
\emph{Paths and cycles.}  Consider the multigraph on the $2N$ slots whose
edges are the pairs of $M$ and of $L$.  Every slot meets at most one edge of
each, so the components are isolated slots, alternating paths, and alternating
cycles (a pair in $M\cap L$ is a cycle of length two).  The operator $P_MP_L$
is the tensor product over the components of the corresponding products, and
$\tau$ is multiplicative over tensor factors.  Let $x$ be an endpoint of a path
component and $e$ its unique edge.  If $e\in M$, write the product for the
component as $P_e\cdot(1_x\otimes B)$, using that the copies of $P$ on edges of
$M$ commute; if $e\in L$, write it as $(1_x\otimes B)\cdot P_e$.  Taking the
partial trace over the slot $x$ and using~\eqref{eq:balanced}, the normalized
partial trace of $P_e$ over $x$ is $p$ times the identity of the other slot of
$e$, so the normalized trace of the component equals $p$ times that of the
path with $e$ removed.  By induction a path with $j$ edges contributes $p^j$.
No commutation between copies of $P$ on edges sharing a slot is used.  On a
cycle the contribution is $\tau(Q_1Q_2)$ for two orthogonal projections
$Q_1,Q_2$, which lies in $[0,1]$.  If $c(M,L)$ is the number of edges of $M$
lying on cycles, the cycles carry $2c(M,L)$ of the $2n$ edges, so
\[
  \tau(P_MP_L)\le p^{2n-2c(M,L)} .
\]

\emph{Counting cycles.}  Fix $M$.  Call a set $T\subset M$ of $k$ edges
\emph{closed} for $L$ if $L$ matches the left slots of $T$ bijectively onto the
right slots of $T$.  The number of matchings of size $n$ is
$\binom Nn^2n!$, and the number of those containing a given bijection between
the slots of $T$ is $\binom{N-k}{n-k}^2(n-k)!$; so the probability that $T$
is closed is $k!\,(n)_k/(N)_k^2$, where $(q)_k=q(q-1)\cdots(q-k+1)$.  The set
of edges of $M$ on cycles is closed, so $p^{-2c(M,L)}\le\sum_Tp^{-2|T|}$ over
the closed sets $T$, and
\[
  \mathbb E_Lp^{-2c(M,L)}\le\sum_{k=0}^n\binom nkk!\frac{(n)_k}{(N)_k^2}p^{-2k}
  =\sum_{k=0}^n\Bigl(\frac{(n)_k}{(N)_k}\Bigr)^2p^{-2k}
  \le\sum_{k\ge0}\Bigl(\frac n{Np}\Bigr)^{2k},
\]
using $(n-i)/(N-i)\le n/N$, which holds because $n\le N$ (indeed $n<Np<N$).
Averaging over $M$ gives the claim.
\end{proof}

\begin{proposition}\label{prop:span}
Let $P$ be an orthogonal projection of rank $r$ on $E_0\otimes F_0$, $0<r<ab$,
and $\kappa\ge1$, $0<\alpha\le1$.  Suppose that
$\mathbb E_{M,L}\tau(P_MP_L)\le\kappa p^{2n}$, and that for every matching
$M$ of size $n$ a subspace $C_M\subset\im P_M$ with $\dim C_M\ge\alpha p^nD$ is
given.  Then $\dim\sum_MC_M\ge(\alpha^2/\kappa)D$.  In particular, if $P$ is
balanced and $N\ge2n/p$, then $\dim\sum_MC_M\ge\tfrac34\alpha^2D$.
\end{proposition}

\begin{proof}
Let $Q_M$ be the orthogonal projection onto $C_M$, so $0\le Q_M\le P_M$, and
$\Tr(Q_MQ_L)\le\Tr(P_MQ_L)\le\Tr(P_MP_L)$ by positivity, applied twice.  Let
$R=\mathbb E_MQ_M$; it is positive semidefinite with range $\sum_MC_M$, and
$\tau(R)\ge\alpha p^n$ and $\tau(R^2)=\mathbb E_{M,L}\tau(Q_MQ_L)\le\kappa
p^{2n}$.  By the Cauchy--Schwarz inequality against the projection onto the
range, $\Tr(R)^2\le\rk(R)\Tr(R^2)$, so $\rk R/D\ge\tau(R)^2/\tau(R^2)\ge
\alpha^2/\kappa$.  The last assertion follows from \Cref{lem:overlap}, since
$n/(Np)\le\tfrac12$.
\end{proof}

\subsection{Slope estimates}
For a bundle $\overline X$ of rank $D$ let $\mu_1(\overline X)\ge\cdots\ge
\mu_D(\overline X)$ be its Harder--Narasimhan slopes, each slope repeated as
often as the rank of the corresponding quotient, and
\[
  \Var_{\mathrm{HN}}(\overline X)=\frac1D\sum_{i=1}^D\bigl(\mu_i(\overline X)
  -\hmu(\overline X)\bigr)^2 .
\]

\begin{lemma}\label{lem:weak}
For every $t\ge1$ there is a constant $c_{K,t}\ge0$ such that for all bundles
$\overline V$ and $\overline T$ with $\rk T\le t$,
\[
  \mumax(\overline V\otimes\overline T)\le\mumax(\overline V)+\mumax(\overline T)
  +c_{K,t},\qquad
  \mumin(\overline V\otimes\overline T)\ge\mumin(\overline V)+\mumin(\overline T)
  -c_{K,t}.
\]
\end{lemma}

\begin{proof}
This is a weak form of known bounds: Bost and Chen~\cite[Theorem~A]{BostChen}
give the first inequality with $c=\tfrac12\sum_{j=2}^tj^{-1}$; see
also~\cite{ChenMaxSlope,GaudronRemond}.  For completeness we recall the direct
argument.  By Minkowski's theorem for Hermitian vector bundles, in the form
of~\cite[Proposition~2.7]{ChenMaxSlope}, which is~\cite[Proposition~3.3.1,
(3.27)]{BostKunnemann}, a line subbundle $Kx$ of maximal degree of a
bundle $\overline S$ of rank $s$ satisfies $\hdeg(Kx)\ge\mumax(\overline
S)-C(K,s)$, with $C(K,s)=\tfrac12\log s+\log|\Delta_K|/(2[K:\Q])$, where $\Delta_K$
is the discriminant of $K$.  Since $\hdeg(Kx)=-\sum_vn_v\log\|x\|_v$ and
$\mumax(\overline S)\ge\hmu(\overline S)$, every bundle $\overline S$ of rank $s$
has a nonzero $x\in S$ with $\sum_vn_v\log\|x\|_v\le-\hmu(\overline S)+C(K,s)$.
Applied to
$\overline T^\vee$ this gives a nonzero linear form $\varphi$ on $T$ such that
the line quotient $T/\ker\varphi$ has degree at most
$\hmu(\overline T)+C(K,\rk T)\le\mumax(\overline T)+C(K,\rk T)$; here we use
that the quotient norm at $v$ of the class of $x$ is $|\varphi(x)|_v/
\|\varphi\|_v$, so that the product formula gives
$\hdeg(T/\ker\varphi)=\sum_vn_v\log\|\varphi\|_v=-\hdeg(K\varphi)$, where
$K\varphi\subset T^\vee$.  Repeating with
$\ker\varphi$, whose maximal slope is at most $\mumax(\overline T)$, produces a
complete flag $0=T_0\subset\cdots\subset T_{\rk T}=T$ whose graded lines
$\overline\Lambda_k$ have $\hdeg\overline\Lambda_k\le\mumax(\overline T)+c_{K,t}$,
with $c_{K,t}=\max_{s\le t}C(K,s)$.  For $W\subset V\otimes T$, the graded
pieces of $W$ along $V\otimes T_k$ map injectively and with norm at most one
into $\overline V\otimes\overline\Lambda_k$ (\Cref{lem:tensor}(ii)); by
\Cref{lem:basic}, \Cref{lem:tensor}(v) and \Cref{lem:northcott}, their degrees
are at most their ranks times $\mumax(\overline V)+\hdeg\overline\Lambda_k$.
Summing gives the first inequality.  The second follows by duality, since
$\mumin(\overline X)=-\mumax(\overline X^\vee)$ (\Cref{lem:northcott}(c)) and
$(\overline V\otimes\overline T)^\vee=\overline V^\vee\otimes\overline T^\vee$
(\Cref{lem:dualannih}(a)).
\end{proof}

\begin{lemma}\label{lem:variance}
Let $\overline T_1,\dots,\overline T_N$ be bundles of rank at most $t$ with
$\mumax(\overline T_i)-\mumin(\overline T_i)\le L$.  Then
\[
  \Var_{\mathrm{HN}}\bigl(\overline T_1\otimes\cdots\otimes\overline T_N\bigr)
  \le N\,(L+c_{K,t})^2 .
\]
\end{lemma}

\begin{proof}
Let $\overline V$ be any bundle, $\overline T$ of rank at most $t$ with spread at
most $L$, and $0=V_0\subset\cdots\subset V_s=V$ the Harder--Narasimhan filtration
of $\overline V$, with semistable quotients $\overline Q_j$ of slopes $\nu_j$.
The filtration $V_j\otimes T$ of $V\otimes T$ has graded pieces
$\overline Q_j\otimes\overline T$ (\Cref{lem:tensor}(ii)).  Let $y$ be the
concatenation of the Harder--Narasimhan slope vectors of the
$\overline Q_j\otimes\overline T$, rearranged in decreasing order, and $x$ the
slope vector of $\overline V\otimes\overline T$.  For $W\subset V\otimes T$ of
dimension $k$, with graded pieces of dimensions $k_j$ along the filtration,
\Cref{lem:basic} and \Cref{lem:northcott}(d) give $\hdeg W\le\sum_j(\text{sum of
the }k_j\text{ largest slopes of }\overline Q_j\otimes\overline T)\le\sum_{i\le
k}y_i$.  At each vertex of the Harder--Narasimhan polygon of
$\overline V\otimes\overline T$, the value of the polygon is the degree of a step
of the Harder--Narasimhan filtration (\Cref{lem:northcott}(c) and
\Cref{lem:basic}(a)), which is at most the corresponding partial sum of $y$;
between vertices the polygon is linear, while the partial sums of the
decreasing sequence $y$ are concave in $k$.  Hence $\sum_{i\le k}x_i\le\sum_{i\le
k}y_i$ for all $k$, with equality for $k=\rk(V\otimes T)$ by
\Cref{lem:basic}(a): $x$ is majorized by $y$.  By Karamata's
inequality, $\sum_ix_i^2\le\sum_iy_i^2$, and $x$ and $y$ have the same mean, so
$\Var(x)\le\Var(y)$.  In the distribution $y$, the block of
$\overline Q_j\otimes\overline T$ has weight $\rk Q_j/\rk V$ and mean
$\nu_j+\hmu(\overline T)$; by \Cref{lem:weak} its slopes lie in
$[\nu_j+\mumin(\overline T)-c_{K,t},\ \nu_j+\mumax(\overline T)+c_{K,t}]$, so they
differ from the block mean by at most $L+c_{K,t}$.  By the law of total
variance, $\Var(y)$ is at most the variance of the block means, which is
$\Var_{\mathrm{HN}}(\overline V)$, plus $(L+c_{K,t})^2$.  Hence
$\Var_{\mathrm{HN}}(\overline V\otimes\overline T)\le\Var_{\mathrm{HN}}(\overline V)
+(L+c_{K,t})^2$.  Starting from $\Var_{\mathrm{HN}}(\overline T_1)\le L^2$ and
iterating gives the lemma.
\end{proof}

\begin{lemma}\label{lem:chebyshev}
Let $\overline X$ be a bundle.
\begin{enumerate}[label=(\alph*)]
\item If $\hmu(\overline X)=0$ and $W\subset X$ is a nonzero subspace with
$\hmu(W)=s>0$, then $(\dim W/\dim X)\,s^2\le\Var_{\mathrm{HN}}(\overline X)$.
\item If $\hmu(\overline X)\ge s>0$, the largest step $C$ of the
Harder--Narasimhan filtration of $\overline X$ all of whose slopes are at least
$s/2$ satisfies $\mumin(\overline C)\ge s/2$ and $\dim C\ge\bigl(1-4\Var_{\mathrm{HN}}
(\overline X)/s^2\bigr)\dim X$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) With $k=\dim W$, \Cref{lem:northcott}(d) and the Cauchy--Schwarz inequality
give $ks=\hdeg W\le\sum_{i\le k}\mu_i\le\sqrt k\,(\sum_i\mu_i^2)^{1/2}=\sqrt
{k\dim X\cdot\Var_{\mathrm{HN}}(\overline X)}$.  (b) The slopes below $s/2$ differ
from the mean by more than $s/2$; by Chebyshev's inequality their proportion is
at most $4\Var_{\mathrm{HN}}(\overline X)/s^2$.
\end{proof}

In (b), if $4\Var_{\mathrm{HN}}(\overline X)<s^2$ then the bound on $\dim C$ is
positive, so $C\ne0$; this is the only case in which (b) is used below.

\begin{lemma}\label{lem:sum}
Let $A_1,\dots,A_q$ be subspaces of a bundle $\overline X$ with
$\mumin(\overline A_i)\ge s$ for all $i$.  Then
$\mumin\bigl(\overline{A_1+\cdots+A_q}\bigr)\ge s$, and in particular
$\hmu(A_1+\cdots+A_q)\ge s$.
\end{lemma}

\begin{proof}
For subspaces $A,B$, the natural map $B/(A\cap B)\to(A+B)/A$ is a bijection of
norm at most one at every place, so by \Cref{lem:basic},
$\hdeg(A+B)-\hdeg A\ge\hdeg B-\hdeg(A\cap B)$, and $\hdeg B-\hdeg(A\cap B)=\hdeg
(B/(A\cap B))\ge s\dim(B/(A\cap B))$ because every nonzero quotient of
$\overline B$ has slope at least $\mumin(\overline B)$.  Induction on $q$ gives
$\hdeg(A_1+\cdots+A_q)\ge s\dim(A_1+\cdots+A_q)$.  For the minimal slope, let
$\overline Q$ be the last Harder--Narasimhan quotient of $\overline A$, where
$A=A_1+\cdots+A_q$.  Some $A_i$ has nonzero image in $Q$; that image, with the
structure induced from $\overline Q$, receives a bijection of norm at most one
from a nonzero quotient of $\overline A_i$, so its slope is at least $s$, and it
is at most $\mumax(\overline Q)=\hmu(\overline Q)=\mumin(\overline A)$.
\end{proof}

\subsection{Balancing a minimal counterexample}
\label{subsec:minimal}
We prove that the tensor product of two semistable bundles over $K$ is
semistable.  Suppose not, and choose semistable $\Ebar$, $\Fbar$ over $K$ with
$\Ebar\otimes\Fbar$ not semistable and with $a+b$ minimal, where $a=\rk E$ and
$b=\rk F$.  The field $K$ stays fixed.  The \emph{standing hypothesis} of this
subsection and the next is that the tensor product of any two semistable
bundles over $K$ whose ranks add up to less than $a+b$ is semistable.
Normalize both slopes to zero, and choose a $K$-subspace $U\subset E\otimes F$
with $r=\dim U$ and $\hmu(U)=\delta>0$; then $0<r<ab$.

Both factors are stable.  If, say, $0\ne E'\subsetneq E$ has degree zero, then
$\overline{E'}$ and $\overline{E/E'}$ are semistable of slope zero, their tensor
products with $\Fbar$ are semistable of slope zero by the standing hypothesis,
and $\Ebar\otimes\Fbar$, an extension of the second by the first
(\Cref{lem:tensor}(ii)), is semistable of slope zero by \Cref{lem:basic}: for
$W\subset E\otimes F$, $\hdeg W$ is the sum of the degree of
$W\cap(E'\otimes F)$ and that of the graded piece, which maps injectively and
with norm at most one into $(E/E')\otimes F$.
This contradicts $\hmu(U)>0$.

Fix an archimedean place $v_0$.  For inner products on $E_{v_0}$ and
$F_{v_0}$, let $P$ be the orthogonal projection of $E_{v_0}\otimes F_{v_0}$
onto $U_{v_0}$ for the tensor inner product, and put
\[
  Z_E=\Tr_FP-\frac raI_E,\qquad Z_F=\Tr_EP-\frac rbI_F,\qquad
  G^2=\|Z_E\|_{\mathrm{HS}}^2+\|Z_F\|_{\mathrm{HS}}^2 .
\]
These operators are self-adjoint of trace zero, and real symmetric if $v_0$ is
real.

\begin{lemma}\label{lem:balance}
Under the standing hypothesis, there is a sequence of inner products on
$E_{v_0}$ and on $F_{v_0}$, all other data of $\Ebar$ and $\Fbar$ being kept
fixed, such that the resulting bundles $\Ebar_k$, $\Fbar_k$ are stable of slope
zero, $\hmu_k(U)\ge\delta$, and $G_k\to0$, where $G_k$ is computed with the
$k$-th inner products.
\end{lemma}

\begin{proof}
Given the current inner products, recompute $P$, $Z_E$, $Z_F$ and $G$, and put
$A=-Z_E$, $B=-Z_F$.  For $t\ge0$ replace the inner products at $v_0$ by
$\langle e^{tA}x,e^{tA}y\rangle$ on $E_{v_0}$ and $\langle
e^{tB}x,e^{tB}y\rangle$ on $F_{v_0}$, so that the new norm of a vector $x$ is the
old norm of $e^{tA}x$, respectively $e^{tB}x$.  Since $\det e^{tA}=\det
e^{tB}=1$, the degrees of $\Ebar$ and $\Fbar$ do not change.  Let
$u_1,\dots,u_r$ be an orthonormal basis of $U_{v_0}$ and
$\omega=u_1\wedge\cdots\wedge u_r$; with $S=A\otimes1+1\otimes B$ and $S_r$ the
self-adjoint operator induced by $S$ on $\Lambda^r(E_{v_0}\otimes F_{v_0})$ as a
derivation, put $f(t)=\log\|e^{tS_r}\omega\|=\tfrac12\log\langle
e^{2tS_r}\omega,\omega\rangle$, the logarithm of the new norm of $\omega$.  Only
the place $v_0$ changes, so $\hdeg_tU=\hdeg U-n_{v_0}\bigl(f(t)-f(0)\bigr)$.  We
have
\[
  f'(0)=\langle S_r\omega,\omega\rangle=\Tr(PS)
  =\Tr\bigl((\Tr_FP)A\bigr)+\Tr\bigl((\Tr_EP)B\bigr)=-G^2,
\]
since $A$ and $B$ have trace zero.  Expanding $\omega$ in an orthonormal
eigenbasis of $S_r$, $f'(t)$ is the mean and $f''(t)$ is twice the variance of
the eigenvalues $\lambda$ of $S_r$ for a probability measure; these satisfy
$|\lambda|\le r(\|A\|+\|B\|)$, so $f''(t)\le2r^2(\|A\|+\|B\|)^2\le4r^2G^2$.
Hence on $[0,t_0]$ with $t_0=1/(4r^2)$ we have $f'(t)\le-G^2+4r^2G^2t\le0$, and
$f(t_0)-f(0)\le-G^2t_0+2r^2G^2t_0^2=-G^2/(8r^2)$.  So $\hdeg U$ is
nondecreasing along the step and increases by at least $n_{v_0}G^2/(8r^2)$.

Concatenating such steps gives a continuous path of inner products.  Along it,
semistability of $\Ebar$ and $\Fbar$ is a closed condition, because each
$\hdeg_tW$ is continuous in $t$; and stability is open, by the proof of
\Cref{lem:open} applied at any point of the path (that proof uses only that
the inner products are uniformly close, which holds near every point of the
continuous path, also where two steps meet).  If stability of $\Ebar$ or
$\Fbar$ failed somewhere, there would be a least such time $t_*>0$; there both
bundles are semistable, and one of them, say $\Ebar_{t_*}$, has a nonzero proper
subspace of degree zero.  The argument showing that both factors are stable,
applied to $\Ebar_{t_*}$ and $\Fbar_{t_*}$, then shows that
$\Ebar_{t_*}\otimes\Fbar_{t_*}$ is semistable of slope zero, while
$\hdeg_{t_*}U\ge r\delta>0$.  This is impossible, so the bundles stay stable.
Along the path, $\hmu(U)\le\mumax(\Ebar_t\otimes\Fbar_t)\le c_{K,\min(a,b)}$ by
\Cref{lem:weak}, so $\hdeg U$ stays bounded.  Hence the increases
$n_{v_0}G_k^2/(8r^2)$ have a finite sum, and $G_k\to0$.
\end{proof}

Choose orthonormal identifications of $E_{v_0}$ and $F_{v_0}$, for the $k$-th
inner products, with fixed Hermitian spaces $E_0$ and $F_0$ (complexified if
$v_0$ is real).  The projections $P_k$ become rank-$r$ projections on
$E_0\otimes F_0$, and by compactness of the Grassmannian a subsequence
converges to a projection $P_\infty$ of rank $r$, which is balanced because
$G_k\to0$.  Only the projections converge; the inner products themselves need
not.

\subsection{Proof of Theorem~G}

\begin{theorem}\label{thm:bost}
Let $\Ebar$ and $\Fbar$ be nonzero Hermitian vector bundles over
$\operatorname{Spec}\OK$.  Then
$\mumax(\Ebar\otimes\Fbar)=\mumax(\Ebar)+\mumax(\Fbar)$.  In particular, the tensor
product of two semistable bundles is semistable.
\end{theorem}

\begin{proof}
\emph{The semistable case.}  Assume the situation of
\Cref{subsec:minimal} and fix the sequence of \Cref{lem:balance} and its
convergent subsequence.  All constants below depend only on $K$, $a$, $b$,
$r$, $\delta$ and $p=r/(ab)$, and not on $n$, $N$ or the member $k$ of the
sequence.

Along the sequence, $\Ebar_k$ and $\Fbar_k$ are semistable of slope zero, so by
\Cref{lem:weak} every Harder--Narasimhan slope of $\overline U$ (for the $k$-th
structure) is at most $c_0=c_{K,\min(a,b)}$.  Since $\hdeg U\ge r\delta>0$, the
least slope of $\overline U$ is at least $-(r-1)c_0$, so the spread of
$\overline U$ is at most $rc_0$.

Fix $n\ge1$ and put $N=\lceil2n/p\rceil$.  Since the function
$P\mapsto\mathbb E_{M,L}\tau(P_MP_L)$ is a polynomial in the entries of $P$,
invariant under unitary changes of basis of $E_0$ and $F_0$, and is at most
$\tfrac43p^{2n}$ at the balanced limit $P_\infty$ by \Cref{lem:overlap}, we may
choose a member $k$ of the subsequence at which it is at most $2p^{2n}$.  From
now on all structures are the $k$-th ones.

Let $\overline X_N=\Ebar^{\otimes N}\otimes\Fbar^{\otimes N}$.  It has slope zero,
and by \Cref{lem:variance} with $2N$ factors of spread zero,
$\Var_{\mathrm{HN}}(\overline X_N)\le CN$ with $C=2c_{K,\max(a,b)}^2$.  For a
matching $M$ of size $n$, let $Y_M\subset X_N$ be the subspace obtained by
putting $U$ in the pairs of factors matched by $M$ and the full factor in the
other slots.  By \Cref{lem:tensor}(i), (iv), $\overline Y_M$ is isometric to
$\overline U^{\otimes n}\otimes\Ebar^{\otimes(N-n)}\otimes\Fbar^{\otimes(N-n)}$,
so $\dim Y_M=p^n\dim X_N$, $\hmu(Y_M)=n\hmu(U)\ge n\delta$ by
\Cref{lem:tensor}(iii), and $\Var_{\mathrm{HN}}(\overline Y_M)\le C'N$ with
$C'=2(rc_0+c_{K,\max(a,b,r)})^2$ by \Cref{lem:variance}.  Let $C_M$ be the largest
step of the Harder--Narasimhan filtration of $\overline Y_M$ all of whose slopes
are at least $n\delta/2$.  By \Cref{lem:chebyshev}(b) applied with
$s=n\delta$,
\[
  \mumin(\overline C_M)\ge n\delta/2,\qquad
  \dim C_M\ge\alpha_n\dim Y_M,\qquad \alpha_n=1-\frac{4C'N}{n^2\delta^2}.
\]

At the place $v_0$ and in the chosen orthonormal coordinates, the orthogonal
projection of $X_{N,v_0}$ onto $Y_{M,v_0}$ is the operator $P_M$ built from
$P_k$, because the inner product of $\overline X_N$ at $v_0$ is the tensor
product inner product.  For $n$ large, $\alpha_n>0$, and \Cref{prop:span} with
$\kappa=2$ and $\alpha=\alpha_n$ shows that the complexification of
$W_n=\sum_MC_M$ has dimension at least $\tfrac12\alpha_n^2\dim X_N$; the same
holds for $W_n$ over $K$.  By \Cref{lem:sum}, $\hmu(W_n)\ge n\delta/2$.  By
\Cref{lem:chebyshev}(a), applied with $s=\hmu(W_n)\ge n\delta/2$,
\[
  \frac{\alpha_n^2}{2}\Bigl(\frac{n\delta}2\Bigr)^2\le\Var_{\mathrm{HN}}(\overline X_N)
  \le CN\le C\Bigl(\frac{2n}p+1\Bigr).
\]
As $n\to\infty$, $\alpha_n\to1$ because $N=O(n)$, so the left side grows like
$n^2\delta^2/8$ while the right side grows linearly.  This is a contradiction
for large $n$.  So the tensor product of two semistable bundles over $K$ is
semistable.

\emph{The general case.}  Let $(E_i)$ and $(F_j)$ be the Harder--Narasimhan
filtrations of $\Ebar$ and $\Fbar$, with semistable quotients of slopes
$\mu_i$ and $\nu_j$.  Filtering $E\otimes F$ first by $E_i\otimes F$ and then
each $\overline{E_i/E_{i-1}}\otimes\Fbar$ by $(E_i/E_{i-1})\otimes F_j$, the
graded pieces are $\overline{E_i/E_{i-1}}\otimes\overline{F_j/F_{j-1}}$
(\Cref{lem:tensor}(ii)), which are semistable of slope $\mu_i+\nu_j$ by the
semistable case.  For $W\subset E\otimes F$, \Cref{lem:basic} shows that each
graded piece of $W$ has slope at most $\mu_i+\nu_j\le\mumax(\Ebar)+\mumax(\Fbar)$,
so $\hmu(W)\le\mumax(\Ebar)+\mumax(\Fbar)$.  The reverse inequality is attained
by the tensor product of the first steps of the two filtrations.
\end{proof}

\begin{remark}\label{rem:momentmap}
Chen and Yuan prove \Cref{thm:CY} through a Schur--Weyl analysis of
rectangular Specht lattices~\cite[\S\S3--5]{ChenYuan}, followed by a geometric
slope inequality for subspaces whose Pl\"ucker point is semistable in the sense
of geometric invariant theory and an induction on the
rank~\cite[\S\S6--7]{ChenYuan}.
The argument above does not use the representation theory of symmetric
groups.  Its balancing condition is related to the semistability hypothesis of
Chen and Yuan as follows.  Let $P$ be the orthogonal projection of
$E_0\otimes F_0$ onto an $r$-dimensional subspace $U_0$, and let
$\omega\in\Lambda^r(E_0\otimes F_0)$ be a unit vector spanning
$\Lambda^rU_0$.  For trace-free self-adjoint $X$ on $E_0$ and $Y$ on $F_0$,
acting on $\Lambda^r(E_0\otimes F_0)$ as derivations, one has
$\langle(X\otimes1+1\otimes Y)\omega,\omega\rangle=\Tr\bigl((\Tr_{F_0}P)X\bigr)+
\Tr\bigl((\Tr_{E_0}P)Y\bigr)$, as in the computation of $f'(0)$ in the proof of
\Cref{lem:balance}.  So $P$ is balanced in the sense of~\eqref{eq:balanced}
exactly when the moment map of $\mathrm{SU}(E_0)\times\mathrm{SU}(F_0)$ vanishes
at the point $[\omega]$ of the projective space of $\Lambda^r(E_0\otimes F_0)$.
If $P$ is balanced, then $[\omega]$ is semistable for the action of
$\mathrm{SL}(E_0)\times\mathrm{SL}(F_0)$, that is, $0$ is not in the closure of
the orbit of $\omega$ (the easy direction of the Kempf--Ness
theorem~\cite{KempfNess}).  Indeed, by the polar decomposition every element of
the group is $(k_1e^X,k_2e^Y)$ with $k_1,k_2$ unitary and $X,Y$ trace-free and
self-adjoint, and it sends $\omega$ to a unitary image of $e^{S_r}\omega$, where
$S=X\otimes1+1\otimes Y$ and $S_r$ is the derivation that $S$ induces on
$\Lambda^r(E_0\otimes F_0)$.  The function $t\mapsto\log\|e^{tS_r}\omega\|^2$ is
the logarithm of a nonzero combination, with nonnegative coefficients, of the
exponentials $e^{2t\lambda}$ over the eigenvalues $\lambda$ of $S_r$, so it is
convex, and its derivative at $0$ is $2\langle S_r\omega,\omega\rangle$, which
vanishes by the identity above because $P$ is balanced.  Hence
every element of the orbit has norm at least $\|\omega\|=1$.  Semistability of the
Pl\"ucker point for this action is the hypothesis of the geometric slope
inequality~\cite[Theorem~6.2]{ChenYuan} (compare~\cite[Problem~1.17]{BostChen}).
Geometric invariant theory was applied to tensor products of filtered objects by
Totaro~\cite{Totaro}.  By the same identity, the direction
$(A,B)=-(Z_E,Z_F)$ of each step in the proof of \Cref{lem:balance} is minus the
gradient at $(0,0)$ of the function $(X,Y)\mapsto\log\|e^{S_r}\omega\|$ on pairs
of trace-free self-adjoint operators, for the inner product
$\Tr(XX')+\Tr(YY')$, where $S=X\otimes1+1\otimes Y$ and $S_r$ is the derivation
that $S$ induces on $\Lambda^r(E_0\otimes F_0)$, as in that proof.  So the deformation of \Cref{lem:balance} is
a discretized gradient flow towards a balanced projection, as in operator
scaling~\cite{GGOW}, and by the minimality of $a+b$ the bundles stay stable
along it.  For probabilistic
statements about the vertices of Harder--Narasimhan polygons of tensor products
of filtered vector spaces see Grieve~\cite{Grieve}.
\end{remark}

\section{Harper's theorem in rank three}
\label{sec:rank3}

In this section a \emph{letter} is a Euclidean lattice $\Ebar$ of rank three
and covolume one, viewed after base change as a Hermitian vector bundle over
$\operatorname{Spec}\OK$ for every number field $K$; so $\hdeg\Ebar=0$.  As
before, $\Delta(X)=-\hdeg X$ for a subspace $X$ of a Hermitian vector bundle, and
all subspaces carry the induced structure.

\subsection{Ternary down-sets and compressions}
Let $T_n=\{0,1,2\}^n$ with the coordinatewise order, and let $S\subset T_n$ be a
down-set.  Each line $\{w:w_i=c_i\text{ for }i\ne j\}$ in the direction $j$
meets $S$ in $\{0,\dots,k-1\}$ (in the coordinate $j$) for some
$k\in\{0,1,2,3\}$; let $N_{j,k}(S)$ be the number of lines in the direction $j$
meeting $S$ in exactly $k$ points.  For real numbers $a_j,b_j$ put
\[
  B(S)=\sum_{j=1}^n\bigl(a_jN_{j,1}(S)+b_jN_{j,2}(S)\bigr),
\]
and write $B_{a,b}$ and $\beta_n(r;a,b)=\min\{B_{a,b}(S):S\text{ a down-set},
|S|=r\}$ when all $a_j=a$ and $b_j=b$.  For $n=0$, $T_0$ has one element and
$B=0$.

\begin{lemma}[Flag prices]\label{lem:flagprice}
Let $\Ebar_1,\dots,\Ebar_n$ be letters, and let $L_j\subset P_j$ be
$\Q$-subspaces of $E_j$ of dimensions one and two, with $a_j=\Delta(L_j)$ and
$b_j=\Delta(P_j)$.
\begin{enumerate}[label=(\alph*)]
\item Choose a basis $(e_{j,0},e_{j,1},e_{j,2})$ of the lattice of $\Ebar_j$ with
$e_{j,0}$ spanning $L_j$ and $e_{j,0},e_{j,1}$ spanning $P_j$, and for $w\in T_n$
put $e_w=e_{1,w_1}\otimes\cdots\otimes e_{n,w_n}$.  For every down-set $S\subset
T_n$ and every number field $K$, the $K$-span $W_S$ of $\{e_w:w\in S\}$ in
$E_1\otimes\cdots\otimes E_n$ satisfies $\Delta(W_S)=B(S)$.
\item Let $n=1$, $\Ebar=\Ebar_1$, $L=L_1$, $P=P_1$, and let $\Fbar$ be a
Hermitian vector bundle over $\operatorname{Spec}\OK$ and $D_1\supset D_2\supset
D_3$ subspaces of $F$ of dimensions $d_1,d_2,d_3$.  Then
$W=L\otimes D_1+P\otimes D_2+E\otimes D_3$ has dimension $d_1+d_2+d_3$ and
\[
  \Delta(W)=\Delta(D_1)+\Delta(D_2)+\Delta(D_3)+a_1(d_1-d_2)+b_1(d_2-d_3).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The flag of saturated sublattices of $\Z^3$ cut out by $L_j\subset P_j$ has
an adapted basis, so such bases exist, and the $e_w$ form a basis of the
lattice of the tensor product over every $\OK$.  Hence $W_S$ meets the lattice
in the span of $\{e_w:w\in S\}$, and the exterior product of these vectors has
norm $1$ at every finite place.  At an archimedean place, let $e_{j,k}^\perp$ be
the Gram--Schmidt vectors of $(e_{j,0},e_{j,1},e_{j,2})$; then
$\|e_{j,0}^\perp\|=e^{a_j}$, $\|e_{j,0}^\perp\|\,\|e_{j,1}^\perp\|=e^{b_j}$ and
$\|e_{j,0}^\perp\|\,\|e_{j,1}^\perp\|\,\|e_{j,2}^\perp\|=1$, so
$\log\|e_{j,k}^\perp\|=\delta_j(k)$ with $\delta_j(0)=a_j$, $\delta_j(1)=b_j-a_j$
and $\delta_j(2)=-b_j$.  Since $e_{j,k}$ is $e_{j,k}^\perp$ plus a combination of
the $e_{j,l}^\perp$ with $l<k$, the vector $e_w$ is
$e_w^\perp=\bigotimes_je_{j,w_j}^\perp$ plus a combination of the $e_u^\perp$ with
$u\le w$, $u\ne w$.  As $S$ is a down-set, the matrix expressing $(e_w)_{w\in S}$
in terms of $(e_u^\perp)_{u\in S}$ is unitriangular for a linear extension of
the order, so the two families have the same exterior product.  The
$e_u^\perp$ are pairwise orthogonal, and
\[
  \Delta(W_S)=\sum_{u\in S}\sum_{j=1}^n\delta_j(u_j)
  =\sum_{j=1}^n\ \sum_{\text{lines }\ell\text{ in the direction }j}\ \ \sum_{u\in
  S\cap\ell}\delta_j(u_j).
\]
A line meeting $S$ in $k$ points meets it in the digits $0,\dots,k-1$, and
contributes $0,a_j,b_j,0$ for $k=0,1,2,3$.  This is $B(S)$.

(b) At a finite place choose bases of the localized lattices adapted to the
flags $L\subset P\subset E$ and $D_3\subset D_2\subset D_1\subset F$; at an
archimedean place choose orthonormal bases adapted to the same flags.  In the
tensor product bases, $W_1=L\otimes D_1$, $W_2=W_1+P\otimes D_2$ and $W$ are
spanned by subsets of the basis, so $W$ has the stated dimension, and the
quotients $W_2/W_1$ and $W/W_2$, with their quotient structures, are isometric
at every place to $\overline{P/L}\otimes\overline D_2$ and
$\overline{E/P}\otimes\overline D_3$, as in the proof of \Cref{lem:tensor}.  By
\Cref{lem:basic}(a) and \Cref{lem:tensor}(iii), and since $\Delta(P/L)=b_1-a_1$
and $\Delta(E/P)=-b_1$,
\[
  \Delta(W)=\bigl(\Delta(D_1)+a_1d_1\bigr)+\bigl(\Delta(D_2)+(b_1-a_1)d_2\bigr)
  +\bigl(\Delta(D_3)-b_1d_3\bigr),
\]
which is the claim.
\end{proof}

\begin{definition}\label{def:compression}
Let $\Ebar$ be a letter and $a,b\in\R$.  A \emph{compression of $\Ebar$ with
prices $(a,b)$} consists of a finite set $\Omega$ with a probability measure $p$
and, for every number field $K$, every Hermitian vector bundle $\Fbar$ over
$\operatorname{Spec}\OK$, every $K$-subspace $W\subset E\otimes F$ and every
$\omega\in\Omega$, a chain $D_1^\omega(W)\supset D_2^\omega(W)\supset
D_3^\omega(W)$ of $K$-subspaces of $F$, of dimensions $d_k^\omega(W)$, such that:
\begin{enumerate}[label=(\roman*)]
\item $d_1^\omega(W)+d_2^\omega(W)+d_3^\omega(W)=\dim W$;
\item if $W\subset W'$, then $D_k^\omega(W)\subset D_k^\omega(W')$ for all $k$ and
$\omega$;
\item $\displaystyle\Delta(W)\ge\sum_{\omega\in\Omega}p(\omega)\Bigl[\sum_{k=1}^3
\Delta\bigl(D_k^\omega(W)\bigr)+a\bigl(d_1^\omega-d_2^\omega\bigr)
+b\bigl(d_2^\omega-d_3^\omega\bigr)\Bigr]$.
\end{enumerate}
\end{definition}

\begin{theorem}\label{thm:principle}
Let $\Ebar_1,\dots,\Ebar_n$ be letters, and suppose that $\Ebar_j$ has a
compression with prices $(a_j,b_j)$.  Let $B$ be the corresponding cost on
down-sets of $T_n$.
\begin{enumerate}[label=(\alph*)]
\item There is a finite probability space $\Omega^n$, depending only on the
compressions, with the following property.  For every number field $K$, every
$r$-dimensional $K$-subspace $W$ of $E_1\otimes\cdots\otimes E_n$ and every
$\omega\in\Omega^n$ there is a down-set $S_\omega(W)\subset T_n$ with
$|S_\omega(W)|=r$, such that $\Delta(W)\ge\mathbb E_\omega B(S_\omega(W))$, and
$W\subset W'$ implies $S_\omega(W)\subset S_\omega(W')$ for every $\omega$.  In
particular $\Delta(W)\ge\min\{B(S):|S|=r\}$.
\item If moreover each $E_j$ has $\Q$-subspaces $L_j\subset P_j$ of dimensions
one and two with $\Delta(L_j)=a_j$ and $\Delta(P_j)=b_j$, then the least value of
$\Delta(W)$ over the $r$-dimensional subspaces $W$ of $E_1\otimes\cdots\otimes
E_n$ defined over $\Qbar$ is $\min\{B(S):|S|=r\}$, and it is attained over $\Q$
by the spaces $W_S$ of \Cref{lem:flagprice} for the minimizing $S$.
\item Under the hypotheses of (b), if $W\subset W'$ are subspaces of dimensions
$r<r'$ attaining the least values at their dimensions, then there are down-sets
$S\subset S'$ of sizes $r$ and $r'$ with $B(S)=\min_{|X|=r}B(X)$ and
$B(S')=\min_{|X|=r'}B(X)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Put $F_j=E_{j+1}\otimes\cdots\otimes E_n$, so $F_0=E_1\otimes\cdots\otimes
E_n$, $F_{j-1}=E_j\otimes F_j$ (\Cref{lem:tensor}(iv)), and $F_n$ is the trivial
bundle of rank one.  Let $(\Omega_j,p_j)$ be the probability space of the
compression of $\Ebar_j$ and $\Omega^n=\Omega_1\times\cdots\times\Omega_n$ with
the product measure.  For $\omega\in\Omega^n$ define subspaces $D_c\subset F_j$,
for $c\in T_j$, by $D_\varnothing=W$ and $D_{cx}=D_{x+1}^{\omega_j}(D_c)$ for $c\in
T_{j-1}$ and $x\in\{0,1,2\}$; the same $\omega_j$ is used for all $c$.  By (i),
$\dim D_c=\sum_x\dim D_{cx}$, so $\sum_{c\in T_j}\dim D_c=r$ for every $j$.  By induction on $j$, using
(ii) and the chain property, $c\le c'$ coordinatewise implies $D_c\supset
D_{c'}$.  For $c\in T_n$, $D_c$ is $0$ or $F_n$, so $S_\omega(W)=\{c:D_c\ne0\}$ is
a down-set with $|S_\omega(W)|=r$, and (ii) gives the monotonicity in $W$.  For
$c\in T_{j-1}$, (iii) for $D_c\subset E_j\otimes F_j$ gives
\[
  \Delta(D_c)\ge\mathbb E_{\omega_j}\Bigl[\sum_x\Delta(D_{cx})+a_j(\dim D_{c0}-
  \dim D_{c1})+b_j(\dim D_{c1}-\dim D_{c2})\Bigr],
\]
for every value of $\omega_1,\dots,\omega_{j-1}$.  Combining these inequalities
over $j$ and $c$, and using $\Delta(0)=\Delta(F_n)=0$,
\[
  \Delta(W)\ge\mathbb E_\omega\sum_{j=1}^n\sum_{c\in T_{j-1}}\bigl[a_j(\dim
  D_{c0}-\dim D_{c1})+b_j(\dim D_{c1}-\dim D_{c2})\bigr].
\]
Since dimensions add up, $\dim D_{cx}$ is the number of elements of
$S_\omega(W)$ with prefix $cx$.  So the bracket, summed over $c$, is
$\sum_{c,s}[a_j(\mathbf 1_{c0s}-\mathbf 1_{c1s})+b_j(\mathbf 1_{c1s}-\mathbf
1_{c2s})]$, summed over the suffixes $s\in T_{n-j}$, with $\mathbf 1$ the
indicator of $S_\omega(W)$.  For fixed $c$ and $s$ the three words $c0s,c1s,c2s$
form a line in the direction $j$, which meets the down-set $S_\omega(W)$ in $k$
points, and the term is $0,a_j,b_j,0$ for $k=0,1,2,3$.  This sum is
$B(S_\omega(W))$.

(b) By (a), applied over every number field, every subspace defined over
$\Qbar$ has $\Delta\ge\min_{|S|=r}B(S)$; by \Cref{lem:flagprice}(a) the bound is
attained by $W_S$, which is defined over $\Q$.

(c) The subspaces $W$ and $W'$ are defined over a common number field, and we
apply (a) over it.  Let $m=\min_{|X|=r}B(X)$.  By (a), $m=\Delta(W)\ge\mathbb E_\omega B(S_\omega(W))
\ge m$, so $B(S_\omega(W))=m$ for every $\omega$ of positive probability, and
likewise for $W'$.  For such an $\omega$, $S=S_\omega(W)\subset S'=S_\omega(W')$.
\end{proof}

\begin{lemma}[Duality]\label{lem:dualcomp}
Let $\Ebar$ be a letter with a compression with prices $(a,b)$.  Then
$\Ebar^\vee$ is a letter with a compression with prices $(b,a)$.  If $L\subset P$
are subspaces of $E$ of dimensions one and two, then their annihilators satisfy
$P^\perp\subset L^\perp$, $\Delta(P^\perp)=\Delta(P)$ and $\Delta(L^\perp)=\Delta(L)$.
\end{lemma}

\begin{proof}
For a subspace $S$ of a Hermitian vector bundle $\overline V$ with annihilator
$S^\perp\subset V^\vee$, restriction identifies $\overline{V^\vee/S^\perp}$ with
$\overline S^\vee$ at every place (at a finite place because $L_V\cap S$ is a
direct summand locally), so by \Cref{lem:basic}(a) and \Cref{lem:tensor}(iii),
$\Delta(S^\perp)=\Delta(S)-\Delta(\overline V)$.  With $\Delta(\Ebar)=0$ this gives
the last assertion, and $\Ebar^\vee$ has covolume one.  Let $W\subset E^\vee\otimes
F$.  Its annihilator $W^\perp\subset E\otimes F^\vee$ has
$\Delta(W^\perp)=\Delta(W)-\Delta(\Ebar^\vee\otimes\Fbar)=\Delta(W)-3\Delta(\Fbar)$,
and for $D\subset F^\vee$ the annihilator $D^\perp\subset F$ has
$\Delta(D^\perp)=\Delta(D)+\Delta(\Fbar)$.  Apply the compression of $\Ebar$ to
$W^\perp$, with outputs $D_1^\omega\supset D_2^\omega\supset D_3^\omega$ in $F^\vee$,
and put $D'^\omega_k=(D^\omega_{4-k})^\perp\subset F$.  These form a chain,
$\dim D'^\omega_k=\dim F-d_{4-k}^\omega$, so the dimensions add up to
$3\dim F-\dim W^\perp=\dim W$; inclusions are preserved, since taking
annihilators reverses them twice; and $\sum_k\Delta(D'^\omega_k)=\sum_k\Delta
(D_k^\omega)+3\Delta(\Fbar)$.  Since $d_1-d_2=d'_2-d'_3$ and $d_2-d_3=d'_1-d'_2$,
inequality (iii) for $W^\perp$ becomes (iii) for $W$ with prices $(b,a)$.
\end{proof}

\subsection{The root lattice \texorpdfstring{$A_3$}{A3}}
Let $H=\{x\in\Q^4:\sum_ix_i=0\}$, and let $\overline A_3$ be the Euclidean lattice
$H\cap\Z^4$ with $2^{-2/3}$ times the standard inner product.  Let
$x_1,\dots,x_4$ be the coordinate forms restricted to $H$, $P_i=\ker x_i$ (four
planes), and $L_{ij}=L_{ji}=P_i\cap P_j$ for $i\ne j$ (six lines; $L_{ij}$ is
spanned by $e_k-e_l$, where $\{k,l\}$ is the complement of $\{i,j\}$).  Put
\[
  a=\tfrac16\log2,\qquad b=\tfrac12\log3-\tfrac23\log2,\qquad
  h=\tfrac14\log\tfrac43,\qquad c=\log\tfrac43=4h .
\]
At an archimedean place, $x^\sharp$ denotes the vector representing the form
$x$ for the metric of $\overline A_3$, as in \Cref{sec:harper}.

\begin{lemma}\label{lem:A3facts}
\begin{enumerate}[label=(\alph*)]
\item $\overline A_3$ is a letter, $\Delta(L_{ij})=a$, $\Delta(P_i)=b$, $a-b/2=h$,
$2a-b=2h>0$ and $2b-a=\log3-\tfrac32\log2>0$.
\item Each $x_i$ maps the lattice onto $\Z$, and at every archimedean place
$\sum_ix_i^\sharp x_i=2^{2/3}\cdot\mathrm{id}$.
\item For each $i$ there is an isomorphism $\psi_i$ from $P_i$ to the space
$K^2$ of the hexagonal lattice $E$ of \Cref{sec:harper}, mapping $P_i\cap\Z^4$
onto $\Z^2$, such that $\|\psi_i(y)\|=e^{-b/2}\|y\|$ at every archimedean place,
$\psi_i$ maps the three lines $L_{ij}$, $j\ne i$, onto $\ell_0,\ell_1,\ell_2$, and
for $j\ne i$ the restriction of $x_j$ to $P_i$ is $\pm\lambda_k\circ\psi_i$,
where $\ell_k=\psi_i(L_{ij})$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The Gram determinant of $H\cap\Z^4$ for the standard inner product is $4$;
after the scaling it is $4\cdot2^{-2}=1$.  The vector $e_k-e_l$ is primitive, of
squared length $2\cdot2^{-2/3}$, so $\Delta(L_{ij})=\tfrac16\log2$.  The lattice
$P_i\cap\Z^4$ is a saturated root lattice of type $A_2$, of Gram determinant
$3$, hence $3\cdot2^{-4/3}$ after scaling, so $\Delta(P_i)=b$.  The remaining
identities are arithmetic, and $2b-a>0$ because $9>8$.  (b) $x_i(e_i-e_j)=1$.
For the standard inner product, the vector representing $x_i$ is the
orthogonal projection $\pi(e_i)$ of $e_i$ to $H$, and $\sum_i\pi(e_i)\pi(e_i)^T$ is
the identity of $H$; after scaling the inner product by $2^{-2/3}$ the
representing vectors are multiplied by $2^{2/3}$.  (c) For $i=4$ take the basis
$f_0=e_1-e_2$, $f_1=e_3-e_2$ of $P_4\cap\Z^4$ and $\psi_4(f_0)=e_0$,
$\psi_4(f_1)=e_1$.  The scaled Gram matrix of $(f_0,f_1)$ is
$2^{-2/3}\bigl(\begin{smallmatrix}2&1\\1&2\end{smallmatrix}\bigr)=e^bG$, with $G$ as
in \Cref{sec:harper}.  The lines $Kf_0$, $Kf_1$, $K(f_1-f_0)$ are $L_{34}$,
$L_{14}$, $L_{24}$, and for $y=\alpha f_0+\beta f_1$ one has $x_3(y)=\beta$,
$x_1(y)=\alpha$ and $x_2(y)=-(\alpha+\beta)$, which are $\lambda_0$, $\lambda_1$
and $-\lambda_2$ composed with $\psi_4$.  For the other $i$, compose with a
permutation of the coordinates, which is an isometry of $\overline A_3$.
\end{proof}

For subspaces $A,B$ of a Hermitian vector bundle $\Fbar$ put
$\operatorname{exc}(A,B)=\Delta(A)+\Delta(B)-\Delta(A+B)-\Delta(A\cap B)$.

\begin{lemma}[Comparators]\label{lem:comparator}
Let $\Fbar$ be a Hermitian vector bundle over $\operatorname{Spec}\OK$.
\begin{enumerate}[label=(\alph*)]
\item For subspaces $A,B$ of $F$, $\operatorname{exc}(A,B)\ge0$, and
$\sum_{v\mid\infty}n_v\bigl(\Tr(P_{A,\sigma_v}P_{B,\sigma_v})-\dim(A\cap B)\bigr)\le
2\,\operatorname{exc}(A,B)$, where $\sigma_v$ is an embedding over $v$.
\item For subspaces $V_1,V_2,V_3$ of $F$ with $\sum_k\dim V_k=r$, put
$D_1=V_1+V_2+V_3$, $D_2=(V_1+V_2)\cap\bigl((V_1\cap V_2)+V_3\bigr)$ and
$D_3=V_1\cap V_2\cap V_3$.  Then $D_1\supset D_2\supset D_3$,
$\sum_k\dim D_k=r$, each $D_k$ is monotone in $(V_1,V_2,V_3)$, and
\[
  \sum_k\Delta(D_k)=\sum_k\Delta(V_k)-e,\qquad e=\operatorname{exc}(V_1,V_2)+\operatorname{exc}(V_1\cap
  V_2,V_3)+\operatorname{exc}\bigl(V_1+V_2,(V_1\cap V_2)+V_3\bigr)\ge0 .
\]
For real $a,b$, with $d_k=\dim D_k$,
\[
  a(d_1-d_2)+b(d_2-d_3)=(2a-b)\dim\textstyle\sum_kV_k+(b-a)r-(2b-a)\dim\bigcap_kV_k
  \eqqcolon C_{a,b}(V_1,V_2,V_3).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By \Cref{lem:supermod}, $\operatorname{exc}(A,B)=\sum_vn_v\ell_v(A,B)$ with all
$\ell_v\ge0$.  At an archimedean place, as in the proof of \Cref{prop:price},
$\ell_v(A,B)=-\sum_i\log\sin\vartheta_i$ over the principal angles
$\vartheta_i\in(0,\pi/2)$ (\Cref{lem:twosub}) between the orthogonal complements of
$N=A_\sigma\cap B_\sigma$ in $A_\sigma$ and $B_\sigma$, while
$\Tr(P_AP_B)-\dim N=\sum_i\cos^2\vartheta_i$; and $-\log\sin\vartheta=-\tfrac12
\log(1-\cos^2\vartheta)\ge\tfrac12\cos^2\vartheta$.  (b) The triple is obtained by
replacing a pair $(X,Y)$ by $(X+Y,X\cap Y)$ three times, at the positions
$(1,2)$, $(2,3)$, $(1,2)$: $(V_1,V_2,V_3)\mapsto(V_1+V_2,V_1\cap V_2,V_3)\mapsto
(V_1+V_2,(V_1\cap V_2)+V_3,D_3)\mapsto(D_1,D_2,D_3)$.  Each replacement preserves
the sum of the dimensions, decreases the sum of the $\Delta$ by the
corresponding $\operatorname{exc}$, and is monotone.  The chain property is clear, and
$d_2=r-d_1-d_3$ gives the last identity.
\end{proof}

For a $K$-subspace $W\subset A_3\otimes F$ we put
\[
  U_i=W\cap(P_i\otimes F),\quad V_i=(x_i\otimes1)(W),\quad
  X_{ij}=\{y:L_{ij}\otimes y\subset W\},\quad Y_{ij}=(x_j\otimes1)(U_i),
\]
\[
  T_i=\{y:P_i\otimes y\subset W\},\qquad K_W=\{y:A_3\otimes y\subset W\},
\]
for $i\ne j$; these are $K$-subspaces of $F$ (and $U_i\subset P_i\otimes F$),
monotone in $W$, and $X_{ij}=X_{ji}$.  The kernel of $x_i\otimes1$ on $W$ is
$U_i$, and the kernel of $x_j\otimes1$ on $U_i$ is $W\cap(L_{ij}\otimes
F)=L_{ij}\otimes X_{ij}$, so
\begin{equation}
  \dim X_{ij}+\dim Y_{ij}=\dim U_i,\qquad \dim X_{ij}+\dim Y_{ij}+\dim V_i=\dim W .
  \label{eq:slicedims}
\end{equation}
When $K_W=0$ we write $r=\dim W$, $s_i=\dim V_i$, $u_i=r-s_i=\dim U_i$, $t_i=\dim
T_i$, $x_{ij}=\dim X_{ij}$, and
\[
  A=\sum_is_i,\quad \tau=\sum_it_i,\quad \nu=2r-A,\quad
  D_{ij}=r-\dim(X_{ij}+Y_{ij}+V_i),\quad D_\Sigma=\frac13\sum_{i\ne j}D_{ij},
\]
\[
  m_i=u_i-2t_i,\qquad \rho_i=m_i-\sum_{j\ne i}(x_{ij}-t_i),\qquad
  \mathcal M(W)=|\nu-\tau|+(D_\Sigma-4\tau)+\sum_i\rho_i .
\]
For a general $W$, $W/(A_3\otimes K_W)$ is a subspace of $A_3\otimes(F/K_W)$,
isometrically by \Cref{lem:tensor}(ii), whose full cylinder is $0$, and we put
$\mathcal M(W)=\mathcal M\bigl(W/(A_3\otimes K_W)\bigr)$.

\begin{theorem}\label{thm:rootcompress}
Let $K$ be a number field, $\Fbar$ a Hermitian vector bundle over
$\operatorname{Spec}\OK$ and $W\subset A_3\otimes F$ a $K$-subspace.  Then
\[
  \Delta(W)\ge\frac1{12}\sum_{i\ne j}\Bigl[\Delta(X_{ij})+\Delta(Y_{ij})+\Delta(V_i)
  +C_{a,b}(X_{ij},Y_{ij},V_i)\Bigr]+c_*\,\mathcal M(W),\qquad
  c_*=\frac{4\log\frac43-1}{40}>0 .
\]
Moreover $3\mathcal M(W)$ is a nonnegative integer, and $\mathcal M(W)=0$ only if
\[
  W/(A_3\otimes K_W)=\sum_iP_i\otimes T'_i+\sum_{i<j}L_{ij}\otimes Z'_{ij}
\]
for subspaces $T'_i$, $Z'_{ij}$ of $F/K_W$ whose sum is direct.  In particular,
if $W/(A_3\otimes K_W)$ is not of this form, the inequality holds with
$c_*/3$ added to its right side.
\end{theorem}

The uniform improvement $c_*/3<0.0013$ is much smaller than the gap
$\tfrac23h>0.047$ of \Cref{thm:harper}.  The proof occupies the next four lemmas.

\begin{lemma}\label{lem:incidence}
Suppose $K_W=0$.
\begin{enumerate}[label=(\alph*)]
\item $T_i\cap T_k=0$ for $i\ne k$, any three of the $T_i$ have direct sum, and
the sum $\sum_iP_i\otimes T_i\subset W$ is direct, so $2\tau\le r$.  For $i\ne
j$ and $\{k,l\}$ the complement of $\{i,j\}$: $T_i\subset X_{ij}\cap Y_{ij}$,
$T_j\subset X_{ij}\cap V_i$, $T_k+T_l\subset Y_{ij}\cap V_i$, and
$\sum_{k\ne i}T_k\subset V_i$ is a direct sum.
\item $\rho_i\ge0$ for every $i$.
\item $D_{ij}\ge\nu$ and $D_{ij}\ge\tau$ for every $i\ne j$; hence
$D_\Sigma\ge4\max(\nu,\tau)$, and $\mathcal M(W)\ge0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $y\in T_i\cap T_k$, then $(P_i+P_k)\otimes y=H\otimes y\subset W$, so $y\in
K_W=0$.  Suppose $y_1+y_2+y_3=0$ with $y_m\in T_{i_m}$ for distinct
$i_1,i_2,i_3$, not all zero.  By the first assertion all three are nonzero and
$y_1,y_2$ are independent.  The map $P_{i_1}\oplus P_{i_2}\oplus P_{i_3}\to
H\otimes\langle y_1,y_2\rangle$, $(p,q,s)\mapsto p\otimes y_1+q\otimes y_2+s\otimes
y_3=(p-s)\otimes y_1+(q-s)\otimes y_2$, has kernel $P_{i_1}\cap P_{i_2}\cap
P_{i_3}=0$, so it is onto, both sides having dimension six; then $H\otimes
y_1\subset W$, a contradiction.  If $\sum_iw_i=0$ with $w_i\in P_i\otimes T_i$,
apply $x_k\otimes1$: the terms $(x_k\otimes1)w_i\in T_i$, $i\ne k$, add up to zero,
so they vanish; hence each $w_i$ is killed by every $x_k\otimes1$, and $w_i=0$
because $\bigcap_k\ker x_k=0$.  The inclusions hold because $L_{ij}\subset P_i\cap
P_j$, $x_j$ and $x_i$ do not vanish on $P_i$ and $P_j$ respectively,
$L_{ik}\otimes T_k\subset P_k\otimes T_k\subset W$ with $L_{ik}\subset P_i$ and
$x_j(L_{ik})\ne0$, and $x_i(P_k)\ne0$.  The last sum is direct by the second
assertion.

(b) By \Cref{lem:A3facts}(c), $(\psi_i\otimes1)(U_i)$ is a subspace of $E\otimes F$
whose kernel subspaces for the lines $\ell_0,\ell_1,\ell_2$ are the $X_{ij}$,
$j\ne i$, whose images under the $\lambda_k$ are the $Y_{ij}$, and whose full
cylinder is $T_i$.  Inequality~\eqref{eq:S} in the proof of \Cref{lem:compress},
applied to it, reads $\sum_{j\ne i}(\dim Y_{ij}-t_i)\ge2m_i$.  By
\eqref{eq:slicedims}, $\dim Y_{ij}=u_i-x_{ij}$, so this is $u_i+t_i-\sum_jx_{ij}\ge
0$, which is $\rho_i\ge0$.

(c) The map $W\to\bigoplus_iV_i$, $w\mapsto((x_i\otimes1)w)_i$, is injective, since
its kernel is $W\cap(\bigcap_i P_i)\otimes F=0$, and its image lies in the kernel
of the sum map $\bigoplus_iV_i\to F$, because $\sum_ix_i=0$ on $H$.  If $f$ is the
dimension of $\sum_iV_i$, the kernel has dimension $A-f$, so $r\le A-f$.  The
subspaces $X_{ij}$, $Y_{ij}$, $V_i$ lie in $\sum_kV_k$: for $X_{ij}$ apply $x_k$
with $k\notin\{i,j\}$, which does not vanish on $L_{ij}$, and $Y_{ij}\subset V_j$.
So $\dim(X_{ij}+Y_{ij}+V_i)\le f\le A-r$, and $D_{ij}\ge2r-A=\nu$.  For the
second bound, $D_{ij}$ is the dimension of the kernel of the sum map
$X_{ij}\oplus Y_{ij}\oplus V_i\to F$, by~\eqref{eq:slicedims}.  By (a) this kernel
contains $(y,-y,0)$ for $y\in T_i$, $(y,0,-y)$ for $y\in T_j$ and $(0,y,-y)$ for
$y\in T_k+T_l$.  If $(\alpha+\beta,-\alpha+\gamma,-\beta-\gamma)=0$ with $\alpha\in
T_i$, $\beta\in T_j$, $\gamma\in T_k+T_l$, then $\beta+\gamma=0$ forces $\beta=\gamma=0$
by (a), and then $\alpha=0$; so these vectors span a subspace of dimension $\tau$.
The last assertions follow by averaging and from (b).
\end{proof}

\begin{lemma}\label{lem:tracecount}
Suppose $K_W=0$, and fix an archimedean embedding $\sigma$.  Let $y$ run, with
multiplicity, over the numbers $2^{-2/3}\varsigma^2$, where $\varsigma$ runs over
the nonzero singular values of the four maps $c_i=(x_i\otimes1)|_{W_\sigma}$
computed for $\overline A_3\otimes\Fbar$.  There are $A$ of them, $\sum y=r$, the
$3\tau$ largest of them have sum at least $2\tau$, and
\[
  \sum\log(2y)\le\nu-(1-3c)\tau,\qquad 1-3c>0 .
\]
\end{lemma}

\begin{proof}
The map $c_i$ has rank $s_i$, and by \Cref{lem:A3facts}(b), $\sum_ic_i^*c_i=
2^{2/3}\,\mathrm{id}_W$, so there are $A$ numbers $y$ and their sum is $r$.  The
numbers $y$ coming from $c_i$ are the nonzero eigenvalues of
$M_i=2^{-2/3}c_ic_i^*$, an operator on $F_\sigma$.  Let $C=\bigoplus_kP_k\otimes T_k$,
of dimension $2\tau$ (\Cref{lem:incidence}(a)), and $G_i=\sum_{k\ne i}T_k\subset
V_i$, of dimension $q=\tau-t_i$.  The sum of the $q$ largest eigenvalues of
$M_i$ is at least $\Tr(P_{G_i}M_i)$ (the maximum principle of
Ky Fan~\cite{KyFan}): if $M_i=\sum_j\mu_jz_jz_j^*$ with an orthonormal basis
$(z_j)$ and $\mu_1\ge\mu_2\ge\cdots$, then $\Tr(P_{G_i}M_i)=\sum_j\mu_jw_j$ with
$w_j=\|P_{G_i}z_j\|^2\in[0,1]$ and $\sum_jw_j=q$, so
$\sum_{j\le q}\mu_j-\sum_j\mu_jw_j=\sum_{j\le q}\mu_j(1-w_j)-\sum_{j>q}\mu_jw_j
\ge\mu_q\bigl(\sum_{j\le q}(1-w_j)-\sum_{j>q}w_j\bigr)=0$.  Since
$P_W\ge P_C$,
\[
  \Tr(P_{G_i}M_i)=2^{-2/3}\Tr\bigl(P_{G_i}(x_i\otimes1)P_W(x_i\otimes1)^*\bigr)\ge
  2^{-2/3}\Tr\bigl((x_i\otimes1)P_C(x_i\otimes1)^*\bigr),
\]
because the range of $(x_i\otimes1)P_C$ is $(x_i\otimes1)(C)\subset G_i$.  Summing over
$i$ and using \Cref{lem:A3facts}(b) again, the right sides add up to
$\Tr(P_C)=2\tau$.  As $s_i\ge\tau-t_i$, these are $\sum_i(\tau-t_i)=3\tau$ of the
numbers $y$, so the $3\tau$ largest numbers $y$ have sum at least $2\tau$.  Let
$\chi(y)=2y-1-\log(2y)$, which is nonnegative and convex on $(0,\infty)$ and
increasing on $[\tfrac12,\infty)$.  Then $\sum\log(2y)=\sum(2y-1)-\sum\chi(y)=
\nu-\sum\chi(y)$.  The $3\tau$ largest numbers have mean at least $\tfrac23$, so
by Jensen's inequality and monotonicity their values of $\chi$ add up to at least
$3\tau\,\chi(\tfrac23)=3\tau(\tfrac13-c)=(1-3c)\tau$, and the other values are
nonnegative.  Finally $3c=3\log\tfrac43<1$ since $(4/3)^3<e$.
\end{proof}

\begin{lemma}\label{lem:planeest}
Suppose $K_W=0$.  For every $i$,
\[
  \Delta(U_i)\ge\frac13\sum_{j\ne i}\bigl[\Delta(X_{ij})+\Delta(Y_{ij})\bigr]
  +a\,u_i-2h\,t_i+\frac{\rho_i}6 .
\]
\end{lemma}

\begin{proof}
By \Cref{lem:tensor}(i) the structure induced on $P_i\otimes F$ is
$\overline P_i\otimes\Fbar$, and by \Cref{lem:A3facts}(c) the map $\psi_i\otimes1$
from $\overline P_i\otimes\Fbar$ to $E\otimes\Fbar$ is an isometry at the finite
places and multiplies all norms by $e^{-b/2}$ at the archimedean places.  So
$U'_i=(\psi_i\otimes1)(U_i)$ has $\Delta(U'_i)=\Delta(U_i)-\tfrac b2u_i$, and, as
in the proof of \Cref{lem:incidence}(b), its kernel and image subspaces are the
$X_{ij}$ and $Y_{ij}$, its full cylinder is $T_i$, and its number $r_0$ is $m_i$.
If $m_i=0$, then $U_i=P_i\otimes T_i$, $X_{ij}=Y_{ij}=T_i$ and $\rho_i=0$, and both
sides equal $2\Delta(T_i)+bt_i$, by \Cref{lem:tensor}(iii) and $2a-2h=b$.  If
$m_i>0$, inequality~\eqref{eq:gt} in the proof of \Cref{lem:compress} gives
$\Delta(U'_i)\ge\tfrac13\sum_j[\Delta(X_{ij})+\Delta(Y_{ij})]+m_ig(t)$ with
$t=\sum_j(\dim Y_{ij}-t_i)/(3m_i)=(2m_i+\rho_i)/(3m_i)$, by the computation in the
proof of \Cref{lem:incidence}(b).  As shown there, $g$ is convex with
$g(\tfrac23)=h$ and $g'(\tfrac23)=\tfrac12$, so $m_ig(t)\ge m_ih+\rho_i/6$.  Finally
$m_ih+\tfrac b2u_i=au_i-2ht_i$, because $h+\tfrac b2=a$.
\end{proof}

\begin{lemma}\label{lem:clean}
Suppose $K_W=0$.
\begin{enumerate}[label=(\alph*)]
\item Let $W'=\sum_iP_i\otimes T'_i+\sum_{i<j}L_{ij}\otimes Z'_{ij}$ for subspaces
$T'_i,Z'_{ij}$ of $F$ whose sum is direct, and for an ordered pair $(i,j)$ let
$\{k,l\}$ be the complement of $\{i,j\}$.  Then $K_{W'}=0$, $T_i(W')=T'_i$,
\[
  X_{ij}(W')=T'_i+T'_j+Z'_{ij},\quad Y_{ij}(W')=T'_i+T'_k+T'_l+Z'_{ik}+Z'_{il},\quad
  V_i(W')=T'_j+T'_k+T'_l+Z'_{jk}+Z'_{jl}+Z'_{kl};
\]
so the three subspaces $X_{ij}(W')$, $Y_{ij}(W')$, $V_i(W')$ have sum
$\bigoplus_mT'_m\oplus\bigoplus_{m<n}Z'_{mn}$ and intersection $0$,
$X_{ij}(W')\cap Y_{ij}(W')=T'_i$, $X_{ij}(W')\cap V_i(W')=T'_j$ and $T'_i\cap
V_i(W')=0$.
\item $W$ contains a subspace $W'$ as in (a) with $\dim W-\dim W'\le\tfrac92\,
\mathcal M(W)$, and $W'=W$ if $\mathcal M(W)=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Write $F=\bigoplus_mT'_m\oplus\bigoplus_{m<n}Z'_{mn}\oplus R$.  Then
$A_3\otimes F$ is the direct sum of the $A_3\otimes Z$ over these summands $Z$, and
$W'$ is the direct sum of $P_m\otimes T'_m$ and $L_{mn}\otimes Z'_{mn}$, one in each
summand.  For a subspace $Q\subset A_3$ it follows that $W'\cap(Q\otimes F)$ is the
direct sum of the $(P_m\cap Q)\otimes T'_m$ and $(L_{mn}\cap Q)\otimes Z'_{mn}$, and
for a form $x$ that $(x\otimes1)(W')$ is the sum of the $T'_m$ with $x(P_m)\ne0$
and of the $Z'_{mn}$ with $x(L_{mn})\ne0$.  Since $L_{ij}\subset P_m$ exactly for
$m\in\{i,j\}$, $P_m\cap P_i=L_{mi}$ for $m\ne i$, $L_{mn}\cap P_i=0$ for $i\notin
\{m,n\}$, and $x_j$ vanishes on $L_{ik}$ exactly for $k=j$, the formulas follow,
and so do the other assertions, the summands being independent.

(b) Let $W_0=\sum_{i<j}L_{ij}\otimes X_{ij}\subset W$, $r_0=\dim W_0$, and
let a subscript $0$ denote the quantities attached to $W_0$.  Since
$P_i=L_{ij}+L_{ik}$ and $T_i\subset X_{ij}\cap X_{ik}$, we have $P_i\otimes T_i\subset
W_0$; hence $X_{ij}(W_0)=X_{ij}$ and $T_i(W_0)=T_i$, while $Y_{ij}(W_0)\subset
Y_{ij}$ and $V_i(W_0)\subset V_i$.  Modulo $P_i\otimes T_i$, the subspaces
$L_{ij}\otimes(X_{ij}/T_i)$, $j\ne i$, of $P_i\otimes(F/T_i)$ have direct sum, by the
argument for~\eqref{eq:S} in the proof of \Cref{lem:compress} transported by
$\psi_i$; so $\dim U_i(W_0)\ge2t_i+\sum_j(x_{ij}-t_i)=u_i-\rho_i$, and
$s_{i,0}\le r_0-u_i+\rho_i$.  Hence $\nu_0=2r_0-A_0\ge\nu+2(r-r_0)-\sum_i\rho_i$.
Since $D_{ij}$ is the dimension of the kernel of a sum map, it decreases when the
three subspaces shrink, so $D_{ij}(W_0)\le D_{ij}$; and \Cref{lem:incidence}(c)
for $W_0$ gives $4\nu_0\le D_\Sigma(W_0)\le D_\Sigma$.  Therefore
$8(r-r_0)\le(D_\Sigma-4\nu)+4\sum_i\rho_i\le4\mathcal M+4\mathcal M$, using
$D_\Sigma-4\nu\le(D_\Sigma-4\tau)+4|\nu-\tau|$; so $r-r_0\le\mathcal M$.

Choose complements $Z_{ij}$ of $T_i+T_j$ in $X_{ij}$ (\Cref{lem:incidence}(a)), so
that $W_0=\sum_iP_i\otimes T_i+\sum_{i<j}L_{ij}\otimes Z_{ij}$.  Adding the
definitions of the $\rho_i$ and using $\sum_iu_i=4r-A=2r+\nu$, the dimensions of
the $T_i$ and $Z_{ij}$ add up to $\sum_{i<j}x_{ij}-2\tau=r+\tfrac12(\nu-3\tau-
\sum_i\rho_i)$.  Their sum is $\sum_{i<j}X_{ij}=\sum_iV_i(W_0)$; since the three
subspaces of each ordered pair lie in it, its dimension $f_0$ satisfies
$D_{ij}(W_0)\ge r_0-f_0$, so $f_0\ge r_0-D_\Sigma/4$ after averaging.  The
difference $e$ between the sum of the dimensions and $f_0$ is therefore at most
$(r-r_0)+\tfrac12(\nu-\tau)+\tfrac14(D_\Sigma-4\tau)-\tfrac12\sum_i\rho_i\le
\tfrac74\mathcal M$.  Choose bases of the $T_i$ and $Z_{ij}$, and remove vectors from
their union, one at a time, until the remaining vectors are independent; at
most $e$ vectors are removed.  The remaining vectors span subspaces $T'_i\subset
T_i$ and $Z'_{ij}\subset Z_{ij}$ whose sum is direct, and $W'=\sum_iP_i\otimes
T'_i+\sum_{i<j}L_{ij}\otimes Z'_{ij}\subset W_0$ has dimension
$2\sum_i\dim T'_i+\sum_{i<j}\dim Z'_{ij}$, at least $\dim W_0-2e$.  So $\dim
W-\dim W'\le\mathcal M+\tfrac72\mathcal M$.  If $\mathcal M=0$ then $r_0=r$, $e=0$
and $W'=W_0=W$.
\end{proof}

\begin{proof}[Proof of \Cref{thm:rootcompress}]
\emph{Reduction to $K_W=0$.}  Put $\overline W=W/(A_3\otimes K_W)\subset A_3\otimes
(F/K_W)$.  Every slice of $W$ contains $K_W$, and the slices of $\overline W$ are
the images of those of $W$ in $F/K_W$; for $U_i$ this uses that $A_3\otimes
K_W\subset W$.  By \Cref{lem:basic}(a), \Cref{lem:tensor}(iii) and $\Delta(\overline
A_3)=0$, $\Delta(W)=\Delta(\overline W)+3\Delta(K_W)$, and each $\Delta$ of a slice
drops by $\Delta(K_W)$, three times in each bracket.  The dimension of $W$ drops by
$3k$, $k=\dim K_W$, and the dimensions of the sums and intersections of the
slices by $k$, so $C_{a,b}$ changes by $3k(b-a)+k(2a-b)-k(2b-a)=0$.  So the
inequality for $W$ is the inequality for $\overline W$, whose full cylinder is $0$.

\emph{The case $K_W=0$.}  For each $i$, the exact sequence $0\to U_i\to W\to
V_i\to0$ and \Cref{lem:basic} give $\Delta(W)=\Delta(U_i)+\Delta(V_i)-J_i$, where
$J_i=\sum_vn_v\log|\det\varphi_i|_v$ for the isomorphism $\varphi_i\colon W/U_i\to V_i$
induced by $x_i\otimes1$.  At a finite place $x_i\otimes1$ has norm at most one
(\Cref{lem:A3facts}(b)), so $\log|\det\varphi_i|_v\le0$.  At an archimedean place,
$|\det\varphi_i|_v$ is the product of the $s_i$ nonzero singular values of $c_i$,
so in the notation of \Cref{lem:tracecount}, $\log|\det\varphi_i|_v=\sum\bigl(\tfrac12
\log y+\tfrac13\log2\bigr)$ over the $y$ coming from $c_i$; as $\tfrac13\log2=2a$
and $3a=\tfrac12\log2$,
\[
  \sum_i(J_i+as_i)\le\frac12\sum_{v\mid\infty}n_v\sum\log(2y)
  \le\frac12\bigl(\nu-(1-3c)\tau\bigr).
\]
Average the identity over $i$ and insert \Cref{lem:planeest}.  By
\Cref{lem:comparator}(b) and~\eqref{eq:slicedims},
$C_{a,b}(X_{ij},Y_{ij},V_i)=ar-(2a-b)D_{ij}-(2b-a)\dim(X_{ij}\cap Y_{ij}\cap V_i)$, so
the average of the $C_{a,b}$ is $ar-2h\,D_\Sigma/4-(2b-a)\delta_\cap$ with
$\delta_\cap\ge0$ the average of the dimensions of the triple intersections.  With
$\sum_iu_i=4r-A$, the terms $\Delta(X_{ij})$, $\Delta(Y_{ij})$, $\Delta(V_i)$ and $ar$
cancel, and $\Delta(W)$ minus the bracketed average is at least
\[
  -\frac14\sum_i(J_i+as_i)-\frac h2\tau+\frac h2D_\Sigma+\frac1{24}\sum_i\rho_i
  +(2b-a)\delta_\cap
  \ge\frac18\Bigl[c(D_\Sigma-4\tau)-(\nu-\tau)\Bigr]+\frac1{24}\sum_i\rho_i,
\]
using $h=c/4$ and the bound above.  Put $\kappa=(4c-1)/5$; note $4c>1$, since
$(4/3)^4>e$.  If $\nu\le\tau$, the bracket is at least $\kappa(D_\Sigma-4\tau+
|\nu-\tau|)$ because $c\ge\kappa$ and $1\ge\kappa$.  If $\nu>\tau$, write
$D_\Sigma-4\tau=(D_\Sigma-4\nu)+4(\nu-\tau)$ with $D_\Sigma-4\nu\ge0$
(\Cref{lem:incidence}(c)); the bracket is $c(D_\Sigma-4\nu)+(4c-1)(\nu-\tau)\ge
\kappa\bigl((D_\Sigma-4\nu)+5(\nu-\tau)\bigr)=\kappa(D_\Sigma-4\tau+|\nu-\tau|)$.  In
both cases the excess is at least $\tfrac\kappa8(|\nu-\tau|+D_\Sigma-4\tau)+
\tfrac1{24}\sum_i\rho_i\ge c_*\mathcal M(W)$, since $\kappa/8=c_*<1/24$.

\emph{The exceptional set.}  By \Cref{lem:incidence}, $3\mathcal M(W)$ is a
nonnegative integer, and by \Cref{lem:clean}(b) $\mathcal M(W)=0$ only if $W$ has
the stated form.
\end{proof}

\begin{corollary}\label{cor:A3comp}
$\overline A_3$ has a compression with prices $(a,b)$: take $\Omega$ the set of
ordered pairs $(i,j)$ with $i\ne j$, with the uniform measure, and let
$D_1\supset D_2\supset D_3$ be the chain of \Cref{lem:comparator}(b) for
$(V_1,V_2,V_3)=(X_{ij},Y_{ij},V_i)$.
\end{corollary}

\begin{proof}
Condition (i) is~\eqref{eq:slicedims} with \Cref{lem:comparator}(b); (ii) holds
because the slices are monotone in $W$ and the operations of
\Cref{lem:comparator}(b) are monotone; (iii) follows from
\Cref{thm:rootcompress}, since $\sum_k\Delta(D_k)\le\Delta(X_{ij})+\Delta(Y_{ij})+
\Delta(V_i)$ and $C_{a,b}(X_{ij},Y_{ij},V_i)=a(d_1-d_2)+b(d_2-d_3)$.
\end{proof}

\begin{theorem}\label{thm:root}
Let $n\ge0$ and $0\le r\le3^n$.
\begin{enumerate}[label=(\alph*)]
\item The least value of $\Delta(W)$ over the $r$-dimensional subspaces $W$ of
$\overline A_3^{\otimes n}$ defined over $\Qbar$ is $\beta_n(r;a,b)$, and over those of
$(\overline A_3^\vee)^{\otimes n}$ it is $\beta_n(r;b,a)$.  Both are attained over
$\Q$, by the spaces $W_S$ of \Cref{lem:flagprice} for the flag $L_{12}\subset P_1$
of $\overline A_3$, respectively $P_1^\perp\subset L_{12}^\perp$ of $\overline
A_3^\vee$, in every factor.
\item Let $n\in\{2,3\}$.  No $3$-dimensional subspace of $\overline A_3^{\otimes n}$
attaining the least value is contained in a $4$-dimensional subspace attaining
it, and no subspace of $(\overline A_3^\vee)^{\otimes n}$ of dimension $3^n-4$
attaining the least value is contained in one of dimension $3^n-3$ attaining it.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) By \Cref{cor:A3comp}, \Cref{lem:A3facts}(a) and \Cref{thm:principle}(b) for
$\overline A_3$; by \Cref{lem:dualcomp} and \Cref{thm:principle}(b) for $\overline
A_3^\vee$.

(b) We have $b<a<2b$ by \Cref{lem:A3facts}(a).  For $n=2$, a down-set of size $3$
is, up to exchanging the coordinates, a line through $00$, of cost $3a$, or
$\{00,10,01\}$, of cost $2a+2b$; a down-set of size $4$ is $\{0,1\}^2$, of cost
$4b$, or a line through $00$ with one more point, of cost $3a+b$.  As $a<2b$ and
$b<a$, the optimal down-sets of size $3$ are the two lines through $00$, and
$\{0,1\}^2$ is the only optimal one of size $4$.  For $n=3$, a down-set of size
$3$ is a line through $000$ (cost $6a$) or of the form $\{000,e_i,e_j\}$ (cost
$5a+2b$), and a down-set of size $4$ is a square $\{0,1\}^2$ in two coordinates
(cost $4a+4b$), a line through $000$ with one more point (cost $7a+b$) or
$\{000,e_1,e_2,e_3\}$ (cost $6a+3b$); the optimal ones are the lines and the
squares.  In both cases every optimal down-set of size $3$ contains a word with a
digit $2$, and no optimal down-set of size $4$ does.  By \Cref{thm:principle}(c)
and (a), no minimizer of dimension $3$ lies in one of dimension $4$.  For the
dual, the map $S\mapsto S^*=\{(2,\dots,2)-w:w\notin S\}$ is an inclusion-reversing
bijection between down-sets of sizes $r$ and $3^n-r$, and a line meeting $S$ in
$k$ points meets $S^*$ in $3-k$ points, so $B_{b,a}(S^*)=B_{a,b}(S)$.  Hence the
optimal down-sets for $(b,a)$ of sizes $3^n-4$ and $3^n-3$ are the $S^*$ of the
optimal ones for $(a,b)$ of sizes $4$ and $3$, and none of the former is
contained in one of the latter.  Apply \Cref{thm:principle}(c) to
$(\overline A_3^\vee)^{\otimes n}$.
\end{proof}

\begin{remark}[Equal weights]\label{rem:equalweights}
For a down-set $S\subset T_n$, a line meeting $S$ in $k\in\{1,2\}$ points
contains exactly two edges of $K_3^n$ between $S$ and its complement, where
$K_3^n$ is the graph on $T_n$ in which two words are adjacent when they differ in
exactly one coordinate.  So $B_{a,a}(S)=\tfrac a2|\partial_{K_3^n}S|$.  By Lindsey's
theorem~\cite{Lindsey}, in the form stated in~\cite[Part~I, \S1,
p.~355]{AhlswedeCai} (the Hamming graph on $\{0,1,2\}^n$ is $K_3^n$), the initial
segments of $T_n$ for the lexicographic order (with $0<1<2$ and the first
coordinate the most significant)
have the least edge boundary in $K_3^n$ among all subsets of their size; they
are down-sets and they are nested.  So for $a=b\ge0$ the minima $\beta_n(r;a,a)$ are
attained by a nested family of down-sets, and, by \Cref{thm:principle}(b), for a
letter with a compression with prices $(a,a)$, $a\ge0$, and a flag as there (for instance
the case $\lambda=1$ of \Cref{cor:ratios}) the spaces $W_S$ for these down-sets
are nested minimizers.  For $\overline A_3$, where $a\ne b$, \Cref{thm:root}(b)
shows that this fails.
\end{remark}

\subsection{A neighbourhood of the root lattice}
Let $G_0$ be the inner product of $\overline A_3$ on $H_\R=H\otimes\R$.  For an
inner product $G$ on $H_\R$ let $\Ebar_G$ be the Euclidean lattice $H\cap\Z^4$
with the inner product $G$, and $\Delta_G$ the corresponding $\Delta$.

\begin{theorem}\label{thm:neighbourhood}
There is $\eps_0>0$ with the following property.  Let $G$ be an inner product on
$H_\R$ for which $H\cap\Z^4$ has covolume one and $e^{-\eps_0}G_0\le G\le
e^{\eps_0}G_0$, and put $a_G=\min_{i<j}\Delta_G(L_{ij})$ and
$b_G=\min_i\Delta_G(P_i)$.
\begin{enumerate}[label=(\alph*)]
\item $\Ebar_G$ is a letter with a compression with prices $(a_G,b_G)$.
\item If $\Delta_G(L_{ij})=a_G$ and $\Delta_G(P_k)=b_G$ for some $L_{ij}\subset P_k$,
then for all $n\ge0$ and $0\le r\le3^n$ the least value of $\Delta_G(W)$ over the
$r$-dimensional subspaces $W$ of $\Ebar_G^{\otimes n}$ defined over $\Qbar$ is
$\beta_n(r;a_G,b_G)$, and it is attained over $\Q$.
\item For $p_1<p_2<p_3<p_4$ close enough to $1$, the multiple of the restriction
of $\sum_ip_ix_i^2$ to $H_\R$ for which $H\cap\Z^4$ has covolume one satisfies the
hypotheses of (a) and (b), with $L_{34}\subset P_4$ the only root line and the
only plane $P_i$ attaining $a_G$ and $b_G$; so do all inner products of
covolume one close enough to it.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Let $\Omega$ be the set of triples $\omega=(i,j,\pi)$ with $i\ne j$ and $\pi$ a
permutation of $\{1,2,3\}$, with the uniform measure, and let
$D_1^\omega\supset D_2^\omega\supset D_3^\omega$ be the chain of
\Cref{lem:comparator}(b) for the triple $(X_{ij},Y_{ij},V_i)$ put in the order
$\pi$.  Conditions (i) and (ii) hold as in \Cref{cor:A3comp}; $D_1^\omega$,
$D_3^\omega$ and the dimensions do not depend on $\pi$, so the price of $\omega$ is
$C_{a_G,b_G}(X_{ij},Y_{ij},V_i)$.  Let $e_\omega(W)\ge0$ be the sum of the three
excesses of \Cref{lem:comparator}(b) for the outcome $\omega$.  The slices do not
depend on the metric, and $\Ebar_G$ is a letter.  The reduction to $K_W=0$ in the
proof of \Cref{thm:rootcompress} uses only $\Delta_G(\Ebar_G)=0$, so we may assume
$K_W=0$.  Write $\Delta_0=\Delta_{G_0}$, $C_0=C_{a,b}$ and $C_G=C_{a_G,b_G}$.  As
$\mathbb E_\omega\sum_k\Delta(D_k^\omega)=\frac1{12}\sum_{i\ne j}[\Delta(X_{ij})+
\Delta(Y_{ij})+\Delta(V_i)]-\mathbb E_\omega e_\omega$, \Cref{thm:rootcompress} shows
that (iii) for $\Ebar_G$ follows from
\begin{equation}
  \Delta_G(W)-\Delta_0(W)\ge\mathbb E_\omega\bigl[C_G-C_0\bigr]-\mathbb E_\omega
  e_\omega-c_*\mathcal M(W).
  \label{eq:nbhd}
\end{equation}
Let $W'=\sum_iP_i\otimes T'_i+\sum_{i<j}L_{ij}\otimes Z'_{ij}\subset W$ be given by
\Cref{lem:clean}(b), $l=\dim W-\dim W'\le\frac92\mathcal M(W)$, $\tau'=\sum_i\dim
T'_i$ and $z'=\sum_{i<j}\dim Z'_{ij}$.  Each of the subspaces $U_i$, $V_i$,
$X_{ij}$ and $Y_{ij}$ for $W'$ has codimension at most $l$ in the same subspace
for $W$.

\emph{Step 1.}  At every archimedean place the inner products of
$\Ebar_G\otimes\Fbar$ and $\Ebar_{G_0}\otimes\Fbar$ differ by a factor between
$e^{-\eps_0}$ and $e^{\eps_0}$, hence so do the quotient inner products on
$W/W'$, and $|\Delta_G(W/W')-\Delta_0(W/W')|\le\eps_0l/2$.  By \Cref{lem:basic}(a),
$\Delta_G(W)-\Delta_0(W)\ge\Delta_G(W')-\Delta_0(W')-\eps_0l/2$.

\emph{Step 2.}  At an archimedean place $v$ with embedding $\sigma$, call the ten
subspaces $P_i$ and $L_{ij}$ of $H$ the \emph{pieces}; put $Z_{P_i,v}=T'_{i,\sigma}$,
and let $Z_{L_{ij},v}$ be the orthogonal complement of $(T'_i+T'_j)_\sigma$ in
$(T'_i+T'_j+Z'_{ij})_\sigma$.  These subspaces of $F_\sigma$ have direct sum, and
$W'_\sigma=\bigoplus_{Q}Q_\sigma\otimes Z_{Q,v}$ over the pieces $Q$.  Put
$b_{QQ',v}=\Tr(P_{Z_{Q,v}}P_{Z_{Q',v}})\ge0$ and $\mathfrak b_v=\sum_{Q\ne Q'}
b_{QQ',v}$, over ordered pairs of distinct pieces.  We claim
\begin{equation}
  \Delta_G(W')-\Delta_0(W')\ge\sum_Q\dim Z_Q\,\bigl(\Delta_G(Q)-\Delta_0(Q)\bigr)
  -2\eps_0\sum_{v\mid\infty}n_v\mathfrak b_v ,
  \label{eq:variation}
\end{equation}
with $\dim Z_{P_i}=\dim T'_i$ and $\dim Z_{L_{ij}}=\dim Z'_{ij}$.  Let $\Xi$ be the
symmetric operator with $G=G_0(e^\Xi\cdot,\cdot)$, so $\|\Xi\|\le\eps_0$ and $\Tr\Xi=0$,
and put $G_s=G_0(e^{s\Xi}\cdot,\cdot)$ for $0\le s\le1$; each $G_s$ gives a letter,
and $H_s=\Xi$ is self-adjoint for $G_s$ with $\|H_s\|\le\eps_0$.  For a subspace
$\mathcal V$ of $H\otimes F$ with a basis given by a matrix $M$, and $\gamma$ the Gram matrix
of the metric of $\Fbar$ at an archimedean place, the Gram matrix for $G_s$ is
$\Gamma_s=M^*(G_s\otimes\gamma)M$, where $G_s$ also denotes the matrix
$G_0e^{s\Xi}$; since $\frac d{ds}G_s=G_s\Xi$, we get $\frac
d{ds}\log\det\Gamma_s=\Tr\bigl((H_s\otimes1)P^{(s)}_{\mathcal V}\bigr)$, where
$P^{(s)}_{\mathcal V}=M\Gamma_s^{-1}M^*(G_s\otimes\gamma)$ is the orthogonal projection
onto $\mathcal V$; the finite places do not change.  So $\frac
d{ds}\Delta_{G_s}(\mathcal V)=\frac12\sum_vn_v\Tr\bigl((H_s\otimes1)P^{(s)}_{\mathcal V,\sigma_v}\bigr)$.
At a place $v$, let $P=P^{(s)}_{W'}$, $Q_Q=P^{(s)}_Q\otimes P_{Z_{Q,v}}$ the
projection onto $Q_\sigma\otimes Z_{Q,v}$, and $R=\sum_QQ_Q$.  Since each $Q_Q\le P$
we have $PR=RP=R$, and $\Tr R=\Tr P$ because the sum is direct.  Hence
$P-R=(P-R)^2-\sum_{Q\ne Q'}Q_QQ_{Q'}$ and $\Tr(P-R)^2=\sum_{Q\ne
Q'}\Tr(Q_QQ_{Q'})$.  As $\Tr(Q_QQ_{Q'})=\Tr(P^{(s)}_QP^{(s)}_{Q'})\,b_{QQ',v}$ and
$|\Tr(H_sP^{(s)}_QP^{(s)}_{Q'})|\le2\|H_s\|$, the pieces having rank at most two,
\[
  \bigl|\Tr\bigl((H_s\otimes1)(P-R)\bigr)\bigr|\le\|H_s\|\,(2\mathfrak b_v+2\mathfrak
  b_v)\le4\eps_0\mathfrak b_v,\qquad \Tr\bigl((H_s\otimes1)R\bigr)=\sum_Q\dim
  Z_Q\,\Tr(H_sP^{(s)}_Q).
\]
So $\frac d{ds}\bigl[\Delta_{G_s}(W')-\sum_Q\dim Z_Q\,\Delta_{G_s}(Q)\bigr]\ge
-2\eps_0\sum_vn_v\mathfrak b_v$; the $\mathfrak b_v$ do not depend on $s$, and
integrating over $[0,1]$ gives~\eqref{eq:variation}.

\emph{Step 3.}  We claim $\sum_vn_v\mathfrak b_v\le C_1\bigl(\mathbb E_\omega
e_\omega+l\bigr)$ with $C_1=13000$.  First, if $X'\subset X$ and $Y'\subset Y$ are
subspaces of $F_\sigma$, $C'=X'\cap Y'$, $A\subset X'$ is orthogonal to $C'$ and
$B\subset Y'$, then
\[
  \Tr(P_AP_B)\le\Tr(P_AP_{Y'})=\Tr(P_AP_{Y'\ominus C'})\le\Tr(P_{X'\ominus C'}
  P_{Y'\ominus C'})=\Tr(P_{X'}P_{Y'})-\dim C',
\]
and $\Tr(P_{X'}P_{Y'})\le\Tr(P_XP_Y)$ while $\dim(X\cap Y)-\dim C'\le\dim(X/X')+
\dim(Y/Y')$; so $\Tr(P_AP_B)\le\Tr(P_XP_Y)-\dim(X\cap Y)+\dim(X/X')+\dim(Y/Y')$.  By
\Cref{lem:clean}(a) we apply this as follows, with all slices taken at $\sigma$.
For the pieces $L_{ij}$ and $L_{ik}$ ($j\ne k$): $X=X_{ij}(W)$, $Y=Y_{ij}(W)$, the
primed spaces those of $W'$, $C'=T'_i$, $A=Z_{L_{ij},v}$, $B=Z_{L_{ik},v}$.  For
$L_{ij}$ and $L_{kl}$ with $\{k,l\}\cap\{i,j\}=\varnothing$: $X=X_{ij}(W)$,
$Y=V_i(W)$, $C'=T'_j$.  For $P_i$ and a piece $Q'\in\{P_k,L_{kl}\}$ with $k\ne i$,
$i\notin\{k,l\}$: $X=X_{ij}(W)\cap Y_{ij}(W)$ for some $j\ne i$, $Y=V_i(W)$,
$X'=T'_i$, $Y'=V_i(W')$, $C'=0$; here $\dim(X/X')\le2l$.  For $P_i$ and $L_{ij}$,
$b_{P_iL_{ij},v}=0$ by the choice of $Z_{L_{ij},v}$.  This covers all pairs.  By
\Cref{lem:comparator}(a), $\sum_vn_v[\Tr(P_XP_Y)-\dim(X\cap Y)]\le2\operatorname{exc}(X,Y)$, and
each pair $(X,Y)$ used is compared by one of the three comparators of some
outcome $\omega$ of probability $1/72$: $(X_{ij},Y_{ij})$ and then $(X_{ij}\cap
Y_{ij},V_i)$ for the order $(X_{ij},Y_{ij},V_i)$, and $(X_{ij},V_i)$ for the order
$(X_{ij},V_i,Y_{ij})$.  So $\operatorname{exc}(X,Y)\le72\,\mathbb E_\omega e_\omega$, each of
the $90$ ordered pairs contributes at most $144\,\mathbb E_\omega e_\omega+3l$, and
the claim follows.

\emph{Step 4.}  For each $\omega$, let $d_1,d_2,d_3$ be the dimensions of the
outputs for $W$ and $d'_k$ those for $W'$.  By \Cref{lem:clean}(a), $d'_1=\tau'+z'$,
$d'_3=0$ and $d'_2=\tau'$.  The sums and intersections of the slices of $W$ and
$W'$ differ in dimension by at most $3l$, and $\dim W-\dim W'=l$, so
$|(d_1-d_2)-z'|\le10l$ and $|(d_2-d_3)-\tau'|\le10l$.  The degree of a line or a
plane changes by at most $\eps_0/2$, respectively $\eps_0$, so
$|a_G-a|\le\eps_0/2$ and $|b_G-b|\le\eps_0$, and
\[
  C_G-C_0=(a_G-a)(d_1-d_2)+(b_G-b)(d_2-d_3)\le(a_G-a)z'+(b_G-b)\tau'+15\eps_0l .
\]
On the other hand, since $\Delta_0(P_i)=b$, $\Delta_G(P_i)\ge b_G$,
$\Delta_0(L_{ij})=a$ and $\Delta_G(L_{ij})\ge a_G$, the sum in~\eqref{eq:variation}
is at least $(b_G-b)\tau'+(a_G-a)z'$.

\emph{Step 5.}  Steps 1--4 give
\[
  \Delta_G(W)-\Delta_0(W)\ge\mathbb E_\omega[C_G-C_0]-2C_1\eps_0\,\mathbb E_\omega
  e_\omega-(16+2C_1)\eps_0\,l .
\]
With $\eps_0=c_*/\bigl(9(8+C_1)\bigr)$ we have $2C_1\eps_0\le1$ and
$(16+2C_1)\eps_0l\le9(8+C_1)\eps_0\mathcal M(W)=c_*\mathcal M(W)$, which
gives~\eqref{eq:nbhd}.

(b) follows from (a) and \Cref{thm:principle}(b), with the flag $L_{ij}\subset P_k$.

(c) For the form $\sum_ip_ix_i^2$, the line spanned by $e_m-e_n$ has squared
length $p_m+p_n$, and the plane $P_d$ has Gram determinant
$p_ap_b+p_ap_c+p_bp_c$, where $\{a,b,c\}$ is the complement of $d$.  Scaling does
not change the order of these values.  So $L_{34}=\Q(e_1-e_2)$ is the only root
line, and $P_4$ the only plane $P_i$, of least deficit, and $L_{34}\subset P_4$.
These are strict inequalities between continuous functions of $G$, and as all
$p_i$ tend to $1$ the normalized form tends to $G_0$.
\end{proof}

\subsection{A family realizing every ratio}
We first record a form of \Cref{lem:wcompress} that keeps all its terms.

\begin{lemma}\label{lem:binaryheights}
Let $\overline B$ be a semistable Euclidean lattice of rank two and covolume one,
with the notation of \Cref{subsec:weighted}, and let $X\subset B\otimes F$, with
the notation of \Cref{lem:wcompress} ($U_i$, $V_i$, $K_X$, $k$, $r_0$, $s'_i$,
$k'_i=r_0-s'_i$).  Then $\rho=r_0-\sum_ik'_i\ge0$ and
\[
  \Delta(X)\ge\sum_i\frac{c_i}C\bigl(\Delta(U_i)+\Delta(V_i)\bigr)+h\,r_0+\sum_i
  \frac{c_i}C(h_i-h)\,k'_i+\frac{c_1\rho+\sum_i(c_1-c_i)k'_i}{2C} .
\]
\end{lemma}

\begin{proof}
$\rho\ge0$ is $\sum_ik'_i\le r_0$ from the proof of \Cref{lem:wcompress}.  The
last displayed inequality in that proof reads
$\Delta(X)\ge\sum_i\frac{c_i}C(\Delta(U_i)+\Delta(V_i))+\frac1C\sum_ic_i(k'_ih_i+s'_ih)
+\frac1{2C}(\sum_ic_is'_i-g_{11}r_0)$.  Since $s'_i=r_0-k'_i$ and $\sum_ic_i=C$,
the middle term is $hr_0+\sum_i\frac{c_i}C(h_i-h)k'_i$; since $g_{11}=C-c_1$
(\Cref{lem:wframe}(d)), $\sum_ic_is'_i-g_{11}r_0=c_1r_0-\sum_ic_ik'_i=c_1\rho+
\sum_i(c_1-c_i)k'_i$.
\end{proof}

\begin{lemma}\label{lem:twolift}
Let $0.98\le d\le1.02$ and $0.49\le\theta\le0.51$, and let $\overline\Pi$ be the
Euclidean lattice $\Z f\oplus\Z g$ with $\|zf+tg\|^2=(z+\theta t)^2+dt^2$.  Let
$z^*,t^*$ be the coordinate forms, $\kappa_1=z^*$ and $\kappa_2=z^*+t^*$, whose
kernels are spanned by $k_1=g$ and $k_2=f-g$.  For $Z\subset\Pi\otimes F$ put
$N=\{y:f\otimes y\in Z\}$, $T=(t^*\otimes1)(Z)$, $C=\{y:\Pi\otimes y\subset Z\}$,
$R_i=\{y:k_i\otimes y\in Z\}$ and $S_i=(\kappa_i\otimes1)(Z)$, with $t=\dim T$ and
$c=\dim C$, and let $I\ge0$ be $-\sum_vn_v\log|\det|_v$ of the natural injective
map $Z/(f\otimes N)\to(\Pi/\Q f)\otimes F$, which has norm at most one at every
place.
\begin{enumerate}[label=(\alph*)]
\item $C\subset N\cap R_1\cap R_2$, $R_1\cap R_2=C$, $R_1+R_2\subset T$, $N\subset
S_1\cap S_2$, $\dim N+t=\dim R_i+\dim S_i=\dim Z$, and all these subspaces are
monotone in $Z$.
\item $\Delta(Z)=\Delta(N)+\Delta(T)+\tfrac t2\log d+I$.
\item $\Delta(N)+\Delta(T)+I\ge0.6\bigl(\Delta(N)+\Delta(T)\bigr)+0.4(1-\theta)
\bigl(\Delta(R_1)+\Delta(S_1)\bigr)+0.4\,\theta\bigl(\Delta(R_2)+\Delta(S_2)\bigr)
+0.06\,(t-c)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $\Pi\otimes y\subset Z$ then $f\otimes y$, $k_1\otimes y$, $k_2\otimes y\in Z$;
conversely $k_1,k_2$ span $\Pi$.  Also $t^*(k_i)=\pm1$ and $\kappa_i(f)=1$.  The
kernel of $t^*\otimes1$ on $Z$ is $f\otimes N$ and that of $\kappa_i\otimes1$ is
$k_i\otimes R_i$.

(b) By \Cref{lem:basic}, $\Delta(Z)=\Delta(f\otimes N)+\Delta(Y)+I$, where $Y\subset
(\Pi/\Q f)\otimes F$ is the image, with the induced structure.  Here
$\Delta(f\otimes N)=\Delta(N)$ since $f$ is primitive of length one, and $Y=\bar
g\otimes T$, where the class $\bar g$ generates the lattice of $\Pi/\Q f$ and has
length $\sqrt d$; so $\Delta(Y)=\Delta(T)+\tfrac t2\log d$ by \Cref{lem:tensor}(i),
(iii).

(c) Fix an archimedean place and an embedding $\sigma$, and use the orthonormal
basis $\epsilon_1=f$, $\epsilon_2=(g-\theta f)/\sqrt d$ of $\Pi_\sigma$, so that
$zf+tg=(z+\theta t)\epsilon_1+\sqrt d\,t\,\epsilon_2$; let $P_{\mathrm{ver}}$ and
$P_{\mathrm{hor}}$ be the projections onto $\epsilon_1\otimes F_\sigma$ and
$\epsilon_2\otimes F_\sigma$.  The orthogonal complement $Z'$ of $f\otimes N$ in
$Z_\sigma$ is the graph $\{\epsilon_1\otimes\psi(y)+\epsilon_2\otimes y:y\in
T_\sigma\}$ of a linear map $\psi\colon T_\sigma\to F_\sigma$, and the local factor
of $I$ is $\tfrac12\sum_k\log(1+\varsigma_k^2)$ over the singular values
$\varsigma_k$ of $\psi$.  For $y\in C_\sigma$, $\epsilon_2\otimes y\in Z'$, so
$\psi$ vanishes on $C_\sigma$, and $\psi^*\psi$ preserves $T_\sigma\ominus C_\sigma$.
Let $\varsigma_1,\dots,\varsigma_{t'}$, $t'=t-c$, be the singular values of $\psi$
on $T_\sigma\ominus C_\sigma$, and let $Z_{\mathrm{res}}$ be the orthogonal
complement of $(\Pi\otimes C)_\sigma$ in $Z_\sigma$; it is the sum of
$f\otimes(N\ominus C)_\sigma$ and the graph of $\psi$ over $T_\sigma\ominus
C_\sigma$, so $p_\sigma=\Tr(P_{\mathrm{hor}}P_{Z_{\mathrm{res}}})=\sum_k(1+
\varsigma_k^2)^{-1}$.  From $\log(1+x)\ge x/(1+x)$, the local factor of $I$ is at
least $\tfrac12(t'-p_\sigma)$; with $p=\sum_{v\mid\infty}n_vp_{\sigma_v}$, and as the
finite factors are nonnegative,
\begin{equation}
  I\ge\tfrac12(t'-p).
  \label{eq:Ip}
\end{equation}
Next, $(1-\theta)z^2+\theta(z+t)^2=(z+\theta t)^2+\theta(1-\theta)t^2$, so with
$q_1=1-\theta$, $q_2=\theta$ and $\mu=\theta(1-\theta)/d$ we have $\sum_iq_i
\kappa_i^\sharp\kappa_i=P_{\epsilon_1}+\mu P_{\epsilon_2}$.  By \Cref{lem:basic},
$\Delta(Z)=\Delta(R_i)+\dim R_i\cdot\log\|k_i\|+\Delta(S_i)-J_i$, where
$J_i=\sum_vn_v\log|\det|_v$ for the map induced by $\kappa_i\otimes1$ from
$Z/(k_i\otimes R_i)$ onto $S_i$; the finite factors are at most one, and
$\|k_1\|^2=d+\theta^2$, $\|k_2\|^2=d+(1-\theta)^2$.  At $\sigma$, the map
$c_i=(\kappa_i\otimes1)|_{Z_\sigma}$ maps $(\Pi\otimes C)_\sigma$ onto $C_\sigma$ with
all singular values $\|\kappa_i\|$, and $Z_{\mathrm{res}}$ into the orthogonal
complement of $C_\sigma$, where it has rank $\dim Z_{\mathrm{res}}-r'_i$ with
$r'_i=\dim R_i-c$.  As $\sum_iq_i\Tr(c_i^*c_i|_{Z_{\mathrm{res}}})=\dim
Z_{\mathrm{res}}-(1-\mu)p_\sigma$, the inequality $\log x\le x-1$ for the squared
nonzero singular values gives
\[
  \sum_iq_i\log|\det c_i|_{Z_{\mathrm{res}}}|\le\tfrac12\Bigl(\sum_iq_ir'_i-(1-\mu)
  p_\sigma\Bigr).
\]
Averaging the degree identities with the weights $q_i$, and using $\|k_i\|^2=
d\,\|\kappa_i\|^2$ (as $\|\kappa_1\|^2=1+\theta^2/d$ and $\|\kappa_2\|^2=
1+(1-\theta)^2/d$), the cylinder contributes $\tfrac c2\log d$, and
\[
  \Delta(Z)\ge\sum_iq_i\bigl(\Delta(R_i)+\Delta(S_i)\bigr)+\tfrac c2\log d+\sum_iq_ir'_i
  \bigl(\log\|k_i\|-\tfrac12\bigr)+\tfrac{1-\mu}2\,p .
\]
Let $\alpha_*=\tfrac12\log(d+\min(\theta,1-\theta)^2)\le\log\|k_i\|$; then
$\alpha_*<\tfrac12$, and $r'_1+r'_2\le t'$ by (a), so $\sum_iq_ir'_i(\log\|k_i\|-
\tfrac12)\ge(\alpha_*-\tfrac12)\max(\theta,1-\theta)\,t'$.  With (b) and
$l=\tfrac{1-\mu}2$,
\[
  \Delta(N)+\Delta(T)+I\ge\sum_iq_i\bigl(\Delta(R_i)+\Delta(S_i)\bigr)+\beta\,t'+l\,p,
  \qquad \beta=(\alpha_*-\tfrac12)\max(\theta,1-\theta)-\tfrac12\log d .
\]
Take $0.6$ times the identity $\Delta(N)+\Delta(T)+I=\Delta(N)+\Delta(T)+I$ plus $0.4$
times this inequality, and use $p\ge t'-2I$ from~\eqref{eq:Ip}:
\[
  \Delta(N)+\Delta(T)+I\ge0.6\bigl(\Delta(N)+\Delta(T)\bigr)+0.4\sum_iq_i
  \bigl(\Delta(R_i)+\Delta(S_i)\bigr)+0.4(\beta+l)\,t'+(0.6-0.8\,l)\,I .
\]
Here $l\le\tfrac12$, so the last term is nonnegative.  On the given ranges,
$\mu\le0.25/0.98$, so $l\ge0.3724$; $\alpha_*\ge\tfrac12\log1.2201\ge0.0994$; and
$\tfrac12\log d\le\tfrac12\log1.02\le0.0100$.  Hence $\beta+l\ge0.3724-0.4006\cdot
0.51-0.0100\ge0.158$, and $0.4(\beta+l)\ge0.06$.
\end{proof}

\begin{theorem}\label{thm:shear}
Let $0<\xi\le10^{-2}$, $1<g_{11}<g_{22}$ with $g_{11}g_{22}=1+\xi^2$, $0\le a\le
\xi/100$ and $0.49\le\theta_1,\theta_2\le0.51$.  Let $\overline B$ be the Euclidean
lattice $\Z^2$ with Gram matrix $\bigl(\begin{smallmatrix}g_{11}&\xi\\\xi&g_{22}
\end{smallmatrix}\bigr)$, and $\Ebar$ the Euclidean lattice $\Z^3$ of vectors
$(z,y_1,y_2)$ with
\[
  \|(z,y)\|^2=e^{2a}(z+\theta_1y_1+\theta_2y_2)^2+e^{-a}\|y\|_B^2 .
\]
Put $b_0=\tfrac12\log g_{11}$, $b=b_0+\tfrac a2$, $L=\Q(1,0,0)$ and
$P=L+\Q(0,1,0)$.
\begin{enumerate}[label=(\alph*)]
\item $\Ebar$ is a letter, $\Delta(L)=a$, $\Delta(P)=b$, and $0<b_0<\xi^2/4$.
\item $\Ebar$ has a compression with prices $(a,b)$, and there is $\eta_E>0$ such
that, for every number field $K$, every $\Fbar$ and every $K$-subspace
$W\subset E\otimes F$, either $W=L\otimes D_1+P\otimes D_2+E\otimes D_3$ for subspaces
$D_1\supset D_2\supset D_3$ of $F$, and then
$\Delta(W)=\sum_k\Delta(D_k)+a(d_1-d_2)+b(d_2-d_3)$ with $d_k=\dim D_k$, or
inequality (iii) of \Cref{def:compression} holds for this compression with
$\eta_E$ added to its right side.
\item $\Ebar$ is semistable; $L$ is the only line and $P$ the only plane of $E$
defined over $\Qbar$ with $\Delta\le a$, respectively $\Delta\le b$; and if $a>0$,
$\Ebar$ is absolutely stable.
\item For all $n\ge0$ and $0\le r\le3^n$, the least value of $\Delta(W)$ over the
$r$-dimensional subspaces $W$ of $E^{\otimes n}$ defined over $\Qbar$ is
$\beta_n(r;a,b)$, and it is attained over $\Q$.
\item When all the inequalities on the parameters are strict, the Gram matrices
of these lattices in the standard basis form an open subset of the set of real
positive definite $3\times3$ matrices of determinant one.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) In the coordinates $(z+\theta_1y_1+\theta_2y_2,y_1,y_2)$, obtained by a
unipotent real change of coordinates, the Gram matrix is block diagonal with determinant
$e^{2a}\det(e^{-a}B)=1$.  The vector $(1,0,0)$ is primitive of length $e^a$, and
$(1,0,0),(0,1,0)$ have Gram determinant $e^{2a}(e^{2a}\theta_1^2+e^{-a}g_{11})-
e^{4a}\theta_1^2=e^ag_{11}$.  Finally $1<g_{11}<(g_{11}g_{22})^{1/2}=(1+\xi^2)^{1/2}$.

(b) Let $f_0,f_1,f_2$ be the standard basis and $\pi\colon E\to\Q^2$,
$(z,y)\mapsto y$, with kernel $L$.  The quotient $\overline{E/L}$ is $\overline B$
with all archimedean norms multiplied by $e^{-a/2}$.  For $W\subset E\otimes F$ let
$U_0=\{y:f_0\otimes y\in W\}$, $X=(\pi\otimes1)(W)\subset B\otimes F$, $u=\dim U_0$
and $r_X=\dim X$, so $\dim W=u+r_X$.  By \Cref{lem:basic} and
\Cref{lem:tensor}(ii),
\begin{equation}
  \Delta(W)=\Delta(U_0)+au+\Delta_B(X)-\tfrac a2r_X+I_W,
  \label{eq:graphid}
\end{equation}
where $I_W\ge0$ is $-\sum_vn_v\log|\det|_v$ of the injective map
$W/(L\otimes U_0)\to(E/L)\otimes F$, of norm at most one, with image $X$.  If
$X'\subset X$ and $W'=W\cap(\pi\otimes1)^{-1}(X')$, then $I_{W'}\le I_W$: the map for
$W'$ is the restriction of the map for $W$ to a subspace, with the induced
structures; at an archimedean place, the singular values of the restriction of
a map with singular values at most one to a subspace of codimension $q$ are at
least the smallest singular values of the map after the $q$ largest have been
removed, by the minimax principle, so the product does not decrease; at a finite
place, in bases of the lattices adapted to the subspace and to its image, the
matrix is block triangular with integral entries, so the determinant of the map
is that of the restriction times an integral number.

The basis $(f_1,f_2)$ of $\overline B$ is reduced, and $\overline B$ is semistable,
with $h_1=b_0$, $c_1=g_{22}-\xi$, $c_2=g_{11}-\xi$, $c_3=\xi$, $C=g_{11}+g_{22}-\xi$
in the notation of \Cref{subsec:weighted}.  Apply \Cref{lem:binaryheights} to
$X$, and write $T_i$ for its subspaces $U_i$ (so $T_i=\{y:L_i\otimes y\subset
X\}$), $V_i$, $K_X$, $k=\dim K_X$, $m=r_X-2k$, $k'_i=\dim T_i-k$, $\rho$, and
$\zeta=m-k'_1-k'_2=\rho+k'_3$; put $p_i=c_i/C$.  For $i=1,2$ let
$\Pi_i=\Q f_0+\Q f_i$ (so $\Pi_1=P$) and $Z_i=W\cap(\pi\otimes1)^{-1}(L_i\otimes
T_i)\subset\Pi_i\otimes F$.  The lattice $\Pi_i\cap\Z^3=\Z f_0\oplus\Z f_i$ of $\Pi_i$ is
saturated, and the induced norm on $\Pi_i$ is $e^a$ times the norm of
\Cref{lem:twolift} with $(f,g)=(f_0,f_i)$ and $(d,\theta)=(d_i,\theta_i)$,
$d_i=e^{-3a}g_{ii}\in[0.98,1.02]$.
For $Z_i$, the subspaces $N$ and $T$ of \Cref{lem:twolift} are $U_0$ and $T_i$; let
$C_i$, $R_{i,1}$, $S_{i,1}$, $R_{i,2}$, $S_{i,2}$ be the others, and
$g_i=\dim T_i-\dim C_i$.  Multiplying a norm by $e^a$ changes $\Delta$ of every
subspace $Y$ by $a\dim Y$ and does not change the excess $I$, and
\Cref{lem:twolift}(c) involves only subspaces of $F$ and $I$; since $\Pi_i/L\subset
E/L$ isometrically, the excess of $Z_i$ is $I_{W'}$ for $X'=L_i\otimes T_i$, so it is
at most $I_W$.  Hence
\[
  \Delta(U_0)+\Delta(T_i)+I_W\ge\mathbb E^{(i)}\bigl[\Delta(R)+\Delta(S)\bigr]+0.06\,g_i
  \qquad(i=1,2),
\]
where $(R,S)$ is $(U_0,T_i)$, $(R_{i,1},S_{i,1})$, $(R_{i,2},S_{i,2})$ with
probabilities $0.6$, $0.4(1-\theta_i)$, $0.4\theta_i$.  Let $\Omega$ consist of
$i=3$, with probability $p_3$ and the triple $(U_0,T_3,V_3)$, and of the six
pairs $(i,(R,S))$, $i=1,2$, with probabilities $p_i$ times those above and the
triples $(R,S,V_i)$; the outputs are the chains of \Cref{lem:comparator}(b).  By
(a) of \Cref{lem:twolift} and the kernel of $\kappa_i\otimes1$ on $X$, each triple
has total dimension $u+r_X$, and all the subspaces are monotone in $W$.  Inserting
\Cref{lem:binaryheights} into~\eqref{eq:graphid}, with $\sum_ip_i=1$ and $I_W\ge0$
for $i=3$,
\[
  \Delta(W)\ge\mathbb E_\omega\bigl[\Delta(R)+\Delta(S)+\Delta(V_i)\bigr]+B_*+0.06
  (p_1g_1+p_2g_2)+\sigma_X,\qquad B_*=au+(b_0-\tfrac a2)r_X-2b_0k,
\]
where $\sigma_X=\sum_ip_i(h_i-b_0)k'_i+\frac{c_1\rho+\sum_i(c_1-c_i)k'_i}{2C}$.  On
the given ranges: $p_1,p_2>0.45$; $c_1/(2C)>0.1\,\xi$; $p_3(h_3-b_0)>0.1\,\xi$,
because $p_3>\xi/2$ and $h_3-b_0=\tfrac12\log\frac{g_{11}+g_{22}-2\xi}{g_{11}}>0.34$;
$c_1\ge c_3$; and $\gamma_E=p_2(h_2-b_0)+(c_1-c_2)/(2C)>0$, as $g_{22}>g_{11}$.  The
terms with $i=1$ in $\sigma_X$ vanish, so
\[
  0.06(p_1g_1+p_2g_2)+\sigma_X\ge0.027\,(g_1+g_2)+0.1\,\xi\zeta+\gamma_E\,k'_2 .
\]
Sort each triple by \Cref{lem:comparator}(b), with outputs of dimensions
$d_1\ge d_2\ge d_3$; then $\sum_k\Delta(D_k)\le\Delta(R)+\Delta(S)+\Delta(V_i)$.  Since
$2a-b=\tfrac32a-b_0$, $b-a=b_0-\tfrac a2$ and $2b-a=2b_0$, \Cref{lem:comparator}(b)
gives
\[
  a(d_1-d_2)+b(d_2-d_3)-B_*=\bigl(\tfrac32a-b_0\bigr)(d_1-u)+2b_0(k-d_3).
\]
We claim $0\le d_1-u\le2(g_1+g_2)+2\zeta$ and $k-d_3\le g_1+g_2$ for every triple.
Each triple contains $U_0$ or a subspace $S_{i,j}\supset U_0$, so $d_1\ge u$.  The
subspace $X$ contains $L_1\otimes T_1+L_2\otimes T_2$, of dimension $\dim T_1+\dim
T_2$, with a complement of dimension $\zeta$, so every $V_i$ lies in $T_1+T_2$ plus a
subspace of dimension at most $\zeta$.  As $T_3\subset V_1$ (apply $\kappa_1\otimes1$
to $L_3\otimes T_3$) and $R_{i,j}\subset T_i$, the sum of the three subspaces of
each triple lies in $U_0+T_1+T_2$, or in $U_0+S_{i,j}+T_1+T_2$, plus a subspace of
dimension at most $2\zeta$.  As $C_i\subset U_0\cap T_i$,
$\dim(U_0+T_1+T_2)\le u+g_1+g_2$; and $\dim(U_0+S_{i,j})\le u+g_i$, because $\dim
S_{i,j}=u+\dim T_i-\dim R_{i,j}$ and $R_{i,j}\supset C_i$.  This gives the
first claim.  For the second, $K_X$ lies in every $T_i$ and
every $V_i$, and $C_i\subset U_0\cap T_i\cap R_{i,j}\cap S_{i,j}$; so the three
subspaces of a triple with $i\in\{1,2\}$ contain $C_i\cap K_X$, and those of the
triple with $i=3$ contain $C_1\cap K_X$.  As $K_X$ and $C_i$ lie in $T_i$, $\dim(C_i
\cap K_X)\ge k-g_i$.  Now $(\tfrac32a-b_0)_+\le0.015\,\xi$ and $2b_0<\xi^2/2$, so the
price difference is at most $(0.03\,\xi+\xi^2/2)(g_1+g_2)+0.03\,\xi\zeta\le0.00035
(g_1+g_2)+0.03\,\xi\zeta$.  Therefore
\[
  \Delta(W)\ge\mathbb E_\omega\Bigl[\sum_k\Delta(D_k)+a(d_1-d_2)+b(d_2-d_3)\Bigr]+0.0266
  \,(g_1+g_2)+0.07\,\xi\zeta+\gamma_Ek'_2 .
\]
This is (iii) for the compression just described, and (i), (ii) hold.  Put
$\eta_E=\min(0.0266,\,0.07\,\xi,\,\gamma_E)$.  If one of the integers $g_1,g_2,\zeta,k'_2$
is positive, the right side exceeds the bound by at least $\eta_E$.  Otherwise
$\zeta=0$ gives $\rho=k'_3=0$, and with $k'_2=0$ we get $\dim T_1=k+m$ and
$X=L_1\otimes T_1+B\otimes K_X$ by dimensions; $g_1=0$ gives $T_1=C_1$, so
$P\otimes T_1\subset W$ and $T_1\subset U_0$; and $g_2=0$ gives $\Pi_2\otimes K_X\subset
W$, hence $E\otimes K_X=P\otimes K_X+\Pi_2\otimes K_X\subset W$.  So $W\supset L\otimes
U_0+P\otimes T_1+E\otimes K_X$, which has dimension $u+\dim T_1+k=\dim W$ by
\Cref{lem:flagprice}(b); hence $W$ has the stated form with $(D_1,D_2,D_3)=
(U_0,T_1,K_X)$, and its degree is given by \Cref{lem:flagprice}(b).

(c) Apply (b) over every number field with $\Fbar$ the trivial bundle of rank one.
A line $W$ has all outputs $(K,0,0)$, so $\Delta(W)\ge a$, with $W=L$ or
$\Delta(W)\ge a+\eta_E$; a plane has outputs $(K,K,0)$, so $\Delta(W)\ge b$, with
$W=P$ or $\Delta(W)\ge b+\eta_E$.  As $\Delta(\Ebar)=0$, $a\ge0$ and $b>0$, this
gives the assertions.

(d) By (b), (a) and \Cref{thm:principle}(b).

(e) A positive definite matrix $\Gamma$ of determinant one determines $a$, the
$\theta_i$ and $e^{-a}B$ by $e^{2a}=\Gamma_{11}$, $\theta_i=\Gamma_{1,i+1}/\Gamma_{11}$
and the Schur complement, and $B$ determines $(g_{11},\xi)$; conversely every
choice of $a$, $\theta_1,\theta_2$ and a positive definite $B$ of determinant one
gives such a $\Gamma$.  So the parameters $(\xi,g_{11},a,\theta_1,\theta_2)$ are
continuous coordinates on these matrices, and the strict inequalities define an
open set of parameters.
\end{proof}

\begin{corollary}\label{cor:ratios}
For every $\lambda>0$ there is an absolutely stable letter $\Ebar$ with
$\Q$-subspaces $L\subset P$ of dimensions one and two such that
$\Delta(L)=\lambda\,\Delta(P)>0$ and $\Ebar$ has a compression with prices
$(\Delta(L),\Delta(P))$; so, for all $n\ge0$ and $0\le r\le3^n$, the least value of
$\Delta(W)$ over the $r$-dimensional subspaces $W$ of $E^{\otimes n}$ defined over
$\Qbar$ is $\beta_n(r;\Delta(L),\Delta(P))$, attained over $\Q$.  For $\lambda<2$ one
can take a lattice of \Cref{thm:shear}, and for $\lambda>\tfrac12$ the dual of one.
\end{corollary}

\begin{proof}
Let $0<\lambda<2$.  Choose $0<\xi\le\min\bigl(10^{-2},(2-\lambda)/(50\lambda)\bigr)$,
$1<g_{11}<(1+\xi^2)^{1/2}$, $g_{22}=(1+\xi^2)/g_{11}$, $\theta_1=\theta_2=\tfrac12$ and
$a=\lambda b_0/(1-\lambda/2)$.  Then $0<a<\lambda\xi^2/(2(2-\lambda))\le\xi/100$, and
$a/b=a/(b_0+a/2)=\lambda$; apply \Cref{thm:shear}.  Let $\lambda>\tfrac12$, and let
$\Ebar$ be the lattice just constructed for $1/\lambda$, with $a=\Delta(L)$ and
$b=\Delta(P)$.  By \Cref{lem:dualcomp}, $\Ebar^\vee$ has a compression with prices
$(b,a)$ and the $\Q$-subspaces $P^\perp\subset L^\perp$ with $\Delta(P^\perp)=b=
\lambda a=\lambda\Delta(L^\perp)$.  Applying (iii) over every number field with
$\Fbar$ trivial, lines and planes of $\Ebar^\vee$ have $\Delta\ge b>0$ and $\Delta\ge
a>0$, so $\Ebar^\vee$ is absolutely stable.  The last assertion is
\Cref{thm:principle}(b).
\end{proof}

\subsection{A lattice whose densest line and plane are not incident}

\begin{lemma}\label{lem:orthsplit}
Let $\Ebar=\overline A\oplus\overline B$ be an orthogonal direct sum of Hermitian
vector bundles over $\operatorname{Spec}\OK$ (orthogonal at the archimedean places,
with lattice $L_A\oplus L_B$), and $W\subset E$ a subspace.  Then, with $p_A,p_B$
the projections,
\[
  \Delta(W)\ge\tfrac12\bigl[\Delta(W\cap A)+\Delta(p_BW)+\Delta(W\cap B)+\Delta(p_AW)
  \bigr]+\tfrac12\log2\,\bigl(\dim W-\dim(W\cap A)-\dim(W\cap B)\bigr).
\]
\end{lemma}

\begin{proof}
By \Cref{lem:basic}, $\Delta(W)=\Delta(W\cap A)+\Delta(p_BW)-J_B=\Delta(W\cap B)+
\Delta(p_AW)-J_A$, where $J_B$ is $\sum_vn_v\log|\det|_v$ of the map induced by
$p_B$ from $W/(W\cap A)$ onto $p_BW$, and similarly for $J_A$.  The projections
have norm at most one at every place, so the finite factors are at most one.  At
an archimedean place, let $W''$ be the orthogonal complement of $(W\cap A)\oplus
(W\cap B)$ in $W_\sigma$.  The map for $J_B$ is the identity on $W\cap B$ and maps
$W''$ injectively into the orthogonal complement of $W\cap B$; as
$p_A^*p_A+p_B^*p_B$ is the identity on $W''$, the restrictions of $p_A$ and $p_B$
to $W''$ have singular values $\cos\vartheta_k$ and $\sin\vartheta_k$ for the same
angles, and $\cos\vartheta\sin\vartheta\le\tfrac12$.  So the archimedean factors of
$J_A+J_B$ are at most $-\log2\cdot\dim W''$.  Average the two identities.
\end{proof}

\begin{proposition}\label{prop:nonincident}
Let $\overline{\mathcal H}$ be the hexagonal lattice of covolume one, $\tau=10^{-9}$, and
$s=(e^{6\tau}-e^{-2\tau})^{1/2}$.  Let $\Ebar$ be the Euclidean lattice $\Z
e\oplus P_\Z$ with the metric for which, in $\R e_0\oplus(P_\Z\otimes\R)$ with
$e_0$ a unit vector orthogonal to $P_\Z\otimes\R$, $e$ is $e^{-\tau}e_0+s\,u$ for a
fixed unit vector $u$ of $P_\Z\otimes\R$, and $P_\Z$ is $e^{\tau/2}$ times its
hexagonal embedding.  Let $L=\Q e$ and $P=P_\Z\otimes\Q$.
\begin{enumerate}[label=(\alph*)]
\item $\Ebar$ is a letter, $\Delta(L)=3\tau$, $\Delta(P)=\tau$, and $L\not\subset P$.
\item Every line of $E$ defined over $\Qbar$ other than $L$, and every plane other
than $P$, has $\Delta>0.07$.  So $\Ebar$ is absolutely stable, and $L$ and $P$ are
its unique densest line and plane.
\item $D=L\otimes L+P\otimes P\subset E\otimes E$ has dimension five and
$\Delta(D)=10\tau+\tfrac12\log(1-q^4)<10\tau$, where $q^2=1-e^{-8\tau}$.
\item For all complete flags $0\subset L_j\subset P_j\subset E$, $j=1,2$, defined
over $\Qbar$, and every down-set $S\subset T_2$ with $|S|=5$,
\[
  \sum_{j=1}^2\bigl(\Delta(L_j)N_{j,1}(S)+\Delta(P_j)N_{j,2}(S)\bigr)\ge12\tau>\Delta(D).
\]
So the least value of $\Delta(W)$ over the $5$-dimensional subspaces $W$ of
$E\otimes E$ is strictly smaller than every such value.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) The determinant of the basis $(e,p_1,p_2)$, for a basis $(p_1,p_2)$ of $P_\Z$,
is $e^{-\tau}\cdot e^\tau\cdot1=1$.  $\|e\|^2=e^{-2\tau}+s^2=e^{6\tau}$, and $P_\Z$ has
covolume $e^\tau$.

(b) Let $\Ebar^0$ be the orthogonal sum of the unit line $\Z e$ and $\overline{\mathcal H}$,
on the same lattice, and $\Delta^0$ its $\Delta$.  Let $\ell\ne L$ be a line.  If
$\ell\subset P$, then $\Delta^0(\ell)\ge h$ by \Cref{thm:harper} for $n=1$;
otherwise $\ell\cap L=\ell\cap P=0$, $p_L\ell=L$ and $p_P\ell$ is a line of $P$, and
\Cref{lem:orthsplit} gives $\Delta^0(\ell)\ge h/2+\tfrac12\log2>h$.  Let $Q\ne P$ be a
plane.  If $L\subset Q$, then $Q=L\oplus(Q\cap P)$ and \Cref{lem:orthsplit} gives
$\Delta^0(Q)\ge\Delta^0(Q\cap P)\ge h$; otherwise $Q\cap L=0$, $Q\cap P$ is a line,
$p_LQ=L$ and $p_PQ=P$, and $\Delta^0(Q)\ge h/2+\tfrac12\log2$.  The metric of
$\Ebar$ is that of $\Ebar^0$ composed with the linear map $\Phi$ given by $e_0\mapsto
e^{-\tau}e_0+su$ and $e^{\tau/2}$ on $P_\Z\otimes\R$; $\|\Phi-1\|\le4\sqrt\tau$, so the
norms of $\Ebar$ and $\Ebar^0$, and hence those of $\Lambda^kE$, differ by factors
in $[(1-4\sqrt\tau)^k,(1+4\sqrt\tau)^k]$, at every archimedean place.  For $k\le2$
this changes $\Delta$ by less than $0.001$, and $h>0.0719$.  So the lines other
than $L$ and the planes other than $P$ have $\Delta>0.07$, while $\Delta(L)=3\tau>0$
and $\Delta(P)=\tau>0$; as $\Delta(\Ebar)=0$, $\Ebar$ is stable over every number
field.

(c) $L\otimes L\cap P\otimes P\subset(L\cap P)\otimes E=0$, so $\dim D=5$.  By
\Cref{lem:supermod}, $\Delta(D)=\Delta(L\otimes L)+\Delta(P\otimes
P)-\sum_vn_v\ell_v$, and $\Delta(L\otimes L)=6\tau$, $\Delta(P\otimes P)=4\tau$ by
\Cref{lem:tensor}(iii).  The lattice of $E\otimes E$ is $\Z e\otimes e\oplus e\otimes
P_\Z\oplus P_\Z\otimes e\oplus P_\Z\otimes P_\Z$, so the lattice of $D$ is $\Z e\otimes
e\oplus P_\Z\otimes P_\Z$ and $\ell_v=0$ at the finite places.  At an archimedean
place, $\ell_v=-\log\sin\varphi$, where $\varphi$ is the angle between $e\otimes e$
and $P\otimes P$; its cosine squared is $\bigl(\|p_Pe\|^2/\|e\|^2\bigr)^2=
(1-e^{-8\tau})^2=q^4$, because the component of $e$ orthogonal to $P$ has length
$e^{-\tau}=e^{-4\tau}\|e\|$.  So $\ell_v=-\tfrac12\log(1-q^4)$.

(d) There are exactly three down-sets of size $5$ in $T_2$: the sets whose lines
in the direction $2$ meet them in $(3,2,0)$, $(3,1,1)$ or $(2,2,1)$ points; their
lines in the direction $1$ meet them in $(2,2,1)$, $(3,1,1)$, $(3,2,0)$ points,
respectively.  With $a_j=\Delta(L_j)$ and $b_j=\Delta(P_j)$ their costs are
$a_1+2b_1+b_2$, $2a_1+2a_2$ and $b_1+a_2+2b_2$.  By (b), all $a_j\ge3\tau$ and
$b_j\ge\tau$.  The second cost is at least $12\tau$.  The first is at least
$a_1+b_1$, and since $L_1\subset P_1$ while $L\not\subset P$, either $L_1\ne L$ or
$P_1\ne P$, so $a_1+b_1>0.07$ by (b); the third likewise.  Finally $D$ is defined
over $\Q$ and $\Delta(D)<10\tau$ by (c).
\end{proof}

When the flags are defined over $\Q$, the sum in (d) is $\Delta(W_S)$ for the
spaces of \Cref{lem:flagprice}(a).  So for this lattice, which is absolutely
stable and has a unique densest line and a unique densest plane, not incident,
the least value of $\Delta$ in dimension five on $E\otimes E$ is smaller than the
value of the down-set problem for every choice of flags in the two factors.

\section*{Declaration of generative AI assistance}

The author used Claude (Anthropic) and ChatGPT/Codex (OpenAI) as research and
software-assistance tools for exploratory mathematics, manuscript
organization, citation checking and language editing.  The author reviewed and
approved the final manuscript and accepts full responsibility for its
contents.

\begingroup\raggedright

\endgroup

\end{document}